\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\usepackage{tikz}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf1}\newcommand{\var}{\mathrm{var}}
\newcommand{\crad}{\operatorname{crad}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\SLE}{\mathrm{SLE}}

\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Alberto Gandolfi},pdftitle={Towards a conformal field theory of critical percolation. I. The bulk stress tensor and Ward identities},pdfsubject={Complete-record angular responses, finite-hole densities, and every finite stress hierarchy}}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\enlargethispage{2\baselineskip}
\centering
{\Large Towards a conformal field theory \par of critical percolation.  I.\par}
\vspace{4mm}
{\LARGE\bfseries  The bulk stress tensor \par and Ward identities\par}
\vspace{8mm}
{\large Alberto Gandolfi\textsuperscript{1,2}\par}
\vspace{4mm}
\begin{minipage}{0.96\textwidth}
\centering\small
\textsuperscript{1}Division of Science, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, United Arab Emirates.\par
\vspace{3mm}
\textsuperscript{2}NYUAD Center for Interdisciplinary Data Science \& AI (CIDSAI),\\
NYUAD Research Institute, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, UAE.\par
\vspace{3mm}
Email: \href{mailto:ag189@nyu.edu}{ag189@nyu.edu}\par
\end{minipage}\par
\vspace{3mm}
{\small December 18, 2026\par}
\vspace{1mm}

\begin{minipage}{0.91\textwidth}
\begin{abstract}
We give a probabilistic construction of the bulk holomorphic stress tensor for critical site percolation on the triangular lattice; we determine its joint correlations with the density field for any fixed finite number of separated insertions in the plane.  Building
upon Camia's  cluster-sign density field and  conformal covariance for its correlations in simply connected domains, we extend his  results to domains with finitely many analytic holes. The stress tensor is obtained
with hole of elliptic form.
 Each stress insertion is obtained from the second Fourier coefficient of the connection probabilities as a function of the orientation of the corresponding ellipse. The stress insertions satisfy the conformal Ward identities at central charge zero, as well as sequential stress-collision and contour identities.

\smallskip

{\bf Status of this version.} This is a preliminary preprint. The detailed verification of the mathematical arguments and their dependencies is ongoing and is not yet complete. The manuscript is being made public to make the arguments available for scrutiny and discussion while this verification continues. Its mathematical claims should therefore be regarded as provisional.
\end{abstract}

\par\smallskip
\begingroup
\par

\par
\endgroup

\vspace{7mm}
\vspace{7mm}

\end{minipage}
\vfill
\end{titlepage}
\hypersetup{pageanchor=true}
\pagenumbering{roman}
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

In the direction of defining a Conformal Field Theory (CFT) for percolation, Camia
~\cite{Camia} introduced the density field $\Phi$ of critical percolation by assigning to each open cluster an independent random sign, equally likely to be $+1$ or $-1$. He proved that the correlation functions of this field are conformally covariant in simply connected domains. Further developments are in 
~\cite{CFOPE, CFE}.
The bulk stress tensor and its logarithmic partner have previously been studied in the conformal field theory of critical percolation in ~\cite{VGJS}.

Here, we revisit the density field construction
and extend the result to domains with finitely many holes bounded by analytic curves. This then
allows us to
 construct the bulk holomorphic stress tensor $T$ directly from percolation and derive the Ward identities for its joint correlations with $\Phi$ at any finite collection of distinct points in the plane. 

In fact, the percolation construction of 
the stress tensor starts from the 
question of whether it is possible
to detect the orientation of a small obstacle by measuring the probability that two distant sites are connected. In particular, following Doyon, Riva and Cardy~\cite{DRC}
(which considers the case of SLE  \(\kappa=8/3\), whereas percolation corresponds to \(\kappa=6\)),
we study how the probability of an open path from $u$ to $v$, two distant vertices, depends on the orientation of a shrinking ellipse centered at a third point $w$.

\medskip
\noindent\textbf{A single stress insertion.}
Due to the invariance of the ellipses under a half turn,  the first possible nonconstant Fourier mode in its orientation angle $\phi$ has frequency two. Following ~\cite{DRC}, we extract this mode by averaging the normalized connection probability against $\mathrm{e}^{-2i\phi}$.

For an ellipse with semiaxes $r(1+e)$ and $r(1-e)$, where $0<e<1$, the conformal map
\[
 z\longmapsto z+\frac{er^2\mathrm{e}^{2i\phi}}{z-w}
\]
takes the exterior of the disk of radius $r$ centered at $w$ onto the exterior of the ellipse. Its dependence on $\phi$ and $r$ accounts for both the choice of Fourier mode and the normalization coefficient $er^2$.
 We denote the limit of the normalized Fourier coefficient as 
the lattice mesh tend to zero, and then  $r$ tend to zero,
by $\langle T(w)\Phi(u)\Phi(v)\rangle$ and refer to $T(w)$ as a \emph{stress insertion}. 

The first Ward identity gives
\[
 \frac{\langle T(w)\Phi(u)\Phi(v)\rangle}
      {\langle\Phi(u)\Phi(v)\rangle}
 =\frac{5}{96}\left(\frac{u-v}{(w-u)(w-v)}\right)^2 .
\]
The modulus and phase of this response determine the amplitude and preferred orientation of the second harmonic. Notice that both are independent of the shape parameter $e$.

\medskip
\noindent\textbf{Several stress insertions.}
Several independently rotating ellipses can affect the same connection (Figure~\ref{fig:ellipse-probes}). Even for two ellipses, the joint response contains an interaction term in addition to the product of the individual responses (Appendix~\ref{subsec:stress-pair-examples}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm,>=stealth]
 \fill (0,0) circle (2pt) node[below=4pt] {$u$};
 \fill (12,0) circle (2pt) node[below=4pt] {$v$};
 \node[above=5pt] at (0,0) {\small marked site};
 \node[above=5pt] at (12,0) {\small marked site};
 \begin{scope}[shift={(3,0.30)}]
  \draw[MidnightBlue,fill=MidnightBlue!8,rotate=25] (0,0) ellipse (0.72 and 0.32);
  \fill (0,0) circle (1.3pt);
  \draw[->,MidnightBlue] (120:0.95) arc (120:315:0.95);
  \node at (0,1.35) {$\phi_1$};
  \node at (0,-1.28) {$w_1$};
 \end{scope}
 \begin{scope}[shift={(6,-0.25)}]
  \draw[MidnightBlue,fill=MidnightBlue!8,rotate=-30] (0,0) ellipse (0.62 and 0.28);
  \fill (0,0) circle (1.3pt);
  \draw[->,MidnightBlue] (120:0.85) arc (120:315:0.85);
  \node at (0,1.25) {$\phi_2$};
  \node at (0,-1.15) {$w_2$};
 \end{scope}
 \begin{scope}[shift={(9,0.30)}]
  \draw[MidnightBlue,fill=MidnightBlue!8,rotate=60] (0,0) ellipse (0.69 and 0.30);
  \fill (0,0) circle (1.3pt);
  \draw[->,MidnightBlue] (120:0.95) arc (120:315:0.95);
  \node at (0,1.35) {$\phi_3$};
  \node at (0,-1.28) {$w_3$};
 \end{scope}
\end{tikzpicture}
\caption{An open path from $u$ to $v$ must avoid all three shaded ellipses. We hold their centers $w_j$ fixed and vary their orientations $\phi_j$ independently.}
\label{fig:ellipse-probes}
\end{figure}

For each ellipse we extract the second Fourier coefficient in its orientation angle and divide by $e_jr_j^2$. Our main result, Theorem~\ref{thm:finite-stress}, establishes the existence of the joint correlations
\[
 \langle T(w_1)\cdots T(w_m)\,\Phi(z_1)\cdots\Phi(z_n)\rangle
\]
for fixed $m,n\geq 0$ and distinct insertion points in the plane. After the mesh limit, the ellipses may shrink simultaneously at arbitrary relative rates, and the limiting correlations are independent of these rates and of the ellipse shapes.

Convergence in the density coordinates is distributional throughout: we integrate against smooth functions of the $z_i$ with compact support on which all insertion points remain separated. The resulting correlations are holomorphic in each $w_j$.

The conformal Ward identities at central charge~\mbox{$c=0$} already determine the joint correlations recursively from the density correlations, and each additional stress insertion acts on both the density fields and  the stress tensors already present: it is the latter contribution accounts for the interaction between ellipses. Notice that all correlations of $T$ alone at distinct points vanish, although $\langle T(w)\Phi(u)\Phi(v)\rangle$ is nonzero.

\medskip
\noindent\textbf{The joint limit.}
For one ellipse, the inverse of the map above transforms the hole into a disk. The angular dependence then arises from the displacement of the marked points and the change of scale at each point. This yields a direct proof of the first Ward identity (Section~\ref{subsec:density-identification}). With several ellipses the same map also deforms the other obstacles. The main difficulty is to control the errors uniformly in their relative sizes.

We surround each ellipse by a disk and record which boundary sites are open and which of them are joined by open paths inside the disk. Given the exterior configuration, this information determines whether two exterior sites are connected, even if a connecting path enters the disk repeatedly. An estimate on the angular response of the joint law of this boundary information therefore applies to all such connection events.

Part~\ref{part:angular} shows that, for a fixed surrounding disk, the normalized angular response of this law converges with error $O(r^{1/4})$. Part~\ref{part:density} constructs the density correlations in domains with holes and estimates the effect of joining interior and exterior connections. In Part~\ref{part:stress} we obtain a joint error bound of $C\sum_{j=1}^m r_j^{1/4}$ for fixed separation and a fixed test function. This bound allows the radii to tend to zero independently. Conformal covariance then yields the Ward identities.

\section{Previous results and conventions}\label{sec:background}
We review the probabilistic inputs and earlier constructions related to the results in Section~\ref{sec:results}.

Unless stated otherwise, theorem, equation, and page numbers in citations refer to the arXiv version linked in the bibliography when one is given, and otherwise to the listed publication.

\subsection{Percolation records and arm estimates}
Critical site percolation on $a\mathbb T$, the triangular lattice of mesh $a>0$, assigns independent fair open or closed colors to the hexagonal cells. We use the inner-cell approximation and forced-closed convention of subsection~\ref{subsec:records}. The two banks of an explored slit are kept separate. A frontier occupation word $\mathcal B$ assigns an open or closed color to every labeled frontier cell. Its maximal consecutive runs of one color are the boundary arcs. The precise frontier, word, and conditional law $\Prob^{a,\mathcal B}$ are defined in subsection~\ref{subsec:records}; connections between distinct open arcs are recorded separately. The standard interface representation is described in \cite[Section~1.2]{Camia} and \cite[Section~6.1.2]{Karrila}.

For a disk $D$, the \emph{complete frontier record} consists of the frontier colors and the partition of the open frontier cells according to open connectivity inside $D$. With a prescribed word, this reduces to a partition of its open arcs. An exterior completion attaches exterior colors and connections to this record, as in subsection~\ref{subsec:records}. Distinct open arcs are identified only when an interior or exterior connection joins them.

For a complex measure $m$ on a finite record space $S$, our variation norm is
\begin{equation}\label{eq:tv}
 \|m\|_{\var}=\sum_{s\in S}|m(s)|
 =\sup_{|F|\le1}\left|\sum_{s\in S}F(s)m(s)\right|.
\end{equation}
A completion kernel $C$ is a Markov kernel and satisfies $\|mC\|_{\var}\le\|m\|_{\var}$. A coupling bounds the variation distance between two laws by twice their disagreement probability.

For $j=4,6$, let $\alpha_j^a(s,t)$ be the probability of $j$ disjoint alternating-color arms across the annulus of radii $s<t$. Write $\alpha_j(s,t)$ for the limit at fixed positive radii. Let $\alpha_3^+(s,t)$ be the corresponding half-plane probability for two open arms and one closed arm. Fixed numerical changes of radii are absorbed into constants. We use
\begin{align}
 \alpha_4(s,t)&\le C_p(s/t)^p, &&0<p<5/4,\label{eq:arm4}\\
 \alpha_6(s,t)&\le C_\eta(s/t)^{35/12-\eta}, &&\eta>0,\label{eq:arm6}\\
 \alpha_3^+(s,t)&\le C(s/t)^2.\notag
\end{align}
The bulk bounds follow from the arm exponents in \cite[Theorem~4 and (9)]{SW}. The constant-times-square half-plane bound follows from \cite[Proposition~17, Section~4.6, and Theorem~24(2)]{Nolin}. Fixed-scale convergence, buffered approximations, and prescribed landing arcs are treated in \cite[Section~2.4, Lemma~2.9, Corollary~2.10, and Remark~2.11]{GPS}; see also subsection~\ref{subsec:strip-measure} below.

Russo--Seymour--Welsh (RSW) estimates and the van den Berg--Kesten (BK) inequality give an exponential tail for the number of disjoint open crossings of a fixed-ratio annulus. A closed circuit has uniformly positive probability, so the probability of an open radial crossing is at most $1-c$. BK then bounds the probability of $k$ disjoint such crossings by $(1-c)^k$. These bounds apply to ordinary product occupations in the annulus; see \cite[Section~2.3 and (4.12)]{Nolin}.

\subsection{Density correlations and logarithmic observables}
Give each open cluster an independent symmetric sign, and let $S_v$ be its sign at an open site $v$, and zero at a closed site. Conditional on the colors, a product of signs has mean one exactly when all marked sites are open and each cluster contains an even number of marks. Otherwise its mean is zero \cite[(1.8)--(1.9)]{Camia}.

Use the density variables $\Phi_a(v)=\pi_a^{-1}S_v$, where $\pi_a=\Prob_a(0\leftrightarrow\partial B(0,1))$ under the unmodified full-plane law. For the domains $U$ of Section~\ref{sec:density-statement}, Theorem~\ref{thm:density-admissibility} gives the following limit and transformation law. The correlation
\begin{equation}\label{eq:camia}
 G_{U,n}(\mathbf z)
 =\lim_{a\downarrow0}\E_U^a\prod_{j=1}^n\Phi_a(z_j^a)
\end{equation}
exists at distinct points and satisfies
\begin{equation}\label{eq:densitycov}
 G_{f(U),n}(f\mathbf z)
 =\prod_{j=1}^n|f'(z_j)|^{-5/48}G_{U,n}(\mathbf z)
\end{equation}
for the conformal bijections $f$ specified in that theorem. Here $z_j^a$ approximates $z_j$ and $\E_U^a$ averages colors and signs. The limiting density insertion $\Phi$ has weights $h_\Phi=\bar h_\Phi=5/96$. For the full-plane random distribution, see \cite[Theorem~1.7]{Camia}. A fixed rescaling to unit plane two-point coefficient is used only in Appendix~\ref{subsec:pair-normalization}.

The rooted one-arm normalization satisfies
\begin{equation}\label{eq:onearm}
 \lim_{a\downarrow0}
 \frac{\Prob_a(0\leftrightarrow\partial B(0,d))}{\pi_a}
 =d^{-5/48},\qquad d>0,
\end{equation}
as in \cite[(2.1)]{Camia}. The one-arm exponent is due to Lawler, Schramm and Werner \cite{LSW}; the ratio limit at two fixed outer scales is given by Garban, Pete and Schramm \cite[Section~5.1]{GPS}. Lemma~\ref{lem:weightedroot} treats the exact marked partition with prescribed closed circuits away from the roots. Theorem~\ref{thm:density-admissibility} also supplies the $L^1$ completion bound~\eqref{eq:density-completion}, uniform over holes inside fixed separated source regions.

Camia and Feng studied the logarithmic term in the four-density correlation \cite[Theorem~1.1]{CFOPE} and the percolation energy field and its logarithmic partner \cite[Section~1]{CFE}. The Ward identities in Theorem~\ref{thm:finite-stress} use the density correlations of Theorem~\ref{thm:density-admissibility}.

\subsection{Continuum interfaces and two-curve estimates}
Camia and Newman establish the full interface scaling limit and its conformal invariance \cite[Theorems~1 and~7]{CN}. The quad-crossing topology has continuous restriction to subdomains \cite[Theorem~1.13(4)]{SS}. For a chordal exploration the convergence to $\SLE_6$ in \cite[Section~5, statement (S)]{CN} concerns a Jordan domain with two distinct marked boundary points and approximating marked Jordan boundaries. Section~\ref{sec:roots} uses the joint quad and loop records for fixed positive scales. In an explored domain we distinguish the two banks of each slit, the marked cuts and their access paths, as specified in subsection~\ref{subsec:records} and Proposition~\ref{prop:compactaccess}. The complete-record angular limits of Theorem~\ref{thm:main} use the rows defined in subsection~\ref{subsec:records} and their completion across meshes in subsection~\ref{subsec:rowcompletion}.

For fixed finite alternating boundary data, Karrila proves joint percolation-interface convergence in disk coordinates, including under marked Carath\'eodory approximation \cite[Section~5.1.1, Theorem~5.8, and the proof of Proposition~6.2]{Karrila}. Karrila's Proposition~5.9 and Theorem~5.10 give the conditional Markov property, positive link-pattern probabilities, and conditional convergence. Uniqueness after uniformization \cite[Theorem~4.2]{ZhanMulti} identifies the fixed-pattern limits as global multiple SLE$_6$. Proposition~1.4 of Beffara--Peltola--Wu concerns FK-Ising; their Remark~1.5 states the percolation extension \cite{BPW}. Theorem~\ref{thm:karrila-criterion} states this criterion with numbered hypotheses; Lemma~\ref{lem:perc-multiple} verifies them for percolation and relates the conclusion to their proof. Proposition~\ref{prop:compactaccess} applies this criterion to the domains left by our exploration, after verifying that they belong to the required model class and converge in the marked sense conditional on the complete transcript. Only disk-coordinate convergence and observables in a compact interior region are used. The stronger convergence of full curves in the physical plane is covered by Karrila's rough-domain theorem \cite[Theorem~4.2]{KarrilaRough}, under the additional endpoint hypotheses stated there.

Condition on all but two curves of a global multiple-SLE law. When the remaining four endpoints lie on one complementary component, the conditional pair has the two-SLE law there. The retained curves have their marginal law, which includes the remaining pair's partition weight. Lemma~\ref{lem:perc-multiple} derives this weight from Zhan's cascade and normalization identities \cite[(2.4)--(2.5), (3.4), and Lemma~3.6]{ZhanMulti}. Lemma~\ref{lem:buffered-pairs} then proves the selected-pair decomposition and its continuum passage.

Let $(\gamma_1,\gamma_2)$ have a two-$\SLE_6$ law in a simply connected domain $U$, with four distinct marked boundary prime ends and a fixed admissible connectivity pattern. Write $\mathfrak g_U(w)$ for its two-curve Green function, normalized as in \cite[Theorem~1.1 and Definition~1.3]{ZhanGreen}. For $w\in U$, the joint approach probability has exponent $5/4$. As $r\downarrow0$,
\begin{equation}\label{eq:greenpositive}
 \Prob_U\{\gamma_1,\gamma_2\text{ both meet }B_r(w)\}
 =c\mathfrak g_U(w)r^{5/4}
 \left[1+O\left((r/\dist(w,\partial U))^{11/15}\right)\right].
\end{equation}
The error constant is uniform in the four boundary endpoints \cite[Theorem~1.1, (1.1)--(1.3)]{ZhanGreen}. We use this positive scalar estimate in the argument below. The weighted second-angular kernel and complete-record angular stabilization are established separately in Theorems~\ref{thm:reference-kernel} and~\ref{thm:main}.

\subsection{Related stress constructions}
Doyon, Riva and Cardy extract spin two from small elliptical perturbations and obtain Ward recursions under conformal restriction and stated regularity assumptions \cite{DRC}. Doyon's construction for dilute CLE, $8/3<\kappa\le4$, gives Ward identities and the stress transformation law under explicit continuity and differentiability hypotheses \cite[Hypotheses~3.1--3.3 and~5.1; Theorems~5.4--5.5]{Doyon}.

Chelkak, Glazman and Smirnov construct a discrete stress observable for the loop $O(n)$ model. In its critical Ising specialization, they prove convergence of one- and two-stress correlations and mixed stress--energy/spin correlations \cite{CGS}. Baverez and Jego construct two commuting Virasoro representations for simple SLE loop measures, with $0<\kappa\le4$ \cite{BJ}.

Camia and Feng identify, up to normalization, a boundary stress tensor and its logarithmic partner in the collision expansion of boundary density correlations \cite[Section~2.2, (2.14)--(2.17)]{CFLog}. Their comparison of crossing events before and after removing a small boundary-attached region relates the response to a boundary three-arm event \cite[Section~3.3, Figure~2]{CFLog}. This gives a percolation antecedent for relating stress insertions to domain perturbations. Their boundary field identification uses the formal limits in (2.16) and (3.35) of that paper.

Camia, Foit, Gandolfi and Kleban identify the Brownian loop soup bulk stress tensor through the second angular mode of an edge-field product. They compute its two-point function and Ward correlations with two edge fields or two layering fields \cite{BLSStress}.

Kupiainen and Oikarinen construct correlations with arbitrary finite numbers of stress insertions in probabilistic Liouville theory on the sphere, with vertex charges satisfying the Seiberg bounds \cite{KO}. These correlations are defined by differentiation with respect to the metric. Smoothness in the metric, diffeomorphism covariance, and Weyl covariance then give Ward identities \cite{KO}.

Here the local source is a shrinking, rotating closed ellipse. Complete-record estimates construct the completed local rows of Theorem~\ref{thm:main}. Together with the fixed-radius density mesh limits and the $L^1$ completion bound, these yield the density-tested stress correlations of Theorem~\ref{thm:finite-stress}. Their Ward action follows from conformal changes of variables. We use $T$ for the insertion defined through these correlation limits, a convention also used in \cite{BLS}. The Ward hierarchy, sequential collision identities, and contour relations hold within the tested correlations specified in Section~\ref{sec:ward}.

\subsection{The bulk stress tensor and its logarithmic partner}\label{subsec:log-stress}
The spin-two scaling dimension underlying our angular estimate is already present in the logarithmic CFT description of percolation. Vasseur, Gainutdinov, Jacobsen and Saleur identify a bulk spin-two four-leg field $X_\kappa$ whose weights in the dense-loop Coulomb-gas continuation, written with their parameter $g=16/\kappa$, are
\[
 h_X(\kappa)=\frac32+\frac3\kappa,\qquad
 \bar h_X(\kappa)=-\frac12+\frac3\kappa,\qquad
 x_X(\kappa)=h_X+\bar h_X=1+\frac6\kappa;
\]
see \cite{VGJS}. At $\kappa=6$ these weights become $(2,0)$, the collision point with the holomorphic stress tensor. Thus the exponent $5/4+3/4=2$ in Proposition~\ref{prop:clean} agrees with a known CFT dimension. Away from $\kappa=6$, this continuation follows the four-leg field, whose dimension differs from the constant stress dimension two. Our construction and estimates concern $\kappa=6$. The new input is the uniform angular control of complete frontier records, its completion against density observations, and the resulting joint limits and Ward identities.

In the normalization in which the zeroth Virasoro modes act by $L_0t=2t+T$ and $\bar L_0t=T$, the bulk logarithmic pair has two-point functions
\[
 \langle T(z)T(0)\rangle=0,\qquad
 \langle T(z)t(0)\rangle=\frac b{z^4},\qquad
 \langle t(z,\bar z)t(0)\rangle
 =\frac{\theta-2b\log|z|^2}{z^4}.
\]
Here $\theta$ is a normalization-dependent constant. Vasseur et al. obtain $b_{\rm bulk}=-5$ from periodic lattice calculations and a Coulomb-gas/OPE argument \cite{VGJS}. The shift $t\mapsto t+\lambda T$ changes $\theta$ by $2\lambda b$ and preserves the logarithmic coefficient. These statements concern the bulk stress partner; the boundary construction recalled above has its own logarithmic coupling.

Our local ellipse variables have exactly zero vacuum two-point function at every mesh whenever their supports are disjoint; see subsection~\ref{subsec:densitycompletion}. Hence their limiting stress insertion satisfies $\langle TT\rangle=0$ before any comparison with logarithmic CFT. Within a pair with the displayed two-point functions and $b\ne0$, a fixed linear combination $A=\alpha T+\beta t$ satisfies
\[
 z^4\langle A(z)A(0)\rangle
 =2\alpha\beta b+\beta^2\bigl(\theta-2b\log|z|^2\bigr).
\]
Vanishing at all separated points forces $\beta=0$. The nonzero Ward action on densities, exemplified by~\eqref{eq:one-stress-pair}, fixes the remaining stress normalization. Thus the lattice identity excludes a nonzero logarithmic-partner component within this standard pair, while the Ward identities identify the stress action in the correlation sector constructed here. The zero alone is not a uniqueness statement about fields in a full logarithmic CFT. It remains to construct $t$ and its mixed correlation with $T$, and to determine $b$ from percolation limits.

\section{Local sources and main results}\label{sec:results}
We introduce the local sources and summarize the geometric estimates, using the definitions and precise hypotheses at the later locations indicated below. The spectral, density, and stress results are stated in Sections~\ref{sec:spectral}, \ref{sec:density-statement}, and~\ref{sec:ward}; this section gives an overview and the proof dependencies.

\subsection{The source is a finite probability experiment}\label{subsec:source-experiment}
At each stress center, rotate a small ellipse with semiaxes $r(1+e)$ and $r(1-e)$ and force its inner-cell approximation closed. The second angular Fourier coefficient defines the local variable $\tau_{a,r,e}$ and the signed complete-record rows $V_{r,e}$ and $Q_{r,e}=r^{-2}V_{r,e}$. Subsection~\ref{subsec:angular-sources} gives the formal definitions, the comparison defect $\Delta_{r,b,e}$, and the exact forcing identity. The identity turns correlations with $\tau$ into angular averages of observations in the domains with closed holes. It also gives zero expectation for every nonempty product of local sources with disjoint supports. The angular prescription has a precedent in \cite{DRC}.

\subsection{Two geometric estimates}
\emph{Strip regularity.}
Theorem~\ref{hyp:strip}, stated and proved in subsection~\ref{subsec:strip-measure}, controls the variation of the complete frontier-record law under a small normal displacement of a closed analytic hole. Its hypotheses use the shape bounds and record conventions of subsection~\ref{subsec:records}; its estimate is preserved by exterior completion.

\emph{Protected exploration.}
Theorem~\ref{hyp:collar}, stated and proved in subsection~\ref{subsec:marked-separation}, reduces arbitrary frontier words to controlled finite interface problems while retaining the original record. The exploration leaves a protected disk unqueried and has a common transcript for every allowed ellipse, in the precise sense of Lemma~\ref{lem:completion}. The theorem combines the completion identities, an exponential bound on the number of surviving tips, a separation estimate, and marked compact exhaustion. Proposition~\ref{prop:compactaccess} then applies the interface-convergence criterion to the conditional residual laws.

\subsection{Main results}
\emph{Complete-record angular stabilization.}
Theorem~\ref{thm:main}, stated and proved in subsection~\ref{subsec:rowcompletion}, gives the uniform $9/4$ defect estimate and arbitrary-radius Cauchy bound for the angular rows. It constructs the completed local limit $T_{D,e}(w)$, including the version uniform over prescribed frontier words. The shape parameter remains part of this local limit. Scalar limits obtained by applying exterior observations also require the fixed-radius mesh limits in subsection~\ref{subsec:jointlimits}.

\emph{Angular spectrum and kernel.}
Proposition~\ref{prop:angular-spectrum} gives the spectrum of the second-angular generator, and Theorem~\ref{thm:reference-kernel} gives the uniform kernel estimate. The operator realization and its identification with the probabilistic semigroup are proved in Propositions~\ref{prop:sector-realization} and~\ref{prop:FK-realization}. The angular kernel with $V$ follows from~\eqref{eq:phasegauge}.

\emph{Density correlations.}
The density variables are the normalized cluster-sign variables $\Phi_a$ of~\eqref{eq:field}; their limiting insertion has weights $h_\Phi=\bar h_\Phi=5/96$. Theorem~\ref{thm:density-admissibility} constructs the density correlations from exact marked partitions in the finite-hole domains of Section~\ref{sec:density-statement}, with covariance~\eqref{eq:covariance} and the uniform completion bound~\eqref{eq:density-completion}. Subsection~\ref{subsec:fixed-radius-density} proves the mesh limits~\eqref{eq:tested-angular-limit} for geometric angular sources at fixed positive radii. These are the inputs used in subsection~\ref{subsec:jointlimits}.

\emph{Stress correlations and Ward identities.}
Theorem~\ref{thm:finite-stress} constructs every fixed finite number of stress insertions against density observations and identifies their limits with the Ward recursion~\eqref{eq:Hrecursion}. The quantitative bounds are~\eqref{fin:raw-error} and~\eqref{fin:center-modulus}.

Appendix~\ref{sec:ward-consequences} records consequences of the recursion, including the sequential stress collision formula~\eqref{fin:TT}. Within the limiting correlations, subtracting its double and simple poles and then merging the two centers defines $:TT:$ in Proposition~\ref{fin:normal-square}. Within the same tested correlations, the contour modes~\eqref{fin:modes} satisfy $[L_p,L_q]=(p-q)L_{p+q}$, as proved in~\eqref{fin:witt}. The stress response with two densities is nonzero by~\eqref{eq:one-stress-pair}, while separated stress-only correlations vanish by~\eqref{eq:stress-vacuum-zero}. Complex conjugation gives the purely antiholomorphic hierarchy. Section~\ref{sec:scope} discusses simultaneous collisions, mixed Ward identities, and further observables.

\subsection{Proof dependencies}\label{subsec:proof-dependencies}
Part~\ref{part:angular} proves the complete-record estimate of Theorem~\ref{thm:main}. Section~\ref{sec:strip} controls shape changes, and the operator and angular analysis in Sections~\ref{sec:spectral}--\ref{sec:clean} gives the two-curve estimate. Section~\ref{sec:resampling} justifies the conditional-pair reduction using percolation convergence and Zhan's cascade law. Proposition~\ref{prop:compactaccess} verifies the convergence hypotheses for the explored residual domains. Protected exploration and Section~\ref{sec:cauchy} then give the uniform Cauchy bounds.

Part~\ref{part:density} proves Theorem~\ref{thm:density-admissibility}. Lemma~\ref{lem:weightedroot} gives the fixed-root limits. Their even-block sum gives the finite-hole density correlations. Part~\ref{part:density} also supplies the completion bound for arbitrary rows and the mesh limits at fixed radii for geometric angular sources. Sections~\ref{sec:roots}--\ref{sec:cov} distinguish the simply connected cluster theorem of Camia--Conijn--Kiss from their restricted-configuration theorem for arbitrary domains, and supply the shielding and transport needed for the holes.

For $m\ge2$, Part~\ref{part:stress} combines these inputs to establish the joint stress limits. Conformal transport and induction identify the limits with the Ward recursion in Theorem~\ref{thm:finite-stress}. Shape independence holds for these density-tested correlations; the complete-record limit~\eqref{eq:completed-stress} retains its shape parameter.

For $m=1$, the direct argument in subsection~\ref{subsec:density-identification} uses Part~\ref{part:density}, the elementary four-arm hole-influence bound~\eqref{eq:holeinfluence}, and smooth test transport to obtain the limit and Ward identity. Its error involves derivatives of the test. The stronger bounds~\eqref{fin:raw-error} and~\eqref{fin:center-modulus}, proportional to $\|\psi\|_{L^1}$, use Part~\ref{part:angular} for every $m\ge1$, including $m=1$.

\part{The signed angular response}\label{part:angular}

\section{The local boundary-strip argument}\label{sec:strip}
To compare the boundary connections obtained by forcing either of two nearby holes closed, we use a common probability space and record the connections at the outer boundary.

\emph{Conventions.}
We use the complex \(L^2\) inner product \(\langle f,g\rangle_{L^2(\mu)}=\int\overline f g\,d\mu\). A subscript on an \(O\)-bound indicates the parameters on which its constant may depend.

\emph{Notation.}
We use $U,D$ for planar domains, $K$ for closed holes, and $Q$ for normalized angular rows. We reserve $\Delta$ for the comparable-radius defect~\eqref{eq:defect}; the signed surgery row is $\mathsf J_{\alpha,ij}$, defined in~\eqref{eq:surgery-row}. Geometric boxes are $\mathsf B$, and compact sets of insertion coordinates are $\mathscr C$. Angular kernels are $\mathsf K_t$, the unitary identification is $\mathscr I$, and generic distributions are $\mathscr F$. The crossing event is $\mathsf{Cross}$, with probability $p_{\rm cr}$; $p_\alpha$ denotes a link-pattern probability. We write $h_\Phi=5/96$ for the density weight, use $\delta_w$ for center displacements, and write $\|\cdot\|_{C^k}$ for derivative norms of tests. Other local symbols are defined where they occur.

\subsection{Configurations, records, and separating paths}\label{subsec:records}
Consider critical site percolation on the triangular lattice $a\mathbb T$ of mesh $a>0$. We identify each site with its hexagonal cell; adjacent cells share an edge. Each random cell is independently open (occupied) or closed with probability $1/2$. A path, understood as a sequence of adjacent cells, is open or closed when all its cells have that color, and simple when it visits each cell at most once. For a planar set $H$, its inner-cell approximation $H^a$ consists of the cells contained in $H$. To \emph{force $H$ closed}, we close every cell of $H^a$ and keep the sampled colors elsewhere.

A Jordan body is the closure of the region enclosed by a simple closed curve. Let $K,K'$ be strictly convex Jordan bodies with real-analytic boundaries. Fix a size $\rho>0$ and uniform constants $\eta\in(0,1)$ and $M>1$. Each body contains a disk of radius $\eta\rho$ and is contained in a disk of radius $M\rho$. For either body $H$, let $n_H(x)$ be the outward unit normal at $x\in\partial H$. The normal map $(x,t)\mapsto x+t n_H(x)$ must be injective for $x\in\partial H$ and $|t|<\eta\rho$, and its image is the \emph{tubular neighborhood}. At each boundary point we require a \emph{boundary chart}, an injective analytic map $f$ on the disk of radius $\eta\rho$ centered there. It takes the boundary portion to the real axis and the exterior side to the upper half-plane, with $M^{-1}\le |f'|\le M$. These bounds define the shape class used below.

Normal displacement at most $\delta$ means that $\partial K'$ is obtained from $\partial K$ by moving each point along its normal by at most $\delta$. Assume $0<\delta\le c\rho$, with $c$ sufficiently small in terms of $\eta,M$.

Write $B(w,r)=\{z\in\C:|z-w|<r\}$. Choose $D=B(w,d_0)$ with $K\cup K'\subset B(w,C_0\rho)$ and $d_0\ge2C_1\rho$, where $C_1>C_0$ is fixed sufficiently large in terms of $\eta,M$ to enclose the local witness regions used below. Its lattice frontier $\Gamma_a$ consists of cells of $D^a$ adjacent to a cell outside $D^a$. This frontier is the \emph{remote cut}. The geometric constants $C_0,C_1$ and the constants $c,C$ depend only on $\eta,M$; $c,C$ may change between estimates. The mesh limit is always taken with $\rho,\delta,d_0$ fixed.

A \emph{frontier occupation word} is a map
\[
 \mathcal B:\Gamma_a\longrightarrow\{\mathrm{open},\mathrm{closed}\}.
\]
Every entry retains its frontier-cell label. Each boundary edge inherits the label and color of its incident frontier cell. Read these labeled boundary edges in cyclic order; maximal consecutive runs of one color are the boundary arcs. The two banks of a later explored slit are kept as separate boundary sides. The conditional law $\Prob^{a,\mathcal B}$ fixes the colors on $\Gamma_a$ to this word and leaves every other sampled cell independent and fair. The containing domain is understood from the notation. Open connections between different boundary arcs are determined by paths and are recorded separately.

For a sampled configuration $\omega$ and a hole $H\subset D$, let $\omega^H$ be the configuration after forcing $H^a$ closed. Its \emph{complete frontier record} is the random variable
\[
 S^H(\omega)=\bigl(\mathcal B^H(\omega),\mathcal P^H(\omega)\bigr).
\]
Here $\mathcal B^H(\omega)$ lists the colors of all cells of $\Gamma_a$ in $\omega^H$, and $\mathcal P^H(\omega)$ partitions its open frontier cells: two belong to the same block exactly when an open path in $D^a$ joins them in $\omega^H$. Write $\nu_H^{a,d_0}$ for the law of $S^H$ under the unconditioned product law and $\mathcal S_a$ for the common finite set of color-and-partition records for this mesh and frontier.

A \emph{row} on $\mathcal S_a$ is a finite complex measure, represented by the vector of its masses $(m(s))_{s\in\mathcal S_a}$. Thus
\[
 m=\sum_{s\in\mathcal S_a}m(s)\delta_s,
 \qquad m(F)=\sum_{s\in\mathcal S_a}m(s)F(s),
\]
where $\delta_s$ is unit mass at $s$ and $F$ is any function on the record space. The law $\nu_H^{a,d_0}$ is a probability row. Angular averages and differences of these laws are complex rows. The \emph{variation norm} of a row is
\[
 \|m\|_{\var}=\sum_{s\in\mathcal S_a}|m(s)|
             =\sup_{|F|\le1}|m(F)|.
\]
The same terminology applies to rows on the finite arc-partition spaces used below.

Attaching a fixed exterior configuration joins the corresponding frontier classes; this operation is an \emph{exterior completion}. If $c$ is its map from local records to completed records, its action on a row is the pushforward
\[
 (mc)(t)=\sum_{s:c(s)=t}m(s).
\]
The triangle inequality gives $\|mc\|_{\var}\le\|m\|_{\var}$. Random exterior data give the completion kernels defined in subsection~\ref{subsec:rowcompletion}.

Choose inward and outward parallel offsets of $K$, obtained by constant normal displacements and denoted by $K^-$ and $K^+$. Choose them so that $K^-\subset K,K'\subset K^+$ and their normal separation is at most $C\delta$. The region $K^+\setminus K^-$ is the \emph{boundary strip}. Sample the cells outside $K^-$ once, and use those same colors for all four holes, closing the cells of the chosen hole. This construction is the \emph{coupling}; $\Prob$ denotes its probability law. The variables $S^{K^-}(\omega)$ and $S^{K^+}(\omega)$ are the records just defined with $H=K^-$ and $H=K^+$, evaluated using this same sample $\omega$. A \emph{discrepancy} means that these two records differ. The frontier colors agree, and closing cells can only split open connectivity classes. Equality of the two extreme records therefore implies equality of the intermediate records. One-cell adjustments, of size $O(a)$, make the lattice envelopes nested.
Summing the differences of the record indicators gives the coupling bound
\[
 \|\nu_{K'}^{a,d_0}-\nu_K^{a,d_0}\|_{\var}
 \le 2\Prob(S^{K'}\ne S^K)
 \le 2\Prob(S^{K^-}\ne S^{K^+}).
\]

An \emph{arm} is a path joining the inner and outer boundaries of a specified annular region. Multiple arms are pairwise disjoint; alternating arms have alternating colors in cyclic order. A \emph{sampled} arm uses the independent random colors in the coupling. A \emph{crosscut} is a simple curve with distinct endpoints on the outer boundary and interior in the domain. Lattice paths are drawn through their cells, with one-cell endpoint adjustments. A \emph{port} is a specified open cell of $\Gamma_a$, used as an endpoint of a connection inside $D^a$. For two distinct ports, choose disjoint short boundary contacts within the incident cells. Their \emph{complementary outer arcs} are the two intervening boundary portions. A closed crosscut separating the ports has one endpoint on each complementary arc; the cell-level endpoint adjustments are described in the proof below. We use the planar crossing alternative: for four successive boundary arcs, failure of an open crossing between one pair of opposite arcs gives a closed crossing between the other pair.

\begin{lemma}[Sampled exterior tails]\label{lem:tails}
If the extreme records differ, there are occupied frontier ports $u,v$, a simple open path $\gamma$ joining them in the smaller-hole configuration, and a closed crosscut $\lambda$ separating them in the larger-hole configuration. The portions of $\lambda$ before its first and after its last visit to $K^+$ are disjoint paths of sampled closed sites from the hole to the two complementary outer arcs.
\end{lemma}

\begin{proof}
The frontier colors agree under the coupling. A discrepancy therefore implies that two open frontier cells are connected only in the smaller-hole configuration. Erasing loops from a connecting path gives $\gamma$. Apply the crossing alternative with the ports as one pair of opposite boundary arcs. The other pair consists of the complementary frontier arcs. A single-cell port can be thickened within its own open cell or extended through a short exterior strip. These extensions are disjoint and add no interior connection. The larger-hole configuration therefore has a closed separator; erase loops to obtain $\lambda$.

If $\lambda$ avoided the changed region, it would already separate $u$ and $v$ in the smaller-hole configuration, a contradiction. Trim at its first and last visits to $K^+$. Simplicity makes the retained tails disjoint, and their interior sites lie outside $K^+$; these sites were sampled, not forced. Endpoint adjustments of one lattice cell do not affect this statement.

\end{proof}

\begin{lemma}[Deterministic-box witness]\label{lem:stripwitness}
If the records differ as in Lemma~\ref{lem:tails}, at least one of at most $C\rho/\delta$ fixed square boxes near $\partial K^-$ has the following property. Two sampled open arms and one sampled closed arm join the box to distance $c\rho$, outside $K^-$. Each box has diameter $C'\delta$; a box with these arms is called a \emph{witness}. In addition, four alternating sampled arms cross an outer annulus centered at $w$, from radius $C_1\rho$ to a radius comparable to $d_0$. This annulus is disjoint from all the local three-arm regions.
\end{lemma}
The witness boxes in the next proof are selected before the paths are observed.
\begin{proof}
Cover $\partial K^-$ by squares of diameter a fixed multiple of $\delta$, chosen before sampling. Choose them with bounded overlap: each point belongs to at most a fixed number of squares. The boundary length is $O(\rho)$, so at most $C\rho/\delta$ squares are needed. Take $a/\delta$ sufficiently small. Draw paths through cell centers and, when necessary, move their terminal pieces within one cell to separate corner contacts. Let $p,q$ be the attachment points of the two sampled closed tails from Lemma~\ref{lem:tails}, and denote those tails by $\lambda_p,\lambda_q$.

The tails have their interiors outside $K^+$. Connect $p$ and $q$ to $K^-$ by inward normal segments and join their inner ends inside $K^-$. The tubular-neighborhood bounds give segment lengths $O(\delta)$. If the attachment cells are within $O(\delta)$ of each other, use their distinct entrance edges. Two short, disjoint connector arcs then fit in one enlarged boundary neighborhood. Join their inner ends inside $K^-$. Erase redundant portions and adjust the curve within one cell to obtain a simple crosscut with the same outer endpoints as $\lambda$. These endpoints separate $u$ from $v$ along the frontier. The replacement crosscut therefore separates the two ports. Figure~\ref{fig:sampled-strip-witness} shows both cases. The connectors are auxiliary geometric curves without a percolation color.

The simple open path $\gamma$ cannot cross either sampled closed tail or enter the forced-closed cells of $K^-$. It must meet a short connector arc. Enlarge the fixed cover so that one box $\mathsf B$ contains this arc and its adjacent closed-tail attachment. A uniform enlargement suffices and preserves the bound on the number of boxes. Orient $\gamma$ from $u$ to $v$. Retain its portion before its first visit to $\mathsf B$ and its portion after its last visit to $\mathsf B$. Reverse the first portion and remove the parts in $\mathsf B$. The resulting branches, denoted by $\gamma_-$ and $\gamma_+$, are disjoint sampled open paths from $\mathsf B$ to the frontier. For the selected closed tail, retain the portion after its last visit to $\mathsf B$. This gives a sampled closed branch to the frontier. Simplicity makes the open branches disjoint, and their color separates them from the closed branch.

Choose a point of $\partial K^-$ within $O(\delta)$ of $\mathsf B$ and a ball of radius $c\rho$ contained in its boundary chart. All three frontier endpoints lie outside this ball because $d_0\ge2C_1\rho$. Stop each branch at its first exit from the ball. This gives the three required arms between $\mathsf B$ and that circle, outside $K^-$. The construction using first and last visits excludes further visits to $\mathsf B$. Returns elsewhere in the strip preserve the exit paths and their disjointness. Every retained cell outside $\mathsf B$ has its sampled color.

For the outer event, take $B(w,C_1\rho)$ enclosing the hole and every local stopping ball. On each open branch and each closed tail, retain the portion after its last departure from this disk. These four disjoint paths cross the outer annulus. Their endpoints alternate in color because the crosscut ends on the two complementary frontier arcs between $u$ and $v$. Planarity preserves this order through the annulus. Choosing $C_1$ sufficiently large makes the local three-arm regions and the outer four-arm annulus disjoint, with their locations fixed before sampling.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\def\witnesscell#1#2#3{%
  \begin{scope}[shift={({0.27*(#1)},{0.22+0.311769*(#2+0.5*(#1))})}]
  \path[draw=gray!35,fill=#3,line width=0.15pt]
    (0:0.18)--(60:0.18)--(120:0.18)--(180:0.18)--(240:0.18)--(300:0.18)--cycle;
  \end{scope}}
\begin{scope}
  \fill[gray!35] (-1.7,-0.55) rectangle (3.2,0);
  \foreach \i in {-5,...,11}{\foreach \j in {-6,...,12}{
    \pgfmathsetmacro{\yy}{0.22+0.311769*(\j+0.5*\i)}
    \ifdim\yy pt>0.17pt\ifdim\yy pt<2.8pt
      \witnesscell{\i}{\j}{white}
    \fi\fi}}
  \foreach \j in {2,...,10}{\witnesscell{-4}{\j}{MidnightBlue!65}}
  \foreach \i/\j in {-3/2,-2/1,-1/1,0/0,1/0,2/-1,3/-1}{\witnesscell{\i}{\j}{MidnightBlue!65}}
  \foreach \j in {-2,...,6}{\witnesscell{4}{\j}{MidnightBlue!65}}
  \foreach \j in {2,...,8}{\witnesscell{0}{\j}{BrickRed!70}}
  \foreach \j in {-3,...,3}{\witnesscell{10}{\j}{BrickRed!70}}
  \draw[gray!70,dashed] (-1.65,0.66)--(3.15,0.66);
  \draw[black,densely dotted,thick] (0,0.84)--(0,-0.24)--(2.7,-0.24)--(2.7,0.84);
  \draw[black,thick] (-0.72,-0.04) rectangle (0.72,1.06);
  \node[anchor=north west,font=\small] at (-0.72,1.06) {$\mathsf B$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (0.12,0.86) {$p$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (2.82,0.86) {$q$};
  \node[font=\small,fill=white,inner sep=1pt] at (-1.10,1.78) {$\gamma_-$};
  \node[font=\small,fill=white,inner sep=1pt] at (1.10,1.78) {$\gamma_+$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (0.18,2.22) {$\lambda_p$};
  \node[font=\small,anchor=east,fill=white,inner sep=1pt] at (2.52,2.22) {$\lambda_q$};
  \node[font=\small] at (-1.08,3.02) {$u$};
  \node[font=\small] at (1.08,3.02) {$v$};
  \node[font=\small] at (1.35,-0.44) {$K^-$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (1.55,0.66) {$\partial K^+$};
  \node[font=\small] at (0.75,-0.95) {(a) Separated attachments};
\end{scope}
\begin{scope}[shift={(6.3,0)}]
  \fill[gray!35] (-2,-0.55) rectangle (1.7,0);
  \foreach \i in {-7,...,6}{\foreach \j in {-4,...,13}{
    \pgfmathsetmacro{\yy}{0.22+0.311769*(\j+0.5*\i)}
    \ifdim\yy pt>0.17pt\ifdim\yy pt<2.8pt
      \witnesscell{\i}{\j}{white}
    \fi\fi}}
  \foreach \j in {3,...,11}{\witnesscell{-6}{\j}{MidnightBlue!65}}
  \foreach \i/\j in {-5/3,-4/2,-3/2,-2/1,-1/1}{\witnesscell{\i}{\j}{MidnightBlue!65}}
  \foreach \j in {0,...,8}{\witnesscell{0}{\j}{MidnightBlue!65}}
  \foreach \j in {4,...,9}{\witnesscell{-2}{\j}{BrickRed!70}}
  \foreach \j in {2,...,7}{\witnesscell{2}{\j}{BrickRed!70}}
  \draw[gray!70,dashed] (-1.95,0.98)--(1.65,0.98);
  \draw[black,densely dotted,thick] (-0.54,1.15)--(-0.54,-0.24)--(0.54,-0.24)--(0.54,1.15);
  \draw[black,thick] (-0.95,-0.04) rectangle (0.95,1.44);
  \node[anchor=north west,font=\small] at (-0.95,1.44) {$\mathsf B$};
  \node[font=\small,anchor=east,fill=white,inner sep=1pt] at (-0.66,1.15) {$p$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (0.66,1.15) {$q$};
  \node[font=\small,fill=white,inner sep=1pt] at (-1.62,1.78) {$\gamma_-$};
  \node[font=\small,fill=white,inner sep=1pt] at (0,1.78) {$\gamma_+$};
  \node[font=\small,anchor=east,fill=white,inner sep=1pt] at (-0.69,2.30) {$\lambda_p$};
  \node[font=\small,anchor=west,fill=white,inner sep=1pt] at (0.69,2.30) {$\lambda_q$};
  \node[font=\small] at (-1.62,3.02) {$u$};
  \node[font=\small] at (0,3.02) {$v$};
  \node[font=\small] at (-0.05,-0.44) {$K^-$};
  \node[font=\small] at (-0.15,-0.95) {(b) Close attachments};
\end{scope}
\end{tikzpicture}
\caption{Cell-level witnesses for Lemma~\ref{lem:stripwitness}. Blue cells form the open path $\gamma$; red cells form the sampled closed tails $\lambda_p,\lambda_q$; gray denotes the forced hole. Smooth envelopes are shown in local boundary coordinates. The dotted geometric connector joins the two tails through $K^-$. The deterministic box $\mathsf B$ contains an intersection of $\gamma$ with a short connector and the adjacent tail attachment. The open portions before the first visit to $\mathsf B$ and after the last visit to $\mathsf B$, together with the closed tail after its last visit to $\mathsf B$, are the three sampled arms. In panel (b), both attachments lie in the same enlarged box. Each displayed branch continues to the remote frontier; the proof stops it upon its first exit from the fixed local chart.}
\label{fig:sampled-strip-witness}
\end{figure}

\subsection{From the witness to the measure estimate}\label{subsec:strip-measure}
For fixed $0<s<t$, let $\alpha_4^a(s,t)$ be the probability, in unmodified full-plane percolation, of four disjoint alternating sampled arms across $B(0,t)\setminus\overline{B(0,s)}$. Define
\[
 \alpha_4(s,t)=\lim_{a\downarrow0}\alpha_4^a(s,t).
\]
This limit exists by \cite[Lemma~2.9]{GPS}. It is unchanged by translating the annulus. Fixed multiplicative changes of the radii affect the comparison only by a constant factor; see \cite[Sections~2.1 and~2.3]{GPS}.

\begin{theorem}[Completed-record strip regularity]\label{hyp:strip}
Let $K,K'$ have size $\rho$ in the strictly convex analytic shape class of subsection~\ref{subsec:records}, with its size, tubular-neighborhood, and boundary-chart bounds fixed. Use the normal-displacement convention there, with displacement at most $0<\delta\le c\rho$, and assume $K\cup K'\subset B(w,C_0\rho)$. Choose a fixed $C_1>C_0$ sufficiently large in terms of these bounds and take the common frontier in $D=B(w,d_0)$ with $d_0\ge2C_1\rho$. For $H=K,K'$, let $\nu_H^{a,d_0}$ be the unconditioned complete frontier-record law after forcing the inner-cell approximation $H^a$ closed. Then
\begin{equation}\label{eq:stripproved}
 \limsup_{a\downarrow0}\|\nu_{K'}^{a,d_0}-\nu_K^{a,d_0}\|_{\var}
 \le C\alpha_4(C_1\rho,d_0)\frac\delta\rho.
\end{equation}
The constants depend only on the fixed shape bounds. The mesh limit keeps $\rho,\delta,d_0$ fixed. Applying the same exterior-completion map of subsection~\ref{subsec:records} to both laws preserves the estimate.
\end{theorem}

\begin{proof}
Let $\mathsf B_1,\ldots,\mathsf B_N$, with $N\le C\rho/\delta$, be the fixed boxes of Lemma~\ref{lem:stripwitness}. For $1\le j\le N$, let $A_j$ be the event that three disjoint sampled arms join $\mathsf B_j$ to its local circle of radius $c\rho$, outside $K^-$. Two arms are open and one is closed. Let $A_4^{\rm out}$ be the event of four alternating sampled arms across the disjoint outer annulus of that lemma. These are existence events in the fixed regions chosen there; their dependence on the mesh $a$ is suppressed. Lemma~\ref{lem:stripwitness} gives
\begin{equation}\label{eq:witnessinclusion}
 \{S^{K^-}\ne S^{K^+}\}\subset A_4^{\rm out}\cap\bigcup_j A_j.
\end{equation}
Each $A_j$ depends on cells disjoint from those determining $A_4^{\rm out}$. Independence and the union bound therefore give
\begin{equation}\label{eq:witnessprob}
 \Prob(S^{K^-}\ne S^{K^+})
 \le\sum_j\Prob(A_j)\Prob(A_4^{\rm out}).
\end{equation}
For fixed $0<s<t$, let $\alpha_3^+(s,t)$ be the mesh-limit probability of three disjoint arms, two open and one closed, joining the two semicircles of the upper half-annulus
\[
 \{z\in\C:s<|z|<t,\ \operatorname{Im}z>0\}.
\]
The half-plane estimate of \cite[Proposition~17, Section~4.6, and Theorem~24(2)]{Nolin} gives
\begin{equation}\label{eq:arm3half}
 \alpha_3^+(s,t)\le C(s/t)^2.
\end{equation}

Keep $\delta,\rho$ fixed and take the mesh limit before applying the boundary chart from subsection~\ref{subsec:records}. The chart's derivative bounds compare the image scales with $\delta,\rho$, and the chart sends the exterior side to the upper half-plane. Conformal invariance and approximation of arm events by crossings with slightly displaced boundaries justify this passage; see \cite[Sections~2.3--2.4]{GPS}. The half-plane estimate gives
\begin{equation}\label{eq:inner3}
 \limsup_{a\downarrow0}\Prob(A_j)\le C(\delta/\rho)^2.
\end{equation}
Fix $C_1$ from subsection~\ref{subsec:records} large enough that $B(w,C_1\rho)$ contains every local witness region. Since $d_0\ge2C_1\rho$, the inner and outer annular radii are distinct. Consequently,
\[
 \limsup_{a\downarrow0}\Prob(A_4^{\rm out})
 \le C\alpha_4(C_1\rho,d_0).
\]

There are at most $C\rho/\delta$ boxes. Combining these bounds with~\eqref{eq:witnessprob} and the coupling inequality of subsection~\ref{subsec:records} bounds the mesh upper limit of the variation distance by
\[
 C\frac\rho\delta\left(\frac\delta\rho\right)^2
       \alpha_4(C_1\rho,d_0)
 =C\alpha_4(C_1\rho,d_0)\frac\delta\rho,
\]
which proves~\eqref{eq:stripproved}. All constants depend only on the fixed shape bounds. The exterior-completion assertion follows from contraction of the variation norm.
\end{proof}

Let $\nu_\varnothing^{a,d_0}$ be the law of the same frontier record with no cells forced closed. We also have
\begin{equation}\label{eq:holeinfluence}
 \limsup_{a\downarrow0}\|\nu_K^{a,d_0}-\nu_\varnothing^{a,d_0}\|_{\var}
 \le C\alpha_4(C_1\rho,d_0).
\end{equation}
To see this, use one common sample for the configurations with and without the hole. A lost connection between two open frontier cells supplies two open branches and two separating closed branches outside a disk enclosing $K$. They form four alternating arms. The coupling inequality gives \eqref{eq:holeinfluence}, using the outer part of the proof of Lemma~\ref{lem:stripwitness}; compare \cite[(2.55)]{Camia}.

\subsection{Ellipses and angular source rows}\label{subsec:angular-sources}
For $w\in\C$, $r>0$, $0<e<1$, and $\phi\in[0,2\pi)$, let
\begin{equation}\label{eq:ellipse}
 K_{r,e,\phi}(w)=\left\{w+e^{i\phi}(x+iy):
 \frac{x^2}{r^2(1+e)^2}+\frac{y^2}{r^2(1-e)^2}\le1\right\}.
\end{equation}
For shape parameter $e$ in a fixed compact subinterval of $(0,1)$, these ellipses satisfy the shape bounds of subsection~\ref{subsec:records} uniformly in the center and angle. Write $K^a_{r,e,\phi}(w)$ for the cells contained in this ellipse, as in subsection~\ref{subsec:records}, and $N_a(r,e,\phi,w)$ for their number. Define
\begin{equation}\label{eq:localtau}
 \tau_{a,r,e}(w)=\frac1{2\pi e r^2}\int_0^{2\pi}e^{-2i\phi}
 2^{N_a(r,e,\phi,w)}\one_{\{K^a_{r,e,\phi}(w)\text{ closed}\}}\,d\phi.
\end{equation}
At fixed mesh the forced set changes only finitely many times with $\phi$. The variable depends only on colors in $B(w,2r)$. The angular prescription has a precedent in \cite{DRC}.

For any deterministic finite set of sampled cells $K$ and any integrable observable $Y$, independence gives
\begin{equation}\label{eq:forcing}
 \E[2^{|K|}\one_{\{K\text{ closed}\}}Y]
 =\E[Y\mid K\text{ closed}].
\end{equation}
Consequently $\E\tau_{a,r,e}=0$, and every nonempty product of these variables at pairwise disjoint supports has expectation zero. For density observations, the conditional law assigns independent signs to the resulting open clusters; see~\eqref{eq:density-forcing}.

Fix $D=B(z_0,d)$, $w\in B(z_0,d/4)$, and $e\in[e_-,e_+]\Subset(0,1)$. Take $0<r\le r_0=c_*d$, with $c_*>0$ sufficiently small. Let $\nu^{a,D}_{r,e,\phi,w}$ be the complete frontier-record law in this fixed disk after forcing $K^a_{r,e,\phi}(w)$ closed, with the record conventions of subsection~\ref{subsec:records}. Define the complex rows
\begin{align}
 V_{r,e}^{a,D}(w)&=\frac1{2\pi e}\int_0^{2\pi}e^{-2i\phi}\nu^{a,D}_{r,e,\phi,w}\,d\phi,
 &Q_{r,e}^{a,D}(w)&=r^{-2}V_{r,e}^{a,D}(w),\label{eq:source}\\
 \Delta_{r,b,e}^{a,D}(w)&=V_{r,e}^{a,D}(w)-b^{-2}V_{br,e}^{a,D}(w),
 &&\tfrac12\le b\le1.\label{eq:defect}
\end{align}
The integrals are taken separately for each record in the finite state space $\mathcal S_a$. Each difference uses the same mesh and record space. Limits follow the convention of subsection~\ref{subsec:limit-order}. For a prescribed frontier occupation word $\mathcal B$, let $\nu^{a,D,\mathcal B}_{r,e,\phi,w}$ be the corresponding law under $\Prob^{a,\mathcal B}$ from subsection~\ref{subsec:records}; the same formulas define $V^{a,D,\mathcal B}_{r,e}$, $Q^{a,D,\mathcal B}_{r,e}$, and $\Delta^{a,D,\mathcal B}_{r,b,e}$. The exploration in subsection~\ref{subsec:frontier-exploration} uses these fixed-color laws.

Since the laws have mass one,
\begin{equation}\label{eq:elementarybounds}
 V_{r,e}^{a,D}(\one)=0,\qquad
 \|V_{r,e}^{a,D}\|_{\var}\le e_-^{-1},\qquad
 \|\Delta_{r,b,e}^{a,D}\|_{\var}\le 5/e_-.
\end{equation}
These mass and variation bounds also hold for the conditional rows, since their underlying laws are probability measures. Lemma~\ref{lem:completion} gives the analogous bounds after conditioning on the common exploration transcript defined there.

For the translation comparison, fix $D=B(z_0,d_0)$ and write $\rho$ for the ellipse radius, with $0<\rho\le c d_0$ and $e\in[e_-,e_+]\Subset(0,1)$. Use the rows of~\eqref{eq:source} in this fixed disk.

Let $\delta_w\in\C$ satisfy $|\delta_w|\le c\rho$. In the supremum below, $w$ ranges over centers with $w,w+\delta_w\in B(z_0,d_0/4)$. At fixed positive scales, slightly displaced boundaries give fixed arm events containing those for all sufficiently close centers, angles, and shape parameters. A finite cover of the compact closure of this parameter range makes the preceding estimates uniform as $a\downarrow0$.

Translation by $\delta_w$ changes the ellipse boundary by normal displacement at most $C|\delta_w|$. Apply~\eqref{eq:stripproved} in $B(w,d_0/2)\subset D$, then complete with the independently sampled exterior inside $D$. Contraction and fixed-factor comparison of $\alpha_4$ give the same bound with outer scale $d_0$. Integrating in angle and using $e\ge e_->0$ therefore gives
\begin{equation}\label{eq:source-translation}
 \limsup_{a\downarrow0}\sup_w
 \|Q_{\rho,e}^{a,D}(w+\delta_w)-Q_{\rho,e}^{a,D}(w)\|_{\var}
 \le C\frac{\alpha_4(C_1\rho,d_0)}{\rho^2}\frac{|\delta_w|}{\rho}.
\end{equation}
The disk and its frontier remain fixed throughout this comparison. The constants are uniform over the stated ranges of centers and shape parameters.

\section{An angular average for two random angles}\label{sec:spectral}
We define two random angles and estimate an expectation with a complex angular weight. Section~\ref{sec:clean} connects this calculation with the ellipse of subsection~\ref{subsec:angular-sources}.

\subsection{The defining equations}\label{subsec:reference-diffusion}
Fix $(Z_1(0),Z_2(0))\in(0,\pi)^2$ and independent standard real Brownian motions $B_1,B_2$. Time is $t\ge0$; omitted time subscripts in differential equations mean evaluation at $t$. Solve
\begin{equation}\label{eq:zhanSDE}
 dZ_j=\sqrt{\frac{6\sin Z_j}{\sin Z_1+\sin Z_2}}\,dB_j
       +\frac{4\cos Z_j}{\sin Z_1+\sin Z_2}\,dt,
 \qquad j=1,2.
\end{equation}
Zhan proves that the solution stays in $(0,\pi)^2$ for all time \cite[Lemma~4.1, (4.2), p.~26]{ZhanGreen}. Write $\Prob_{c4}$ for its law and $\E$ for expectation under that law. We call it the reference diffusion.

Put $q=(Z_1+Z_2)/2$ and $v=(Z_1-Z_2)/2$. Define $B_+,B_-$, starting at zero, by
\[
 dB_\pm=\frac{\sqrt{\sin Z_1}\,dB_1\pm\sqrt{\sin Z_2}\,dB_2}
                  {\sqrt{\sin Z_1+\sin Z_2}}.
\]
Each is standard Brownian motion by L\'evy's characterization, since its quadratic variation is $t$. Their joint equations are
\begin{align}
 dq&=\frac{\sqrt6}{2}\,dB_++2\cot q\,dt,
 &dv&=\frac{\sqrt6}{2}\,dB_- -2\tan v\,dt,\label{eq:qv}\\
 d\langle B_+,B_-\rangle_t&=\cot q\tan v\,dt.\label{eq:qvcov}
\end{align}
Thus $B_+$ and $B_-$ need not be independent. These formulas specialize \cite[(5.1) and the following equations, p.~31]{ZhanGreen} to Zhan's parameter $\kappa=6$.

Define a further real process $V$, starting at $V_0=0$, by
\begin{equation}\label{eq:Vdrift}
 dV=-\frac{\cos Z_1+\cos Z_2}{\sin Z_1+\sin Z_2}\,dt=-\cot q\,dt.
\end{equation}
This is the variable in \cite[(4.3), p.~27, and the proof of Lemma~4.1, p.~31]{ZhanGreen}. Define the angle $\Theta$ by
\begin{equation}\label{eq:Theta}
 \Theta=V+\frac q2,
 \qquad d\Theta=\frac{\sqrt6}{4}\,dB_+,
 \qquad d\langle\Theta,q\rangle_t=\frac34\,dt.
\end{equation}
This gives $\E e^{2i(\Theta_t-\Theta_0)}=e^{-3t/4}$. The nonzero quadratic covariation records the dependence between $\Theta$ and $q$.

Set $z=\sin v/\sin q$, $\mathsf X=(0,\pi)\times(-1,1)$, and $X_t=(q_t,z_t)$. The inverse coordinates are $v=\arcsin(z\sin q)$, using values in $(-\pi/2,\pi/2)$, and $Z_1=q+v$, $Z_2=q-v$. For $x=(q,z)\in\mathsf X$, write $\Prob_{c4,x}$ for the law with $X_0=x$, and $\E_{c4,x}=\E_{c4,q,z}=\E_{q,z}$ for its expectation.

Unless specified otherwise, $f:\mathsf X\to\C$ is bounded and Borel measurable.

The transition probabilities and their action on functions are
\[
 P_t(x,A)=\Prob_{c4,x}\{X_t\in A\},\qquad
 P_tf(x)=\E_{c4,x}f(X_t)=\int f(y)P_t(x,dy).
\]
Because the coefficients do not depend on time, the Markov property gives $P_0f=f$ and $P_{s+t}f=P_s(P_tf)$ for $s,t\ge0$.

For $f\in C_c^\infty(\mathsf X)$, define the pointwise generator by $\mathcal Af(x)=\lim_{s\downarrow0}(P_sf(x)-f(x))/s$. It\^o's formula gives
\begin{equation}\label{eq:A}
 \mathcal A=\frac34\partial_q^2+2\cot q\,\partial_q
 +\frac{3}{4\sin^2q}
 \left[(1-z^2)\partial_z^2-\frac83z\partial_z\right].
\end{equation}
Indeed $d\langle q,z\rangle=d\langle\Theta,z\rangle=0$, the coefficient of $dt$ in $dz$ is $-2z/\sin^2q$, and $d\langle z,z\rangle_t=3(1-z^2)(2\sin^2q)^{-1}dt$.

Let $dq\,dz$ be Lebesgue area measure and put $Z_0=\int_{\mathsf X}\sin^{8/3}q(1-z^2)^{1/3}\,dq\,dz$. The probability measure
\begin{equation}\label{eq:pi0}
 \pi_0(dq\,dz)=Z_0^{-1}\sin^{8/3}q(1-z^2)^{1/3}\,dq\,dz
\end{equation}
is invariant: $\int P_tf\,d\pi_0=\int f\,d\pi_0$ for every bounded Borel $f$ and $t\ge0$. This follows from \cite[(5.12) and Lemma~5.2, pp.~33--34]{ZhanGreen} under the coordinate change $(q,z)\mapsto(\cos q,z\sin q)$, whose area factor is $\sin^2q$.

Define the second-angular kernel by
\begin{equation}\label{eq:Ktheta}
 \mathsf K_t f(q,z)=\E_{c4,q,z}
 \left[e^{2i(\Theta_t-\Theta_0)}f(q_t,z_t)\right].
\end{equation}
For Borel $A$, put $\mathsf K_t(x,A)=\mathsf K_t\one_A(x)$. Then $P_t$ and $\mathsf K_t$ are probability and finite complex Borel kernels, respectively.

For $s,t\ge0$, conditioning at time $s$ gives $\mathsf K_{s+t}=\mathsf K_s\mathsf K_t$. Its pointwise generator on the smooth compactly supported functions above is
\begin{equation}\label{eq:A2}
 \mathcal A_2=\mathcal A+\frac{3i}{2}\partial_q-\frac34.
\end{equation}
The last term comes from the quadratic variation of $\Theta$; the imaginary derivative comes from the quadratic covariation in \eqref{eq:Theta}. Equation~\eqref{eq:A2} specifies a differential expression; its closed $L^2(\pi_0)$ realization and its identification with the semigroup generator are proved in subsection~\ref{subsec:operator-realization}. Substituting $V_t=-\int_0^t\cot q_s\,ds$ into $\Theta=V+q/2$ gives
\begin{equation}\label{eq:FKphase}
 \mathsf K_tf(q,z)=e^{-iq}\E_{q,z}
 \left[e^{-2i\int_0^t\cot q_s\,ds}e^{iq_t}f(q_t,z_t)\right].
\end{equation}
In particular, $|\mathsf K_tf|\le P_t|f|$. For $f(q,z)=\cos q$ and $q=\pi/2$, a direct It\^o calculation gives $\mathsf K_tf=-3it/2+o(t)$. In contrast, $P_tf=0$, since the equation for $q$ is unchanged by reflection $q\mapsto\pi-q$. Thus $\mathsf K_t$ is not $e^{-3t/4}P_t$.

\subsection{Reduction to one variable}\label{subsec:operator-realization}
The bound $|\mathsf K_tf|^2\le P_t|f|^2$ and invariance of $\pi_0$ give $\|\mathsf K_tf\|_{L^2(\pi_0)}\le\|f\|_{L^2(\pi_0)}$. Approximation by bounded functions therefore extends $\mathsf K_t$ uniquely to a contraction on $L^2(\pi_0)$. For bounded continuous $f$, path continuity gives $\mathsf K_tf(x)\to f(x)$ at every $x$, and dominated convergence gives convergence in $L^2(\pi_0)$. Such functions are dense in this space, so the contraction bound gives strong continuity for every $f\in L^2(\pi_0)$. Write $\mathcal B_2$ for this semigroup's generator: its domain consists of those $f$ for which $(\mathsf K_tf-f)/t$ has an $L^2$ limit as $t\downarrow0$, and $\mathcal B_2f$ is that limit; see \cite[Definition~II.1.2]{EN}. We construct its operator domain below.

Let $C_n^{5/6}$ be the degree-$n$ Gegenbauer polynomial, $n=0,1,\ldots$, as in \href{https://dlmf.nist.gov/18.3}{NIST DLMF, Table~18.3.1}. These polynomials form an orthogonal basis of $L^2((-1,1),(1-z^2)^{1/3}dz)$; completeness follows from \href{https://dlmf.nist.gov/18.2.viii}{DLMF, Section~18.2(viii)}. By \href{https://dlmf.nist.gov/18.8}{Table~18.8.1}, the bracketed $z$-operator in~\eqref{eq:A} sends $C_n^{5/6}$ to $-n(n+5/3)C_n^{5/6}$. The $n$th Gegenbauer sector is the subspace of functions $f_n(q)C_n^{5/6}(z)$ with $f_n\in L^2((0,\pi),\sin^{8/3}q\,dq)$. Completeness and the product form of $\pi_0$ give the orthogonal decomposition into these sectors.

Set $\ell=4/3$, $b=-i\ell$, and $L=\ell+n$. Define the multiplication operator $\mathscr I$ by
\begin{equation}\label{eq:gauge}
 (\mathscr I\psi)(q)=e^{-iq}\sin^{-\ell}q\,\psi(q).
\end{equation}
It is unitary from $L^2((0,\pi),dq)$ to the weighted $q$-space. Direct differentiation on the $n$th sector gives the identity of differential expressions
\begin{equation}\label{eq:Hoperator}
 \mathscr I^{-1}(-\mathcal A_2)\mathscr I=\frac34(H_{\ell+n}-\ell^2),
 \qquad H_L=-\partial_q^2+L(L-1)\csc^2q-2b\cot q.
\end{equation}
The displayed $H_L$ is the trigonometric Rosen--Morse expression: \cite[(28)]{FR} gives $H_L/2$ with parameter $a=L-1$. In particular,~\eqref{eq:Hoperator} has not yet specified a boundary condition.

Let $\mathcal V=H_0^1(0,\pi)$ be the closure of $C_c^\infty(0,\pi)$ under the norm $(\int_0^\pi(|\psi|^2+|\psi'|^2)\,dq)^{1/2}$. Here $\psi'$ is the weak derivative, defined by $\int\psi\phi'=-\int\psi'\phi$ for every $\phi\in C_c^\infty(0,\pi)$. Inner products and norms without a measure subscript in the one-dimensional calculation use $L^2((0,\pi),dq)$. Put $c_L=L(L-1)$ and define
\[
 \begin{split}
 a_L(\psi)&=\int_0^\pi\bigl(|\psi'|^2+c_L\csc^2q\,|\psi|^2\bigr)\,dq,
 \qquad \|\psi\|_{\mathcal V_L}^2=a_L(\psi)+\|\psi\|_2^2,\\
 \mathfrak q_L(\phi,\psi)&=\int_0^\pi
 \bigl(\overline{\phi'}\psi'+c_L\csc^2q\,\overline\phi\psi
                  -2b\cot q\,\overline\phi\psi\bigr)\,dq.
 \end{split}
\]
A form is closed when its domain is complete in its form norm. It is sectorial with vertex zero if its diagonal values lie in a sector $|\operatorname{Im}w|\le C\operatorname{Re}w$, with $\operatorname{Re}w\ge0$; see \cite[Chapter~VI, Sections~1.2--1.3]{Kato}.

\begin{proposition}[The closed sector operators]\label{prop:sector-realization}
For every $L=\ell+n$, the form $\mathfrak q_L$ on $\mathcal V$ is densely defined, closed, and sectorial. Its associated operator, also denoted by $H_L$, has domain
\begin{equation}\label{eq:HL-domain}
 \operatorname{Dom}(H_L)=\left\{\psi\in \mathcal V:
 -\psi''+c_L\csc^2q\,\psi-2b\cot q\,\psi\in L^2(0,\pi)\right\},
\end{equation}
where the complete differential expression is interpreted distributionally. It is characterized by
$\mathfrak q_L(\phi,\psi)=\langle\phi,H_L\psi\rangle$ for every $\phi\in \mathcal V$ and $\psi\in \operatorname{Dom}(H_L)$.
The operator is closed and maximal accretive, has compact resolvent, and satisfies
\[
 \|(H_L+1)^{-1}\|_{2\to2}\le\frac1{L^2+1}.
\]
Here maximal accretivity means accretivity, $\operatorname{Re}\langle\psi,H_L\psi\rangle\ge0$, together with surjectivity of $H_L+1$. The numerical range lies in the common sector $|\operatorname{Im}w|\le3\operatorname{Re}w$; thus these are $m$-sectorial operators in the terminology of \cite[Chapter~V, Section~3.10]{Kato}. The adjoint $H_L^*$ is the realization~\eqref{eq:HL-domain} with $b$ replaced by $\overline b$.
\end{proposition}
\begin{proof}
\emph{The form norm and coercivity.}
With $d(q)=\min(q,\pi-q)$, the Hardy inequality for convex domains \cite[Theorem~2]{DaviesHardy}, applied to $(0,\pi)$, and $\sin q\ge2d(q)/\pi$ give
\[
 \int_0^\pi\frac{|\psi|^2}{d(q)^2}\,dq\le4\|\psi'\|_2^2,
 \qquad
 \|\psi'\|_2^2\le a_L(\psi)\le(1+\pi^2c_L)\|\psi'\|_2^2.
\]
Thus $\|\cdot\|_{\mathcal V_L}$ is equivalent to the $H_0^1$ norm for fixed $L$, and $C_c^\infty$ is dense in this form norm.

For $\psi\in C_c^\infty$, integration by parts gives
\begin{equation}\label{eq:lower}
 a_L(\psi)=\|\psi'-L\cot q\,\psi\|_2^2+L^2\|\psi\|_2^2
 \ge L^2\|\psi\|_2^2.
\end{equation}
Hardy's inequality makes multiplication by $\cot q$ continuous from $\mathcal V$ to $L^2$, so the identity extends to all of $\mathcal V$. Since $b=-i\ell$, $\operatorname{Re}\mathfrak q_L(\psi,\psi)=a_L(\psi)$. Also, for every $\eta>0$,
\begin{equation}\label{eq:formbound}
 2\ell|\cot q|\le\eta c_L\csc^2q+\frac4\eta,
 \qquad c_L\ge4/9.
\end{equation}
Indeed, use $|\cot q|\le\csc q$ and $2xy\le\eta x^2+\eta^{-1}y^2$ with $x=\sqrt{c_L}\csc q$ and $y=\ell/\sqrt{c_L}$.
The off-diagonal estimate needed below is
\[
 \left|2b\int_0^\pi\cot q\,\overline\phi\psi\,dq\right|
 \le\frac{2\ell}{L\sqrt{c_L}}a_L(\phi)^{1/2}a_L(\psi)^{1/2}
 \le3a_L(\phi)^{1/2}a_L(\psi)^{1/2}.
\]
It follows by Cauchy--Schwarz, $\|\cot q\,\phi\|_2\le a_L(\phi)^{1/2}/\sqrt{c_L}$, and~\eqref{eq:lower}. Consequently
\begin{equation}\label{eq:form-continuity}
 \begin{split}
 |\mathfrak q_L(\phi,\psi)+\langle\phi,\psi\rangle|
      &\le4\|\phi\|_{\mathcal V_L}\|\psi\|_{\mathcal V_L},\\
 \operatorname{Re}\bigl(\mathfrak q_L(\psi,\psi)+\|\psi\|_2^2\bigr)
      &=\|\psi\|_{\mathcal V_L}^2,
 \qquad |\operatorname{Im}\mathfrak q_L(\psi,\psi)|\le3a_L(\psi).
 \end{split}
\end{equation}
These estimates prove closedness and sectoriality with constants uniform in $L$.

\emph{The operator and its domain.}
The first representation theorem \cite[Theorem~VI.2.1]{Kato} supplies the associated closed $m$-sectorial operator. Its form characterization gives~\eqref{eq:HL-domain}: testing against $C_c^\infty$ gives the displayed distributional expression; conversely, if that expression is an $L^2$ function, integration against compactly supported test functions, followed by density in the form norm, gives the characterization for every $\phi\in \mathcal V$.
Only the sum in~\eqref{eq:HL-domain} is required to be in $L^2$. For example, at $L=4/3$ the second derivative and inverse-square term of a regular eigenfunction need not be individually in $L^2$.

The shifted weak equation
\[
 \mathfrak q_L(\phi,u)+\langle\phi,u\rangle=\langle\phi,g\rangle,
 \qquad\phi\in \mathcal V,
\]
has a unique solution for every $g\in L^2$, by the bounded coercive form in~\eqref{eq:form-continuity}. Taking $\phi=u$ and real parts gives
\[
 (L^2+1)\|u\|_2^2\le\|u\|_{\mathcal V_L}^2
       =\operatorname{Re}\langle u,g\rangle\le\|u\|_2\|g\|_2.
\]
The energy inequality bounds both the resolvent and \(\|u\|_{\mathcal V}\) on bounded sets of data. The compact embedding $H_0^1(0,\pi)\hookrightarrow L^2(0,\pi)$ follows from \cite[Theorem~8.8, (6)]{Brezis}, applied to real and imaginary parts. Thus $(H_L+1)^{-1}$ is compact.

Finally, the adjoint form is obtained by replacing $b$ by $\overline b$. The adjoint assertion follows from \cite[Theorem~VI.2.5]{Kato}, including equality of the stated domains.
\end{proof}

On the $n$th sector define $\mathcal A_2^{(n)}$ by~\eqref{eq:Hoperator}, with inputs $(\mathscr I\psi)C_n^{5/6}$ for $\psi\in \operatorname{Dom}(H_{\ell+n})$. Define the candidate full operator by the orthogonal sum
\begin{equation}\label{eq:angular-domain}
 \begin{split}
 \operatorname{Dom}(\mathcal A_2)=\biggl\{f=\sum_{n\ge0}f^{(n)}:\;&f^{(n)}\in \operatorname{Dom}(\mathcal A_2^{(n)}),\quad
       \sum_{n\ge0}\|\mathcal A_2^{(n)}f^{(n)}\|_{L^2(\pi_0)}^2<\infty\biggr\},\\
 \mathcal A_2f&=\sum_{n\ge0}\mathcal A_2^{(n)}f^{(n)}.
 \end{split}
\end{equation}
The notation $f=\sum f^{(n)}$ here presupposes $f\in L^2(\pi_0)$. Each sector operator is closed, so componentwise passage to a graph limit proves that this sum is closed. Finite sums of sector functions for which $\mathscr I^{-1}f_n$ is smooth and compactly supported show that its domain is dense.

\begin{proposition}[Identification with the angular expectation]\label{prop:FK-realization}
The generator $\mathcal B_2$ of the probabilistic semigroup~\eqref{eq:Ktheta}, equivalently the Feynman--Kac expectation~\eqref{eq:FKphase}, is exactly $\mathcal A_2$ with domain~\eqref{eq:angular-domain}. This operator has compact resolvent.
\end{proposition}
\begin{proof}
\emph{A fixed resolvent of the candidate operator.}
Put $\lambda_*=\tfrac34(\ell^2+1)=25/12$. On the $n$th sector,
\begin{equation}\label{eq:sector-resolvent}
 (\lambda_*-\mathcal A_2^{(n)})^{-1}
 =\frac43\mathscr I(H_{\ell+n}+1)^{-1}\mathscr I^{-1},\qquad
 \|(\lambda_*-\mathcal A_2^{(n)})^{-1}\|
 \le\frac{4/3}{(\ell+n)^2+1}\le\lambda_*^{-1}.
\end{equation}
These blocks therefore define a bounded operator on the orthogonal sum. If $u^{(n)}$ is the image of $f^{(n)}$ under the corresponding block, then
$\mathcal A_2^{(n)}u^{(n)}=\lambda_*u^{(n)}-f^{(n)}$.
Both terms on the right are square summable, so $u\in \operatorname{Dom}(\mathcal A_2)$ and $(\lambda_*-\mathcal A_2)u=f$. The same identity proves injectivity. Thus the block sum is the resolvent of the operator with the stated domain.

\emph{Cutoff resolvents converge in the form norm.}
For $0<\varepsilon<\pi/2$, put $I_\varepsilon=(\varepsilon,\pi-\varepsilon)$ and identify $\mathcal V_\varepsilon=H_0^1(I_\varepsilon)$ with its zero extension in $\mathcal V$. Let $H_L^\varepsilon$ be the operator of $\mathfrak q_L$ restricted to this space. For $g\in L^2(0,\pi)$ set
\[
 u=(H_L+1)^{-1}g,\qquad
 u_\varepsilon=(H_L^\varepsilon+1)^{-1}(g|_{I_\varepsilon}),
\]
extending $u_\varepsilon$ by zero. Write $B_L(\phi,\psi)=\mathfrak q_L(\phi,\psi)+\langle\phi,\psi\rangle$. The two weak equations give $B_L(v,u-u_\varepsilon)=0$ for every $v\in \mathcal V_\varepsilon$. For $e=u-u_\varepsilon$ and any such $v$,~\eqref{eq:form-continuity} therefore gives
\[
 \|e\|_{\mathcal V_L}^2=\operatorname{Re}B_L(e,e)
     =\operatorname{Re}B_L(u-v,e)
     \le4\|u-v\|_{\mathcal V_L}\|e\|_{\mathcal V_L}.
\]
Consequently
\begin{equation}\label{eq:cutoff-resolvent}
 \|u-u_\varepsilon\|_{\mathcal V_L}
 \le4\inf_{v\in \mathcal V_\varepsilon}\|u-v\|_{\mathcal V_L}\longrightarrow0.
\end{equation}
The limit holds because every compactly supported smooth approximation to $u$ belongs to all sufficiently large cutoff intervals, and such approximations are dense in the form norm by the Hardy estimate. The cutoff resolvents satisfy the same bound $(L^2+1)^{-1}$ as the full resolvent.

\emph{Stopped It\^o identity on the cutoff interval.}
Let $\tau_\varepsilon=\inf\{t\ge0:q_t\notin I_\varepsilon\}$, with $\tau_\varepsilon=0$ when the initial point is outside the interval. Define the killed family
\[
 \mathsf K_t^\varepsilon f(x)=\E_x\left[
  e^{2i(\Theta_t-\Theta_0)}f(X_t)\one_{\{t<\tau_\varepsilon\}}\right],
 \qquad \mathsf R_\varepsilon f=\int_0^\infty e^{-\lambda_*t}\mathsf K_t^\varepsilon f\,dt.
\]
Its time-zero operator on the full space is the strip projection. The bounds
$|\mathsf K_t^\varepsilon f|^2\le P_t|f|^2$ imply $\|\mathsf K_t^\varepsilon\|_{2\to2}\le1$ and $\|\mathsf R_\varepsilon\|_{2\to2}\le\lambda_*^{-1}$.

Fix $n$ and first take $g\in C_c^\infty(I_\varepsilon)$. The weak Dirichlet solution $u_\varepsilon$ above is smooth up to both ends of $I_\varepsilon$: its equation expresses $u_\varepsilon''$ in terms of smooth bounded coefficients, $u_\varepsilon$, and $g$, and one-dimensional regularity can be iterated. Put
\[
 F(q,z)=(\mathscr I u_\varepsilon)(q)C_n^{5/6}(z),
 \qquad \widehat g(q,z)=(\mathscr I g)(q)C_n^{5/6}(z)
\]
on the strip, extending them by zero outside. On its interior, the differential identity~\eqref{eq:Hoperator} gives
$(\lambda_*-\mathcal A_2)F=\tfrac34\widehat g$.
Use a $C^2$ continuation of the strip formula for $F$ past the cutoff endpoints to apply It\^o's product rule to
$e^{-\lambda_*s+2i(\Theta_s-\Theta_0)}F(X_s)$ up to $s=t\wedge\tau_\varepsilon$. Only values in the closed strip enter this calculation; the zero extension is used in the Hilbert-space formulas.
All $q$ coefficients and derivatives of $\mathscr I u_\varepsilon$ are bounded on the closed cutoff interval, and the Gegenbauer polynomial and its derivatives are bounded on $[-1,1]$. The covariance coefficients from~\eqref{eq:qv},~\eqref{eq:Theta}, and~\eqref{eq:A} are bounded there as well. Thus the stopped stochastic integral is square integrable on each bounded time interval and has mean zero. The reference process stays in $\mathsf X$, so the cutoff in $q$ suffices.

At $\tau_\varepsilon$ the function $F$ is zero by the Dirichlet condition. Taking expectations yields, for $x$ in the strip,
\[
 F(x)=e^{-\lambda_*t}\mathsf K_t^\varepsilon F(x)
       +\frac34\int_0^t e^{-\lambda_*s}\mathsf K_s^\varepsilon\widehat g(x)\,ds.
\]
The first term tends to zero as $t\to\infty$ because $F$ is bounded and $\lambda_*>0$. Hence
\begin{equation}\label{eq:killed-FK-resolvent}
 \mathsf R_\varepsilon\bigl((\mathscr I g)C_n^{5/6}\bigr)
 =\frac43\mathscr I(H_L^\varepsilon+1)^{-1}(g|_{I_\varepsilon})\,C_n^{5/6},
 \qquad L=\ell+n,
\end{equation}
with the zero-extension convention. The $L^2$ bounds on both sides extend this identity to every $g\in L^2(0,\pi)$, by first approximating its restriction to the strip by $C_c^\infty(I_\varepsilon)$. This establishes the sector resolvent identity directly from the stochastic law.

\emph{Removal of the cutoffs and equality of domains.}
Every continuous path $q_s$, $0\le s\le t$, stays in a compact subinterval of $(0,\pi)$, because the reference diffusion never reaches the endpoints. Thus $\tau_\varepsilon\to\infty$ almost surely as $\varepsilon\downarrow0$. For bounded $f$, dominated convergence gives $\mathsf K_t^\varepsilon f\to \mathsf K_tf$ pointwise and in $L^2(\pi_0)$. The uniform contraction bounds extend this convergence to every $f\in L^2(\pi_0)$. Dominated convergence for the norm-valued Laplace integrals then gives
\[
 \mathsf R_\varepsilon f\longrightarrow
 \int_0^\infty e^{-\lambda_*t}\mathsf K_tf\,dt
       =(\lambda_*-\mathcal B_2)^{-1}f;
\]
the last identity is \cite[Theorem~II.1.10]{EN}.
On a single sector,~\eqref{eq:cutoff-resolvent} and~\eqref{eq:killed-FK-resolvent} identify this limit with~\eqref{eq:sector-resolvent}. The two bounded resolvents therefore agree on finite sector sums, a dense subspace, and hence on all of $L^2(\pi_0)$. Their ranges are their respective operator domains. Equality of the resolvents gives equality of these domains and, on their common range, equality of the operators $\mathcal B_2=\mathcal A_2$.

Finally, each resolvent block in~\eqref{eq:sector-resolvent} is compact, and its norm tends to zero as $n\to\infty$. The full resolvent is a norm limit of finite sums of these compact blocks, and is therefore compact.
\end{proof}

\subsection{Computing the eigenvalues}\label{subsec:operator-spectrum}
We now use the boundary condition determined by the form to justify the first-order factorization. Define the differential expressions
\begin{equation}\label{eq:partners}
 A_L^- =\partial_q-L\cot q+b/L,
 \qquad A_L^+=-\partial_q-L\cot q+b/L.
\end{equation}
The superscripts distinguish the two expressions; with imaginary $b$ they do not denote a Hilbert-space adjoint pair. Multiplication on the interior gives
\begin{align}
 H_L&=A_L^+A_L^-+E_0(L),
 &H_{L+1}&=A_L^-A_L^++E_0(L),\label{eq:factor}\\
 E_0(L)&=L^2-\frac{b^2}{L^2}=L^2+\frac{\ell^2}{L^2},
 &\psi_{L,0}(q)&=\sin^Lq\,e^{-bq/L}.\label{eq:ground}
\end{align}
Every solution of $A_L^-\psi=0$ is a constant multiple of $\psi_{L,0}$. This function belongs to $\mathcal V$, satisfies $H_L\psi_{L,0}=E_0(L)\psi_{L,0}$ in the interior, and therefore belongs to $\operatorname{Dom}(H_L)$ by~\eqref{eq:HL-domain}. The factorization method is described in \cite[(7)--(8)]{FR}; the domain arguments needed for the present imaginary parameter follow next.

\begin{proposition}[Spectrum of the angular generator]\label{prop:angular-spectrum}
The spectrum of the closed operator $-\mathcal A_2$ from Proposition~\ref{prop:FK-realization} consists exactly of
\begin{equation}\label{eq:spectrum}
 \lambda_N=\frac34\left[(N+4/3)^2-\frac{16}{9}
                   +\frac{16}{9(N+4/3)^2}\right],
 \qquad N=0,1,\ldots.
\end{equation}
In particular,
\begin{equation}\label{eq:gap}
 \lambda_0=\frac34,\qquad \lambda_1=\frac{587}{196},
 \qquad \lambda_1-\lambda_0=\frac{110}{49}.
\end{equation}
\end{proposition}
\begin{proof}
\emph{Endpoint behavior and preservation of the domains.}
Let $H_L\psi=E\psi$ with $\psi\in \operatorname{Dom}(H_L)$ nonzero. Interior regularity makes $\psi$ a classical solution. At zero the indicial exponents are $L$ and $1-L$. Their difference $2L-1=5/3+2n$ is nonintegral. The Frobenius theorem therefore gives two independent convergent power series with these leading powers; see \href{https://dlmf.nist.gov/2.7.i}{DLMF, Section~2.7(i), (2.7.3)--(2.7.5)}. The branch $q^{1-L}$ has infinite form energy, since its derivative squared has order $q^{-2L}$. Its coefficient must vanish. At $L=4/3$ this excluded branch is nevertheless in $L^2$, which is why the form boundary condition in~\eqref{eq:HL-domain} is essential. The same argument holds at $\pi$.

We call the surviving behaviors $q^L$ and $(\pi-q)^L$ regular. At zero the regular expansion is
\begin{equation}\label{eq:frob}
 \psi(q)=q^L(c_0+c_1q+c_2q^2+O(q^3)),\qquad
 c_1=-\frac bL c_0,\qquad
 c_2=\frac{L(L-1)/3+2b^2/L-E}{2(2L+1)}c_0,
\end{equation}
with $c_0\ne0$. The coefficient equations follow by substituting $\csc^2q=q^{-2}+1/3+O(q^2)$ and $\cot q=q^{-1}-q/3+O(q^3)$ into the differential equation. Convergence of the Frobenius series also justifies differentiation of the remainder. At $\pi$, use $s=\pi-q$ and replace $b$ by $-b$ in these coefficients.

It follows that
\[
 A_L^-\psi(q)=\frac{E_0(L)-E}{2L+1}c_0q^{L+1}+O(q^{L+2}),
 \qquad (A_L^-\psi)'(q)=O(q^L).
\]
The analogous bounds hold at $\pi$. Thus $A_L^-\psi\in \mathcal V$. The differential identities~\eqref{eq:factor} imply
$H_{L+1}(A_L^-\psi)=E(A_L^-\psi)$ in the interior, so its complete differential expression is in $L^2$. By~\eqref{eq:HL-domain}, a nonzero image lies in $\operatorname{Dom}(H_{L+1})$ and is an eigenfunction with the same eigenvalue.

Conversely, if $\eta\in \operatorname{Dom}(H_{L+1})$ is an eigenfunction, its regular expansion gives
\[
 A_L^+\eta(q)=-(2L+1)d_0q^L+O(q^{L+1}),\qquad d_0\ne0.
\]
At $\pi$ the leading coefficient has the opposite sign and is again nonzero. The derivatives have order $q^{L-1}$ and $(\pi-q)^{L-1}$, so $A_L^+\eta\in \mathcal V$ and is nonzero. The partner equation gives its $L^2$ differential expression; hence it belongs to $\operatorname{Dom}(H_L)$. These checks justify the factorizations as mappings of eigenfunctions with the stated domains.

\emph{Exhaustion of the sector spectrum.}
Apply $A_L^-$ successively to a nonzero eigenfunction. If the chain never terminates,~\eqref{eq:lower} forces its unchanged eigenvalue to satisfy $\operatorname{Re}E\ge(L+j)^2$ for every $j\ge0$, a contradiction. At its terminal stage, the function is a multiple of $\psi_{L+j,0}$, and
\begin{equation}\label{eq:Elist}
 E=E_j(L)=(L+j)^2+\frac{\ell^2}{(L+j)^2},\qquad j=0,1,\ldots.
\end{equation}
Conversely, applying $A_L^+\cdots A_{L+j-1}^+$ to $\psi_{L+j,0}$ produces a nonzero regular eigenfunction in $\operatorname{Dom}(H_L)$ at this value; the empty product is used when $j=0$. Compact resolvent implies that every finite spectral value is an eigenvalue of finite algebraic multiplicity \cite[Corollary~IV.1.19]{EN}. Thus~\eqref{eq:Elist} is the full sector spectrum. For real $b$, its classical counterpart is \cite[(41)]{FR}; the argument above proves the formula for $b=-4i/3$ with the required realization.

\emph{The full spectrum.}
The full operator has compact resolvent by Proposition~\ref{prop:FK-realization}. Each of its eigenfunctions has a nonzero component in some Gegenbauer sector, which is an eigenfunction of that sector operator. Conversely, a sector eigenfunction is in the full domain. Applying~\eqref{eq:Hoperator} to~\eqref{eq:Elist} and putting $N=n+j$ gives exactly~\eqref{eq:spectrum}. The function $x\mapsto x^2+\ell^2/x^2$ is strictly increasing for $x\ge\ell$, since $\ell>1$. This orders the values and gives~\eqref{eq:gap}.
\end{proof}

\subsection{The limiting measure and a uniform bound}\label{subsec:operator-kernel}
For a finite complex Borel measure $\mu$ on $\mathsf X$, write $\mu(f)=\int f\,d\mu$ and
\[
 \|\mu\|_{\var}=\sup_{\|f\|_\infty\le1}|\mu(f)|,
\]
with the supremum over bounded Borel functions. Let $\one$ be the constant function one. If $I_p=\int_0^\pi\sin^p q\,dq$, integration by parts gives $I_{p+2}/I_p=(p+1)/(p+2)$. Symmetry makes the integral of $\sin(2q)\sin^p q$ zero. Since $\cos(2q)=1-2\sin^2q$, taking $p=8/3$ gives
\begin{equation}\label{eq:beta}
 \frac{\int_0^\pi e^{2iq}\sin^{8/3}q\,dq}
      {\int_0^\pi\sin^{8/3}q\,dq}=-\frac47.
\end{equation}
Define
\begin{equation}\label{eq:pi2}
 \pi_2(dq\,dz)=-\frac74e^{2iq}\pi_0(dq\,dz),\qquad
 \pi_2(1)=1,\qquad
 \pi_2(\mathcal A_2f)=-\frac34\pi_2(f)\quad(f\in \operatorname{Dom}(\mathcal A_2)).
\end{equation}
To prove the last assertion on the stated operator domain, observe that the function
$\chi(q)=\sin^\ell q\,e^{-iq}$ is the regular ground eigenfunction for the adjoint realization $H_\ell^*$, with eigenvalue $\ell^2+1$, by Proposition~\ref{prop:sector-realization} and~\eqref{eq:ground} with $b$ replaced by $\overline b$. It belongs to the adjoint domain because it is in $\mathcal V$ and its differential expression equals $(\ell^2+1)\chi\in L^2$. Under $\mathscr I$ it becomes $e^{-2iq}$. Consequently
\[
 g_*=-\frac74e^{-2iq}\in \operatorname{Dom}(\mathcal A_2^*),\qquad
 \mathcal A_2^*g_*=-\frac34g_*,\qquad
 \pi_2(f)=\langle g_*,f\rangle_{L^2(\pi_0)}.
\]
Only its zeroth sector is nonzero, so the adjoint identity holds on the entire domain~\eqref{eq:angular-domain}, including infinite sector sums. It also gives $\pi_2(\mathsf K_tf)=e^{-3t/4}\pi_2(f)$ by differentiating first for $f\in \operatorname{Dom}(\mathcal A_2)$ and then using density.

\emph{The principal spectral projection.}
For $n=j=0$, $\mathscr I\psi_{\ell,0}=\one$, so $\one\in \operatorname{Dom}(\mathcal A_2)$ and $\mathcal A_2\one=-\tfrac34\one$. The ordering in Proposition~\ref{prop:angular-spectrum} and uniqueness, up to scale, of the regular Frobenius solution at one endpoint show that its eigenspace is exactly $\C\one$. There is no $g\in \operatorname{Dom}(\mathcal A_2)$ with $(\mathcal A_2+3/4)g=\one$, because applying $\pi_2$ would give $0=1$. Every longer nontrivial generalized-eigenvector chain would produce this equation at its penultimate step after rescaling. Thus $-3/4$ is algebraically simple; see \cite[Section~IV.1.17]{EN} for these notions.

Put $\Pi f=\pi_2(f)\one$. The identities just proved show that $\Pi^2=\Pi$ and that it commutes with $\mathsf K_t$ and its generator on the generator domain. It is the Riesz spectral projection for $-3/4$: the spectral projection has range $\C\one$ by algebraic simplicity, while the left eigenfunctional $\pi_2$, normalized by $\pi_2(1)=1$, annihilates its invariant spectral complement. More explicitly, applying~\eqref{eq:pi2} to $u=(\zeta-\mathcal A_2)^{-1}f$ gives
\[
 \pi_2((\zeta-\mathcal A_2)^{-1}f)=(\zeta+3/4)^{-1}\pi_2(f).
\]
Integrating around $-3/4$ in the contour formula for the Riesz projection $P$ \cite[formula~(1.7) and Proposition~IV.1.16]{EN} gives $\pi_2(Pf)=\pi_2(f)$. Since $\operatorname{ran}P=\C\one$ and $\pi_2(1)=1$, it follows that \(Pf=\pi_2(f)\one=\Pi f\). Finally, $\|\pi_2\|_{\var}=7/4$ directly from its density in~\eqref{eq:pi2}.

\emph{Analyticity on the full orthogonal sum.}
The argument must be uniform over the sectors to obtain analyticity on their orthogonal sum. Let $\widehat C_n$ be $C_n^{5/6}$ normalized to have norm one in $L^2((-1,1),(1-z^2)^{1/3}dz)$. The unitary identification of $\mathscr H=\bigoplus_{n\ge0}L^2(0,\pi)$ with $L^2(\pi_0)$ is
\[
 (\mathscr I_{\oplus}\psi)(q,z)=Z_0^{1/2}\sum_{n\ge0}(\mathscr I\psi_n)(q)\widehat C_n(z).
\]
Orthogonality and~\eqref{eq:pi0} show that $\|\mathscr I_{\oplus}\psi\|_{L^2(\pi_0)}^2=\sum_n\|\psi_n\|_2^2$. On this sum define
\[
 \mathscr V=\left\{\psi=(\psi_n):\psi_n\in \mathcal V,\quad
                  \sum_{n\ge0}\|\psi_n\|_{\mathcal V_{\ell+n}}^2<\infty\right\},
 \qquad \mathfrak q(\phi,\psi)=\sum_{n\ge0}\mathfrak q_{\ell+n}(\phi_n,\psi_n).
\]
The bound~\eqref{eq:form-continuity} makes the series absolutely convergent. The form domain is complete in the summed form norm, and finite sector sums show that it is dense. Moreover, $|\operatorname{Im}\mathfrak q(\psi,\psi)|\le3\operatorname{Re}\mathfrak q(\psi,\psi)$. Thus $\mathfrak q$ is a densely defined closed sectorial form with vertex zero.

Its associated operator is exactly $H=\bigoplus H_{\ell+n}$ with square-summable component actions. Indeed, tests supported in one sector give the component domains and actions for any vector in the associated operator domain. Conversely, for a vector in the direct-sum graph domain,
\[
 \sum_{n\ge0}a_{\ell+n}(\psi_n)
 =\operatorname{Re}\sum_{n\ge0}\langle\psi_n,H_{\ell+n}\psi_n\rangle
 \le\left(\sum_n\|\psi_n\|_2^2\right)^{1/2}
      \left(\sum_n\|H_{\ell+n}\psi_n\|_2^2\right)^{1/2}<\infty.
\]
This places it in $\mathscr V$, and passage from finite-sector tests to all of $\mathscr V$ proves the form identity. Under the same unitary identification, $\mathcal A_2=\tfrac34(\ell^2-H)$, with equality of domains.

Kato's holomorphic-semigroup theorem for $m$-sectorial operators \cite[Theorem~IX.1.24]{Kato} gives
\[
 \|e^{-\zeta H}\|\le1\quad
 (\zeta\ne0,\ |\arg\zeta|<\arctan(1/3)).
\]
After the fixed shift and scaling, this is an analytic extension of $\mathsf K_t$, with bound
$\|\mathsf K_\zeta\|\le\exp(\tfrac34\ell^2\operatorname{Re}\zeta)$ in that sector. Here analytic means holomorphic in operator norm away from zero, with the semigroup property and strong continuity at zero in each smaller sector, as in \cite[Definition~II.4.5]{EN}. Its generator agrees with the probabilistic generator by Proposition~\ref{prop:FK-realization}, so uniqueness of the generated semigroup identifies this extension on positive real times. Analyticity implies norm continuity for positive times, and the compact resolvent proved above then gives compactness of $\mathsf K_t$ for every $t>0$ by \cite[Theorem~II.4.29]{EN}.

\emph{From the spectral gap to an operator-norm bound.}
On the closed invariant complement $Y=\ker\pi_2$ of $\C\one$, the restricted generator has spectrum $\{-\lambda_N:N\ge1\}$. Spectral mapping for analytic semigroups \cite[Corollary~IV.3.12]{EN} therefore gives
\[
 r\bigl(e^{3/4}\mathsf K_1|_Y\bigr)=e^{-110/49},
\]
where $r$ is the spectral radius. For any $0<\gamma<110/49$, the spectral-radius formula $r(T)=\lim_{k\to\infty}\|T^k\|^{1/k}$ gives a constant $M_\gamma$ with
$\|(e^{3/4}\mathsf K_1|_Y)^k\|\le M_\gamma e^{-\gamma k}$ for all integers $k\ge0$. Write $t=k+s$ with $0\le s<1$. Since $\|\mathsf K_s\|\le1$, multiplication by $e^{3s/4}\mathsf K_s$ and by $I-\Pi$ gives
\begin{equation}\label{eq:L2gap}
 \|e^{3t/4}\mathsf K_t-\one\pi_2\|_{L^2(\pi_0)\to L^2(\pi_0)}
 \le C_\gamma e^{-\gamma t},\qquad t\ge0.
\end{equation}
This is also the remainder estimate of \cite[Corollary~V.3.2(iii)]{EN}, with loss $110/49-\gamma$. The strict inequality on $\gamma$ absorbs polynomial factors from higher generalized eigenspaces.

Zhan's bound \cite[Lemmas~5.1--5.2, pp.~33--34]{ZhanGreen} gives $P_1(x,A)\le C\pi_0(A)$ for every Borel $A\subset\mathsf X$ and every $x\in\mathsf X$. Consequently,
\begin{equation}\label{eq:smoothing}
 |\mathsf K_1f(x)|\le P_1|f|(x)\le C\|f\|_{L^2(\pi_0)}.
\end{equation}
This defines $\mathsf K_1f(x)$ for every $f\in L^2(\pi_0)$, independently of its values on sets of $\pi_0$-measure zero.

\begin{theorem}[Uniform angular-kernel convergence]\label{thm:reference-kernel}
For the probabilistic kernel $\mathsf K_t$ of~\eqref{eq:Ktheta} and the measure $\pi_2$ of~\eqref{eq:pi2}, every $0<\gamma<110/49$ admits $C_\gamma<\infty$ such that
\begin{equation}\label{eq:TVgap}
 \sup_{x\in\mathsf X}\|e^{3t/4}\mathsf K_t(x,\cdot)-\pi_2\|_{\var}
 \le C_\gamma e^{-\gamma t},\qquad t\ge1.
\end{equation}
\end{theorem}
\begin{proof}
For a bounded Borel $f$ and $t\ge1$, write
\[
 (e^{3t/4}\mathsf K_t-\Pi)f
 =e^{3/4}\mathsf K_1(e^{3(t-1)/4}\mathsf K_{t-1}-\Pi)f.
\]
The identity uses $\mathsf K_1\one=e^{-3/4}\one$, which follows from~\eqref{eq:Theta} at every starting point. The smoothing estimate~\eqref{eq:smoothing} turns the $L^2$ estimate~\eqref{eq:L2gap} into a bound uniform over all $x\in\mathsf X$. Since $\|f\|_{L^2(\pi_0)}\le\|f\|_\infty$, taking the supremum over $\|f\|_\infty\le1$ proves~\eqref{eq:TVgap}.
\end{proof}

\subsection{The angular average with \texorpdfstring{$V$}{V}}
For $V$ from \eqref{eq:Vdrift}, define
\begin{equation}\label{eq:KV}
 \mathsf K_t^Vf(x)=\E_{c4,x}[e^{2i(V_t-V_0)}f(X_t)],\qquad X_t=(q_t,z_t).
\end{equation}
Its measure notation is $\mathsf K_t^V(x,A)=\mathsf K_t^V\one_A(x)$. Define $\varphi_0$ and a complex measure $\nu$ by
\begin{equation}\label{eq:h0nu}
 \varphi_0(q,z)=e^{iq},\qquad
 \nu(f)=-\frac74\int_{\mathsf X}e^{iq}f(q,z)\,\pi_0(dq\,dz),\qquad \nu(\varphi_0)=1.
\end{equation}
Write $(\varphi_0\nu)f=\varphi_0\nu(f)$ for the resulting rank-one projection. Since $\Theta=V+q/2$, for every $0<\gamma<110/49$ there is $C_\gamma<\infty$ such that
\begin{equation}\label{eq:phasegauge}
 \begin{aligned}
 \mathsf K_t^Vf(q,z)&=e^{iq}\mathsf K_t(e^{-iq}f)(q,z),\\
 \sup_{x\in\mathsf X}\|e^{3t/4}\mathsf K_t^V(x,\cdot)-\varphi_0(x)\nu\|_{\var}
 &\le C_\gamma e^{-\gamma t},\qquad t\ge1.
 \end{aligned}
\end{equation}
The estimate follows from \eqref{eq:TVgap}, since multiplication by $e^{\pm iq}$ preserves absolute values. The same identity gives $\mathsf K_t^V\varphi_0=e^{-3t/4}\varphi_0$, and the defining expectation gives $\|\mathsf K_t^Vf\|_\infty\le\|f\|_\infty$.

\section{Crossing probabilities with an elliptical hole}\label{sec:clean}
We study the change in a crossing probability when the ellipse of subsection~\ref{subsec:angular-sources} is forced closed.

\subsection{A crossing removed by a closed set}\label{subsec:quad-hit}
Use the lattice model of subsection~\ref{subsec:records}. A lattice Jordan domain is a finite union of cells whose boundary is a simple closed curve. Divide its boundary into four successive arcs $A,B,C,D$. Fix the boundary cells on $A,C$ to be open and those on $B,D$ to be closed. An open crossing from $A$ to $C$ is an open path between these arcs inside the domain. Let $\mathsf{Cross}$ be the event that such a crossing exists.

Let $W_B,W_D$ be the closed clusters containing the cells on $B,D$. For a connected set $K$ of interior cells, write $W\rightsquigarrow K$ if the cluster $W$ contains or is adjacent to a cell of $K$. Let $\mathsf{Cross}^K$ be the crossing event after forcing $K$ closed in the same sample. Write $\Prob$ for the law of the random cell colors, and put $p_{\rm cr}=\Prob(\mathsf{Cross})>0$, $p_{\rm cr}^{K}=\Prob(\mathsf{Cross}^K)$.

\begin{lemma}[Lost crossing]\label{lem:lost}
With these definitions,
\begin{equation}\label{eq:lost}
 \one_{\mathsf{Cross}\setminus \mathsf{Cross}^K}
 =\one_{\mathsf{Cross}}\one_{\{W_B\rightsquigarrow K\}}
          \one_{\{W_D\rightsquigarrow K\}}.
\end{equation}
Define the conditional contact probability by
\[
 H(K)=\frac{\Prob(\mathsf{Cross}\cap\{W_B\rightsquigarrow K,\ W_D\rightsquigarrow K\})}{p_{\rm cr}}.
\]
Then
\begin{equation}\label{eq:pK}
 p_{\rm cr}^{K}=p_{\rm cr}[1-H(K)].
\end{equation}
\end{lemma}

\begin{proof}
On $\mathsf{Cross}$, the two closed boundary clusters are distinct. If closing $K$ removes the open crossing, the crossing alternative of subsection~\ref{subsec:records} gives a closed $B$--$D$ path. This path must visit $K$. Its portions before the first and after the last visit give the two original closed-cluster contacts. Conversely, forcing the connected set $K$ closed joins these contacts into a closed $B$--$D$ path, which prevents $\mathsf{Cross}^K$. We have thus identified the loss event in \eqref{eq:lost}. Since $\mathsf{Cross}^K\subset \mathsf{Cross}$, taking expectations gives \eqref{eq:pK}.
\end{proof}

An interface follows cell edges separating open and closed cells. On $\mathsf{Cross}$, the two interfaces starting at boundary color changes pair the endpoints of $B$ and the endpoints of $D$.

A \emph{quad} consists of a domain $\Omega$ conformally equivalent to $\D=B(0,1)$ and four distinct marked boundary points in cyclic order. Denote the successive arcs by $A,B,C,D$, with $A,C$ open and $B,D$ closed. If the boundary is not a simple closed curve, the marks and arcs mean points and arcs of the unit circle in a conformal disk coordinate. These are the boundary prime ends used in \cite[Section~2.1, pp.~6--8]{ZhanGreen}.

Use chordal SLE$_6$ as defined in \cite[Section~2.1, pp.~6--8]{ZhanGreen}. A global two-SLE$_6$ pair $(\gamma_1,\gamma_2)$ with a prescribed pairing satisfies the following conditional law: given either curve, the other is chordal SLE$_6$ in the component of $\Omega$ minus that curve whose boundary contains its assigned endpoints. For the lattice limits, first take a bounded quad whose boundary is a simple closed curve. Use the marked lattice approximations of \cite[Definition~4.1]{BPW} as $a\downarrow0$. Conditional on $\mathsf{Cross}$, the two interfaces converge in law to this pair, with the pairing specified above. This is the $m=2$ case of Lemma~\ref{lem:perc-multiple}, whose percolation convergence proof uses \cite[Proposition~6.2 and Theorems~5.8 and~5.10]{Karrila}. Curves are compared uniformly after increasing changes of their parameters, as in \cite[Section~1.2]{BPW}.

Write $\Prob_\Omega$ for the law of this pair and $p_{{\rm cr},\Omega}>0$ for the limit of the unconditioned crossing probabilities. The latter is given by Cardy's formula \cite[preprint (1.1)--(1.2)]{SheffieldWilson}. For a general quad, define $\Prob_\Omega$ by conformal transport of the corresponding disk curves, with boundary points interpreted in the prime-end closure, and define $p_{{\rm cr},\Omega}$ by the disk crossing probability. A \emph{target} is a compact set $K\subset\Omega$. A curve hits $K$ when the corresponding disk curve hits its image under the disk map; this agrees with intersection of the physical trace with $K$. Only the map on the interior is needed for this definition. Define
\[
 H_\Omega(K)=\Prob_\Omega\{\gamma_1\cap K\ne\varnothing,
                                      \gamma_2\cap K\ne\varnothing\}.
\]

Continue the lattice-limit argument in a bounded quad with simple closed boundary. Fix $\epsilon>0$. For the targets below, impose all the geometric assumptions of subsection~\ref{subsec:records}, with fixed constants $\eta,M$ and scale $\rho=\epsilon$. In particular, the targets are strictly convex Jordan bodies with the stated size, tubular-neighborhood, and analytic-boundary-chart bounds. For sufficiently small real $s$, let $K^{(s)}$ be the body enclosed by
\[
 \partial K^{(s)}=\{y+s n_K(y):y\in\partial K\},
\]
where $n_K$ is the outward unit normal from subsection~\ref{subsec:records}. Positive $s$ moves the boundary outward; negative $s$ moves it inward. A \emph{continuity offset} is a value $s$ for which
\[
 \lim_{\varepsilon\to0}H_\Omega(K^{(s+\varepsilon)})=H_\Omega(K^{(s)}).
\]
The function of $s$ is nondecreasing and bounded by one, so its discontinuities are at most countable.

At mesh $a$, apply the lattice identity to the inner-cell approximation $K^a$ of subsection~\ref{subsec:records}. There is a constant $c_{\rm lat}>0$, depending only on the cell geometry, with the following property. On $\mathsf{Cross}$, the two-contact event contains the event that both interfaces hit $K^{(-c_{\rm lat}a)}$ and is contained in the event that both hit $K^{(c_{\rm lat}a)}$. Conditional interface convergence therefore gives \eqref{eq:pK} at each fixed continuity offset as $a\downarrow0$.

To remove this restriction, let $K'$ be a second target in the same class. Choose a disk as in subsection~\ref{subsec:records} around $K,K'$, with its closure inside $\Omega$, and fix the colors outside it. The crossing indicator is a function of the frontier record and these exterior colors. Apply \eqref{eq:stripproved}, average over the exterior colors, and divide by $p_{{\rm cr},\Omega}$. For normal displacement at most $\delta\le c\epsilon$, this gives a finite constant $C_\epsilon$ such that
\begin{equation}\label{eq:Hlip}
 |H_\Omega(K')-H_\Omega(K)|\le C_\epsilon\frac{\delta}{p_{{\rm cr},\Omega}}.
\end{equation}
The bound first holds at continuity offsets. Approximating from both sides by such offsets makes the two limits agree. Thus it holds for all targets in the specified class. The constant depends on the fixed disk, $\epsilon$, and the bounds in subsection~\ref{subsec:records}, uniformly in the four boundary marks. The forced-crossing probabilities consequently converge. Writing $p_{\rm cr}^{K}=\lim_{a\downarrow0}\Prob(\mathsf{Cross}^{K^a})$, equation~\eqref{eq:pK} holds in the continuum with $p_{\rm cr}=p_{{\rm cr},\Omega}$ and $H=H_\Omega$.

\subsection{The two-curve exploration and the angular integral}\label{subsec:two-curve-angular-integral}
Orient each curve from its initial point $a_j$ to its terminal point $b_j$. First take $b_1=1$ and $b_2=-1$ in $\D$. The oriented pairs are
\[
 (a_1\longrightarrow b_1;\ a_2\longrightarrow b_2)
 =(e^{iZ_1}\longrightarrow1;\ -e^{iZ_2}\longrightarrow-1),
 \qquad 0<Z_1,Z_2<\pi.
\]
The counterclockwise arcs from $b_j$ to $a_j$ are closed; the remaining two arcs are open. Put $q=(Z_1+Z_2)/2$, $v=(Z_1-Z_2)/2$, and $z=\sin v/\sin q$, as in Section~\ref{sec:spectral}. Write $x=(q,z)\in\mathsf X$, and let $p_{\rm cr}(x),H_x,\Prob_{2,x},\E_{2,x}$ denote the crossing probability, target-hitting function, two-curve law, and its expectation in this quad.

An exposed initial segment runs from a curve's initial point to its last revealed point, called its \emph{tip}. Its \emph{filled hull} is the closure of the segment together with all components of $\D$ minus that segment which do not contain $0$. This includes its initial boundary point. Two exposed segments are admissible when their filled hulls are disjoint, avoid $0$, and contain neither terminal point. Let $D$ be the component containing $0$ after these hulls are removed. Its radial conformal map is the map $g:D\to\D$ with $g(0)=0$ and $g'(0)>0$.

The \emph{balanced parametrization} grows both initial segments continuously and increasingly, writing $D_t,g_t$ for the resulting domain and map, so that
\[
 g_t'(0)=e^t,\qquad g_t(b_2)=-g_t(b_1).
\]
Thus $t=\log g_t'(0)$ is the radial capacity, and the terminal images remain opposite. Define $T$, the \emph{lifetime of this exploration}, by taking $[0,T)$ to be the maximal interval on which an admissible choice satisfying these conditions exists. The admissibility definition and the construction of this clock are in \cite[Section~3.1, p.~14, and Section~4, pp.~25--26]{ZhanGreen}.

Write $g_t(b_1)=e^{iV_t}$, with $V_t$ continuous and $V_0=0$. The two tip images have arguments $W_1(t),W_2(t)$, chosen so that
\[
 Z_1(t)=W_1(t)-V_t\in(0,\pi),\qquad
 Z_2(t)=W_2(t)-(V_t-\pi)\in(0,\pi).
\]
Apply the same formulas for $q,v,z$ to obtain $X_t=(q_t,z_t)$.

On the reference probability space $\Prob_{c4,x}$ of Section~\ref{sec:spectral}, use the diffusion \eqref{eq:zhanSDE} and $V_t$ from \eqref{eq:Vdrift}. Set
\[
 W_1=V+Z_1,\qquad W_2=V-\pi+Z_2,\qquad
 \lambda_j=\frac{\sin Z_j}{\sin Z_1+\sin Z_2},\quad j=1,2.
\]
Define its maps by the radial Loewner equation
\[
 \partial_t g_t(\zeta)=g_t(\zeta)
 \sum_{j=1}^2\lambda_j(t)
 \frac{e^{iW_j(t)}+g_t(\zeta)}{e^{iW_j(t)}-g_t(\zeta)},
 \qquad g_0(\zeta)=\zeta.
\]
The domain $D_t$ consists of points whose solutions remain in $\D$ up to time $t$. The weights $\lambda_j$ are the two contributions to the joint capacity rate, and their sum is one. This constructs the reference maps for every $t\ge0$. It is Zhan's reference evolution in the balanced clock; see \cite[p.~6, (3.7), p.~15, and (4.2)--(4.3), pp.~26--27]{ZhanGreen}.

Let ${}_2F_1$ denote the Gauss hypergeometric function defined in \href{https://dlmf.nist.gov/15.2.E1}{NIST DLMF, (15.2.1)}. Put
\[
 R=\frac{\cos(Z_1/2)\cos(Z_2/2)}{\cos v}\in(0,1),
\]
and define
\begin{equation}\label{eq:G}
 \mathfrak g(x)=\mathfrak g(Z_1,Z_2)=
 \frac{[\sin(Z_1/2)\sin(Z_2/2)]^{1/3}\cos^{2/3}v}
 {{}_2F_1(1/3,2/3;4/3;R)}.
\end{equation}
For every bounded measurable function $\Psi$ of the maps and angles up to a fixed time $t$,
\begin{equation}\label{eq:likelihood}
 \E_{2,x}[\one_{\{t<T\}}\Psi]
 =e^{-5t/4}\mathfrak g(x)\E_{c4,x}\!\left[\frac{\Psi}{\mathfrak g(X_t)}\right].
\end{equation}
This identity specifies the change from the reference law to the two-curve law before $T$. It is the expectation form of the formula preceding Zhan's Lemma~5.4 \cite[p.~35]{ZhanGreen}.

A holomorphic map is \emph{normalized} at $0$ when it fixes $0$ and has derivative one there. Write $B_s=B(0,s)$ and define
\begin{equation}\label{eq:Fgerm}
 F_t(\zeta)=e^{-iV_t}g_t(e^{-t+iV_t}\zeta),
 \qquad F_t(0)=0,\quad F_t'(0)=1.
\end{equation}
Koebe's quarter theorem applied to \(g_t^{-1}\) gives \(B_{e^{-t}/4}\subset D_t\). Thus \(F_t\) is univalent on \(B_{1/4}\), and the distortion theorem and Cauchy's estimates bound all its derivatives uniformly on each fixed \(B_s\), \(s<1/4\).

Fix $e\in[e_-,e_+]\subset(0,1)$ as in subsection~\ref{subsec:angular-sources} and choose a sufficiently small $\epsilon>0$. For any injective holomorphic map $F$ on a neighborhood of $\overline B_{(1+e_+)\epsilon}$ that maps this disk into $\D$, define
\begin{equation}\label{eq:hterminal}
 \mathfrak h_{\epsilon,e}(x,F)=\frac1{2\pi e}\int_0^{2\pi}
 e^{2i\theta}H_x(F(K_{\epsilon,e,\theta}(0)))\,d\theta.
\end{equation}
The ellipses $K_{r,e,\phi}(w)$ are those defined in subsection~\ref{subsec:angular-sources}. The bound $0\le H_x\le1$ gives $|\mathfrak h_{\epsilon,e}|\le e_-^{-1}$. For $0<r\le\epsilon$, define the positive second angular coefficient to mean
\[
 \mathcal H^+_{r,e}(x)=\frac1{2\pi e}\int_0^{2\pi}
 e^{2i\phi}H_x(K_{r,e,\phi}(0))\,d\phi.
\]
Replacing $e^{2i\phi}$ by $e^{-2i\phi}$ gives its complex conjugate, called the negative coefficient.

Set $t=\log(\epsilon/r)$ and require $(1+e_+)\epsilon<1/4$. If both curves eventually hit the ellipse, then $t<T$ and their exposed segments avoid it. The containing disk has radius $(1+e_+)r<e^{-t}/4$; see \cite[proof of Theorem~1.1, p.~38]{ZhanGreen}. Conditional on the exposed segments, the remaining curves have the two-SLE$_6$ law in $D_t$, from their respective current tips to $b_1,b_2$. This is the domain Markov property in \cite[Lemma~6.1, pp.~36--37]{ZhanGreen}. Mapping by $e^{-iV_t}g_t$ and setting $\theta=\phi-V_t$ therefore gives
\begin{equation}\label{eq:physical}
 \mathcal H^+_{r,e}(x)
 =\E_{2,x}\left[\one_{\{t<T\}}e^{2iV_t}
       \mathfrak h_{\epsilon,e}(X_t,F_t)\right],
\end{equation}
because $e^{-iV_t}g_t(K_{r,e,\phi}(0))=F_t(K_{\epsilon,e,\phi-V_t}(0))$.

\subsection{Comparison of the normalized maps}
Let $\mathrm{id}(\zeta)=\zeta$ be the identity map. For $f$ analytic on a neighborhood of the closed disk $\overline B_s$, define
\[
 \|f\|_{C^k(\overline B_s)}
 =\max_{0\le j\le k}\sup_{\zeta\in\overline B_s}|f^{(j)}(\zeta)|,
 \qquad k=0,1,\ldots,
\]
where $f^{(j)}$ is its $j$th derivative and $f^{(0)}=f$. For $s,u\ge0$ under the reference law, the map
$g_{s,s+u}=g_{s+u}\circ g_s^{-1}:g_s(D_{s+u})\to\D$ describes the additional growth after time $s$. Define
\[
 F_u^{\rm new}(\zeta)=e^{-iV_{s+u}}g_{s,s+u}(e^{-u+iV_{s+u}}\zeta).
\]
Thus $F_u^{\rm new}$ uses the same future angles and capacity weights as $F_{s+u}$, but starts with the identity map at time $s$.

\begin{lemma}[Comparison of normalized maps]\label{lem:memory}
There is a fixed $r_*\in(0,1/4)$ and, for every integer $k\ge0$, a finite constant $C_k$ such that, for every $s,u\ge0$,
\begin{equation}\label{eq:memory}
 \|F_{s+u}-F_u^{\rm new}\|_{C^k(\overline B_{r_*})}\le C_k e^{-u}.
\end{equation}
The constants are independent of $s$, the initial angles, and the reference path.
\end{lemma}

\begin{proof}
Substitution in $g_{s+u}=g_{s,s+u}\circ g_s$ gives
\begin{equation}\label{eq:composition}
 F_{s+u}(\zeta)=F_u^{\rm new}
 \left(e^{u-i(V_{s+u}-V_s)}F_s(e^{-u+i(V_{s+u}-V_s)}\zeta)\right).
\end{equation}
Set $a_n=F_s^{(n)}(0)/n!$ for $n\ge2$. The Taylor expansion is $F_s(\zeta)=\zeta+\sum_{n\ge2}a_n\zeta^n$. The inner argument becomes
\begin{equation}\label{eq:coeffmemory}
 \zeta+\sum_{n\ge2}a_ne^{-(n-1)u+i(n-1)(V_{s+u}-V_s)}\zeta^n.
\end{equation}
For fixed $R\in(0,1/4)$, Cauchy's formula and the uniform bounds above give $|a_n|\le C_R R^{-n}$. On a sufficiently small fixed disk, the last sum is therefore at most $C|\zeta|^2e^{-u}$. Choose a slightly larger disk where the derivatives of $F_u^{\rm new}$ remain bounded. Integrating its first derivative along the segment between the two arguments proves \eqref{eq:memory} for $k=0$. Cauchy's derivative formula on this larger disk proves the claim for each $k$.
\end{proof}

Decrease $\epsilon$ so that $(1+e_+)\epsilon<r_*$. For the normalized univalent maps just considered, $F(\epsilon\zeta)/\epsilon=\zeta+O(\epsilon)$ with uniform derivative bounds. Hence their images of the ellipses satisfy the geometric assumptions of subsection~\ref{subsec:records} with common constants. In particular, the bounds on the tubular neighborhoods and boundary charts remain uniform. Lemma~\ref{lem:memory} changes these image boundaries by normal displacement at most $C\epsilon e^{-u}$.

\subsection{An integral bound}
Put $c_C=\Gamma(2/3)/[\Gamma(1/3)\Gamma(4/3)]$. Cardy's formula gives
\begin{equation}\label{eq:cardyp}
 p_{\rm cr}(x)=c_C R^{1/3}{}_2F_1(1/3,2/3;4/3;R).
\end{equation}
This follows by substituting the cyclic endpoints $(e^{iZ_1},-1,-e^{iZ_2},1)$ into \cite[preprint (1.1)--(1.2)]{SheffieldWilson}. Multiplication by \eqref{eq:G} gives
\begin{equation}\label{eq:pG}
 p_{\rm cr}(x)\mathfrak g(x)=c_C2^{-2/3}
 [\sin Z_1\sin Z_2\cos v]^{1/3}.
\end{equation}
The invariant probability measure $\pi_0$ and its normalization $Z_0$ were defined in \eqref{eq:pi0}. Put $c_\pi=(2Z_0)^{-1}$. Changing variables from $(q,z)$ to $(Z_1,Z_2)$ gives
\begin{equation}\label{eq:piangles}
 \pi_0(dZ_1\,dZ_2)
 =c_\pi\sin q\cos v(\sin Z_1\sin Z_2)^{1/3}\,dZ_1\,dZ_2.
\end{equation}
Indeed, $dq\,dz=\cos v\,(2\sin q)^{-1}dZ_1\,dZ_2$. Thus, for a finite positive constant $C$,
\begin{equation}\label{eq:integrable}
 \frac{\pi_0(dZ_1\,dZ_2)}{p_{\rm cr}(x)\mathfrak g(x)}
 =C\sin q\cos^{2/3}v\,dZ_1\,dZ_2,
 \qquad \int_{\mathsf X}\frac{d\pi_0}{p_{\rm cr}\mathfrak g}<\infty.
\end{equation}
The factor $\sin q\cos^{2/3}v$ is bounded on $(0,\pi)^2$.

Define $\varphi(x,F)=\mathfrak h_{\epsilon,e}(x,F)/\mathfrak g(x)$ and $m(x)=1/[p_{\rm cr}(x)\mathfrak g(x)]$. Since $p_{\rm cr}\le1$, we have $\mathfrak g^{-1}\le m$. Equation~\eqref{eq:Hlip}, the map comparison, and \eqref{eq:integrable} give
\begin{equation}\label{eq:terminalmemory}
 \begin{aligned}
 |\varphi(x,F)|&\le Cm(x),\\
 |\varphi(x,F_{s+u})-\varphi(x,F_u^{\rm new})|
 &\le C_\epsilon e^{-u}m(x),\qquad m\in L^1(\pi_0).
 \end{aligned}
\end{equation}

\subsection{Iteration and the angular limit}\label{subsec:angular-limit}
Define
\begin{equation}\label{eq:Ut}
 u_t(x)=\E_{c4,x}[e^{2iV_t}\varphi(X_t,F_t)],\qquad F_0=\mathrm{id}.
\end{equation}
The transition bound $P_1(x,dy)\le C\pi_0(dy)$ proved in Section~\ref{sec:spectral}, together with invariance of $\pi_0$, gives
\[
 \sup_x\E_{c4,x}m(X_t)\le C\int_{\mathsf X}m\,d\pi_0<\infty,
 \qquad t\ge1.
\]
Hence $u_t$ is uniformly bounded for $t\ge1$. Condition at a time $s\in[0,1]$. Replace $F_{s+t}$ by $F_t^{\rm new}$ while keeping $X_s$ and the subsequent reference evolution. The expectation with this replacement is $\mathsf K_s^Vu_t$, where $\mathsf K_s^V$ is defined in \eqref{eq:KV}. Define $d_{s,t}=u_{s+t}-\mathsf K_s^Vu_t$. Equation~\eqref{eq:terminalmemory} and the displayed expectation bound give
\begin{equation}\label{eq:reset}
 \begin{aligned}
 u_{s+t}&=\mathsf K_s^Vu_t+d_{s,t},\\
 \|d_{s,t}\|_\infty&\le C_\epsilon e^{-t},
 \qquad t\ge1,\quad 0\le s\le1.
 \end{aligned}
\end{equation}
The norm is the supremum over $x\in\mathsf X$, as in Section~\ref{sec:spectral}.

For integers $n\ge1$, put $f_n=u_n$ and $d_n=d_{1,n}$. Iteration gives
\begin{equation}\label{eq:renewal}
 f_n=\mathsf K_{n-1}^Vf_1+\sum_{j=1}^{n-1}\mathsf K_{n-1-j}^Vd_j.
\end{equation}
Using $\varphi_0(q,z)=e^{iq}$ and the measure $\nu$ from \eqref{eq:h0nu}, define
\begin{equation}\label{eq:terminalconstant}
 \mathfrak a_{\epsilon,e}=e^{3/4}\nu(f_1)
 +\sum_{j\ge1}e^{3(j+1)/4}\nu(d_j).
\end{equation}
The Cardy calculation below evaluates $\mathfrak a_{\epsilon,e}$ in~\eqref{eq:cardy-amplitude}. Constants denoted by $C$, $C_\epsilon$, or $C_\gamma$ are finite positive bounds and may change between estimates. The series converges absolutely because $\|d_j\|_\infty\le Ce^{-j}$ leaves the summable factor $e^{-j/4}$.

Choose $1/4<\gamma<110/49$. Equation~\eqref{eq:phasegauge} bounds the difference between $\mathsf K_\tau^Vf$ and $e^{-3\tau/4}\varphi_0\nu(f)$ by $C_\gamma e^{-(3/4+\gamma)\tau}\|f\|_\infty$ for $\tau\ge1$. Enlarge the constant to include $\tau=0$. Apply these bounds in \eqref{eq:renewal} and multiply by $e^{3n/4}$. The sum of the errors is at most
\begin{equation}\label{eq:renewalerror}
 C\sum_{j=1}^{n-1}e^{-\gamma(n-1-j)}e^{-j/4}
 \le C'e^{-n/4}.
\end{equation}
The error from the initial term and the tail of \eqref{eq:terminalconstant} satisfy the same bound. For $t=n+s$, with $n\ge1$ an integer and $0\le s<1$, use \eqref{eq:reset}. Here $\mathsf K_s^V\varphi_0=e^{-3s/4}\varphi_0$ and $\|\mathsf K_s^Vf\|_\infty\le\|f\|_\infty$ by \eqref{eq:KV}--\eqref{eq:phasegauge}.

\begin{proposition}[Limit and normalization of the angular coefficient]\label{prop:clean}
The amplitude in~\eqref{eq:terminalconstant} is
\begin{equation}\label{eq:cardy-amplitude}
 \mathfrak a_{\epsilon,e}=\frac43\epsilon^2.
\end{equation}
For $t\ge1$,
\begin{equation}\label{eq:Ulimit}
 \sup_{x\in\mathsf X}|e^{3t/4}u_t(x)-e^{iq}\mathfrak a_{\epsilon,e}|
 \le C_\epsilon e^{-t/4}.
\end{equation}
With $L_e(x)=\tfrac43\mathfrak g(x)e^{iq}$, independent of $e$, as $r\downarrow0$ through arbitrary positive values,
\begin{equation}\label{eq:cleanasympt}
 \mathcal H^+_{r,e}(x)=r^2L_e(x)+O_\epsilon(\mathfrak g(x)r^{9/4}).
\end{equation}
For the ratio $b\in[1/2,1]$ between two radii and $0<r\le\epsilon\exp(-1)$,
\begin{equation}\label{eq:cleandefect}
 |\mathcal H^+_{r,e}(x)-b^{-2}\mathcal H^+_{br,e}(x)|
 \le C \mathfrak g(x)r^{9/4}.
\end{equation}
The bounds are uniform in $x$ and $e\in[e_-,e_+]$; constants may depend on the fixed $\epsilon,e_-,e_+$.
\end{proposition}
\begin{proof}
The preceding iteration proves~\eqref{eq:Ulimit} for the series~\eqref{eq:terminalconstant}. Initially set $L_e(x)=\epsilon^{-2}\mathfrak g(x)e^{iq}\mathfrak a_{\epsilon,e}$. Equations~\eqref{eq:likelihood}, \eqref{eq:physical}, and \eqref{eq:Ut} give $\mathcal H^+_{r,e}=e^{-5t/4}\mathfrak g(x)u_t(x)$. Substitution of $t=\log(\epsilon/r)$ gives~\eqref{eq:cleanasympt} with this coefficient. The terms proportional to $r^2$ cancel at the two radii because $b^{-2}(br)^2=r^2$. The remaining bounds give \eqref{eq:cleandefect}. The limit $L_e=\lim_{r\downarrow0}r^{-2}\mathcal H^+_{r,e}$ is independent of the auxiliary $\epsilon$. Equation~\eqref{eq:pK} multiplies the angular coefficient by $-p_{\rm cr}(x)$ for the crossing-probability change $p_{\rm cr}^{K}-p_{\rm cr}$. Its negative coefficient is obtained by complex conjugation.

\emph{Cardy calibration.}
We identify the coefficient by applying conformal maps to the crossing event. Throughout this calculation, $\boldsymbol Z=(Z_1,Z_2)$ ranges over a compact subset of $(0,\pi)^2$, enlarged slightly when a change of variables is made.

First, the crossing probability in an analytic annulus, with the two prescribed open outer arcs and the remaining boundary closed, is invariant under a conformal bijection extending across both boundary components with nonzero derivative. We verify the boundary conditions needed to apply Camia--Conijn--Kiss's restricted-configuration theorem \cite[Definition~4.4 and Theorem~9.5, pp.~16 and~39--40]{CCK}. Trim $\eta$-neighborhoods of the four marks and use interior boundary collars of width $\delta$. In the remaining region, connections and their dual separators have buffered quad witnesses, as in Camia--Conijn--Kiss's Definition~4.5. A countable dense quad family and finite truncation give finite Boolean approximations; Schramm--Smirnov's Corollary~5.2 \cite{SS} gives their joint lattice limits.

Passage to the boundary follows from the side and endpoint perturbation estimates in Schramm--Smirnov's Appendix~A \cite[Lemmas~A.1--A.2]{SS}. More explicitly, away from the marks a discrepancy produces two branches of the crossing and a dual separating branch, or the color-reversed configuration, in a boundary half-annulus. These are three sampled arms. Covering the smooth boundary by $O(\delta^{-1})$ boxes and using~\eqref{eq:arm3half} gives $O_\eta(\delta)$. Near a mark, the discrepancy requires an arm through random cells avoiding the already wired adjacent arc; the endpoint argument in Schramm--Smirnov's Lemma~A.1(1), or the corner argument in their Lemma~A.2, makes its probability tend to zero with $\eta$. Thus the upper and lower crossing approximations agree after the mesh limit, then $\delta\downarrow0$ and $\eta\downarrow0$. The map and its inverse are bi-Lipschitz in boundary charts, so their transported collars have the same vanishing errors. Camia--Conijn--Kiss's Theorem~9.5 now gives the asserted fixed-hole invariance.

Put $\xi=er^2e^{2i\phi}$. The inverse Joukowski map
\[
 \psi_\xi(z)=\frac{z+\sqrt{z^2-4\xi}}2
            =z-\frac{\xi}{z}+O(|\xi|^2)
\]
uses the square-root branch asymptotic to $z$ at infinity. It maps the exterior of $K_{r,e,\phi}(0)$ onto the exterior of $\overline B_r$; the expansion and its derivatives are uniform near $\partial\D$. Let $\Omega_\xi$ be the bounded domain enclosed by $\psi_\xi(\partial\D)$, and normalize $\chi_\xi:\D\to\Omega_\xi$ by $\chi_\xi(0)=0$, $\chi_\xi'(0)>0$. Then
\begin{equation}\label{eq:cardy-outer-map}
 \chi_\xi(z)=z-\overline\xi z^3+O(|\xi|^2),\qquad
 \chi_\xi^{-1}(\zeta)=\zeta+\overline\xi\zeta^3+O(|\xi|^2|\zeta|).
\end{equation}
The first expansion holds in $C^3(\overline\D)$; the second holds on a fixed interior disk, with the corresponding boundary expansion on $\partial\Omega_\xi$. To verify them, write $\chi_\xi(z)=z(1+a_\xi(z))$, with $a_\xi(0)$ real. On $|z|=1$ its boundary equation is
\[
 \left|1+a_\xi(z)+\frac{\xi z^{-2}}{1+a_\xi(z)}\right|^2=1.
\]
At $(a,\xi)=(0,0)$ the linearized equation is $2\operatorname{Re}a+2\operatorname{Re}(\xi z^{-2})=0$. The real-part map is an isomorphism from analytic boundary functions with real constant coefficient to real boundary functions, as seen by comparing Fourier coefficients. The implicit-function theorem in $H^s(\partial\D)$, $s>9/2$, therefore gives $a_\xi(z)=-\overline\xi z^2+O(|\xi|^2)$ in $C^3$. The derivative of $z(1+a_\xi(z))$ is close to one, so this map is univalent; the boundary equation identifies its image with $\Omega_\xi$. Inversion gives~\eqref{eq:cardy-outer-map}, with the extra factor $|\zeta|$ because the remainder vanishes at zero. Central symmetry and uniqueness make $\chi_\xi$ odd.

Let $\beta_\xi=\arg[(\chi_\xi^{-1}\circ\psi_\xi)(1)]$, chosen near zero, and set $\mathcal F_\xi=e^{-i\beta_\xi}\chi_\xi^{-1}\circ\psi_\xi$. This maps the outer circle onto itself and fixes $1,-1$. Its image hole is $\widetilde K_\xi=e^{-i\beta_\xi}\chi_\xi^{-1}(\overline B_r)$. Equation~\eqref{eq:cardy-outer-map} bounds the normal displacement of its boundary from $\partial B_r$ by $C(|\xi|r^3+|\xi|^2r)=O(r^5)$, with uniform rescaled $C^2$ shape bounds. Write $\mathcal F_\xi(e^{i\theta})=e^{i\vartheta_\xi(\theta)}$ and $\boldsymbol Z_\xi=(\vartheta_\xi(Z_1),\vartheta_\xi(Z_2))$. Since $\beta_\xi=-2\operatorname{Im}\xi+O(|\xi|^2)$,
\begin{equation}\label{eq:cardy-angle-map}
 \vartheta_\xi(\theta)=\theta+
 2er^2\{\sin(2\theta-2\phi)+\sin(2\phi)\}+O(r^4)
\end{equation}
in $C^2$, uniformly in $e,\phi$. Define $p_r^\circ(\boldsymbol Z)$ as the crossing probability with the closed circular hole $\overline B_r$. Fixed-hole invariance and~\eqref{eq:stripproved}, completed against the crossing indicator outside a fixed disk $B(0,d)\Subset\D$, give
\[
 p_{\rm cr}^{K_{r,e,\phi}}(\boldsymbol Z)
 =p_r^\circ(\boldsymbol Z_\xi)
   +O\bigl(r^4\alpha_4(Cr,d)\bigr).
\]

To remove the circular-hole contribution, put $\mathcal E_r=p_r^\circ-p_{\rm cr}$. Equation~\eqref{eq:holeinfluence} gives $\|\mathcal E_r\|_\infty\le C\alpha_4(Cr,d)$ on the enlarged compact set of marks. For $\zeta\in C_c^\infty((0,\pi)^2)$, transfer $\boldsymbol Z\mapsto\boldsymbol Z_\xi$ to the test function and its Jacobian. Equation~\eqref{eq:cardy-angle-map} implies that the transported test differs from $\zeta$ by at most $C|\xi|\|\zeta\|_{C^1}$ in $L^1$, and hence
\[
 \left|\int\zeta(\boldsymbol Z)
  [\mathcal E_r(\boldsymbol Z_\xi)-\mathcal E_r(\boldsymbol Z)]
  \,d\boldsymbol Z\right|
 \le C|\xi|\alpha_4(Cr,d)\|\zeta\|_{C^1}.
\]
The unshifted term is independent of $\phi$. Its second angular coefficient is zero, and the shifted contribution divided by $er^2$ tends to zero. Taylor expansion of the explicit Cardy function and~\eqref{eq:cardy-angle-map} therefore give, in distributions in $\boldsymbol Z$,
\[
 \lim_{r\downarrow0}\frac1{2\pi er^2}\int_0^{2\pi}e^{2i\phi}
  (p_{\rm cr}^{K_{r,e,\phi}}-p_{\rm cr})\,d\phi
 =-i\sum_{j=1}^2(e^{2iZ_j}-1)\partial_{Z_j}p_{\rm cr}.
\]
The asymptotic already proved identifies the same limit locally uniformly as $-p_{\rm cr}L_e$, by~\eqref{eq:pK}. Thus
\begin{equation}\label{eq:cardy-response}
 L_e=\frac{i}{p_{\rm cr}}
       \sum_{j=1}^2(e^{2iZ_j}-1)\partial_{Z_j}p_{\rm cr}.
\end{equation}

For the final calculation, write $p_{\rm cr}=\mathcal C(R)$ as in~\eqref{eq:cardyp}. The incomplete-beta representation of Cardy's formula gives
\[
 \mathcal C'(R)=\frac{c_C}{3}[R(1-R)]^{-2/3};
\]
see \href{https://dlmf.nist.gov/8.17.E1}{DLMF (8.17.1)} and \href{https://dlmf.nist.gov/8.17.E7}{(8.17.7)}. Direct differentiation of $R=(\cos q+\cos v)/(2\cos v)$ gives
\[
 \partial_{Z_1}R=-\frac{\sin Z_2}{4\cos^2v},\qquad
 \partial_{Z_2}R=-\frac{\sin Z_1}{4\cos^2v},\qquad
 R(1-R)=\frac{\sin Z_1\sin Z_2}{4\cos^2v}.
\]
Consequently
\[
 i\sum_{j=1}^2(e^{2iZ_j}-1)\partial_{Z_j}p_{\rm cr}
 =\mathcal C'(R)\frac{\sin Z_1\sin Z_2}{\cos v}e^{iq}
 =\frac43p_{\rm cr}\mathfrak g\,e^{iq},
\]
where the last equality uses~\eqref{eq:pG}. Substitution in \eqref{eq:cardy-amplitude} gives \(L_e=(4/3)\mathfrak g e^{iq}\) throughout the allowed range of \(e\). The estimates above were needed only on compact sets of marks to identify the coefficient; the iteration supplies the stated bounds uniformly on all of $\mathsf X$.
\end{proof}

The exponent in~\eqref{eq:cleanasympt} is the sum of the four-arm exponent $5/4$ and the spin-two angular decay $3/4$. Its value two agrees with the bulk spin-two four-leg dimension in~\cite{VGJS}; see subsection~\ref{subsec:log-stress}. Proposition~\ref{prop:clean} supplies the uniform asymptotic and the quantitative defect bound needed for completion to arbitrary frontier records.

\subsection{Four arbitrary boundary points}\label{subsec:quad-angular-defect}
Let $\Omega$ be a quad as defined in subsection~\ref{subsec:quad-hit}. Label its marks $a_1,b_1,a_2,b_2$ clockwise, with curves $\gamma_j:a_j\to b_j$, $j=1,2$. For $w\in\Omega$, let $S=\inf_{y\in\partial\Omega}|w-y|$ be its distance to the boundary. Fix $e\in[e_-,e_+]$ and $b\in[1/2,1]$. Recall that $H_\Omega(K)$ is the probability that both curves of this prescribed two-$\SLE_6$ pair hit $K$, under the law $\Prob_\Omega$ defined in subsection~\ref{subsec:quad-hit}. For the ellipses of \eqref{eq:ellipse}, whenever they lie inside $\Omega$, define the \emph{second angular defect} by
\[
 \mathcal A_{r,b}^{\Omega}(w)=\frac1{2\pi e}\int_0^{2\pi}e^{-2i\phi}
 \bigl[H_\Omega(K_{r,e,\phi}(w))-b^{-2}H_\Omega(K_{br,e,\phi}(w))\bigr]\,d\phi.
\]
The two terms use the same center, shape parameter, orientation, and two-curve law. The parameter $e$ is fixed and suppressed in the notation. The multiplier $b^{-2}$ cancels a contribution proportional to the squared radius; dividing $\mathcal A_{r,b}^{\Omega}$ by $r^2$ gives the difference of the quadratically normalized coefficients. For the corresponding crossing-probability change, \eqref{eq:pK} gives the defect $-p_{{\rm cr},\Omega}\mathcal A_{r,b}^{\Omega}$.

Choose the conformal map $f:\Omega\to\D$ with $f(w)=0$ and $f'(w)>0$. Define the \emph{conformal radius} by $\mathfrak r=1/f'(w)$. Since $|f|<1$ on $B(w,S)$, Cauchy's derivative formula gives $f'(w)\le1/S$. Koebe's quarter theorem applied to $f^{-1}-w$ gives $\mathfrak r/4\le S$. Hence $S\le\mathfrak r\le4S$. Put $\xi_j=f(a_j)$, $\eta_j=f(b_j)$, and
\[
 \begin{aligned}
 \chi&=\frac{|\xi_1-\eta_2||\xi_2-\eta_1|}
            {|\xi_1-\xi_2||\eta_1-\eta_2|}\in(0,1),\\
 \mathfrak g_{\D}&=\frac{(|\xi_1-\eta_1||\xi_2-\eta_2|)^{1/3}
                 (|\xi_1-\xi_2||\eta_1-\eta_2|)^{2/3}}
                {4\,{}_2F_1(1/3,2/3;4/3;\chi)}.
 \end{aligned}
\]
Define $\mathfrak g_\Omega(w)=\mathfrak r^{-5/4}\mathfrak g_{\D}$, called the two-curve Green function in this normalization. For the disk with terminal points $1,-1$, $\mathfrak g_{\D}$ is exactly \eqref{eq:G}. These formulas are \cite[(3.35), p.~25, and Theorem~1.1, p.~2]{ZhanGreen}. That theorem also gives a universal $C_*>0$ such that
\[
 \Prob_\Omega\{\gamma_1,\gamma_2\text{ both hit }B(w,\rho)\}
 =C_*\mathfrak g_\Omega(w)\rho^{5/4}
 \bigl[1+O((\rho/S)^{11/15})\bigr]
\]
as $\rho/S\downarrow0$, with the error bound independent of the boundary marks.

\begin{lemma}[Angular difference in a quad]\label{lem:quad}
For the second angular defect of subsection~\ref{subsec:quad-angular-defect} and the Green function just defined,
\begin{equation}\label{eq:quad}
 |\mathcal A_{r,b}^{\Omega}(w)|
 \le C\mathfrak g_\Omega(w)\frac{r^{9/4}}S,
 \qquad 0<r<cS.
\end{equation}
For a length $R>0$ with $R\le S<2R$, a fixed small $c_0>0$ can be chosen so that
\begin{equation}\label{eq:greenweighted}
 |\mathcal A_{r,b}^{\Omega}(w)|
 \le C(r/R)^{9/4}\Prob_\Omega
 \{\gamma_1,\gamma_2\text{ both hit }B(w,c_0R)\},
 \qquad 0<r<cR.
\end{equation}
The constants depend only on the fixed interval $[e_-,e_+]$, uniformly in the four boundary marks. The conclusions apply to either noncrossing pairing, with the Green function for that pairing. They also apply almost surely to the conditional two-curve components of Lemma~\ref{lem:perc-multiple}; neither boundary smoothness nor a positive lower bound on the separation of their prime ends is required.
\end{lemma}

\begin{proof}
\emph{1. Uniformity under a normalized analytic change of the target.}
First keep the terminal points $1,-1$. Fix $a\in(0,1/4)$ and let $J$ be univalent on $B_a$, with $J(0)=0$ and $J'(0)=1$. Write
\[
 \mathcal H^\pm_{r,e,J}(x)=\frac1{2\pi e}\int_0^{2\pi}
 e^{\pm2i\phi}H_x\bigl(J(K_{r,e,\phi}(0))\bigr)\,d\phi.
\]
The same $J$ is used for every angle and both radii. We show that, for sufficiently small $r$,
\begin{equation}\label{eq:germ-defect}
 \left|\mathcal H^\pm_{r,e,J}(x)
       -b^{-2}\mathcal H^\pm_{br,e,J}(x)\right|
 \le C_a\mathfrak g(x)r^{9/4},
\end{equation}
uniformly over this entire class of $J$, all $x\in\mathsf X$, and the specified $e,b$.

The bounds for normalized univalent maps recalled in subsection~\ref{subsec:two-curve-angular-integral}, applied to $J(a\zeta)/a$, and Cauchy's formula give
$J(z)=z+O_a(|z|^2)$, $J'(z)=1+O_a(|z|)$, and $J''(z)=O_a(1)$ on a fixed smaller disk. They also bound every higher derivative there. Consequently
\[
 J_{t,V}(\zeta):=e^{t-iV}J(e^{-t+iV}\zeta)
 =\zeta+O_a(e^{-t}|\zeta|^2)
\]
has the corresponding first- and second-derivative errors
$O_a(e^{-t}|\zeta|)$ and $O_a(e^{-t})$, uniformly in $V$ and $t\ge1$. On a smaller fixed disk, $J_{t,V}$ takes values in $B_{1/4}$, so $F_t\circ J_{t,V}$ is defined and univalent. The uniform bounds for $F_t$ apply to this composition as well.

We now check the geometric hypotheses needed to apply \eqref{eq:Hlip}. A boundary parametrization of the ellipse is
$z(\alpha)=\epsilon e^{i\phi}(e^{i\alpha}+e e^{-i\alpha})$. It satisfies
\[
 |z'(\alpha)|\ge\epsilon(1-e_+),\qquad
 \operatorname{Im}\bigl(\overline{z'(\alpha)}z''(\alpha)\bigr)
 =\epsilon^2(1-e^2).
\]
For either map $F_t$ or $F_t\circ J_{t,V}$, the derivative on this target is $1+O_a(\epsilon)$ and the second derivative is $O_a(1)$. The curvature numerator of the image boundary is therefore
$\epsilon^2(1-e^2)(1+O_a(\epsilon))+O_a(\epsilon^3)>c\epsilon^2$
when $\epsilon$ is sufficiently small. After rescaling by $\epsilon$, these boundaries are uniformly close, with all required analytic-chart derivatives, to the fixed compact family of ellipses. Thus they have the common size, strict-convexity, and tubular-neighborhood bounds of subsection~\ref{subsec:records}. Their parametrizations differ in $C^2(\alpha)$ by at most $C_a\epsilon^2e^{-t}$. Projection in the common tubular neighborhood expresses one boundary as a normal graph over the other, with displacement of at most the same order. Equation~\eqref{eq:Hlip} is consequently applicable with constants independent of the angles and boundary marks.

Decrease the fixed $\epsilon$ once more so that, when $t=\log(\epsilon/r)\ge1$,
\[
 J(K_{r,e,\phi}(0))\subset B_{e^{-t}/4}
\]
for every allowed $J,e,\phi$. This follows from $|J(z)|\le C_a|z|$ on the smaller disk and $C_a(1+e_+)\epsilon<1/4$. The survival and avoidance argument preceding \eqref{eq:physical} now applies to these targets. Substituting $\theta=\phi-V_t$ gives the exact identity
\[
 \mathcal H^+_{r,e,J}(x)
 =\E_{2,x}\!\left[\one_{\{t<T\}}e^{2iV_t}
   \mathfrak h_{\epsilon,e}(X_t,F_t\circ J_{t,V_t})\right].
\]
The exploration is unchanged from the case of the undistorted ellipse.
The normal-displacement estimate gives
\[
 \frac{\left|\mathfrak h_{\epsilon,e}(X_t,F_t\circ J_{t,V_t})
             -\mathfrak h_{\epsilon,e}(X_t,F_t)\right|}
      {\mathfrak g(X_t)}
 \le C_{a,\epsilon}e^{-t}m(X_t),
 \qquad m=(p_{\rm cr}\mathfrak g)^{-1}.
\]
Although $p_{\rm cr}(x)$ can tend to zero, \eqref{eq:integrable} and the transition bound used in subsection~\ref{subsec:angular-limit} give
$\sup_x\E_{c4,x}m(X_t)\le C$ for $t\ge1$. Apply \eqref{eq:likelihood} with this integrable weight to obtain
\begin{equation}\label{eq:germ-comparison}
 |\mathcal H^+_{r,e,J}(x)-\mathcal H^+_{r,e}(x)|
 \le C_{a,\epsilon}\mathfrak g(x)e^{-9t/4}
 \le C_a\mathfrak g(x)r^{9/4}.
\end{equation}
The chosen $\epsilon$ depends only on $a,e_-,e_+$. Proposition~\ref{prop:clean} therefore yields
$\mathcal H^+_{r,e,J}=r^2L_e+O_a(\mathfrak g r^{9/4})$ with the same $L_e$ for every $J$. Since each hitting probability is real, the negative coefficient is the complex conjugate. Applying these estimates at $r$ and $br$, with the same $J$, proves \eqref{eq:germ-defect}.

\emph{2. The bounded preliminary exploration for arbitrary disk marks.}
Denote the four disk marks by $y=(\xi_1,\eta_1,\xi_2,\eta_2)$ in clockwise order, and choose continuous argument lifts
$W_1>V_1>W_2>V_2>W_1-2\pi$. Write $\varpi_s=V_1(s)-V_2(s)$ for the terminal angle gap during the preliminary exploration, with $\varpi_0=V_1-V_2$.
If $\varpi_0<\pi$, grow curve $2$ alone, with radial capacity $s$ and normalized map $g_s'(0)=e^s$. Its radial lifetime ends when the curve is completed or when $0$ is disconnected from any of the required marked prime ends $\eta_2,\xi_1,\eta_1$, whichever occurs first, as in \cite[proof of Theorem~1.1, p.~37]{ZhanGreen}. Stop at the first time $\varpi_s=\pi$ before that lifetime, or at the lifetime if no such time exists. Call the resulting time $\sigma$, and call the first alternative $E$. The time $\sigma$ is a stopping time for the exposed curve, and $E$ belongs to its stopped sigma-field.

Before $\sigma$, the radial Loewner equation for the two terminal images gives
\[
 \frac{d\varpi_s}{ds}
 =\cot\frac{V_1(s)-W_2(s)}2
  +\cot\frac{W_2(s)-V_2(s)}2
 \ge2\cot\frac{\varpi_s}4.
\]
For the inequality, the two positive arguments have sum $\varpi_s/2<\pi/2$; their sine product is at most $\sin^2(\varpi_s/4)$, and their cotangent sum is the sine of their sum divided by that product. It follows that
$\frac d{ds}\log\cos(\varpi_s/4)\le-1/2$.
Thus the opposite-terminal level is reached, or the lifetime ends, by
\begin{equation}\label{eq:prefix-time}
 \sigma\le
 2\log\frac{\cos(\varpi_0/4)}{\cos(\pi/4)}
 \le\log2.
\end{equation}
If $\varpi_0>\pi$, grow curve $1$ alone and apply the same calculation to $2\pi-\varpi_s$. If $\varpi_0=\pi$, take $\sigma=0$ and $E$ certain. The bound is uniform in all four marks \cite[pp.~39--40]{ZhanGreen}.

By Koebe's quarter theorem, the exposed hull avoids $B_{1/8}$ up to $\sigma$, since the remaining domain has conformal radius $e^{-s}\ge1/2$. On $E^c$, at least one of the two full curves avoids this ball. Indeed, if the exposed curve finishes, its entire trace is already outside the ball. Otherwise, when the lifetime ends, the component containing the protected ball no longer carries all the required marked prime ends. The two assigned endpoints of the unexposed curve belong to one remaining component, and its trace stays in the closure of that component. If this component does not contain $0$, the unexposed curve avoids the ball. If it does, the missing terminal belongs to the exposed curve, whose remaining part stays in its own terminal component and also avoids the ball. These component assignments are those of the two-SLE domain Markov property \cite[Lemma~6.1, pp.~36--37]{ZhanGreen}; they give the failure-case conclusion needed from the argument on p.~39. Thus $E^c$ contributes zero to joint hitting of any target contained in $B_{1/8}$.

On $E$, let $\theta=\arg g_\sigma(\eta_1)$ and rotate by $e^{-i\theta}$. The terminal images become $1,-1$ and the two remaining tip images determine $X_\sigma\in\mathsf X$. The stopping vector is $(0,\sigma)$ or $(\sigma,0)$ and is finite by \eqref{eq:prefix-time}. It lies in Zhan's admissible time region exactly on $E$. His domain Markov lemma therefore gives the conditional law of the remaining pair as $\Prob_{2,X_\sigma}$.

We also need the following exact Green normalization at the stopping time:
\begin{equation}\label{eq:prefix-green}
 \E_{2,y}\!\left[\one_E e^{5\sigma/4}\mathfrak g(X_\sigma)\right]
 =\mathfrak g_{\D}(y).
\end{equation}
To prove this identity, let $\Prob_{c4,y}$ be Zhan's reference law for the same four initial marks. Zhan's Lemma~3.5 \cite[p.~25]{ZhanGreen} states that its admissible time region is all of $[0,\infty)^2$. Thus the bounded stopping vector above is admissible almost surely under that law. Equations~(3.34) and~(3.36) of that paper give the density of the original two-SLE law, restricted to $E$ at this stopping vector, relative to the reference law:
\[
 e^{-5\sigma/4}\frac{\mathfrak g_{\D}(y)}
                         {\mathfrak g(X_\sigma)}.
\]
Here $\sigma$ is the capacity, the exponent at $\kappa=6$ is $5/4$, and rotation leaves the Green function unchanged. Multiplying the density by $e^{5\sigma/4}\mathfrak g(X_\sigma)$ and integrating gives \eqref{eq:prefix-green}, as in \cite[(3.37), p.~25]{ZhanGreen}.

\emph{3. The Fourier identity at the stopping time.}
Consider initial targets of the form $J_0(K_{r,e,\phi}(0))$, where $J_0$ is normalized and univalent on $B_{1/4}$. Normalized-map bounds give a universal $a_0>0$ with $J_0(B_{a_0})\subset B_{1/8}$ for all such $J_0$. On $E$, define
\[
 \widehat J(\zeta)=e^{-i\theta}g_\sigma
       \bigl(J_0(e^{-\sigma+i\theta}\zeta)\bigr).
\]
The protected ball ensures that this map is defined and univalent on $B_{a_0}$; its value and derivative at $0$ are $0$ and $1$. The constants in Step~1 are therefore uniform over these random maps. Moreover,
\[
 e^{-i\theta}g_\sigma\bigl(J_0(K_{r,e,\phi}(0))\bigr)
 =\widehat J(K_{e^\sigma r,e,\phi-\theta}(0)).
\]
The exposed segment, the event $E$, $\sigma$, and $\theta$ depend only on the initial marked pair and its preliminary exploration; $\widehat J$ also depends on the fixed map $J_0$. None depends on $r,b,e,\phi$.

Use $\mathcal H^-_{r,e,J_0}(y)$ for the negative coefficient in the original disk quad. Conditional expectation, the preceding target identity, and the substitution $\phi-\theta$ in the angular integral give
\begin{equation}\label{eq:prefix-fourier}
 \begin{aligned}
 &\mathcal H^-_{r,e,J_0}(y)-b^{-2}\mathcal H^-_{br,e,J_0}(y)\\
 &\quad=\E_{2,y}\!\left[\one_E e^{-2i\theta}
 \left\{\mathcal H^-_{e^\sigma r,e,\widehat J}(X_\sigma)
       -b^{-2}\mathcal H^-_{b e^\sigma r,e,\widehat J}(X_\sigma)\right\}\right].
 \end{aligned}
\end{equation}
Fubini's theorem applies because the hitting probabilities are bounded by one and $e\ge e_->0$. The angular integrands are periodic, so the random rotation changes only the displayed phase. Choose $r$ below a fixed threshold so that $e^\sigma r\le2r$ is in the range of Step~1. The two leading terms proportional to $(e^\sigma r)^2$ then cancel for each exposed segment. Taking absolute values in \eqref{eq:prefix-fourier}, applying \eqref{eq:germ-defect}, and using \eqref{eq:prefix-time} gives
\begin{equation}\label{eq:prefix}
 \begin{aligned}
 \left|\mathcal H^-_{r,e,J_0}(y)-b^{-2}\mathcal H^-_{br,e,J_0}(y)\right|
 &\le Cr^{9/4}\E_{2,y}
       [\one_E e^{9\sigma/4}\mathfrak g(X_\sigma)]\\
 &\le2Cr^{9/4}\E_{2,y}
       [\one_E e^{5\sigma/4}\mathfrak g(X_\sigma)]\\
 &=2C\mathfrak g_{\D}(y)r^{9/4}.
 \end{aligned}
\end{equation}
By \eqref{eq:prefix-green} the disk estimate is uniform as distinct marks approach one another.

\emph{4. An arbitrary simply connected quad.}
Use the normalized map $f$ and conformal radius $\mathfrak r$ defined before the lemma, and set $J_0(\zeta)=f(w+\mathfrak r\zeta)$. The bounds $B(w,S)\subset\Omega$ and $\mathfrak r\le4S$ imply that $J_0$ is univalent on $B_{1/4}$, with $J_0(0)=0$ and $J_0'(0)=1$. Since $f'(w)>0$, the angle is unchanged in
\[
 f(K_{r,e,\phi}(w))=J_0(K_{r/\mathfrak r,e,\phi}(0)).
\]
Conformal transport of the two-curve law and \eqref{eq:prefix} now bound the defect by
\[
 C\mathfrak g_{\D}(r/\mathfrak r)^{9/4}
 =C\mathfrak g_\Omega(w)\frac{r^{9/4}}{\mathfrak r}
 \le C\mathfrak g_\Omega(w)\frac{r^{9/4}}S.
\]
Since \(S\le\mathfrak r\), the condition \(r<cS\) allows us to apply the disk estimate from Step~3 and gives \eqref{eq:quad}. Distinct prime ends give distinct disk marks, even if their Euclidean impressions meet.

Either noncrossing pairing can be put in the stated clockwise order by relabeling the curves and, when needed, reversing their orientations. This preserves their hitting events and their two-SLE law; see the reversibility discussion in \cite[Section~2.1, p.~8]{ZhanGreen}. The formula for $\mathfrak g_\Omega$ is always evaluated with that pairing.

\emph{5. Conversion to a joint-hitting weight.}
Choose $c_0>0$ so small that the uniform relative error in Zhan's joint-hitting estimate above is at most $1/2$ whenever $\rho/S\le c_0$. For $R\le S<2R$, take $\rho=c_0R$. Then
\[
 \Prob_\Omega\{\gamma_1,\gamma_2\text{ hit }B(w,c_0R)\}
 \ge \tfrac12 C_*c_0^{5/4}\mathfrak g_\Omega(w)R^{5/4}.
\]
Substitute this lower bound into \eqref{eq:quad}, using $S\ge R$, to obtain \eqref{eq:greenweighted}. The permissible $c_0$ is independent of the marks because the relative Green-function error is uniform in them.

\emph{6. Conditional quads and averaging.}
Fix a link pattern and retain all curves except a selected pair. The conditional-law assertion of Lemma~\ref{lem:perc-multiple}, whose proof uses no estimate from the present lemma, identifies a version of the conditional pair kernel almost surely. The component construction can be performed in a disk coordinate for the original domain, before the retained curves are deleted. For $\kappa=6<8$, the compact retained traces almost surely avoid the remaining assigned boundary marks; the remaining marked components are of the type specified in \cite[Section~3, pp.~5--6, especially the remark after Definition~3.1]{ZhanMulti}. Each remaining mark has a neighborhood avoiding the retained traces, so distinct marks remain distinct prime ends. Conformal transport gives the corresponding physical components and their inherited banks without any assumption on the physical outer boundary.

If the two assigned pairs lie in distinct complementary components, or their common component does not contain $w$, they cannot both hit a connected target contained in the component of $w$. Their contribution is zero. In the remaining case, that component is simply connected and carries the four assigned, distinct prime ends; with their inherited banks it is a quad in the sense of subsection~\ref{subsec:quad-hit}. Conditional on the retained data, its kernel is exactly the prescribed global two-SLE law. Steps~1--5 therefore apply to this fixed component, using the same conditional kernel and disk map for both radii and all angles.

This argument allows arbitrary geometry of the retained curves. Only the interior distance $S=\operatorname{dist}(w,\partial\Omega)>0$ enters the small-radius condition; the analytic target estimates were proved after mapping into the disk. Fix the normalized cascade kernel constructed in Lemma~\ref{lem:perc-multiple} on its admissible retained tuples with positive remaining mass. It is a version of the regular conditional law as a probability measure, so the same full-measure set of retained data can be used for all allowed target parameters. Tuples with zero remaining mass have zero marginal weight and can be omitted.

For clarity, if $\mathcal F_{\rm ret}$ is the sigma-field of the retained data, \eqref{eq:greenweighted} reads, on $\{R\le S<2R\}$ and for $r<cR$,
\[
 |\mathcal A_{r,b}^{\Omega}(w)|
 \le C(r/R)^{9/4}
 \Prob\{\gamma_i,\gamma_j\text{ hit }B(w,c_0R)\mid\mathcal F_{\rm ret}\}.
\]
In the other component configurations the contribution is zero. Multiply the shell bound by a bounded nonnegative \(\mathcal F_{\rm ret}\)-measurable weight and take expectations. The tower property gives the same bound after integration against \(\mu_{\alpha,ij}\) and summation with the pattern probabilities \(p_\alpha\) of Lemma~\ref{lem:buffered-pairs}.
\end{proof}

\section{Connections between finitely many boundary arcs}\label{sec:resampling}
We apply the two-curve estimate of Lemma~\ref{lem:quad} to the law of the connections between finitely many labeled boundary arcs.

\subsection{Effect of closing a connected set}\label{subsec:arc-data}
Use the lattice model of subsection~\ref{subsec:records}. Let $U$ be a bounded domain conformally equivalent to $\D$, with $2m$ distinct marked boundary prime ends $x_1,\ldots,x_{2m}$ in cyclic order, where $m\ge1$ is an integer. Interpret the boundary in a disk coordinate as in subsection~\ref{subsec:quad-hit}. Take uniformly bounded lattice approximations $U^a$ with marked points $x_j^a$, in the model of \cite[Section~6.1.2]{Karrila}. Require \emph{marked Carath\'eodory convergence}: for disk maps $f_a:U^a\to\D$ and $f:U\to\D$ taking a fixed interior reference point to $0$ with positive derivative there,
\[
 f_a^{-1}\longrightarrow f^{-1}
 \quad\hbox{uniformly on compact subsets of }\D,
 \qquad f_a(x_j^a)\longrightarrow f(x_j),\quad j=1,\ldots,2m.
\]
The same convention permits converging interior reference points after translation. See \cite[Sections~3.2.3 and~5.1.1]{Karrila}. The maps $f_a$ then converge to $f$ on compact subsets of $U$. Full-curve convergence below is asserted in disk coordinates under these boundary assumptions.

For $k=1,\ldots,m$, give the successive arcs $A_k=(x_{2k-1},x_{2k})$ open boundary cells and $C_k=(x_{2k},x_{2k+1})$ closed boundary cells, with $x_{2m+1}=x_1$. Use the same arc names on the lattice approximations. Here $\mathcal B$ denotes the boundary-word data of subsection~\ref{subsec:records} in marked-domain form: the ordered marks, the prescribed colors of their intervening arcs, and the labels $1,\ldots,m$ of the open arcs. These data determine the fixed boundary-cell colors on each approximation. The number, cyclic order, and colors of the arcs remain fixed as $a\downarrow0$.

At finite mesh, the interfaces of subsection~\ref{subsec:quad-hit} consist of $m$ disjoint simple paths joining the color-change points, together with interior loops. Call the boundary paths \emph{chords}; they meet the original boundary only at their endpoints. If a cut has two boundary sides, keep those sides separately labeled. The pairing of the endpoint indices is the \emph{link pattern} $\alpha$. It is noncrossing: its pairs can be joined by disjoint chords. Number the chords $\gamma_1,\ldots,\gamma_m$ by increasing smaller endpoint index. The pairing and the prescribed boundary colors form the \emph{colored link diagram}; compare \cite[Section~1.1]{BPW}.

Let $\mathcal S_{\mathcal B}$ be the finite set of partitions of the open-arc labels. The original partition $s_\alpha$ puts two labels in the same block exactly when an open path joins their arcs. It is determined by the colored link diagram. For $s\in\mathcal S_{\mathcal B}$, let $\delta_s$ be unit mass at $s$. For a complex measure $\mu$ on this set, use the norm of subsection~\ref{subsec:records}:
\[
 \|\mu\|_{\var}=\sum_{s\in\mathcal S_{\mathcal B}}|\mu(s)|.
\]

Let $K$ be an edge-connected union of interior cells: any two of its cells are joined by a cell path contained in $K$. Let $s^K$ be the partition after forcing $K$ closed in the original sample. The open and closed cells along the two sides of a chord are its \emph{banks}. A chord contacts $K$ when one of its edges is incident to a cell of $K$. For the ellipses used below, the inner and outer offsets of width $c_{\rm lat}a$ from subsection~\ref{subsec:quad-hit} compare this contact convention with geometric hitting.

\begin{lemma}[Effect on the boundary partition]\label{lem:surgery}
If $K$ contacts at most one boundary chord, then $s^K=s_\alpha$. If it contacts exactly two, $i,j$, then $s^K$ is a deterministic partition $s_{\alpha,ij}$ depending only on the colored link diagram and that pair. Define
\begin{equation}\label{eq:surgery-row}
 \mathsf J_{\alpha,ij}=\delta_{s_{\alpha,ij}}-\delta_{s_\alpha},
 \qquad \|\mathsf J_{\alpha,ij}\|_{\var}\le2.
\end{equation}
Set $\mathsf J_{\alpha,ij}=0$ if no connected interior set can contact exactly that pair. The difference may also be zero otherwise.
\end{lemma}

\begin{proof}
Temporarily fill the outermost interior interface loops with their surrounding color. This preserves the connections between boundary arcs. The components after removing the boundary chords are called faces. Form a graph with one vertex per face and one edge per separating chord. Each new chord divides one face into two. Thus this graph is connected and has no cycles, hence is a tree. Adjacent faces have opposite colors.

Represent cell paths in $K$ joining its contact cells as walks in this tree, recording every contacted chord and its adjacent faces. The contacted edges and intervening faces form a connected part of the tree. Hence two contacted chords share a face: an intervening third edge would require another chord contact. Call their common face the middle face. Repeated visits to a chord retrace its tree edge.

Repeated contacts create no further split of the boundary labels. Indeed, trim a simple cell path between contacts at its first and last visits to the relevant chord banks. Two connections to the same bank, together with the intervening chord segment, enclose only an interior region. After a small thickening, its boundary is a simple closed curve inside the original domain, so its interior contains no original boundary label. The same argument applies to an additional connection after the first connection between two selected chords. Further pieces of $K$ therefore alter only such interior regions unless they contact another boundary chord.

If the middle face is closed, the outside faces are open. The new closed cells extend the same middle closed face; any additional pieces cut off only the interior regions just described. The open boundary partition stays unchanged. If the middle face is open, the outside closed faces are distinct vertices of the tree. Connectivity of $K$ joins their banks, creating a crosscut of the middle face. The cyclic order of the chord endpoints determines the original boundary labels on its two sides. This determines $s_{\alpha,ij}$. With at most one contacted chord, at most one closed boundary face can be extended, so the partition stays unchanged.

For four successive arcs, write $A=A_1$, $C_1$, $B=A_2$, $C_2$. In the open-middle case, $A,B$ initially belong to one block. Closing $K$ joins $C_1,C_2$ and separates $A,B$. In the closed-middle case, $C_1,C_2$ are already connected and $A,B$ are separate; their partition stays unchanged. Figure~\ref{fig:surgery-cases} shows both cases.

Restoring an interior interface loop adds a vertex with no original boundary label, joined to its surrounding face by one edge. Nested loops repeat this operation. A path through these new faces cannot join distinct boundary faces without contacting their intervening boundary chord. Thus restoring the loops leaves the conclusion unchanged. Finally, the difference of two unit point masses has variation norm at most two.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm]
 \begin{scope}
  \fill[BrickRed!14] (0,0) rectangle (4,2.4);
  \fill[RoyalBlue!13] (1,0) rectangle (3,2.4);
  \draw (0,0) rectangle (4,2.4);
  \draw[thick] (1,0)--(1,2.4) (3,0)--(3,2.4);
  \filldraw[fill=gray!55,draw=black,dashed] (0.65,1.05) rectangle (3.35,1.35);
  \node at (2,1.58) {$K$};
  \node[RoyalBlue] at (2,2.1) {$A$};
  \node[RoyalBlue] at (2,0.3) {$B$};
  \node[BrickRed] at (0.47,1.8) {$C_1$};
  \node[BrickRed] at (3.53,1.8) {$C_2$};
  \node[above] at (1,2.4) {$i$};
  \node[above] at (3,2.4) {$j$};
  \node at (2,-0.48) {\small Open middle face};
 \end{scope}
 \begin{scope}[shift={(5.6,0)}]
  \fill[RoyalBlue!13] (0,0) rectangle (4,2.4);
  \fill[BrickRed!14] (1,0) rectangle (3,2.4);
  \draw (0,0) rectangle (4,2.4);
  \draw[thick] (1,0)--(1,2.4) (3,0)--(3,2.4);
  \filldraw[fill=gray!55,draw=black,dashed] (0.65,1.05) rectangle (3.35,1.35);
  \node at (2,1.58) {$K$};
  \node[BrickRed] at (2,2.1) {$C_1$};
  \node[BrickRed] at (2,0.3) {$C_2$};
  \node[RoyalBlue] at (0.47,1.8) {$A$};
  \node[RoyalBlue] at (3.53,1.8) {$B$};
  \node[above] at (1,2.4) {$i$};
  \node[above] at (3,2.4) {$j$};
  \node at (2,-0.48) {\small Closed middle face};
 \end{scope}
\end{tikzpicture}
\caption{The two four-arc colored link diagrams in Lemma~\ref{lem:surgery}. Blue regions are open and red regions are closed. The gray connected set $K$ is forced closed. In the left diagram this joins the closed banks and separates $A$ from $B$; in the right diagram their partition stays unchanged. Interior interface loops enclose no original boundary labels.}
\label{fig:surgery-cases}
\end{figure}

\subsection{Conditioning on all but two interfaces}\label{subsec:pair-defect}
Beffara, Peltola and Wu prove convergence for FK-Ising interfaces and describe the percolation extension in their Remark~1.5 \cite[Proposition~1.4 and Remark~1.5]{BPW}. For percolation we use Karrila's verification of the multiple-interface criterion \cite[Proposition~6.2]{Karrila}.

Write $\Prob^a$ for the original color law, before closing a hole, and $p_\alpha^a$ for the probability of the link pattern $\alpha$. A global multiple SLE$_6$ law with that pattern is a law under which, conditional on all other curves, each curve is chordal SLE$_6$ in the component with its assigned endpoints; see \cite[Section~2.3, pp.~3--4]{ZhanMulti}. We compare complete curves with their endpoint labels in the conformal disk coordinates of subsection~\ref{subsec:arc-data}, using the uniform metric modulo increasing reparametrizations.

\emph{The imported convergence criterion.}
We state the disk-coordinate version of \cite[Theorem~5.8, Proposition~5.9, and Theorem~5.10, p.~28]{Karrila} at $\kappa=6$. The hypotheses below concern either the model family or the particular sequence of domains.

For the crossing conditions, a \emph{boundary annulus} of $\Omega$ is
$A=A(z;s,t)=B(z,t)\setminus\overline{B(z,s)}$, with $B(z,s)\cap\partial\Omega\ne\varnothing$.
A \emph{boundary quadrilateral} $\mathcal Q\subset\Omega$ has cyclically ordered sides $S_0,S_1,S_2,S_3$, with $S_1,S_3\subset\partial\Omega$ and $S_0,S_2$ in $\Omega$ except at their endpoints. Its modulus $\operatorname{mod}\mathcal Q$ is the length $L$ of the conformally equivalent rectangle $(0,L)\times(0,1)$, with $S_0$ corresponding to the left side. A crossing joins the two circles of $A$ through one component of $A\cap\Omega$, or joins $S_0$ to $S_2$ through $\mathcal Q$. Boundary sides are understood separately along the two banks of a slit. These are the conventions of \cite[Section~4.1.3, pp.~17--18]{Karrila}.

\begin{theorem}[Karrila's convergence criterion in disk coordinates]\label{thm:karrila-criterion}
Consider a family of laws of disjoint simple lattice chords on simply connected marked subgraphs of lattices whose maximal edge length tends to zero. For every fixed number $k\ge1$ of curves, assume the following model-family hypotheses.
\begin{enumerate}[label=\textnormal{(K\arabic*)},ref=K\arabic*,leftmargin=3.7em]
\item\label{hyp:karrila-model} \textbf{Model and domain Markov property.}
The $k$ paths are vertex-disjoint, pair $2k$ distinct cyclically ordered marked boundary edges, and otherwise use interior edges. The intervening boundary arcs carry alternating conditions; path $j$ starts at edge $2j-1$ and ends at its even-index partner. Cyclic relabeling by two places preserves the law up to the corresponding permutation of paths. After revealing an initial segment from any marked edge, or a full curve, the remaining curves have the model laws on the resulting marked components, independently between components. These are the discrete domain Markov conventions of \cite[Sections~3.1.1--3.1.2]{Karrila}.

\item\label{hyp:karrila-one} \textbf{One-curve crossing control.}
Consider the one-curve family, in which both endpoints are specified. At every stopping time $\tau$ before its terminal time $T$, let $\Omega_\tau$ be the remaining domain. A crossing is \emph{unforced} if its annular component, or its quadrilateral, does not separate the current tip from the target in $\Omega_\tau$. Write $E_\tau(A)$ and $E_\tau(\mathcal Q)$ for the corresponding future-crossing events. For every $\varepsilon>0$ there are thresholds $M_\varepsilon,L_\varepsilon$, uniform over meshes, admissible graphs, and stopping times, such that
\[
\begin{aligned}
(G)\quad&\Prob^a(E_\tau(A)\mid\mathcal F_\tau)\le\varepsilon,
&&t/s\ge M_\varepsilon,\\
(C)\quad&\Prob^a(E_\tau(\mathcal Q)\mid\mathcal F_\tau)\le\varepsilon,
&&\operatorname{mod}\mathcal Q\ge L_\varepsilon.
\end{aligned}
\]
Here $\mathcal F_\tau$ records the curve up to $\tau$, and the annulus or quadrilateral is a boundary test in $\Omega_\tau$. The two conditions are equivalent with adjusted thresholds; either suffices \cite[Section~4.1.3]{Karrila}.

\item\label{hyp:karrila-collective} \textbf{Collective crossing control.}
Index the intervening boundary arcs by the parity of their initial marked edge. An annular component $\mathcal V$ is unforced for the collection when $\partial\mathcal V\cap\partial\Omega$ lies entirely in arcs of one parity. A boundary quadrilateral is unforced for the collection when its sides $S_1,S_3$ lie entirely in arcs of the same parity. Let $E'(A)$ and $E'(\mathcal Q)$ be the events that at least one curve makes such a crossing. For every $\varepsilon>0$, the unconditioned collection law must satisfy $(C')$ below:
\[
\begin{aligned}
(G')\quad&\Prob^a(E'(A))\le\varepsilon,
&&t/s\ge M_{k,\varepsilon},\\
(C')\quad&\Prob^a(E'(\mathcal Q))\le\varepsilon,
&&\operatorname{mod}\mathcal Q\ge L_{k,\varepsilon}.
\end{aligned}
\]
The thresholds are uniform over all admissible marked graphs and meshes. The displayed annular condition $(G')$ is a sufficient way to verify $(C')$: one may take $L_{k,\varepsilon}=4(M_{k,\varepsilon}+1)^2$ \cite[Assumption~5.6 and Lemma~5.7, pp.~27--28]{Karrila}.

\item\label{hyp:karrila-local} \textbf{Local driving limit.}
Along every uniformly bounded marked Carath\'eodory convergent sequence with distinct limiting disk marks, the half-plane-capacity driving functions from each marked edge converge weakly, in the topology of uniform convergence on compact time intervals, to the local multiple-SLE$_6$ driving law with $Z_k\equiv1$. For every localization neighborhood, both laws are stopped using Karrila's continuous modification of its exit time. Such a neighborhood is closed in $\overline\D$, contains a neighborhood of the starting disk mark, avoids the other marks, and has simply connected complement in $\D$. These are the localization and stopping conventions of \cite[Section~2.1, especially Section~2.1.5 and Appendix~B]{Karrila}, as required by Karrila's Assumption~5.1, p.~25.

\item\label{hyp:karrila-inner} \textbf{Close inner approximations.}
Along the lattice sequence under consideration, every bounded simply connected auxiliary domain $V$ whose marked prime ends have radial limits admits model domains $V^a$, with $V^a\subset V$ for all sufficiently fine meshes, converging in the marked Carath\'eodory sense and closely at the marks. Here close approximation means the following. If $p$ is a mark's radial limit and $u$ the interior reference point, the corresponding Euclidean endpoints satisfy $p^a\to p$. For $0<r<|p-u|$, let $S_r$ be the innermost component of $V\cap\partial B(p,r)$ separating that prime end from $u$. For every fixed $w_r\in S_r$ and all sufficiently fine approximations, an access path from $p^a$ to $w_r$ has interior in $V^a\cap B(p,r)$. This is \cite[Assumption~5.4, p.~26, and Section~3.2.4, p.~14]{Karrila}.
\end{enumerate}
For the particular sequence with $k=m$, assume in addition:
\begin{enumerate}[label=\textnormal{(K\arabic*)},ref=K\arabic*,leftmargin=3.7em,start=6]
\item\label{hyp:karrila-sequence} \textbf{Marked domain convergence.}
The domains are uniformly bounded and converge in the marked Carath\'eodory sense of subsection~\ref{subsec:arc-data}, with $2m$ distinct limiting disk marks. Radial limits and close approximation are not required for these marks.
\end{enumerate}
Then the labeled full-curve tuple converges jointly in disk coordinates, in the uniform curve metric modulo reparametrization. Every admissible link pattern has a positive limiting probability, and the laws conditioned on each pattern also converge. In the limit, the regular conditional law of any one curve given the others is chordal SLE$_6$ between its assigned prime ends, which almost surely are boundary prime ends of the same simply connected component of the complement of the other curves.
\end{theorem}

\begin{lemma}[Percolation convergence and conditional pairs]\label{lem:perc-multiple}
Critical site percolation on every prescribed sequence of translated triangular lattices satisfies hypotheses~\ref{hyp:karrila-model}--\ref{hyp:karrila-inner} of Theorem~\ref{thm:karrila-criterion}. For the fixed marked data of subsection~\ref{subsec:arc-data}, write $p_\alpha>0$ and $\Prob_\alpha$ for the limiting pattern probability and conditional curve law furnished by that theorem. Then $\Prob_\alpha$ is the unique global multiple SLE$_6$ law with pattern $\alpha$.

Fix $i<j$ and let $\boldsymbol\eta=(\gamma_k)_{k\ne i,j}$, with its marginal law $\mu_{\alpha,ij}$ under $\Prob_\alpha$. Conditional on this tuple, the remaining curves have the prescribed two-SLE$_6$ law if their four assigned prime ends belong to one complementary component. If the two assigned pairs belong to different components, their law is the product of the two chordal SLE$_6$ laws. These assertions hold for $\mu_{\alpha,ij}$-almost every retained tuple. In particular, a connected interior target disjoint from the retained curves can be hit by both remaining curves only in a component containing all four assigned prime ends.
\end{lemma}

\begin{proof}
\emph{Verification of \ref{hyp:karrila-model}: the model family.}
The cells in our triangular-lattice model are the faces of the honeycomb lattice in \cite[Section~6.1.2 and Proposition~6.2, pp.~45--46]{Karrila}. Its alternating face colors give exactly our boundary word, and its interfaces are disjoint simple lattice chords. Karrila indexes the curves by their odd starting endpoints. For each fixed link pattern, a deterministic permutation gives our ordering by smaller endpoint index; we keep the odd endpoint as the starting point of each oriented curve. Cyclic relabeling by two places preserves the boundary prescription and product law. Revealing an exploration fixes the colors on its two banks, while all unrevealed cells remain independent fair cells, independently in different remaining components. The same conditioning gives the discrete domain Markov property on slit domains and translated meshes.

\emph{Verification of \ref{hyp:karrila-one}: one-curve crossings.}
For the one-curve family, the percolation proof of \cite[Proposition~6.2, pp.~45--46]{Karrila} verifies $(G)$, hence $(C)$, uniformly over all admissible marked subgraphs. Its RSW blocking argument applies to the family above: in an unforced annular component, a monochromatic connection across a fixed-ratio layer blocks the interface crossing with probability bounded below independently of the graph. Boundary portions can be filled with their prescribed colors, so the bound does not require smoothness of the boundary. After any exploration stopping time, \ref{hyp:karrila-model} gives the same product law on the remaining marked graph. Reapplying the bound there supplies the conditional estimate required in \ref{hyp:karrila-one}.

\emph{Verification of \ref{hyp:karrila-collective}: collection crossings.}
In a component unforced for the collection, every contact with the domain boundary lies on marked arcs of one parity, hence of one fixed color. Fill the complementary pieces with that color. The monochromatic RSW blocking crossings used in \cite[proof of Proposition~6.2]{Karrila} then prevent any interface from crossing the component. For mesoscopic annuli, revealing separated fixed-ratio layers successively under the original product law gives, for $a\le cs<R$ and $R/s$ sufficiently large,
\[
 \begin{aligned}
 \Prob^a\{\text{an unforced crossing of the annular component}\}
 &\le C(1-c_*)^{\lfloor c_1\log(R/s)\rfloor}\\
 &\le C(s/R)^\zeta,\qquad \zeta>0.
 \end{aligned}
\]
The constants may depend on the fixed number of marks. The displayed estimate gives the annular iteration; the proof of Karrila's Proposition~6.2 supplies the crossing condition for all annuli, including tests at the lattice scale. Thus $(G')$ holds on this family, and \cite[Lemma~5.7]{Karrila} gives $(C')$. These estimates concern the unconditioned collection on each marked graph. By \ref{hyp:karrila-model} they also apply after an exploration, with the unforced regions recomputed from its induced marks and colors.

\emph{Verification of \ref{hyp:karrila-local}: the local driving law.}
The local multiple-SLE partition function is $Z_m\equiv1$. It is positive and has the required conformal covariance because the SLE boundary weight at $\kappa=6$ is zero. Its differential equations and driving drift reduce to
\[
 \left[3\partial_{x_j}^2+
       \sum_{k\ne j}\frac{2}{x_k-x_j}\partial_{x_k}\right]1=0,
 \qquad 6\partial_{x_j}\log Z_m=0.
\]
Thus the local driver satisfies $dW_t=\sqrt6\,dB_t$, starting at its marked real coordinate. Up to the localized stopping used in \ref{hyp:karrila-local}, the discrete exploration is unaffected by the other marks. Single-interface convergence and SLE$_6$ locality give the local driving convergence along the prescribed marked Carath\'eodory sequences, exactly as in \cite[proof of Proposition~6.2, (6.2), pp.~45--46]{Karrila}.

\emph{Verification of \ref{hyp:karrila-inner}: close inner approximations.}
Lemma~\ref{lem:close-inner-approximations} in Appendix~\ref{app:close-inner-approximations} constructs admissible marked percolation domains inside every bounded simply connected auxiliary domain with radial limits at its marks, along every prescribed sequence of translated lattices. It proves marked Carath\'eodory convergence and the local access condition in~\ref{hyp:karrila-inner}, including the case of coincident Euclidean landing points. This verifies Karrila's Assumption~5.4.

\emph{Verification of \ref{hyp:karrila-sequence} and application.}
The fixed marked data of subsection~\ref{subsec:arc-data} satisfy \ref{hyp:karrila-sequence}. Theorem~\ref{thm:karrila-criterion} therefore gives joint convergence of the full curves in disk coordinates, positive limiting pattern probabilities, convergence after conditioning on each pattern, and the regular conditional one-curve SLE law. Write $\Prob$ for the unconditioned limit and $\E$ for its expectation. The cited theorem includes the conditional-domain assertion: the last curve's endpoints are prime ends of the same remaining component. These are the issues treated for FK-Ising by tightness, exclusion of pinching, and conditional-law identification in \cite[Lemmas~4.5--4.7]{BPW}; here the percolation hypotheses have been verified above.

For a fixed pattern, the crossing estimates can also be conditioned by the elementary bound
\[
 \Prob^a(E\mid\alpha)\le\frac{\Prob^a(E)}{p_\alpha^a}
 \le\frac{2}{p_\alpha}\Prob^a(E)
\]
for all sufficiently small $a$, using the positivity just obtained. This gives the required event bound under conditioning on any fixed full pattern.

We now identify the limit for a fixed pattern by conditioning. Let $Y$ consist of all curves except $\gamma_j$, and let $k_j(Y;f)$ be the expectation of a bounded Borel function $f$ under chordal SLE$_6$ in its remaining marked component. Once the endpoint pairs in $Y$ are given, the last pair is forced. The link-pattern event is therefore measurable with respect to $Y$. For every bounded Borel $F$, the conditional-law conclusion of Theorem~\ref{thm:karrila-criterion} gives
\[
 \E_\alpha[F(Y)f(\gamma_j)]
 =p_\alpha^{-1}\E\!\left[
   \one_{\{\text{link pattern}=\alpha\}}F(Y)k_j(Y;f)\right]
 =\E_\alpha[F(Y)k_j(Y;f)].
\]
This is the global multiple-SLE conditional property. Uniqueness in \cite[Theorem~4.2, p.~11]{ZhanMulti}, applied in the disk, identifies the limit with $\Prob_\alpha$.

\emph{Disintegration of two remaining curves.}
To compute the weight of the other curves, write $\mathsf M_\lambda^V$ for Zhan's finite SLE$_6$ measure with pairing $\lambda$, and $\mathsf Z_\lambda^V=|\mathsf M_\lambda^V|$ for its mass; see \cite[Definition~3.1 and Theorem~3.8]{ZhanMulti}. The empty pairing has unit mass. The measures can be defined first in disk coordinates and then transported conformally; the SLE boundary weight is zero. Write $\alpha_k$ for the assigned endpoint pair of $\gamma_k$. Put $\widehat\alpha=\alpha\setminus\{\alpha_i,\alpha_j\}$, $\beta=(\alpha_i,\alpha_j)$, and $U_{\boldsymbol\eta}=U\setminus\bigcup_{k\ne i,j}\eta_k$. For a disconnected remaining domain, the measure is the product over components; it is zero if an assigned pair does not belong to one component.

Permute the two selected curves to the last positions. The cascade and permutation identities \cite[(3.4) and the proof of Lemma~3.6, pp.~6 and~8]{ZhanMulti} give
\[
 \mathsf M_\alpha^U(d\boldsymbol\eta,d\boldsymbol\xi)
 =\mathsf M_{\widehat\alpha}^U(d\boldsymbol\eta)
   \mathsf M_\beta^{U_{\boldsymbol\eta}}(d\boldsymbol\xi),
 \qquad \boldsymbol\xi=(\gamma_i,\gamma_j).
\]
Taking the first marginal and dividing by $\mathsf Z_\alpha^U$ yields
\[
 \mu_{\alpha,ij}(d\boldsymbol\eta)
 =\frac{\mathsf Z_\beta^{U_{\boldsymbol\eta}}}{\mathsf Z_\alpha^U}
   \mathsf M_{\widehat\alpha}^U(d\boldsymbol\eta),
 \qquad
 \Prob_\alpha(d\boldsymbol\xi\mid\boldsymbol\eta)
 =\frac{\mathsf M_\beta^{U_{\boldsymbol\eta}}(d\boldsymbol\xi)}
        {\mathsf Z_\beta^{U_{\boldsymbol\eta}}}.
\]
The conditional identity is the normalization rule \cite[(2.4)--(2.5)]{ZhanMulti}; a zero denominator has zero marginal weight. In a component with four assigned prime ends, the normalized kernel is its two-SLE law. In two distinct components it factors into the two chordal laws, as in \cite[proof of Lemma~3.5, p.~7]{ZhanMulti}. Components with no assigned endpoint contribute unit probability. Since a connected target avoiding the retained curves lies in one component, both selected curves can hit it only in the four-endpoint case.
\end{proof}

\begin{remark*}[Conditioning and marked boundary data]
Hypothesis~\ref{hyp:karrila-one} gives the stopping-time estimate for a single curve, while \ref{hyp:karrila-collective} bounds crossings under the unconditioned law of the marked graph. By \ref{hyp:karrila-model}, both apply in the domain left by an exploration. Conditioning on a full link pattern can force a crossing that was unforced for the collection, so we apply $(C')$ before conditioning. Once Theorem~\ref{thm:karrila-criterion} gives $p_\alpha>0$, the event bound above applies to the fixed pattern with constant $2/p_\alpha$.

We use Karrila's relaxed boundary conditions \cite[Remark~4.2 and Section~5.1.1]{Karrila}. The one-curve conditional law in Theorem~\ref{thm:karrila-criterion}, together with Zhan's uniqueness and cascade identities, gives the conditional laws in Lemma~\ref{lem:perc-multiple}.
\end{remark*}

Fix $w\in U$ and $d>0$ with $B(w,d)\subset U$. Use the ellipses $K_{\rho,e,\phi}(w)$ of subsection~\ref{subsec:angular-sources}, with $e\in[e_-,e_+]$ and $b\in[1/2,1]$. For such an ellipse contained in $U$, let $\nu_{\rho,e,\phi,w}^{a,U,\mathcal B}$ be the law on $\mathcal S_{\mathcal B}$ after closing its inner-cell approximation. For $r>0$ small enough, define
\[
 \Delta_{r,b,e}^{a,U,\mathcal B}(w)
 =\frac1{2\pi e}\int_0^{2\pi}e^{-2i\phi}
 \left[\nu_{r,e,\phi,w}^{a,U,\mathcal B}
       -b^{-2}\nu_{br,e,\phi,w}^{a,U,\mathcal B}\right]d\phi.
\]
The integral is taken at each partition, so this is a row in the sense of subsection~\ref{subsec:records}. Define $V^{a,U,\mathcal B}$ and $Q^{a,U,\mathcal B}$ by \eqref{eq:source}, using this arc-partition law. Then
\[
 \Delta_{r,b,e}^{a,U,\mathcal B}(w)
 =V_{r,e}^{a,U,\mathcal B}(w)-b^{-2}V_{br,e}^{a,U,\mathcal B}(w)
 =r^2\bigl(Q_{r,e}^{a,U,\mathcal B}(w)-Q_{br,e}^{a,U,\mathcal B}(w)\bigr).
\]
Its variation norm is at most $5/e_-$. Choose a fixed $M_0>1+e_+$ sufficiently large for Lemma~\ref{lem:quad} and the local conformal-map estimate below, and take $2M_0r<d/64$. Along any mesh sequence choose a subsequence on which every mass of this finite row converges, and write
\[
 \Delta_{r,b,e}^{U,\mathcal B}(w)(s)
 =\lim_{a\downarrow0}\Delta_{r,b,e}^{a,U,\mathcal B}(w)(s),
 \qquad s\in\mathcal S_{\mathcal B},
\]
with the limit taken along that subsequence. The estimate below applies to every such subsequential limit. By Lemma~\ref{lem:perc-multiple}, the original curve law has the limit
\[
 \Prob=\sum_\alpha p_\alpha\Prob_\alpha,
 \qquad \E\text{ denotes expectation under }\Prob.
\]

For a retained tuple $\boldsymbol\eta$, let $\Omega_{ij}$ be the component containing $w$. Its boundary data inherit the original arc colors and the two separately labeled banks of each retained curve. Use this component only if $\mathsf J_{\alpha,ij}\ne0$, the retained curves avoid $w$, and all four assigned endpoints are prime ends of this component. Put $S_{ij}=\operatorname{dist}(w,\partial\Omega_{ij})$ in that case, and put $S_{ij}=0$ and the pair contribution equal to zero otherwise. The coefficients $\mathsf J_{\alpha,ij}$ remain those of the finite colored link diagram in Lemma~\ref{lem:surgery}. For a contributing pair the inherited colors and pairing give the open-middle case, so its conditional joint-hitting function is $H_{\Omega_{ij}}$.

On each contributing tuple the distance has the representation
\[
 S_{ij}=\min\!\left\{\operatorname{dist}(w,\partial U),\
       \inf_{k\ne i,j}\operatorname{dist}(w,\eta_k\cap U)\right\},
\]
where the infimum over an empty collection is $+\infty$. Indeed, a disk centered at $w$ lies in its complementary component exactly when it avoids the original boundary and all retained traces. These distances are measurable, for example by the truncated-distance representation below, so the shells $\{R\le S_{ij}<2R\}$ are measurable with respect to the retained data. If $2R<\operatorname{dist}(w,\partial U)$, such a shell forces a retained curve to enter $B(w,2R)$.

Let $N_R$ count the original limiting boundary curves meeting $B(w,R)$, and let $N_R^a$ be the lattice count. Choose $R_0\in[M_0r,2M_0r]$ so that the minimum distance to $w$ of each limiting curve has no atom at $R_0$. Require the same for every lattice curve along the selected countable mesh sequence. Such a choice exists because a real random variable has at most countably many atoms. The buffer $B(w,R_0)$ contains both ellipse sizes for every angle.

Its avoidance indicators and the count $N_{R_0}^a$ are continuity events even when full curves converge only in disk coordinates. Indeed, choose $R_0<L<d$, and let $g:U\to\D$ be a normalized disk map. The function
\[
 \chi(z)=\min\{L,|g^{-1}(z)-w|\},\qquad z\in\D,
\]
extends continuously to $\overline\D$ by the value $L$: its nonconstant part lies in the compact set $g(\overline{B(w,L)})$. Under marked Carath\'eodory convergence, the analogous functions $\chi_a$ converge uniformly to $\chi$. This follows from convergence of both maps on the interior compact sets in question; their nonconstant parts remain in a common compact subset of $\D$. Taking the minimum along a curve is continuous in the uniform curve metric. The atom-free choice of $R_0$ now gives convergence of all the buffer indicators and of $N_{R_0}^a$. This argument also applies to converging centers.

\begin{lemma}[Buffered pair decomposition]\label{lem:buffered-pairs}
With these definitions and $\mathcal A_{r,b}^{\Omega}$ from subsection~\ref{subsec:quad-angular-defect}, every subsequential row limit satisfies
\begin{align}
 \Delta_{r,b,e}^{U,\mathcal B}(w)
 &=\sum_\alpha p_\alpha\sum_{i<j}\mathsf J_{\alpha,ij}
   \int\one_{\{S_{ij}>R_0\}}\mathcal A_{r,b}^{\Omega_{ij}}(w)
       \,d\mu_{\alpha,ij}+\mathcal E_{r,b},\label{eq:pairdecomp}\\
 \|\mathcal E_{r,b}\|_{\var}
 &\le\frac5{e_-}\Prob(N_{R_0}\ge3).\label{eq:pairerror}
\end{align}
The error constant is independent of the number and positions of the boundary marks. The same conclusion holds for uniformly bounded marked Carath\'eodory approximations with a fixed number of distinct limiting marks, convergent interior centers, and parameters $r_a\to r>0$, $e_a\to e$, $b_a\to b$ in the stated ranges, provided that a common interior disk contains the buffer with the scale separation specified above.
\end{lemma}

\begin{proof}
\emph{The identity before taking limits.}
For a target $K$ in the buffer, write $C_i^a(K)$ for contact by chord $i$ in the convention of Lemma~\ref{lem:surgery}. Put
\[
 E_{ij}^a=\{\gamma_k^a\cap B(w,R_0)=\varnothing\text{ for all }k\ne i,j\},
 \qquad B^a=\{N_{R_0}^a\ge3\}.
\]
For each sample with pattern $\alpha$, Lemma~\ref{lem:surgery} gives the exact identity of measures on $\mathcal S_{\mathcal B}$,
\[
 \begin{aligned}
 \delta_{s^K}-\delta_{s_\alpha}
 ={}&\sum_{i<j}\mathsf J_{\alpha,ij}\one_{E_{ij}^a}
      \one_{C_i^a(K)\cap C_j^a(K)}\\
 &+\one_{B^a}(\delta_{s^K}-\delta_{s_\alpha}).
 \end{aligned}
\]
On $B^a$ every pair leaves a retained curve in the buffer, so all pair terms vanish. On its complement at most two chords contact $K$. Zero or one contact changes no boundary partition; two contacts select exactly that pair. Conversely, a nonzero pair indicator forces $N_{R_0}^a=2$. Hence the sum does not overcount.

The normalization can also be checked directly. Fix the other paths and their banks, indexed by their endpoint pairs, and let $c^a(\boldsymbol\eta)$ be the probability of this color cylinder before requiring the remaining pairing. Given this cylinder, all other cells are independent and fair. Let $q^a(\boldsymbol\eta)$ be the probability of the required remaining pairing under that law. If $\mu_{\alpha,ij}^a$ is the marginal law of the other curves conditional on $\alpha$, then
\[
 p_\alpha^a\mu_{\alpha,ij}^a(\{\boldsymbol\eta\})
 =c^a(\boldsymbol\eta)q^a(\boldsymbol\eta).
\]
The conditional probability of both contacts is normalized by this same $q^a$. Thus multiplying it by $p_\alpha^a\,d\mu_{\alpha,ij}^a$ already includes the probability of the remaining pairing. This is the discrete counterpart of the cascade calculation in Lemma~\ref{lem:perc-multiple}.

\emph{Continuity of the target event in the limiting component.}
We verify this continuity also for components with nonsmooth boundary. Fix a contributing retained tuple with $S=S_{ij}>R_0$ and let $f:\Omega_{ij}\to\D$ satisfy $f(w)=0$ and $f'(w)>0$. The normalized map $f(w+S\zeta)/(Sf'(w))$ is univalent on $\D$. The normalized-map bounds and Cauchy estimates recalled in subsection~\ref{subsec:two-curve-angular-integral} therefore give, for $r/S$ small,
\[
 \sup_{|z-w|\le2r}\left|\frac{f'(z)}{f'(w)}-1\right|
 +r\sup_{|z-w|\le2r}\frac{|f''(z)|}{f'(w)}
 +r^2\sup_{|z-w|\le2r}\frac{|f'''(z)|}{f'(w)}
 \le C\frac rS.
\]
Take $0<s<s_*r$, with $s_*>0$ small enough that the offsets of both ellipse sizes stay in the buffer, in $B(w,2r)$, and in the specified shape class. Since $e\le e_+<1$, increasing $M_0$ makes their images strictly convex analytic targets in the shape class of subsection~\ref{subsec:quad-hit}. The same holomorphic distortion bounds on a fixed neighborhood of the rescaled ellipse control its analytic boundary charts. Their scale is comparable to $f'(w)r$, and the image offset boundaries are normal graphs over $\partial f(K)$ of displacement at most $Cf'(w)s$. Apply~\eqref{eq:Hlip} in the unit disk, where it was proved using the strip estimate, and use conformal transport of the two-SLE law. For each fixed tuple of the other curves,
\[
 H_{\Omega_{ij}}(K^{(+s)})-H_{\Omega_{ij}}(K^{(-s)})
 \longrightarrow0\qquad(s\downarrow0).
\]
Its crossing probability is positive. In particular, monotone convergence for the increasing inner offsets shows that the probability that both curves hit $K$ equals the probability that both hit $\operatorname{int}K$. The joint hitting probabilities are therefore continuous. Their difference is bounded by one, so the same limit holds after integration against the marginal law of the other curves.

\emph{Passage of joint curve events.}
It suffices to consider pairs with $\mathsf J_{\alpha,ij}\ne0$. Fix such a pattern and pair, an orientation $\phi$, and one of the two radii. Set
\[
 I_{\alpha,ij}^a(K)
 =\Prob^a(E_{ij}^a\cap C_i^a(K)\cap C_j^a(K)\mid\alpha).
\]
For each fixed sufficiently small offset $s>0$, joint curve convergence from Lemma~\ref{lem:perc-multiple} brackets this quantity between the corresponding limiting probabilities with targets $K^{(-s)}$ and $K^{(+s)}$. To see this, realize the convergent tuples in an almost surely convergent coupling; the curve space is Polish by \cite[Section~3.3.1, p.~14]{Karrila}. A hit of $K^{(-s)}$ has a positive margin inside $K^{(-s/2)}$, so survives a sufficiently small curve perturbation as a hit of that inner offset. Any limit of contacts with $K^a$ is a hit of the larger target. The contact convention contributes an offset of at most $c_{\rm lat}a$, absorbed by the same margin. The buffer indicator converges by the preceding truncated-distance argument.

Let $E_{ij}$ denote avoidance of the buffer by all retained limiting curves, and write
\[
 I_{\alpha,ij}(K)
 =\Prob_\alpha(E_{ij},\ \gamma_i\cap K\ne\varnothing,
                                  \gamma_j\cap K\ne\varnothing).
\]
The resulting bounds are
\[
 I_{\alpha,ij}(K^{(-s)})
 \le\liminf_{a\downarrow0}I_{\alpha,ij}^a(K)
 \le\limsup_{a\downarrow0}I_{\alpha,ij}^a(K)
 \le I_{\alpha,ij}(K^{(+s)}).
\]
Disintegrate only these limiting probabilities, using Lemma~\ref{lem:perc-multiple}. On $E_{ij}$ the connected target is contained in the component of $w$. If the selected pairs belong to different components, or to a different common component, their simultaneous hitting probability is zero. For a pair with $\mathsf J_{\alpha,ij}\ne0$, the remaining case gives
\[
 I_{\alpha,ij}(K)
 =\int\one_{\{S_{ij}>R_0\}}H_{\Omega_{ij}}(K)\,d\mu_{\alpha,ij}.
\]
The preceding target continuity makes the outer bounds agree as $s\downarrow0$. Therefore $I_{\alpha,ij}^a(K)\to I_{\alpha,ij}(K)$. Thus the joint observable converges before we disintegrate its limiting law.

There are finitely many patterns and pairs. Each $I_{\alpha,ij}^a$ lies between zero and one, so bounded convergence also allows passage to the limit in the orientation integral. Taking expectations in the exact lattice identity, multiplying by the angular weights at radii $r$ and $br$, and using $p_\alpha^a\to p_\alpha$ now gives the pair sum in~\eqref{eq:pairdecomp}. In this calculation every term containing $\delta_{s_\alpha}$ has zero angular integral, including its restriction to $B^a$. The remainder is consequently
\[
 \mathcal E_{r,b}^a
 =\frac1{2\pi e}\int_0^{2\pi}e^{-2i\phi}
 \E^a\!\left[\one_{B^a}
  \left(\delta_{s^{K_{r,e,\phi}(w)^a}}
        -b^{-2}\delta_{s^{K_{br,e,\phi}(w)^a}}\right)\right]d\phi,
\]
and
\[
 \|\mathcal E_{r,b}^a\|_{\var}
 \le\frac{1+b^{-2}}e\Prob^a(B^a)
 \le\frac5{e_-}\Prob^a(N_{R_0}^a\ge3).
\]
The chosen radius gives $\Prob^a(N_{R_0}^a\ge3)\to\Prob(N_{R_0}\ge3)$. The full row and its pair part converge along the selected subsequence, so the remainder converges too, proving~\eqref{eq:pairerror}. The bound on the bad event was obtained before summing pairs; hence it has no factor depending on their number.

Finally, for varying marked domains use their normalized disk maps. They converge uniformly, with their derivatives, near the fixed compact target region. Ellipses with converging centers and parameters are bracketed there by arbitrarily small offsets of the limiting ellipses. The two offsets have the same limiting joint hitting probability as their widths decrease to zero, giving the assertion for varying domains.
\end{proof}

\subsection{Counting interfaces near the target}\label{subsec:interface-count}
An arm event is \emph{polychromatic} when its disjoint arms use both colors. Work first at finite mesh with $0<R<d/16$. A chord entering $B(w,R)$ supplies two disjoint portions across
\[
 B(w,d/2)\setminus\overline{B(w,2R)}.
\]
Orient each chord with its open bank on the left. Keep its first incoming and last outgoing portions across the annulus. Reorient both from the inner to the outer boundary and take their left banks. These lie in distinct regions between consecutive portions. Reversing the incoming portion exchanges its bank colors, so each chord contributes one open and one closed bank. Thus three chords give six disjoint arms using both colors, after moving the annular boundaries by at most a constant times $a$.

The six-arm exponent is $(6^2-1)/12=35/12$; see \cite[Theorem~4 and (9), and Remark~6]{SW}. Convergence of this arm event at fixed scales follows from \cite[Lemma~2.9]{GPS}. Consequently, for every $\eta>0$,
\begin{equation}\label{eq:N3}
 \Prob(N_R\ge3)\le C_\eta(R/d)^{35/12-\eta},
 \qquad 0<R<d/16.
\end{equation}
The estimate is taken in the original unconditioned sample. The cells in this annulus have independent random colors, regardless of the prescribed colors outside it.

There is also a bound on the probability of a large count:
\begin{equation}\label{eq:Ntail}
 \Prob(N_R\ge k)\le Ce^{-ck},
 \qquad k=1,2,\ldots,\quad 0<R\le d/16.
\end{equation}
Indeed, $k$ chords supply at least a fixed positive fraction of $k$ disjoint open crossings of $B(w,d/2)\setminus\overline{B(w,d/4)}$. A radial crossing joins its inner and outer boundaries. The Russo--Seymour--Welsh (RSW) estimate gives a probability at least $c_*>0$ of a simple loop of closed cells surrounding the inner disk, hence an open radial crossing has probability at most $1-c_*$. See \cite[Theorem~2 and Corollary~3, and the circuit argument following (4.10)]{Nolin}. For integers $h\ge1$, the van den Berg--Kesten (BK) inequality bounds the probability of $h$ open crossings with disjoint cell sets by the $h$th power of the one-crossing probability; see \cite[Section~2.3]{Nolin}. The product over the disjoint crossings gives \eqref{eq:Ntail}, as in \cite[(4.12)]{Nolin}. These lattice bounds pass to the limiting curves by convergence and arbitrarily small changes of the annular radii.

\begin{lemma}\label{lem:Nmom}
For every $\eta>0$, uniformly over the finite boundary data $\mathcal B$,
\begin{equation}\label{eq:Nmom}
 \E[N_R^2\one_{\{N_R\ge3\}}]
 \le C_\eta(R/d)^{35/12-\eta},\qquad 0<R<d/16.
\end{equation}
Also $\E N_{d/16}^2\le C$.
\end{lemma}
\begin{proof}
Use \eqref{eq:N3} with $\eta/2$. Put $L=\lceil C_1\log(d/R)\rceil$, where $C_1$ is a sufficiently large fixed constant, so $L\ge3$. The contribution with $N_R\le L$ is at most $L^2\Prob(N_R\ge3)$. Summing \eqref{eq:Ntail} bounds the remaining contribution by $C(L+1)^2e^{-cL}$. Increasing $C_1$ if needed makes this tail smaller than the required power. The logarithmic factors are bounded by a constant times $(R/d)^{-\eta/2}$, proving \eqref{eq:Nmom}. Summing \eqref{eq:Ntail} also gives the final assertion.
\end{proof}

\subsection{Summing over distance scales}\label{subsec:distance-sum}
Fix $R\ge R_0$ and restrict a pair integral to $R\le S_{ij}<2R$. Apply Step~6 of the proof of Lemma~\ref{lem:quad} to the limiting conditional kernel of Lemma~\ref{lem:perc-multiple}, after passing the joint events to the limit in Lemma~\ref{lem:buffered-pairs}. Increase the fixed $M_0$, if necessary, so that $r<cR_0$. The bound for $|\mathcal A_{r,b}^{\Omega_{ij}}(w)|$ is then
\begin{equation}\label{eq:shellpoint}
 C(r/R)^{9/4}\Prob_{\Omega_{ij}}
 \{\gamma_i,\gamma_j\text{ both meet }B(w,c_0R)\},
\end{equation}
where $c_0$ is the fixed constant in \eqref{eq:greenweighted}. If $2R<d$, the original boundary is farther than $2R$ from $w$. Thus $S_{ij}<2R$ requires a retained curve to come within $2R$ of the center. When the selected pair also enters $B(w,c_0R)$, at least three original curves enter $B(w,2R)$.

The tower property gives
\begin{align}\label{eq:towercount}
 &\sum_{\alpha:p_\alpha>0}p_\alpha\sum_{i<j}\int
 \one_{\{R\le S_{ij}<2R\}}
 \Prob_{\Omega_{ij}}\{\gamma_i,\gamma_j\text{ meet }B(w,c_0R)\}
 \,d\mu_{\alpha,ij}\notag\\
 &=\E\!\left[\sum_{i<j}\one_{\{R\le S_{ij}<2R\}}
   \one_{\{\gamma_i,\gamma_j\text{ meet }B(w,c_0R)\}}\right]\notag\\
 &\le\E[N_{2R}^2\one_{\{N_{2R}\ge3\}}].
\end{align}
Indeed, the left side is the expected number of pairs with the stated properties. In each sample that number is at most $N_{2R}^2$, and is zero unless $N_{2R}\ge3$. The marginal laws and pattern weights in this formula are those of the original sample.

For $R<d/32$, apply Lemma~\ref{lem:Nmom} and $\|\mathsf J_{\alpha,ij}\|_{\var}\le2$. This part of \eqref{eq:pairdecomp} is bounded by
\begin{equation}\label{eq:shellsum}
 C_\eta(r/R)^{9/4}(R/d)^{35/12-\eta}
 =C_\eta(r/d)^{9/4}(R/d)^{2/3-\eta}.
\end{equation}
Choose $0<\eta<2/3$ and sum over $R_k=2^kR_0$, $k=0,1,\ldots$, while $R_k<d/32$. The sum of $(R_k/d)^{2/3-\eta}$ is bounded by a constant, because successive terms have a fixed ratio greater than one and the last radius is at most $d/32$. The total is at most $C(r/d)^{9/4}$.

The remaining pair domains have $S_{ij}\ge d/32$. Choose a fixed $\kappa_0\in(0,1/32)$ small enough that the joint-hitting estimate in subsection~\ref{subsec:quad-angular-defect} gives
\[
 \Prob_{\Omega_{ij}}\{\gamma_i,\gamma_j\text{ meet }B(w,\kappa_0d)\}
 \ge c_1\mathfrak g_{\Omega_{ij}}(w)d^{5/4},
\]
where $c_1>0$ is fixed. This uses the Green function defined there and \cite[Theorem~1.1, (1.2), pp.~2--3]{ZhanGreen}. Together with \eqref{eq:quad} and $S_{ij}\ge d/32$, it bounds the angular difference by
\[
 C(r/d)^{9/4}
 \Prob_{\Omega_{ij}}\{\gamma_i,\gamma_j\text{ meet }B(w,\kappa_0d)\}.
\]
Average with $\mu_{\alpha,ij}$ and $p_\alpha$ and count pairs again. The result is at most $C(r/d)^{9/4}\E N_{\kappa_0d}^2\le C'(r/d)^{9/4}$. Equation~\eqref{eq:N3} also bounds the error in \eqref{eq:pairerror} by this order, since $R_0\le2M_0r$ and $35/12-\eta>9/4$.

Every subsequential limit of the finite vector $\Delta_{r,b,e}^{a,U,\mathcal B}(w)$ therefore satisfies this bound. Hence, for sufficiently small $r/d$,
\begin{equation}\label{eq:finiteboundary}
 \limsup_{a\downarrow0}
 \|\Delta_{r,b,e}^{a,U,\mathcal B}(w)\|_{\var}
 \le C(r/d)^{9/4}.
\end{equation}
The constant is independent of the number and positions of the marked boundary points. The gain that makes the scale sum finite is $35/12-9/4=2/3$.

A fixed exterior wiring specifies further identifications of the open-arc labels. Combining them with a partition $s$ gives a deterministic map $F$ on $\mathcal S_{\mathcal B}$. The resulting mass at an output partition $t$ is $\sum_{s:F(s)=t}\mu(s)$, whose absolute values sum to at most $\|\mu\|_{\var}$. Thus \eqref{eq:finiteboundary} also holds after this exterior completion, as defined in subsection~\ref{subsec:records}.

The boundary data are fixed during this mesh limit. Section~\ref{sec:frontier} treats boundary specifications whose number of arcs may grow as $a\downarrow0$.

\section{An estimate for the complete frontier record}\label{sec:frontier}
We extend \eqref{eq:finiteboundary} to the complete frontier record of subsection~\ref{subsec:records}, uniformly over prescribed frontier colors. The number of boundary arcs may now grow as the mesh tends to zero.

\subsection{Exploring outside a fixed disk}\label{subsec:frontier-exploration}
Fix $z_0\in\C$, $d>0$, and $D=B(z_0,d)$. Let $w\in B(z_0,d/4)$. Use the ellipses $K_{\rho,e,\phi}(w)$ of subsection~\ref{subsec:angular-sources}, with $e\in[e_-,e_+]\subset(0,1)$ and $b\in[1/2,1]$. Fix $R=\theta d$, where $0<\theta<1/64$, and take $r>0$ sufficiently small that $(1+e_+)r<R/10$. Thus all ellipses of sizes $r,br$ lie in $B(w,R/10)$ and $B(w,4R)\subset D$. Constants below may depend on $\theta,e_-,e_+$, but not on the prescribed frontier colors.

Give each cell of the frontier $\Gamma_a$ from subsection~\ref{subsec:records} a distinct label. A \emph{boundary word} $\mathcal B$ is the color assignment of subsection~\ref{subsec:records}. Read the cells in order along the boundary; maximal consecutive runs of one color are its boundary arcs. Let $\Prob^{a,\mathcal B}$ be the law with this word fixed and all other cells independently open or closed with probability $1/2$. The word may depend on $a$. Write $\nu_{\rho,e,\phi,w}^{a,D,\mathcal B}$ for the resulting complete frontier-record law after forcing $K_{\rho,e,\phi}(w)$ closed. Define
\[
 \Delta_{r,b,e}^{a,D,\mathcal B}(w)
 =\frac1{2\pi e}\int_0^{2\pi}e^{-2i\phi}
 \left[\nu_{r,e,\phi,w}^{a,D,\mathcal B}
       -b^{-2}\nu_{br,e,\phi,w}^{a,D,\mathcal B}\right]d\phi.
\]
The integral is taken at each record, and $\|\Delta_{r,b,e}^{a,D,\mathcal B}(w)\|_{\var}\le5/e_-$. Omitting $\mathcal B$ means that the frontier colors are also sampled independently. In that case
\[
 \Delta_{r,b,e}^{a,D}(w)
 =r^2\bigl(Q_{r,e}^{a,D}(w)-Q_{br,e}^{a,D}(w)\bigr),
\]
with $Q$ as defined in subsection~\ref{subsec:angular-sources}.

An exploration reveals cell colors successively, making each decision from the colors already revealed. Work at sufficiently small fixed $a/R$, and protect every cell whose geometric closure meets $\overline{B(w,R)}$: its color must not be revealed. The component containing these cells is the \emph{target component}. Trace interfaces with their two banks separately labeled, as in subsections~\ref{subsec:quad-hit} and~\ref{subsec:arc-data}. An \emph{active start} is a boundary color change whose interface has not been completed. A traced initial segment is a \emph{prefix}, and its current endpoint is its \emph{tip}. A tip is \emph{frozen} when the next unknown color needed to continue lies in a protected cell. Figure~\ref{fig:frozen-tips} shows the stopping and boundary-mark conventions.

\emph{Exploration algorithm.}
\begin{enumerate}[label=\textbf{Step \arabic*.},ref=\arabic*,leftmargin=4.7em,labelsep=0.7em,itemsep=5pt]
\item \textbf{Initialize and order.}\label{step:explore-initialize}
Start with the prescribed frontier colors and give every initial active start a permanent label. Order oriented boundary edges by the horizontal coordinate of their midpoint, then by its vertical coordinate, and then by their direction; use the bank label to distinguish coincident sides of a cut. Store each prefix's whole path from the original frontier, oriented toward its tip, and carry its original start label along every continuation.

\item \textbf{Choose a start and trace.}\label{step:explore-trace}
If every active start is frozen, stop. Otherwise choose the least active start that is not frozen and follow its interface into the unexplored region. Reveal the next incident cell only if its color is unknown and it is unprotected. Use the color of a known bank cell to determine the continuation; contact with it is not a stopping event. Continue until the prefix pairs with another marked start or retained prefix, or until the next required face is protected. In the latter case freeze the current tip. Every possible contact is checked below.

\item \textbf{Retain the marked edge.}\label{step:explore-edge}
For every unfinished prefix use the boundary-edge convention of \cite[Section~3.1.2(i), p.~12]{Karrila}. If its successive vertices are $\lambda(0),\ldots,\lambda(t)$, retain the final edge $\langle\lambda(t-1),\lambda(t)\rangle$ as the new marked boundary edge; put only $\lambda(0),\ldots,\lambda(t-1)$ on the cut boundary. The marked prime end is $p=\lambda(t-1)$, approached through the retained edge. At a frozen prefix the unqueried face is incident to the stopping tip $q=\lambda(t)$, which remains an interior vertex. The faces incident to the newly cut boundary vertices already have their bank colors fixed. This convention preserves the sampled cells and their adjacencies, and $p$ and $q$ are at most one lattice edge apart.

\item \textbf{Cut and retain the target component.}\label{step:explore-cut}
Cut completed segments along their full length, and unfinished prefixes as in Step~\ref{step:explore-edge}, keeping their two banks separately labeled. Retain the component containing the protected cells.

\item \textbf{Complete the discarded components.}\label{step:explore-complete}
In every other component reveal all remaining cell colors, ordered by the horizontal and then vertical coordinates of their centers, and record the resulting connections. These components are \emph{completed}.

\item \textbf{Update the starts and repeat.}\label{step:explore-update}
Retire starts whose pairing is determined. Remove every marked edge not incident to the target component, storing its labels and connections with the completed components; a frozen tip removed this way is called \emph{swallowed}. Keep the surviving frozen tips on the active list, relist the color changes on the target boundary, and return to Step~\ref{step:explore-trace}.
\end{enumerate}
The \emph{transcript} records the ordered sequence of reveals and colors, traced segments, labels, and connections.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=1.02cm,>=stealth,font=\small]
 \node at (0,2.82) {\textbf{(a)} Surviving prefixes};
 \fill[gray!10] (0,0) circle (0.80);
 \draw[dashed] (0,0) circle (0.80);
 \draw[MidnightBlue,thick] (45:2.30) arc (45:135:2.30);
 \draw[BurntOrange,thick,dashed] (135:2.30) arc (135:225:2.30);
 \draw[MidnightBlue,thick] (225:2.30) arc (225:315:2.30);
 \draw[BurntOrange,thick,dashed] (315:2.30) arc (315:405:2.30);
 \foreach \ang/\sgn/\lab in {45/1/1,135/-1/2,225/1/3,315/-1/4} {
  \begin{scope}[rotate=\ang]
   \draw[MidnightBlue,line width=0.8pt] (2.27,{0.055*\sgn})--(1.04,{0.055*\sgn});
   \draw[BurntOrange,dashed,line width=0.8pt] (2.27,{-0.055*\sgn})--(1.04,{-0.055*\sgn});
   \draw[line width=0.8pt] (2.30,0)--(0.99,0);
   \draw[->,line width=0.8pt] (0.99,0)--(0.84,0);
   \filldraw[fill=white] (0.99,0) circle (1.5pt);
   \fill (0.84,0) circle (1.1pt);
   \fill (2.30,0) circle (1.5pt);
  \end{scope}
  \node at (\ang:2.57) {$\lab$};
 }
 \fill (0,0) circle (1.2pt) node[above=3pt] {$w$};
 \node at (0,-0.35) {$B(w,R)$};
 \node at (0,1.62) {$U_a$};
 \node at (-2.33,2.06) {$D$};
 \draw[MidnightBlue,line width=0.8pt] (-2.25,-2.85)--(-1.72,-2.85);
 \node[anchor=west] at (-1.62,-2.85) {open bank};
 \draw[BurntOrange,dashed,line width=0.8pt] (0.35,-2.85)--(0.88,-2.85);
 \node[anchor=west] at (0.98,-2.85) {closed bank};

 \begin{scope}[shift={(6.0,0)}]
  \node at (0.38,2.82) {\textbf{(b)} A frozen tip};
  \path[fill=gray!10] (3.64,0) ++(140:2.8)
   arc (140:220:2.8)--(2.5,-1.80)--(2.5,1.80)--cycle;
  \foreach \cx/\cy/\cc in {-1.4/0/BurntOrange,-0.35/0.606218/MidnightBlue,-0.35/-0.606218/BurntOrange,0.7/0/gray} {
   \begin{scope}[shift={(\cx,\cy)}]
    \filldraw[fill=\cc!12,draw=black!60] (0:0.7)--(60:0.7)--(120:0.7)--(180:0.7)--(240:0.7)--(300:0.7)--cycle;
   \end{scope}
  }
  \draw[dashed] (3.64,0) ++(140:2.8) arc (140:220:2.8);
  \node[align=center,text=MidnightBlue] at (-0.35,0.606218) {known\\open};
  \node[align=center,text=BurntOrange] at (-0.35,-0.606218) {known\\closed};
  \node at (0.7,0) {$?$};
  \node[align=center] at (0.75,1.77) {unqueried\\protected cell};
  \draw[->] (0.75,1.37)--(0.75,0.69);
  \draw[line width=1pt] (-1.75,0.606218)--(-1.05,0.606218)--(-0.7,0);
  \draw[->,line width=1pt] (-0.7,0)--(0,0);
  \filldraw[fill=white] (-0.7,0) circle (2pt);
  \fill (0,0) circle (1.5pt);
  \node[anchor=north east,font=\footnotesize,fill=white,inner sep=0.3pt] at (-0.73,-0.04) {$p$};
  \node[anchor=north west,font=\footnotesize,fill=white,inner sep=0.3pt] at (0.03,-0.04) {$q$};
  \node[align=center] at (-1.65,1.10) {cut};
  \draw[->] (-1.65,0.92)--(-1.65,0.66);
  \node[align=center] at (-0.85,-1.82) {retained edge $\langle p,q\rangle$};
  \draw[->] (-1.15,-1.57)--(-0.95,-0.65)--(-0.40,-0.06);
  \node[align=center] at (2.00,1.02) {$B(w,R)$};
  \node[align=center,font=\footnotesize] at (0.35,-2.85) {$p$: boundary mark\qquad $q$: interior stopping tip};
 \end{scope}
\end{tikzpicture}
\caption{The exploration stops before querying a protected cell. (a) Four surviving prefixes, with their original start labels and separately retained banks; the shaded disk remains in the target component $U_a$. (b) At a frozen prefix, $p=\lambda(t-1)$ is the boundary mark and $q=\lambda(t)$ remains interior. The edge $\langle p,q\rangle$ is retained, while the next unknown face meets $\overline{B(w,R)}$. The lattice scale and bank separation are exaggerated.}
\label{fig:frozen-tips}
\end{figure}

\emph{Exploration invariants.}
We verify after every update that the protected cells lie in one component, that this component is simply connected, that its boundary faces have known colors and all its other faces are unrevealed, and that its boundary color changes are exactly its live marked edges. Here a start label is \emph{live} until it is paired or assigned to a completed component; relisting transports the existing labels and creates no new ones.

First, Lemma~\ref{lem:lattice-disk} shows that the inner-cell disk is connected, has no holes, and has one simple boundary cycle when $a/d$ is sufficiently small. The initial boundary word supplies precisely its marked color changes, and the protected cells are separated from this frontier.

At a honeycomb vertex with specified face colors, either zero or two incident edges separate opposite colors. By this \emph{three-face rule}, the color of the third face determines the outgoing edge of an incoming interface. Every completion of the unqueried colors gives disjoint simple boundary chords as in subsection~\ref{subsec:arc-data}, so each stored prefix is part of such a chord.

At the interior endpoint of a retained edge, the two banks have known, opposite colors. When the third face is unprotected, use its recorded color or reveal it if necessary. The three-face rule chooses the next edge and leaves the unused edge between equal-colored faces. Put the old endpoint on the cut and retain the new edge. All three faces at the newly cut vertex are now known: the two banks keep their opposite colors, and the old color change is transported to the new marked edge without creating any other change. Consecutive cells along either bank are equal or share the unused edge, so each bank is a connected monochromatic cell chain. If the third face is protected, reveal no color and make no further cut; freeze the existing marked edge.

A prefix cannot meet an interior vertex of a previously traced interface, including its own prefix: that would require three interface edges at the contact vertex. Nor can it terminate at an unmarked incoming boundary edge, whose incident boundary faces have the same color. A genuine boundary meeting therefore joins the current prefix to another marked start or retained prefix. Concatenate the known portions, reading the second prefix in reverse so that its bank colors match the adjacent boundary arcs, and retire the two start labels. Cutting the completed chord removes exactly the two paired color changes; the other changes are inherited by the resulting components.

Every newly cut interior vertex has all three incident face colors known. Hence the cut avoids the closure of every protected cell; the next vertex adjacent to a protected face stays interior by the retained-edge convention. The protected cells all remain in one component because they meet the connected disk and any two honeycomb faces meeting at a vertex share an edge. For simple connectedness, adjoin all cuts to the original exterior in the Riemann sphere. This closed set remains connected, since every added segment starts on the existing boundary. A Jordan loop in a complementary component cannot enclose any of this connected exterior, which contains infinity; its entire interior belongs to the same component. Thus every component is simply connected, including those with slit boundaries. Completing a discarded component adjoins its closure to the same exterior and preserves this argument for the target component.

Remove precisely the marked edges not incident to the retained component, recording their labels and connections. Boundary colors agree at every gluing point by the local rule just checked, so no additional color change appears. Every face revealed during a continuation touches a vertex that has become part of the cut; it consequently remains a boundary face if retained. Additional reveals during completion lie in discarded components. The surviving prefixes keep their entire explored paths, and all four invariants pass to the next step. The resulting domain reductions are those of \cite[Section~3.1.2, p.~12]{Karrila}.

\emph{Termination and the remaining domain.}
The original sets of cells, directed edges, and start labels are finite. The sum of the numbers of unqueried cells, untraced directed edges, live labels, and unfrozen live labels is a nonnegative integer. Every reveal, continuation, freezing, or pairing strictly decreases it: these operations use a new cell or directed edge, remove an unfrozen label, or retire paired labels. A frozen label never becomes unfrozen, since its next required face remains protected and unknown. Each prefix is a segment of a simple chord, so it cannot retrace an edge before a pairing is recorded. Completion only reveals additional cells and retires any labels it contains; every discarded component is processed once. Completion and relisting cannot increase the potential, and their finite bookkeeping is performed only after a step that decreases the potential. The procedure terminates, and all surviving tips are frozen.

Denote the remaining domain by $U_a$ and its ordered colored arcs, marked boundary edges, and arc labels by $\mathcal B_a$. The boundary of $U_a$ consists of honeycomb edges and vertices, including the two sides of each slit. Its corresponding graph is a simply connected lattice subgraph in the precise sense of \cite[Section~3.1.1, p.~11]{Karrila}; this definition permits slit boundaries and does not require a Jordan boundary. The verified boundary-face invariant gives exactly the percolation model of \cite[Section~6.1.2]{Karrila}. Distinct surviving prefixes are vertex-disjoint paths from their original frontier starts; two may be the disjoint endpoint portions of the same eventual chord.

Represent each remaining mark by the boundary endpoint $p$ of its retained edge. Enlarging a fixed cell-geometry constant $C_{\rm lat}$ to include that edge, we have
\[
 B(w,R-C_{\rm lat}a)\subset U_a\subset D,
 \qquad \bigl||p-w|-R\bigr|\le C_{\rm lat}a
\]
for every remaining mark $p$. Because exploration stops just before the first protected cell, each mark has an access path of diameter at most $3C_{\rm lat}a$ to $B(w,R-C_{\rm lat}a)$. The path starts through its retained edge and lies in $U_a$ except at $p$. When no tips remain, the boundary has one color and admits a single arc partition, empty for a closed boundary and consisting of one block for an open boundary. Call its unique state $s_{\mathrm{triv}}$ the \emph{neutral remaining record}. For every allowed ellipse size, shape, and orientation its law is the unit point mass $\delta_{s_{\mathrm{triv}}}$. Its second angular coefficient and angular defect are therefore zero. The completion below still recovers all original frontier colors and connections through the stored transcript.

Let $\mathcal T_a$ be the full transcript and $\Pi_a$ its law under $\Prob^{a,\mathcal B}$. Write $\tau$ for a possible value, and $U_a(\tau),\mathcal B_a(\tau)$ for its remaining domain and boundary data. The transcript also stores the original frontier labels and colors. On the union of the original open labels and remaining open-arc labels it records connections through revealed cells, including those recorded when tips were swallowed. The dependence of $\Pi_a$ on $\mathcal B,w$ is suppressed.

Given a remaining arc partition $s$, combine it with the stored exterior relation by taking the smallest equivalence relation containing both. Restrict to the original open frontier labels and append their stored colors. Call the resulting record $C_a(\tau)(s)$. For a complex measure $m$ on the remaining partitions, its completed measure is
\[
 (mC_a(\tau))(t)=\sum_{s:C_a(\tau)(s)=t}m(s)
\]
for each original record $t$. The triangle inequality gives $\|mC_a(\tau)\|_{\var}\le\|m\|_{\var}$.

\begin{lemma}[Exact completion identity]\label{lem:completion}
At fixed $a,\mathcal B,w,R$, the common-color coupling gives the same realized transcript $\mathcal T_a$ for every allowed ellipse size, shape, and orientation. This is the common transcript; its law $\Pi_a$ is independent of those ellipse parameters. Before any ellipse is forced closed, conditional on $\mathcal T_a$, all unrevealed cells are independent fair cells. With the remaining arc-partition measure defined as in subsection~\ref{subsec:pair-defect},
\begin{align}
 \Delta_{r,b,e}^{a,D,\mathcal B}(w)
 &=\int \Delta_{r,b,e}^{a,U_a(\tau),\mathcal B_a(\tau)}(w)
             C_a(\tau)\,\Pi_a(d\tau),\label{eq:completion}\\
 \|\Delta_{r,b,e}^{a,D,\mathcal B}(w)\|_{\var}
 &\le\int\|\Delta_{r,b,e}^{a,U_a(\tau),\mathcal B_a(\tau)}(w)\|_{\var}
                  \,\Pi_a(d\tau).\label{eq:completionnorm}
\end{align}
\end{lemma}
\begin{proof}
Use the same sampled colors for every forced ellipse, as in subsection~\ref{subsec:records}. All reveals occur outside every ellipse, so the decisions and transcript agree. For a feasible transcript, replay the deterministic exploration with its recorded colors. Every reveal, cut, discarded component, and stopping decision is then the same for every assignment of the unqueried colors. The transcript event therefore fixes exactly the queried colors and imposes no condition on the others. Under the product law, the remaining colors are consequently independent and fair, also after all cells in completed components have been revealed. A related exploration leaving specified cells unobserved appears in \cite[proof of Lemma~2.1]{Camia}.

Since each known open boundary arc is connected along its bank, $C_a(\tau)$ recovers the original frontier connections, including those through completed components. The angular integrands are bounded and the transcript law is common to both radii and all angles, so we may integrate the conditional rows to obtain \eqref{eq:completion}. For each transcript the completion map $m\mapsto mC_a(\tau)$ is a contraction in variation norm. Taking the norm in \eqref{eq:completion} and applying the triangle inequality under the transcript integral therefore gives \eqref{eq:completionnorm}.
\end{proof}

\subsection{Number and separation of the remaining tips}\label{subsec:tip-bounds}
Let $k_a$ be the number of surviving frozen tips, represented by the boundary endpoints $p_1^a,\ldots,p_{k_a}^a$ of their retained edges, as above. Put
\[
 \operatorname{sep}_a=\min_{i<j}|p_i^a-p_j^a|,
\]
with $\operatorname{sep}_a=+\infty$ when $k_a<2$. In this subsection probabilities are under the unforced lattice law $\Prob^{a,\mathcal B}$.

For this estimate, sample the remaining cells without closing an ellipse. Each frozen prefix belongs to a boundary-to-boundary interface reaching $B(w,R+C_{\rm lat}a)$. Each such full chord supplies at most two prefixes. Distinct chords supply a fixed positive fraction of that many disjoint open crossings of
\[
 B(w,4R)\setminus\overline{B(w,2R)}.
\]
Its cells are separated from the prescribed frontier. The finite-mesh RSW and BK argument of subsection~\ref{subsec:interface-count} thus gives, uniformly in $\mathcal B,w$ and for sufficiently small $a/R$,
\begin{equation}\label{eq:ktail}
 \Prob^{a,\mathcal B}(k_a>M)\le Ce^{-cM},
 \qquad M=1,2,\ldots.
\end{equation}

Fix $0<\delta<cR$, with $c>0$ sufficiently small, and take $a/\delta$ sufficiently small. Cover the deterministic circle $\partial B(w,R)$ by at most $CR/\delta$ square boxes centered on that circle and chosen before sampling. The cover can be enlarged by a fixed factor so that two marks at distance less than $\delta$, together with their terminal retained edges, lie in one covering disk $B(z,s)$, where $z\in\partial B(w,R)$ and $s=C_1\delta$. Put $L=R/4$, with $c$ small enough that $2s<L/2$. The deterministic region
\[
 A_z(s,L)=
 \bigl(B(z,L)\setminus\overline{B(z,s)}\bigr)
       \setminus\overline{B(w,R)}
\]
is a curvilinear half-annulus, with inner and outer circular arcs and two sides on the protecting circle.

Follow each of the two stored prefixes backwards from its tip to its first hit of $\partial B(z,L)$, and retain the portion after its last hit of $\partial B(z,s)$. The original frontier starts lie outside $B(z,L)$. The exploration invariants give two disjoint simple crosscuts of $A_z(s,L)$, joining its inner and outer arcs; all their bank cells are already revealed and unprotected. Orient these crosscuts from the inner to the outer arc, irrespective of their original exploration directions. Order them from left to right in this quadrilateral, and write $L_i,R_i$ for the left and right banks of the $i$th crosscut in this orientation. The two crosscuts separate the region into a left, a middle, and a right component. Other prefixes may lie between the chosen pair.

Write $\mathrm O,\mathrm C$ for open and closed. The bank choices are
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$(L_1,R_1)$ & $(L_2,R_2)$ & Selected banks & Arm colors\\
\midrule
$(\mathrm O,\mathrm C)$ & $(\mathrm O,\mathrm C)$
 & $L_1,R_1,L_2$ & $\mathrm O,\mathrm C,\mathrm O$\\
$(\mathrm O,\mathrm C)$ & $(\mathrm C,\mathrm O)$
 & $L_1,R_1,R_2$ & $\mathrm O,\mathrm C,\mathrm O$\\
$(\mathrm C,\mathrm O)$ & $(\mathrm O,\mathrm C)$
 & $L_1,R_1,R_2$ & $\mathrm C,\mathrm O,\mathrm C$\\
$(\mathrm C,\mathrm O)$ & $(\mathrm C,\mathrm O)$
 & $L_1,R_1,L_2$ & $\mathrm C,\mathrm O,\mathrm C$\\
\bottomrule
\end{tabular}
\end{center}
If the left-bank colors are opposite, the outer banks $L_1,R_2$ have the same color and lie in the two outer components; either middle bank supplies the opposite-colored arm. The middle banks $R_1,L_2$ may merge, so only $R_1$ is counted. If the left-bank colors agree, select $L_1,R_1,L_2$: the equal-colored banks $L_1,L_2$ lie on opposite sides of the first crosscut, and $R_1$ has the other color. Figure~\ref{fig:tip-separation-banks} shows the two cases and their possible bank coalescence.

To obtain disjoint \emph{cell} arms, follow these bank chains between the buffered radii $2s$ and $L/2$ by the same last-departure/first-hit rule, and erase loops in each monochromatic chain. For $a/s$ small, each cell in those chains lies wholly within the larger region $A_z(s,L)$, so it cannot pass around a crosscut endpoint. Its connected interior is disjoint from the honeycomb edge-path and belongs to one complementary component. The selected same-colored paths therefore cannot share a cell, while paths of opposite colors cannot share a cell in any case. These are three disjoint sampled arms across $A_z(2s,L/2)$; their cells are far from the prescribed frontier, and the protecting circle supplies no colored arm.

Two prefixes of the same eventual chord have opposite outward bank orientations and are covered by the corresponding cases above. Their stored portions are disjoint, since portions that have already joined are paired and removed. Subsequent continuation and pairing, wherever they occur, do not alter the sampled arms already extracted.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  interfacearc/.style={black,->,line width=.8pt,>=latex},
  openarm/.style={RoyalBlue!85!black,line width=1.6pt,line cap=round},
  closedarm/.style={BrickRed,line width=1.6pt,line cap=round},
  unused/.style={densely dashed,line width=1.1pt},
  banklabel/.style={font=\small,anchor=north},
  scalelabel/.style={font=\scriptsize,anchor=east},
  paneltitle/.style={font=\small,align=center}]
 \begin{scope}
  \node[paneltitle] at (3.2,4.82)
    {(a) Opposite left-bank colors};
  \draw[gray!65] (.7,.4) rectangle (5.7,4.1);
  \draw[gray!50,densely dotted] (.7,1.05)--(5.7,1.05);
  \draw[gray!50,densely dotted] (.7,3.55)--(5.7,3.55);
  \node[scalelabel] at (.57,.4) {$s$};
  \node[scalelabel] at (.57,1.05) {$2s$};
  \node[scalelabel] at (.57,3.55) {$L/2$};
  \node[scalelabel] at (.57,4.1) {$L$};
  \draw[interfacearc] (2,.4)
    .. controls (2,1.35) and (2.85,1.65) .. (2.85,2.1)
    --(2.85,2.6)
    .. controls (2.85,3.05) and (2,3.35) .. (2,4.1);
  \draw[interfacearc] (4.3,.4)
    .. controls (4.3,1.35) and (3.45,1.65) .. (3.45,2.1)
    --(3.45,2.6)
    .. controls (3.45,3.05) and (4.3,3.35) .. (4.3,4.1);
  \node[font=\small] at (2,4.34) {$\gamma_1$};
  \node[font=\small] at (4.3,4.34) {$\gamma_2$};
  \draw[openarm] (1.4,1.05)
    .. controls (1.4,1.55) and (2.5,1.75) .. (2.5,2.1)
    --(2.5,2.6)
    .. controls (2.5,3.0) and (1.4,3.1) .. (1.4,3.55);
  \draw[closedarm] (2.45,1.05)
    .. controls (2.45,1.55) and (3.15,1.75) .. (3.15,2.1)
    --(3.15,2.6)
    .. controls (3.15,3.0) and (2.45,3.1) .. (2.45,3.55);
  \draw[closedarm,unused] (3.85,1.05)
    .. controls (3.85,1.55) and (3.15,1.75) .. (3.15,2.1)
    --(3.15,2.6)
    .. controls (3.15,3.0) and (3.85,3.1) .. (3.85,3.55);
  \draw[openarm] (4.9,1.05)
    .. controls (4.9,1.55) and (3.8,1.75) .. (3.8,2.1)
    --(3.8,2.6)
    .. controls (3.8,3.0) and (4.9,3.1) .. (4.9,3.55);
  \node[banklabel,RoyalBlue!85!black] at (1.4,.94) {$L_1$};
  \node[banklabel,BrickRed] at (2.45,.94) {$R_1$};
  \node[banklabel,BrickRed] at (3.85,.94) {$L_2$};
  \node[banklabel,RoyalBlue!85!black] at (4.9,.94) {$R_2$};
  \node[font=\small] at (3.2,.12)
    {Selected: $L_1,\ R_1,\ R_2$};
 \end{scope}
 \begin{scope}[xshift=6.8cm]
  \node[paneltitle] at (3.2,4.82)
    {(b) Equal left-bank colors};
  \draw[gray!65] (.7,.4) rectangle (5.7,4.1);
  \draw[gray!50,densely dotted] (.7,1.05)--(5.7,1.05);
  \draw[gray!50,densely dotted] (.7,3.55)--(5.7,3.55);
  \node[scalelabel] at (.57,.4) {$s$};
  \node[scalelabel] at (.57,1.05) {$2s$};
  \node[scalelabel] at (.57,3.55) {$L/2$};
  \node[scalelabel] at (.57,4.1) {$L$};
  \draw[interfacearc] (2,.4)--(2,4.1);
  \draw[interfacearc] (4.3,.4)--(4.3,4.1);
  \node[font=\small] at (2,4.34) {$\gamma_1$};
  \node[font=\small] at (4.3,4.34) {$\gamma_2$};
  \draw[openarm] (1.4,1.05)--(1.4,3.55);
  \draw[closedarm] (2.45,1.05)--(2.45,3.55);
  \draw[openarm] (3.85,1.05)--(3.85,3.55);
  \draw[closedarm,unused] (4.9,1.05)--(4.9,3.55);
  \node[banklabel,RoyalBlue!85!black] at (1.4,.94) {$L_1$};
  \node[banklabel,BrickRed] at (2.45,.94) {$R_1$};
  \node[banklabel,RoyalBlue!85!black] at (3.85,.94) {$L_2$};
  \node[banklabel,BrickRed] at (4.9,.94) {$R_2$};
  \node[font=\small] at (3.2,.12)
    {Selected: $L_1,\ R_1,\ L_2$};
 \end{scope}
\end{tikzpicture}
\caption{Bank extraction for tip separation, after straightening the exterior half-annulus $A_z(s,L)$. Black arrows orient the retained prefix crosscuts from the inner to the outer boundary. Blue banks are open and red banks closed. Solid colored paths are the selected three arms, restricted to $A_z(2s,L/2)$; dashed banks are not counted. In (a) the middle closed banks may merge, whereas in (b) the middle banks have opposite colors. Color reversal gives the other two cases. Other interfaces can lie between the displayed prefixes.}
\label{fig:tip-separation-banks}
\end{figure}

For each covering disk this is an ordinary arm event in a deterministic region outside the circle. The boundary-chart argument of subsection~\ref{subsec:strip-measure}, applied to this circle and with colors exchanged when necessary, bounds its mesh-limit probability by $C(\delta/R)^2$; the fixed-factor buffers change only the constant. The underlying half-plane estimate is \cite[Proposition~17, Section~4.6, and Theorem~24(2)]{Nolin}. As in subsection~\ref{subsec:strip-measure}, take the fixed-scale mesh limit before flattening the circle; slightly displaced boundaries and a finite cover of the allowed centers make the bound uniform in $w$. Summing over the deterministic cover gives
\begin{equation}\label{eq:tipsep}
 \limsup_{a\downarrow0}\sup_{\mathcal B,w}
 \Prob^{a,\mathcal B}(\operatorname{sep}_a<\delta)
 \le C\frac R\delta\left(\frac\delta R\right)^2=C\frac\delta R.
\end{equation}
For integers $M\ge2$, call a transcript \emph{good} when it lies in
\[
 \mathsf E_{M,\delta}^a
 =\{k_a\le M,\ \operatorname{sep}_a\ge\delta\}.
\]
Call its complement bad. Both events are determined by the transcript, and
\begin{equation}\label{eq:goodbad}
 \limsup_{a\downarrow0}\sup_{\mathcal B,w}
 \Prob^{a,\mathcal B}((\mathsf E_{M,\delta}^a)^c)
 \le Ce^{-cM}+C\delta/R.
\end{equation}
Conditioning on either event adds no information once the transcript is given. The conditional independence in Lemma~\ref{lem:completion} therefore still holds.

\subsection{Separation after conformal mapping}\label{subsec:marked-separation}
For a bounded simply connected domain $U$ containing $0$, let $f_U:U\to\D$ be the conformal map with $f_U(0)=0$ and $f_U'(0)>0$. Boundary marks are prime ends, as in subsection~\ref{subsec:quad-hit}. An approach to a boundary point along a curve in $U$ specifies the boundary side being marked. Radial access to $p\in\partial B(0,R)$ means approach along $tp$, $0\le t<1$.

Under \(f_U\), the harmonic measure of a prime-end arc seen from \(0\) is the length of its image on the unit circle divided by \(2\pi\).

\begin{lemma}[Separation of accessible boundary marks]\label{lem:visible}
Suppose $B(0,R)\subset U\subset B(0,L)$, where $0<R\le L$, and $U$ is simply connected. Let $p,q\in\partial U\cap\partial B(0,R)$ have radial access and $|p-q|\ge\delta>0$. Both circular arcs between their images under $f_U$ have lengths bounded below by a positive constant depending only on $R,L,\delta$.
\end{lemma}
\begin{proof}
The chord joining $p,q$ is a crosscut, in the sense of subsection~\ref{subsec:records}, whose interior lies in $B(0,R)$. Put $\delta_{\mathrm{cap}}=\delta^2/(8R)$. The smaller of the two circular caps cut off by its supporting line has depth
\[
 R-\sqrt{R^2-|p-q|^2/4}\ge \delta_{\mathrm{cap}}.
\]
Consequently, on either side choose a disk of radius $\delta_{\mathrm{cap}}/8$ whose closure lies in $B(0,R)$ and stays a distance at least $\delta_{\mathrm{cap}}/8$ from both the chord and the circle. Brownian motion from $0$ has a probability bounded below in terms of $R,\delta_{\mathrm{cap}}$ of reaching a concentric smaller disk before leaving $B(0,R)$. This initial part of its path may cross the chord, including when the chord passes through $0$.

From the chosen disk take a straight outward path, on its side of the supporting line, to a point outside $B(0,L)$. A tube of width depending only on $\delta_{\mathrm{cap}}$ around this path avoids the chord. By the strong Markov property and the positive probability of Brownian motion staying in such a tube, there is a further lower bound depending only on $R,L,\delta_{\mathrm{cap}}$ for following the tube until leaving $B(0,L)$. If the path leaves $U$ sooner, its first exit is through the boundary arc on the chosen side of the crosscut. Thus the probability of exit through that arc is uniformly positive. The same argument on the other side bounds both harmonic measures below. Their circular images have lengths $2\pi$ times those measures.
\end{proof}

For the remaining lattice domains, translate $w$ to $0$. The access paths constructed in subsection~\ref{subsec:frontier-exploration} have diameter at most $3C_{\rm lat}a$. For two $\delta$-separated marks they lie in disjoint neighborhoods when $a/\delta$ is small. Take simple subarcs of these paths ending inside $B(0,R-C_{\rm lat}a)$, join their inner endpoints by a chord there, and erase loops. This gives a crosscut with the specified prime-end banks. It lies within distance $Ca$ of the chord between the radial projections of the marks onto $\partial B(0,R)$. These projections are at least $\delta/2$ apart for small $a$. Apply the preceding construction with $\delta_{\mathrm{cap}}=\delta^2/(32R)$. Its cap disks lie inside the protected inner disk, and its outward tubes remain a fixed positive distance from the lattice crosscut once $a/\delta_{\mathrm{cap}}$ is sufficiently small. The same Brownian argument therefore bounds both prime-end arc measures below, uniformly over these domains. The two sides of every cut keep their separate labels.

Use marked Carath\'eodory convergence as defined in subsection~\ref{subsec:arc-data}, translating the interior reference points to $0$. Write $p_j^{(n)},p_j$ for the ordered boundary marks of $U_n,U$, and normalize $f_n:U_n\to\D$ and $f:U\to\D$ at $0$ with positive derivative. The required convergence is that of the inverse maps on compact subsets of $\D$ and of the marked disk coordinates. It also gives $f_n\to f$ uniformly on compact subsets of $U$.

\begin{lemma}[Subsequences with separated boundary marks]\label{lem:markedcompact}
For fixed $M,\delta$, every sequence of good remaining domains with mesh tending to zero has a subsequence with a fixed number of marks and marked Carath\'eodory convergence. Its limiting marks are distinct, and the translated limiting domain contains $B(0,R)$.
\end{lemma}
\begin{proof}
Let $a_n\downarrow0$ be the meshes and translate the centers to $0$. All domains lie in $B(0,2d)$. Their inverse maps $f_n^{-1}:\D\to U_n$ are uniformly bounded and hence have a subsequence converging uniformly on compact subsets of $\D$ to an analytic map $g$. Their derivatives at $0$ lie between $R-C_{\rm lat}a_n$ and $2d$, by the Schwarz lemma. The limit is therefore nonconstant and injective, by the conformal-map facts cited above. Set $U=g(\D)$ and $f=g^{-1}$. The domain-convergence equivalence in \cite[Section~3.2.3, p.~13]{Karrila} gives $B(0,R)\subset U$.

There are at most $M$ marks. Take a further subsequence with a fixed number and cyclic labels. Lemma~\ref{lem:visible}, with its lattice extension, separates their disk images by a fixed positive amount. A further subsequence makes every image converge to a distinct point of $\partial\D$. These coordinates define the limiting marked prime ends. The case of no marks requires only the domain argument.
\end{proof}

\begin{theorem}[Protected exploration and marked compact exhaustion]\label{hyp:collar}
Fix $D=B(z_0,d)$, where $z_0\in\C$ and $d>0$, $0<\theta<1/64$, and $0<e_-\le e_+<1$. Put $R=\theta d$. For $w\in B(z_0,d/4)$ and a prescribed frontier word $\mathcal B$, use the protected exploration of subsection~\ref{subsec:frontier-exploration}. Its allowed ellipses are those of subsection~\ref{subsec:angular-sources}, with $e\in[e_-,e_+]$, arbitrary orientation, and $(1+e_+)r<R/10$; the defect compares $r$ with $br$ for $b\in[1/2,1]$. Let $k_a$ and $\operatorname{sep}_a$ be as in subsection~\ref{subsec:tip-bounds}, with $\operatorname{sep}_a=\infty$ if $k_a<2$. Then:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.5em]
\item \textbf{Exploration and completion.}
The exploration terminates, leaves all protected cells unqueried, and has a common transcript for all allowed ellipses. Conditional on this transcript, the unrevealed cells are independent fair cells under the unforced law. The remaining domain $U_a$ is simply connected and, for a fixed lattice constant $C_{\rm lat}$ and sufficiently small $a/R$, satisfies
\[
 B(w,R-C_{\rm lat}a)\subset U_a\subset D,
 \qquad \bigl||p-w|-R\bigr|\le C_{\rm lat}a
\]
for each retained-edge mark $p$. Each mark has an access path, through its retained edge, to $B(w,R-C_{\rm lat}a)$ of diameter at most $3C_{\rm lat}a$. The completion map is a contraction in variation norm and satisfies~\eqref{eq:completion}--\eqref{eq:completionnorm}. With no marks, the remaining arc-partition record is the neutral state $s_{\mathrm{triv}}$ defined in subsection~\ref{subsec:frontier-exploration}, and its angular defect is zero; the original frontier colors and connections remain in the transcript used for completion.

\item \textbf{Tip bounds.}
There are constants $C,c>0$, independent of the word and center, such that under the law before closing an ellipse,
\begin{equation}\label{eq:collarinput}
 \Prob^{a,\mathcal B}(k_a>M)\le Ce^{-cM},\qquad
 \limsup_{a\downarrow0}\sup_{\mathcal B,w}
 \Prob^{a,\mathcal B}(\operatorname{sep}_a<\delta)
 \le C\delta/R.
\end{equation}
The first bound holds for every integer $M\ge1$ and sufficiently small $a/R$; the second holds for every fixed $0<\delta<cR$. The suprema run over all prescribed words at mesh $a$ and all $w\in B(z_0,d/4)$.

\item \textbf{Marked compactness.}
For every fixed integer $M\ge2$ and $0<\delta<cR$, every sequence of remaining domains with $a\downarrow0$, $k_a\le M$, and $\operatorname{sep}_a\ge\delta$, translated by $-w_a$, has a marked Carath\'eodory convergent subsequence with a fixed number and cyclic order of marks. Its limit contains $B(0,R)$ and has distinct marked prime ends. The frontier words and centers may vary along the sequence. With no marks, the conclusion is ordinary Carath\'eodory convergence.
\end{enumerate}
All constants may depend on the fixed $\theta,e_-,e_+$, but not on the word, center, mesh, or allowed ellipse parameters.
\end{theorem}
\begin{proof}
The exploration invariants, termination argument, and retained-edge geometry in subsection~\ref{subsec:frontier-exploration} give the domain and access assertions in~\textnormal{(i)}, including the neutral case. Lemma~\ref{lem:completion} proves the common-transcript, conditional-independence, and completion assertions. Equations~\eqref{eq:ktail} and~\eqref{eq:tipsep} give~\textnormal{(ii)} under the unforced law. Lemma~\ref{lem:markedcompact}, using the lattice extension of Lemma~\ref{lem:visible}, gives~\textnormal{(iii)} with the stated freedom to vary words and centers.
\end{proof}

\subsection{A uniform estimate for the remaining domains}
Let $\mathcal K_{M,\delta}^a$ consist of all triples $(U_a,\mathcal B_a,w)$ produced by good transcripts at mesh $a$, over the prescribed words and centers fixed in subsection~\ref{subsec:frontier-exploration}. Thus the center and the ordered colored boundary data are part of each element.

\begin{proposition}[Uniform bound for separated marks]\label{prop:compactaccess}
Fix $M,\delta,r,R>0$ in the ranges above, with $r/R$ sufficiently small. Then
\begin{equation}\label{eq:compactupper}
 \limsup_{a\downarrow0}
 \sup_{(U_a,\mathcal B_a,w)\in\mathcal K_{M,\delta}^a}
 \sup_{e\in[e_-,e_+],\ b\in[1/2,1]}
 \|\Delta_{r,b,e}^{a,U_a,\mathcal B_a}(w)\|_{\var}
 \le C(r/R)^{9/4}.
\end{equation}
The constant is independent of $M,\delta$. The mesh needed to approach this upper bound may depend on $M,\delta,r$.
\end{proposition}
\begin{proof}
\emph{1. The conditional lattice model.}
Fix a realizable transcript $\tau$. The exploration choices are functions of the colors already known, so the event $\{\mathcal T_a=\tau\}$ specifies only the colors revealed in that transcript. If $J$ is any set of its unrevealed cells and $\sigma$ is any color assignment on $J$, independence gives
\[
 \Prob^{a,\mathcal B}\{\omega|_J=\sigma\mid\mathcal T_a=\tau\}
 =2^{-|J|}.
\]
This remains true for a good transcript: whether it is good is already determined by $\tau$. The boundary-edge convention in subsection~\ref{subsec:frontier-exploration} makes $U_a(\tau)$ a simply connected honeycomb subgraph with alternating fixed boundary-face colors, exactly as in \cite[Sections~3.1.1--3.1.2 and~6.1.2]{Karrila}. Subsequent interface exploration has the same domain Markov property. The two slit banks are distinct boundary sides, not additional sampled faces. Stored exterior connections enter only the completion map $C_a(\tau)$; they impose no conditioning on the remaining link pattern.

\emph{2. A deterministic convergent sequence.}
Let $C_0$ be the constant furnished by subsection~\ref{subsec:distance-sum} with available interior radius $R/2$, absorbing the resulting fixed power of $2$. If \eqref{eq:compactupper} with $C=C_0$ fails, choose $\eta>0$, meshes $a_\ell\downarrow0$, good transcript values $\tau_\ell$, and parameters $w_\ell,e_\ell,b_\ell$ such that
\[
 \|\Delta_{r,b_\ell,e_\ell}^{a_\ell,U_\ell,\mathcal B_\ell}
                      (w_\ell)\|_{\var}
 > C_0(r/R)^{9/4}+\eta,
 \qquad
 (U_\ell,\mathcal B_\ell)
 =(U_{a_\ell}(\tau_\ell),\mathcal B_{a_\ell}(\tau_\ell)).
\]
The selected domains and their conditional color laws are now deterministic. Domains with no marks give zero and can be omitted. Lemma~\ref{lem:markedcompact} supplies a subsequence with a fixed even number $2m\le M$ of marks. Translate $w_\ell$ to $0$. The domains lie in $B(0,2d)$, contain $B(0,R-C_{\rm lat}a_\ell)$, and converge in the marked Carath\'eodory sense to a domain $U$ containing $B(0,R)$. Their normalized maps $f_\ell$ have inverse maps converging locally uniformly in $\D$, and their marked disk coordinates have distinct limits. The distinctness follows from Lemma~\ref{lem:visible}. Pass also to convergent subsequences of $e_\ell,b_\ell$.

\emph{3. Applying the verified convergence criterion.}
Step~1 identifies the conditional law on each remaining domain as an unconditioned member of the percolation family in Lemma~\ref{lem:perc-multiple}. That lemma verifies hypotheses~\ref{hyp:karrila-model}--\ref{hyp:karrila-inner} of Theorem~\ref{thm:karrila-criterion} for this model family on every prescribed translated lattice sequence, including the sequence selected here. Step~2 verifies the remaining hypothesis~\ref{hyp:karrila-sequence}. In particular, the auxiliary close inner approximations required by \ref{hyp:karrila-inner} have already been constructed on every prescribed translated mesh sequence.

Theorem~\ref{thm:karrila-criterion} now gives joint convergence of the complete labeled curves in disk coordinates, positive limiting pattern probabilities, and convergence after conditioning on each pattern. Lemma~\ref{lem:perc-multiple} identifies the conditional limit as the unique global multiple SLE$_6$ law.

\emph{4. Interior events and the row limit.}
Relabel the remaining open arcs in cyclic order. Their partition space is then fixed and finite. The bound $5/e_-$ permits a further subsequence on which every mass of the angular row converges; call the limit $\Delta_*$. Original frontier labels remain in the completion map.

Choose a common buffer radius $R_0\in[M_0r,2M_0r]$ as in Lemma~\ref{lem:buffered-pairs}, avoiding atoms of the truncated minimum distances of all limiting curves and all lattice curves in this countable sequence. Require $2M_0r<R/128$. To check continuity despite the rough outer boundary, choose $2M_0r<L<R/2$ and, in the translated coordinates, set
\[
 \chi_\ell(z)=\min\{L,|f_\ell^{-1}(z)|\},\qquad z\in\D.
\]
Extend $\chi_\ell$ by $L$ to $\partial\D$, and define $\chi$ analogously from the limiting map. The nonconstant parts lie in a common compact subset of $\D$: for large $\ell$, the Schwarz lemma on $B(0,R/2)\subset U_\ell$ gives
\[
 |f_\ell(u)|\le 2|u|/R,\qquad |u|\le L.
\]
Local uniform convergence of the inverse maps therefore yields uniform convergence $\chi_\ell\to\chi$ on $\overline\D$. The minimum of such a function along a curve is continuous for the uniform curve metric modulo reparametrization. The atom-free choice of $R_0$ gives convergence of the buffer-avoidance indicators and of the buffer counts.

The ellipse sizes remain positive in this mesh limit. On a compact neighborhood of these targets, $f_\ell$ and their derivatives converge uniformly, and the ellipses with parameters $e_\ell,b_\ell$ are bracketed by arbitrarily small offsets of the limiting ellipses. The cell-contact convention contributes only an additional $O(a_\ell)$ offset. Lemma~\ref{lem:buffered-pairs} proves the required joint hitting continuity for these offsets, including in the rough complementary components of retained limiting curves. Its bounded-convergence argument also gives convergence of the angular integral. Consequently $\Delta_*$ has decomposition~\eqref{eq:pairdecomp}, with the limiting pattern weights and their conditional marginals. The limiting joint law is disintegrated after these joint observables have been passed to the limit.

\emph{5. Uniformity of the estimate.}
The remainder in \eqref{eq:pairdecomp} is bounded before summing pairs by the probability that at least three interfaces enter the buffer. Its six-arm estimate and the interface-count moment bounds of subsection~\ref{subsec:interface-count} use only annuli inside $B(0,R/2)$. Those cells retain their independent fair colors even after the transcript has been fixed. Subsection~\ref{subsec:distance-sum} therefore bounds the limiting pair sum and remainder by
\[
 \|\Delta_*\|_{\var}\le C_0(r/R)^{9/4}.
\]
This constant is independent of the number or separation of the marks. Since the partition space is finite, coordinatewise convergence of the rows implies convergence of their variation norms, contradicting the fixed excess $\eta$.

\end{proof}

\begin{remark*}[Uniformity and boundary topology]
The mesh threshold in Proposition~\ref{prop:compactaccess} can depend on the compact family selected by $M$ and $\delta$, but the limiting angular bound is the same for all these families. Hypothesis~\ref{hyp:karrila-inner} supplies the close inner approximations for the model family.

Karrila's Theorem~4.2 \cite[Sections~4.1--4.3]{KarrilaRough} compares disk-coordinate and physical-plane limits of entire curves. Beyond marked Carath\'eodory convergence and one-curve crossing control, its requirements are a bounded limiting domain, uniformly bounded areas, radial limits at the marked endpoints, and close approximation of those endpoints. At the endpoints, close approximation requires both Euclidean convergence and local access to the appropriate separating crosscuts. Theorem~\ref{thm:karrila-criterion} and the compact-interior argument above provide the disk-coordinate convergence used in Proposition~\ref{prop:compactaccess}.
\end{remark*}

\subsection{Passing to the complete frontier record}\label{subsec:limit-order}
Split \eqref{eq:completionnorm} into good and bad transcripts. On the bad transcripts use the bound $5/e_-$ from subsection~\ref{subsec:frontier-exploration}. On the good transcripts use Proposition~\ref{prop:compactaccess}. Equations~\eqref{eq:completionnorm} and~\eqref{eq:goodbad} give
\begin{equation}\label{eq:finaltransfer}
 \limsup_{a\downarrow0}\sup_{\mathcal B,w,e,b}
 \|\Delta_{r,b,e}^{a,D,\mathcal B}(w)\|_{\var}
 \le C(r/R)^{9/4}+\frac5{e_-}\left(Ce^{-cM}+C\delta/R\right).
\end{equation}
Every supremum uses the ranges of subsection~\ref{subsec:frontier-exploration}. Keep $r,R$ fixed, let $M\to\infty$, and then let $\delta\downarrow0$. With \(R=\theta d\) the resulting bound, for every sufficiently small fixed \(r/d\), is
\begin{equation}\label{eq:frontierdefect}
 \limsup_{a\downarrow0}\sup_{\mathcal B,w,e,b}
 \|\Delta_{r,b,e}^{a,D,\mathcal B}(w)\|_{\var}
 \le C(r/d)^{9/4}.
\end{equation}
Averaging over the prescribed words with their original probabilities gives the same estimate for $\Delta_{r,b,e}^{a,D}(w)$. The complete record contains the word, so different words give disjoint sets of output records. Any fixed exterior completion also preserves the bound by the contraction in subsection~\ref{subsec:records}.

\emph{Order of limits.}
For ellipse-source limits, the mesh tends to zero at fixed positive radii and separated marked points; the radii then tend jointly to zero at arbitrary relative rates. Auxiliary cutoffs are removed at the stages specified in each proof. For the frontier estimate above, the order is
\begin{equation}\label{eq:limitorder}
 \text{fix }r,R;\quad \text{fix }M,\delta;\quad a\downarrow0;
 \quad M\uparrow\infty,\ \delta\downarrow0;\quad r\downarrow0.
\end{equation}
Thus the bad-transcript errors vanish before division by $r^2$ in the comparison of the measures $Q$. Section~\ref{sec:cauchy} uses this bound to compare different ellipse radii.

\section{Limits as the ellipse radii tend to zero}\label{sec:cauchy}
We use the limit convention of subsection~\ref{subsec:limit-order}, the angular measures $Q$ of subsection~\ref{subsec:angular-sources}, and the variation norm of subsection~\ref{subsec:records}.

\subsection{Comparing arbitrary small radii}
Fix $D=B(z_0,d)$, with $z_0\in\C$ and $d>0$. Let $w\in B(z_0,d/4)$ and $e\in[e_-,e_+]\subset(0,1)$. Choose $r_0=c_*d$, with $c_*>0$ small enough for \eqref{eq:frontierdefect}. All suprema over $w,e$ below are taken over these ranges. These complex measures are the rows defined in subsection~\ref{subsec:records}.

Fix $0<r\le\epsilon\le r_0$. Choose an integer $n\ge0$ such that $2^{-n-1}\epsilon<r\le2^{-n}\epsilon$, and put $r_j=2^{-j}\epsilon$. Then $r=br_n$ for $b\in(1/2,1]$. In the next identity abbreviate $Q_\rho=Q_{\rho,e}^{a,D}(w)$. At each fixed mesh these measures have the same record space, and
\begin{equation}\label{eq:telescoping}
 Q_r-Q_\epsilon=(Q_r-Q_{r_n})+
 \sum_{j=0}^{n-1}(Q_{r_{j+1}}-Q_{r_j}).
\end{equation}
For $0<s\le r_0$ and $b\in[1/2,1]$, subsection~\ref{subsec:frontier-exploration} gives
$\Delta_{s,b,e}^{a,D}(w)=s^2(Q_{s,e}^{a,D}(w)-Q_{bs,e}^{a,D}(w))$.
Divide \eqref{eq:frontierdefect} by the larger radius squared in each term. The sum is finite for fixed $r,\epsilon$. After taking $\limsup_{a\downarrow0}\sup_{w,e}$, the triangle inequality bounds its norm by
\begin{equation}\label{eq:cauchysum}
 Cd^{-2}(\epsilon/d)^{1/4}\sum_{j=0}^{n}2^{-j/4}
 \le \frac{C}{1-2^{-1/4}}d^{-2}(\epsilon/d)^{1/4}.
\end{equation}
Taking the supremum over $r$ only after this mesh upper limit gives
\begin{equation}\label{eq:allradiuscauchy}
 \sup_{0<r\le\epsilon}\limsup_{a\downarrow0}\sup_{w,e}
 \|Q_{r,e}^{a,D}(w)-Q_{\epsilon,e}^{a,D}(w)\|_{\var}
 \le Cd^{-2}(\epsilon/d)^{1/4}.
\end{equation}
The final comparison uses every $b\in(1/2,1]$. Comparisons only at successive halvings would allow a periodic oscillation in $\log_2r$.

Each law in the angular integral defining $Q$ has mass one. Thus
$\|Q_{r_0,e}^{a,D}(w)\|_{\var}\le e_-^{-1}r_0^{-2}$.
Comparing with this reference radius in \eqref{eq:allradiuscauchy} yields
\begin{equation}\label{eq:rowbound}
 \sup_{0<r\le r_0}\limsup_{a\downarrow0}\sup_{w,e}
 \|Q_{r,e}^{a,D}(w)\|_{\var}\le C d^{-2}.
\end{equation}

\subsection{A space for the limits}\label{subsec:rowcompletion}
For the fixed disk $D$, write $S_a(D)$ for the finite complete frontier-record space of subsection~\ref{subsec:records}. Consider families $v=(v^a)_{a>0}$ of complex measures on these spaces with
\begin{equation}\label{eq:completion-seminorm}
 \|v\|_{D,*}:=\limsup_{a\downarrow0}\|v^a\|_{\var}<\infty.
\end{equation}
Quotient these families by the subspace of zero seminorm, and let $\mathcal V_D$ be the Banach completion of the resulting normed space \cite[Theorem~2.3-2]{Kreyszig}. We identify the quotient with its dense isometric image and keep the notation $\|\cdot\|_{D,*}$ for the extended norm. All measure differences are taken at the same mesh.

Write $Q_{r,e}(w)$ for the element represented by the family $(Q_{r,e}^{a,D}(w))_{a>0}$. For a prescribed frontier word $\mathcal B$, use the conditional angular rows $Q_{r,e}^{a,D,\mathcal B}(w)$ of subsection~\ref{subsec:angular-sources}. For families $v=(v^{a,\mathcal B})_{a,\mathcal B}$, repeat the quotient and completion construction with
\[
 \|v\|_{D,*}^{\mathrm{unif}}
 :=\limsup_{a\downarrow0}\sup_{\mathcal B}
       \|v^{a,\mathcal B}\|_{\var}.
\]
The supremum runs over all prescribed frontier words at mesh $a$.

\begin{theorem}[Complete-record angular stabilization]\label{thm:main}
Fix $D=B(z_0,d)$, where $z_0\in\C$ and $d>0$, $0<e_-\le e_+<1$, and a protected-radius ratio $0<\theta<1/64$. There are constants $c_*,C>0$, depending only on $\theta,e_-,e_+$, with $c_*<\theta/[10(1+e_+)]$, for which the following holds. Put $r_0=c_*d$ and use the complete-record angular rows and defects of subsection~\ref{subsec:angular-sources}. All suprema below range over $w\in B(z_0,d/4)$, $e\in[e_-,e_+]$, and, where present, $b\in[1/2,1]$.

For every $0<r\le r_0$,
\begin{equation}\label{eq:maindefect}
 \limsup_{a\downarrow0}\sup_{w,e,b}
 \|\Delta_{r,b,e}^{a,D}(w)\|_{\var}\le C(r/d)^{9/4}.
\end{equation}
For every $0<\epsilon\le r_0$,
\begin{equation}\label{eq:maincauchy}
 \sup_{0<r\le\epsilon}\limsup_{a\downarrow0}\sup_{w,e}
 \|Q_{r,e}^{a,D}(w)-Q_{\epsilon,e}^{a,D}(w)\|_{\var}
 \le Cd^{-2}(\epsilon/d)^{1/4}.
\end{equation}
Both estimates also hold for the conditional rows when the supremum over all frontier words $\mathcal B$ at mesh $a$ is taken inside the mesh upper limit, together with the displayed suprema over $w,e,b$ or $w,e$.

For each fixed $e,w$, $Q_{r,e}(w)$ therefore converges as $r\downarrow0$ through arbitrary positive radii to an element $T_{D,e}(w)\in\mathcal V_D$, and
\begin{equation}\label{eq:completed-stress}
 \|Q_{r,e}(w)-T_{D,e}(w)\|_{D,*}
 \le Cd^{-2}(r/d)^{1/4},\qquad
 \|T_{D,e}(w)\|_{D,*}\le Cd^{-2},
 \qquad 0<r\le r_0.
\end{equation}
The conditional families converge in the completion for $\|\cdot\|_{D,*}^{\mathrm{unif}}$ and satisfy the same bounds. The shape parameter $e$ remains part of these local limits.
\end{theorem}
\begin{proof}
The transfer to the complete frontier record in~\eqref{eq:frontierdefect} gives~\eqref{eq:maindefect}, including its conditional version. The finite telescoping sum~\eqref{eq:telescoping} and bound~\eqref{eq:cauchysum} give~\eqref{eq:maincauchy}, as recorded in~\eqref{eq:allradiuscauchy}. This argument compares every smaller radius with the reference radius. It applies unchanged with the supremum over frontier words inside the mesh upper limit.

In either completion, the comparison bound makes the family Cauchy as both radii tend to zero. Completeness gives its limit. For fixed $r$, let the smaller radius tend to zero in~\eqref{eq:maincauchy}, with $\epsilon=r$, to obtain the first bound in~\eqref{eq:completed-stress}. The reference-radius estimate~\eqref{eq:rowbound} gives the second. Its proof uses only the mass-one bound for the conditional or unconditioned laws and the same radius comparison, so it applies in both norms.
\end{proof}

Let $s$ range over the input records and $t$ over a finite set of output records. A randomized exterior completion is specified by numbers $P_a(s,t)\ge0$ with $\sum_tP_a(s,t)=1$. It acts by
\[
 (v^aP_a)(t)=\sum_s v^a(s)P_a(s,t),\qquad
 \|v^aP_a\|_{\var}\le\sum_{s,t}|v^a(s)|P_a(s,t)=\|v^a\|_{\var}.
\]
A fixed family $(P_a)$ therefore descends to a linear contraction between the quotient spaces and extends uniquely to their Banach completions, with norm at most one \cite[Theorem~2.7-11]{Kreyszig}.

Subsection~\ref{subsec:jointlimits} treats scalar values assigned to the records, using the fixed-radius mesh-limit assumption stated there.

\subsection{Joint limits for several ellipses}\label{subsec:jointlimits}
Fix an integer $m\ge1$, disjoint disks $D_j=B(c_j,d_j)$, centers $w_j\in B(c_j,d_j/4)$, and parameters $e_j\in[e_-,e_+]$. Write
\[
 \mathbf w=(w_1,\ldots,w_m),\qquad
 \boldsymbol r=(r_1,\ldots,r_m),\qquad
 Q_j^a(r_j,w_j)=Q_{r_j,e_j}^{a,D_j}(w_j),
 \quad 0<r_j\le cd_j.
\]
The disks stay fixed when the centers move. Additional observation points, if present, are denoted $\mathbf z=(z_1,\ldots,z_n)$, for an integer $n\ge1$. They are integrated against a fixed smooth function $\psi(\mathbf z)$ of compact support
$\operatorname{supp}\psi=\overline{\{\mathbf z:\psi(\mathbf z)\ne0\}}$.
Require every $z_i$ on this support to lie outside $\bigcup_j\overline{D_j}$. With no additional points, omit this integration and take $\psi=1$.

At mesh $a$, let $s_j\in S_a(D_j)$ for $1\le j\le m$. An exterior observation assigns a complex value $g_\psi^a(s_1,\ldots,s_m)$ to each such record tuple, after any integration against $\psi$. It defines
\[
 \mathcal J_\psi^a(v_1,\ldots,v_m)
 =\sum_{s_1,\ldots,s_m}g_\psi^a(s_1,\ldots,s_m)
       \prod_{j=1}^m v_j(s_j),
\]
where $v_j$ is a complex measure on $S_a(D_j)$. This is an $m$-linear functional, meaning a complex-valued map linear in each argument separately. Assume
\begin{equation}\label{eq:gluingbound}
 |\mathcal J_\psi^a(v_1,\ldots,v_m)|
 \le C_\psi\prod_{j=1}^m\|v_j\|_{\var},
\end{equation}
for all sufficiently small meshes, uniformly in any additional positive parameters used to approximate the exterior observation. The coefficients $g_\psi^a$ are independent of the ellipse radii and centers. For a bounded function $F$ of the completed records, averaging $F$ over the exterior colors gives $|g_\psi^a|\le\sup|F|$ when no additional integration is present. The displayed bound then follows directly from the finite sum.

Keep any additional approximation parameters fixed in the mesh limit. Assume that, for every fixed positive radius tuple and every allowed center tuple, the scalar limit
\begin{equation}\label{eq:tested-angular-limit}
 f_{\boldsymbol r}(\mathbf w)
 :=\lim_{a\downarrow0}\mathcal J_\psi^a
       \bigl(Q_1^a(r_1,w_1),\ldots,Q_m^a(r_m,w_m)\bigr)
\end{equation}
exists. We call this the \emph{tested correlation}. The shape parameters and $\psi$ are kept fixed and suppressed in its notation.

For two tuples of rows $(v_1,\ldots,v_m)$ and $(u_1,\ldots,u_m)$, multilinearity gives
\begin{equation}\label{eq:multitelescope}
 \mathcal J_\psi^a(v_1,\ldots,v_m)-\mathcal J_\psi^a(u_1,\ldots,u_m)
 =\sum_{j=1}^m\mathcal J_\psi^a
 (u_1,\ldots,u_{j-1},v_j-u_j,v_{j+1},\ldots,v_m).
\end{equation}
Apply \eqref{eq:allradiuscauchy} to the changed row, \eqref{eq:rowbound} to the other rows, and \eqref{eq:gluingbound} to each term. There are finitely many terms, so these estimates bound the mesh upper limit of their sum. For $0<r_j\le\epsilon_j\le cd_j$ this gives
\begin{equation}\label{eq:multicauchy}
 \sup_{\mathbf w}|f_{\boldsymbol r}(\mathbf w)
                  -f_{\boldsymbol\epsilon}(\mathbf w)|
 \le C_\psi\sum_{j=1}^m\epsilon_j^{1/4},
 \qquad \boldsymbol\epsilon=(\epsilon_1,\ldots,\epsilon_m),
\end{equation}
where the fixed disk radii are absorbed into $C_\psi$.

Compare any two small radius tuples through their coordinatewise minimum. Equation~\eqref{eq:multicauchy} makes their pairwise differences tend to zero uniformly over the allowed centers. Hence
\[
 f(\mathbf w):=\lim_{\max_j r_j\downarrow0}f_{\boldsymbol r}(\mathbf w),
 \qquad
 \sup_{\mathbf w}|f_{\boldsymbol r}(\mathbf w)-f(\mathbf w)|
 \le C_\psi\sum_{j=1}^m r_j^{1/4}.
\]
The same comparison applies when only a subset of radii changes. Thus every successive order of taking these limits exists and gives $f$. Sections~\ref{sec:completion}--\ref{sec:infinity} will verify these assumptions for the observations introduced in Section~\ref{sec:density-statement}.

\subsection{Dependence on the centers}\label{subsec:center-dependence}
Let $O\subset\C^m$ be an open set on which the hypotheses of subsection~\ref{subsec:jointlimits} hold locally for a common family $f_{\boldsymbol r}$. Fix a compact set $\mathscr C\subset O$ of \emph{separated configurations}: the distances $|w_i-w_j|$, $i\ne j$, and $|w_i-z_\ell|$, for $\mathbf z\in\operatorname{supp}\psi$, have a common positive lower bound on $\mathscr C$. Omit the latter condition when there are no additional points. Write
\[
 |\mathbf w-\mathbf w'|:=\max_j|w_j-w'_j|.
\]
Near each tuple, keep one choice of the disks $D_j$ fixed throughout a comparison. Finitely many such neighborhoods cover $\mathscr C$. For all sufficiently small $\delta_w>0$, any two tuples of $\mathscr C$ at distance at most $\delta_w$ lie in one of these neighborhoods.

The four-arm probability $\alpha_4$ defined in subsection~\ref{subsec:strip-measure} satisfies
\[
 \alpha_4(s,t)\le C_p(s/t)^p,\qquad 0<s<t,\quad 1<p<5/4,
\]
by \cite[Theorem~4 and (9)]{SW}. Choose $\epsilon>0$ small enough for every disk choice in this cover. Take $0<r_j\le\epsilon$ and $\delta_w>0$ small enough that $\delta_w<c\epsilon$ and the preceding neighborhood condition holds. Comparing each radius tuple with $(\epsilon,\ldots,\epsilon)$ gives an error of at most $C_\psi\epsilon^{1/4}$ by \eqref{eq:multicauchy}. Move the centers one at a time at this fixed radius. Equation~\eqref{eq:source-translation} and the four-arm bound give a row difference of at most $C_p \delta_w\epsilon^{p-3}$ after taking the mesh limsup. The other rows are bounded by \eqref{eq:rowbound}. The finite cover makes the constants uniform on $\mathscr C$, so
\begin{equation}\label{eq:modulus}
 \limsup_{\max_j r_j\downarrow0}
 \sup_{\substack{\mathbf w,\mathbf w'\in \mathscr C\\|\mathbf w-\mathbf w'|\le \delta_w}}
 |f_{\boldsymbol r}(\mathbf w)-f_{\boldsymbol r}(\mathbf w')|
 \le C_{\mathscr C,\psi,p}\left(\epsilon^{1/4}+\delta_w\epsilon^{p-3}\right),
 \quad \delta_w<c\epsilon,\quad1<p<5/4.
\end{equation}
Define the \emph{modulus of continuity} of the limiting correlation on $\mathscr C$ by
\[
 \omega_{\mathscr C,\psi}(\delta_w):=
 \sup_{\substack{\mathbf w,\mathbf w'\in \mathscr C\\|\mathbf w-\mathbf w'|\le \delta_w}}
 |f(\mathbf w)-f(\mathbf w')|.
\]
For sufficiently small $\delta_w$, take $p=6/5$ and $\epsilon=\delta_w^{20/41}$. Then $\delta_w<c\epsilon$ and both terms in \eqref{eq:modulus} are $\delta_w^{5/41}$. Consequently,
\begin{equation}\label{eq:holder}
 \omega_{\mathscr C,\psi}(\delta_w)\le C_{\mathscr C,\psi}\delta_w^{5/41}.
\end{equation}
More generally the exponent is $(1/4)/(1/4+3-p)$, which approaches $1/8$ from below as $p\uparrow5/4$.

Suppose a continuous function $g$ on $O$ has been identified after testing the centers, meaning that
\[
 \lim_{\max_j r_j\downarrow0}\int_O
       f_{\boldsymbol r}(\mathbf w)\chi(\mathbf w)\,d^{2m}\mathbf w
 =\int_O g(\mathbf w)\chi(\mathbf w)\,d^{2m}\mathbf w
\]
for every smooth $\chi$ whose support is a compact subset of $O$. Here $d^{2m}\mathbf w$ is the product of planar area measures. Uniform convergence on compact sets gives the same integral identity with $f$ in place of $f_{\boldsymbol r}$. Choose nonnegative $\chi$ of integral one supported in shrinking neighborhoods of a fixed tuple. Continuity of $f$ and $g$ gives $f=g$ at that tuple. The same continuity extends identities from noncollinear to collinear triples.

The convergence is \emph{locally uniform}, meaning uniform on each compact separated set $\mathscr C$, by \eqref{eq:multicauchy} and a finite cover. Section~\ref{sec:ward} will supply the tested identities for the observations introduced later.

\part{Density correlations}\label{part:density}

\section{Finite-hole density correlations}\label{sec:density-statement}
Section~\ref{sec:cauchy} gives joint limits once the fixed-radius scalar limits and the bound \eqref{eq:gluingbound} are known. We now establish these properties for variables obtained by assigning random signs to open clusters, in domains with finitely many holes.

Let $D_0$ be $\C$ or a bounded simply connected domain with analytic Jordan boundary. Fix an integer $m\ge0$ and pairwise disjoint compact Jordan bodies $K_1,\ldots,K_m$ with analytic boundaries, contained in $D_0$. Set
\begin{equation}\label{eq:U}
 U=D_0\setminus\bigcup_{j=1}^mK_j.
\end{equation}
For $m=0$ the union is empty. Use the inner-cell approximations of subsection~\ref{subsec:records}: sample the cells of $D_0^a$ independently, force all cells of $K_j^a$ closed, and close the cells outside $D_0^a$. This specifies our lattice approximation of $U$.

Conditional on the cell colors, give each open cluster $C$ an independent sign $\sigma_C$, equal to $1$ or $-1$ with probability $1/2$ each. Let $\Prob_a$ denote the unmodified full-plane percolation law. Write $0\leftrightarrow\partial B(0,1)$ for an open path from the origin's cell to a cell meeting the unit circle. For a lattice vertex $z$, define
\begin{equation}\label{eq:field}
 S_z=\begin{cases}\sigma_C,&z\in C\text{ open},\\0,&z\text{ closed},\end{cases}
 \qquad \Phi_a(z)=\pi_a^{-1}S_z,
 \qquad \pi_a=\Prob_a(0\leftrightarrow\partial B(0,1)).
\end{equation}
This is the cluster-sign construction of \cite[Section~1.2, (1.8)--(1.10)]{Camia}, with each point variable normalized by $\pi_a^{-1}$. We call expected products of $\Phi_a$ the \emph{density correlations}. Write $\E_U^a$ for expectation over both the cell colors and the signs in the model just defined. A fixed multiplicative normalization of $\Phi_a$ leaves the arguments unchanged.

For an integer $n\ge0$, let
\[
 \mathcal C_n(U)=\{\mathbf z=(z_1,\ldots,z_n)\in U^n:
                         z_i\ne z_j\text{ for }i\ne j\}.
\]
Its elements are the marked-point configurations. Choose $z_i^a$ as a nearest lattice vertex to $z_i$, resolving ties by increasing real coordinate and then imaginary coordinate. For sufficiently small $a$ these vertices lie in the allowed region. Empty products equal one.

\phantomsection\label{def:density-geometry}
Uniform geometric statements concern families with a fixed bound on the numbers of marks and boundary components. Require common positive lower bounds on distances between distinct marks, between marks and boundary components, and between distinct boundary components. At fixed positive hole sizes, also require common positive radii for the boundary charts and tubular neighborhoods of subsection~\ref{subsec:records}, with common bounds on the chart derivatives. The cited definitions specify the charts and normal neighborhoods; the holes here are analytic Jordan bodies and need not be convex. The additional uniformity bounds for boundary-collar comparisons are stated in Section~\ref{sec:collar}.

\phantomsection\label{def:density-charts}
We use the following convention at infinity. Write $\widehat\C=\C\cup\{\infty\}$. For $D_0=\C$, the associated spherical domain is $U\cup\{\infty\}$; otherwise it is $U$. Use the coordinate $z$ at finite points and $\zeta=1/z$ near infinity; these coordinates are called \emph{charts}. A conformal map of these spherical domains is a bijection whose expressions in charts are holomorphic with nonzero derivative. Lattice formulas use the planar domain in the chosen chart, with all marked points finite. Derivatives are computed in the same coordinates. Lattice connections still mean connections by finite paths: adjoining infinity adds no vertex and identifies no distinct clusters.

\phantomsection\label{def:density-exterior}
To specify the exterior functional, fix an integer $k\ge1$ and bounded domains $V_1,\ldots,V_k$ with pairwise disjoint closures contained in $D_0$. These are the \emph{source regions}. Each hole is contained in one source region or lies outside all their closures. Define the frontier and complete records of $V_j^a$ as in subsection~\ref{subsec:records}, replacing $D^a$ by $V_j^a$. Let $S_a(V_j)$ contain exactly the records obtainable from colorings of those cells; these are its \emph{realizable records}.

Let $\psi$ be smooth with compact support in $\mathcal C_n(U)$, with every marked point on its support a positive distance from the source regions. For a record tuple $\mathbf s=(s_1,\ldots,s_k)$ with $s_j\in S_a(V_j)$, sample the exterior cells, with the fixed holes there still closed, and attach the colors and connections prescribed by $\mathbf s$. Let $p_{\mathbf z}^a(\mathbf s)$ be the probability that every $z_i^a$ is open and every resulting open cluster contains an even number of these marks. Conditional on the completed colors, the sign average of $\prod_iS_{z_i^a}$ is the indicator of this event; see \cite[(1.9)]{Camia}. Averaging over the exterior colors therefore gives $p_{\mathbf z}^a(\mathbf s)$. With both integrals over $\mathcal C_n(U)$, define
\[
 g_\psi^a(\mathbf s)=\pi_a^{-n}
       \int\psi(\mathbf z)p_{\mathbf z}^a(\mathbf s)\,d^{2n}\mathbf z,
 \qquad
 \|\psi\|_{L^1}:=\int|\psi(\mathbf z)|\,d^{2n}\mathbf z.
\]
The measure is the product of planar area measures, as in subsection~\ref{subsec:center-dependence}. Use these coefficients in the $k$-linear functional $\mathcal J_\psi^a$ of subsection~\ref{subsec:jointlimits}, with arbitrary complex measures $v_j$ on $S_a(V_j)$. For $n=0$, take $\psi=1$ and omit the integrations, so $\|\psi\|_{L^1}=1$.

For a partition $\lambda$ of the marks, let $P_\lambda^a$ require that all marks be open and that their open clusters induce exactly $\lambda$. Write $\mathcal E_n$ for the set of partitions of $\{1,\ldots,n\}$ all of whose blocks have even size. Conditional sign averaging gives the disjoint sum over $\mathcal E_n$ at every mesh.

For uniform completion bounds, require root disks of a common positive radius for every configuration in $\operatorname{supp}\psi$, with disjoint closures in $U$ outside the source closures; see~\eqref{eq:normfactor}.

\begin{theorem}[Density limits and completion bound]\label{thm:density-admissibility}
With the preceding conventions:
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.5em]
\item \textbf{Density limits.}
For every $n\ge0$ and $\mathbf z\in\mathcal C_n(U)$,
\begin{equation}\label{eq:mainlimit}
 G_{U,n}(\mathbf z)=\lim_{a\downarrow0}\E_U^a\prod_{i=1}^n\Phi_a(z_i^a)
\end{equation}
exists and is locally bounded and locally integrable. More precisely, for each $\lambda$ whose blocks have size at least two,
\begin{equation*}\tag{\ref*{eq:mainlimit}a}\label{eq:exact-density-limit}
 H_{U,\lambda}(\mathbf z)=\lim_{a\downarrow0}\pi_a^{-n}\Prob_U^a(P_\lambda^a),
 \qquad G_{U,n}(\mathbf z)=\sum_{\lambda\in\mathcal E_n}H_{U,\lambda}(\mathbf z).
\end{equation*}
Each $H_{U,\lambda}$ is locally bounded. The empty partition has mass one, and $G_{U,n}=0$ for odd $n$.

\item \textbf{Conformal covariance.}
If $f:U\to U'$ is conformal between domains of the stated class and extends holomorphically across each analytic boundary component with nonzero derivative, then
\begin{equation}\label{eq:covariance}
 G_{U',n}(f\mathbf z)=\prod_{i=1}^n|f'(z_i)|^{-5/48}G_{U,n}(\mathbf z),
 \qquad f\mathbf z=(f(z_1),\ldots,f(z_n)).
\end{equation}
Each $H_{U,\lambda}$ satisfies the same formula, with one factor $|f'(z_i)|^{-5/48}$ per mark. Finite unions of the stated exact partitions obey the formula by addition. The same conclusions hold in the spherical charts specified above.

\item \textbf{Completion bound.}
For complex rows $v_j$ on $S_a(V_j)$ and all sufficiently small meshes,
\begin{equation}\label{eq:density-completion}
 |\mathcal J_\psi^a(v_1,\ldots,v_k)|
 \le C\|\psi\|_{L^1}\prod_{j=1}^k\|v_j\|_{\var}.
\end{equation}
For fixed $n$, the constant is uniform under the root-disk condition, independently of hole sizes and shapes inside the fixed source regions; for $n=0$, that condition is vacuous and $C=1$ suffices. The bound also holds when the exterior completion tests membership in any fixed family of exact partitions without singleton blocks.
\end{enumerate}
\end{theorem}

An additional hole $H$ of the stated class inside a source region contributes its frontier-record row $\nu_H$; write $\nu_\varnothing$ for the row with that hole absent. Since $\|\nu_H\|_{\var}=1$ and $\|\nu_H-\nu_\varnothing\|_{\var}\le2$, the completion bound applies to both rows. At fixed mesh, conditioning all cells of $\bigcup_jK_j^a$ to be closed gives the same hole model, with independent signs subsequently assigned to its open clusters, by~\eqref{eq:forcing}.

Sections~\ref{sec:roots}--\ref{sec:shield} prove existence and local bounds. Section~\ref{sec:cov} proves covariance, and Section~\ref{sec:completion} proves the exterior bound and conditioning identity. Section~\ref{sec:infinity} verifies the convention at infinity and the mesh limits of angular averages at fixed positive hole radii.

\section{Fixed roots and normalization at the marks}\label{sec:roots}
We begin the proof of Theorem~\ref{thm:density-admissibility} with limits in $D_0$, retaining prescribed closed circuits in a finite collection of annuli away from the marks. Each marked vertex contributes the factor $\pi_a^{-1}$ defined in Section~\ref{sec:density-statement}. We use Camia\rq{}s local arm coupling \cite[Lemma~2.1]{Camia}. We call a marked lattice vertex $z_i^a$ a \emph{root}.

\subsection{Configurations and events at fixed positive scales}\label{subsec:positive-scale-inputs}
Write $\Prob_V^a$, for $V=D_0$ or $U$, for the law of the cell colors specified in Section~\ref{sec:density-statement}. Write $E\leftrightarrow F$ when an open path joins cells meeting the sets $E$ and $F$; for a lattice vertex, use its own cell. A specified disk or annulus confines the path, with endpoint cells allowed to meet its boundary. All other paths stay in the ambient lattice domain. A \emph{smooth annulus} is the region between two nested, disjoint, smooth Jordan curves. A \emph{circuit} is a simple closed path of adjacent cells; it is open or closed according to their color. A circuit in an annulus must surround its inner boundary. In this subsection all radii and separations are fixed and positive while $a\downarrow0$.

The \emph{quad-crossing configuration} records which quads have an open path between their designated opposite sides. Its state space and topology are defined in \cite[Section~1.3]{SS}. Restriction to an open set retains the quads contained there and is continuous \cite[Theorem~1.13(4)]{SS}. The accompanying collections of interface loops and their topology are defined in \cite[Sections~4.1--4.2]{CCK}. The restricted loop record consists of excursions, meaning the maximal portions lying in that open set \cite[Definition~4.4, p.~16]{CCK}. Write $(\omega_{0,V},L_{0,V})$ for these two records of the full-plane scaling limit restricted to an open set $V$. In particular, this restriction records only connections that can be tested inside $V$; it does not identify excursions through connections made in its complement.

The domain assumptions of the two CCK results used below are different. The cluster-convergence theorem \cite[Theorem~7.1, p.~31; proof, pp.~32--33]{CCK} assumes a bounded simply connected domain with piecewise smooth boundary. Our bounded ambient domain $D_0$ satisfies those hypotheses. The restricted-configuration theorem \cite[Theorem~9.5, pp.~39--40]{CCK}, with the restriction defined in Camia--Conijn--Kiss's Definition~4.4, allows an arbitrary domain $V$ and gives
\begin{equation}\label{eq:restricted-record-covariance}
 \bigl(f(\omega_{0,V}),f(L_{0,V})\bigr)
 \ \overset{\rm law}{=}\
 \bigl(\omega_{0,f(V)},L_{0,f(V)}\bigr)
\end{equation}
for a conformal bijection $f$ on $V$. This statement concerns restrictions of the ambient configuration to an arbitrary domain; the density model with forced closed holes is constructed separately in Section~\ref{sec:shield}. Lemma~\ref{lem:shielded-restriction} below verifies that the positive-scale events used for its covariance are functions of these restricted records.

Take a coupling on which the loop and quad records converge jointly almost surely \cite[Sections~4.1--4.2, Remark~4.17 and Theorem~7.1]{CCK}. Smooth annular one-arm indicators converge in probability on this coupling \cite[Lemma~2.9 and Remark~2.12]{GPS}. A closed circuit surrounding the inner boundary is the planar dual alternative to the open radial arm. The one-cell choices at the two boundaries are covered by the buffered approximation in that lemma. For a finite family, all these indicators converge jointly.

Let $I_i^a$ be the cells of a small disk about the $i$th mark, and fill each $I_i^a$ open. For sufficiently small mesh the disks are connected and pairwise nonadjacent. To read their \emph{wired partition}, delete the disk interiors, put a labeled vertex in place of each filled set, and join that vertex to every adjacent open exterior cell. The connected components of this graph give a partition $\Pi^a_{\mathbf I}$ determined by the exterior colors alone. No condition is imposed on the colors removed from the disks.

There is a second way to compute the same partition, useful for taking a mesh limit. In the original sample make a graph on the labels, with edge $ij$ if one original open cluster meets the one-cell enlargements of both $I_i^a$ and $I_j^a$. An edge gives a path after filling. Conversely, split a path in the filled configuration at successive visits to labeled sets. Between visits to distinct labels it follows one original open cluster. Thus the connected components of the second graph give $\Pi^a_{\mathbf I}$. Individual edges in this second graph may use the colors inside a third disk. Only the partition read from its components is used as an exterior observation.

We give the details of positive-scale convergence needed for these tests. In a fixed rectangle, the original open connection between two disjoint open targets with piecewise smooth boundaries has an indicator limit on the common coupling \cite[Definition~4.5 and Lemma~4.18]{CCK}. For the plane, confining paths to a growing rectangle costs at most the probability of an open arm from a fixed circle to that rectangle, which tends to zero by RSW. We can also use the coupled macroscopic clusters of \cite[Sections~6--7]{CCK}. Only clusters of diameter at least half the distance between the targets can contribute. There are finitely many such clusters in a fixed box, with convergence in the Hausdorff metric after matching clusters.

We first justify contact with a smooth target in the plane. Let \(W\) be a disk or a conformal image of a disk with analytic boundary. For a nonempty compact set \(K\) put
\[
 B_K=\{y:K\cap(y+\overline W)\ne\varnothing,\quad K\cap(y+W)=\varnothing\}.
\]
This is a Borel set: the first condition describes the compact set \(K-\overline W\) of translations and the second removes the open set \(K-W\). If \(y\in B_K\), choose \(k\in K\cap(y+\partial W)\). The translates that bring \(k\) into the interior form the open set \(k-W\), which is disjoint from \(B_K\). The interior cone condition on the compact boundary of \(W\) gives constants \(c,r_0>0\), independent of the contact point, such that
\[
 |(k-W)\cap B(y,r)|\ge c\,|B(y,r)|,\qquad 0<r<r_0 .
\]
Here the bars denote area. Thus no point of \(B_K\) has density one, and the Lebesgue density theorem gives \(|B_K|=0\).

Apply this deterministic argument to the plane clusters of positive diameter. Almost surely these form a countable family of compact sets. Indeed, for each fixed box the probability of an open arm from that box to distance \(R\) tends to zero by the RSW circuit bound. Exhausting by boxes excludes unbounded clusters meeting a bounded observation. Within a larger box there are only finitely many clusters above each positive diameter cutoff by \cite[Theorem~7.1]{CCK}. Exhausting the boxes and then taking cutoffs \(1/j\) gives the asserted countability. The exceptional translates for all these clusters together still have area zero. Their indicator is jointly measurable in the configuration and the translation, by the finite cluster lists and the open and closed contact tests above. Let \(q(y)\) be the probability that some positive-diameter cluster meets \(y+\overline W\) and misses \(y+W\). Fubini's theorem gives \(\int_{[0,1]^2}q(y)\,d^2y=0\). Translation invariance gives \(q(y)=q(0)\) for every \(y\), so \(q(0)=0\). The same assertion holds simultaneously for any prescribed finite list of targets.

For two disjoint such targets \(W_i,W_j\), let \(W_i^\pm(h),W_j^\pm(h)\) be the images of the concentric disks with radii increased or decreased by \(h\). We claim that
\begin{equation}\label{eq:smooth-target-continuity}
 \lim_{h\downarrow0}\limsup_{a\downarrow0}
 \Prob_a\bigl(\{W_i^+(h)\leftrightarrow W_j^+(h)\}
       \setminus\{W_i^-(h)\leftrightarrow W_j^-(h)\}\bigr)=0 .
\end{equation}
First confine the connections to a large box; the discarded probability is bounded by the arm from a fixed box containing the targets to the large box boundary. On the complement of that arm event the relevant plane clusters agree with their box versions. If the claim failed, there would be sequences \(h_k,a_k\downarrow0\) on which the displayed difference has probability bounded away from zero. The targets are separated, so a cluster witnessing the outer connection has diameter bounded below independently of \(k\). On a coupling with almost sure matching of the macroscopic clusters along a subsequence, any infinitely recurring discrepancy has a further subsequence on which the witnesses match the same limiting cluster \(K\). Compactness gives a point of \(K\) in each closed target. The contact result gives points of \(K\) in both interiors; each point has a ball about it contained in a fixed smaller target. Hausdorff convergence puts a cell of the matched cluster in each ball for all sufficiently large \(k\), even after allowing one mesh diameter at the endpoints. The same cluster then witnesses the inner connection, a contradiction. Taking probabilities and finally removing the box proves \eqref{eq:smooth-target-continuity}. For a conformal image of a disk the connected component of the inner cells containing its center may be wired: every fixed smaller concentric image has positive clearance and, for sufficiently fine mesh, its cells connect to the center inside the original image. The upper and lower target comparisons therefore cover this convention as well.

Section~\ref{sec:shield} uses the plane case of Lemma~\ref{lem:weightedroot}. We include the bounded-domain case for later papers in the series. In a bounded $D_0$, Theorem~7.1 of \cite{CCK} gives the macroscopic clusters for the closed boundary condition. For the fixed-root proof it suffices to choose disk radii $t\downarrow0$ at continuity points. Given a limiting compact cluster $K$ and a center $z_i$, the only radius at which it touches the closed disk without entering the open disk is $\dist(z_i,K)$. Fubini and the countability of the clusters exclude a null set of radii simultaneously for the finitely many labels. At all other radii the same Hausdorff comparison gives joint convergence with the annular tests. The boundary discretization in \cite[Section~7]{CCK} and our inner-cell discretization agree on fixed compact subsets. To compare their exterior connections, place a fixed cut inside $D_0$ around all the tests. Both discretizations are between the inner-cell domains with boundary displaced by $\pm h$ for every fixed $h>0$ and small mesh. The outer-record estimate of Lemma~\ref{lem:collar}, proved from the boundary three-arm bound, gives a disagreement probability $O(h)$ on that cut. Sending $h$ to zero gives the same limit. In each construction all graph edges, circuits and arm events are evaluated on the same colors, so their indicator convergence gives joint convergence by a finite union bound.

For fixed $z\in\C$ and $t>0$, let $z^a$ be its lattice representative from Section~\ref{sec:density-statement}. The one-arm ratio theorem of Garban, Pete and Schramm \cite[Section~5.1]{GPS}, with the exponent of Lawler, Schramm and Werner \cite{LSW}, gives the following normalization at any lattice translate, as in \cite[(2.1)]{Camia}:
\begin{equation}\label{eq:density-onearm}
 \lim_{a\downarrow0}\frac{\Prob_a(z^a\leftrightarrow\partial B(z^a,t))}{\pi_a}=t^{-5/48}.
\end{equation}
The same limit holds with the circle centered at $z$. Indeed, $|z-z^a|\to0$, so circles centered at $z^a$ with radii $t-\epsilon$ and $t+\epsilon$ bound the event for every fixed $\epsilon>0$ and all sufficiently small meshes.

\subsection{Cluster signs and local arms}
Fix $\mathbf z\in\mathcal C_n(U)$. When all marked vertices are open, their \emph{marked partition} groups indices belonging to the same open cluster. Let $P_n$ be the event that all marks are open and every block of this partition has even size. We suppress its dependence on the mesh, marks, and ambient domain. Averaging $\prod_i S_{z_i^a}$ over the independent signs gives $\one_{P_n}$, as in \cite[(1.9)]{Camia}. Hence
\begin{equation}\label{eq:parity}
 \E_U^a\prod_i\Phi_a(z_i^a)=\pi_a^{-n}\Prob_U^a(P_n).
\end{equation}
For odd $n$ the left side is identically zero.

Choose $d_i>0$ so that the closed disks $\overline{B(z_i,d_i)}$ are pairwise disjoint and contained in $U$. Call these the \emph{root disks}. For even $n\ge2$, $P_n$ requires the local arm events
\begin{equation}\label{eq:arms}
 A_i^a=\{z_i^a\leftrightarrow\partial B(z_i,d_i)\},
 \qquad A^a=\bigcap_i A_i^a.
\end{equation}
Here each path is stopped at its first cell meeting the outer circle. Every marked vertex must connect to another mark outside its own disk. For all sufficiently small meshes these events use disjoint sets of sampled cells, so they are independent and have their full-plane probabilities. Equation~\eqref{eq:density-onearm} gives
\begin{equation}\label{eq:basicbound}
 0\le \pi_a^{-n}\Prob_U^a(P_n)
 \le\prod_i\frac{\Prob_a(A_i^a)}{\pi_a},
 \qquad
 \limsup_{a\downarrow0}\pi_a^{-n}\Prob_U^a(P_n)
 \le\prod_i d_i^{-5/48}.
\end{equation}
This bound depends only on the root disks.

For a prescribed partition of $\{1,\ldots,n\}$, its \emph{exact-partition event} requires all marks to be open and their marked partition to equal that partition. In the proof of Theorem~1.5, Camia uses the local arm coupling to pass from lattice marks to small neighborhoods \cite[Lemma~2.1, (2.46)--(2.48)]{Camia}. The following lemma completes the derivation of the exact-partition limit (2.46) by comparing the partitions themselves on one configuration. In particular the comparison also applies when the event requires two specified pairs to belong to different clusters.

\begin{lemma}[A fixed exterior event and the density limit]\label{lem:weightedroot}
Let $D_0$ be the plane or a bounded simply connected domain with analytic Jordan boundary, as in Section~\ref{sec:density-statement}. Fix $\mathbf z\in\mathcal C_n(D_0)$ and root disks as above, with $U=D_0$. Let $\mathsf{Circ}$ require a closed circuit in each of a prescribed finite collection of smooth annuli whose closures are contained in $D_0$ and disjoint from the root disks. The circuit events are sampled in $D_0$; no interior holes are forced closed in this lemma. We suppress their mesh dependence. Then
\begin{equation}\label{eq:weightedroot}
 G_{D_0,n}[\mathsf{Circ}](\mathbf z)=\lim_{a\downarrow0}\pi_a^{-n}\Prob_{D_0}^a(P_n\cap\mathsf{Circ})
\end{equation}
exists. The bracketed argument records the exterior event in the numerator. The same conclusion holds when $P_n$ is replaced by an exact-partition event whose blocks all have at least two indices, or by a finite union of such events. The estimates concern intersections with $\mathsf{Circ}$, without conditioning on $\mathsf{Circ}$.
\end{lemma}

\begin{proof}
For $n=0$ use convergence of the circuit indicators. For $n=1$ the sign average is zero and there are no partitions without singleton blocks. For $n\ge2$, fix any family $\mathcal P$ of partitions without singleton blocks and put $F^a=\bigcup_{\lambda\in\mathcal P}P_\lambda^a$. Then $F^a\subset A^a$ for either parity of $n$. Choose $0<t<\min_i d_i/8$ among the radii in subsection~\ref{subsec:positive-scale-inputs} and put $W_t=\{\Pi^a_t\in\mathcal P\}$, where $\Pi^a_t$ is the wired partition for the disks $B(z_i,t)$. Let $O_i(t)$ require a sampled open circuit surrounding the disk in $B(z_i,d_i/2)\setminus\overline{B(z_i,2t)}$.

On $A^a$ the arm from each root meets its surrounding circuit whenever that circuit exists. Filling the disks preserves all original open connections. Conversely, a path joining filled disks meets the corresponding circuits. Replace each excursion through a filled disk by an arc of its surrounding open circuit, from the last circuit visit before entrance to the first visit after exit. The circuits lie in disjoint neighborhoods. Equivalently, contract each open circuit to a vertex: all connections from its interior to its exterior pass through that vertex, to which the root is already attached. The same argument applies to every pair of labels, so it also preserves separation of distinct blocks. Writing $\Pi^a_{\rm root}$ for the marked partition on $A^a$, we have
\begin{equation}\label{eq:wireroot}
 \Prob_{D_0}^a(\Pi^a_{\rm root}\ne\Pi^a_t\mid A^a)
 \le\sum_i\Prob_a(O_i(t)^c\mid A_i^a).
\end{equation}
Disjoint root disks give the individual conditional probabilities on the right. The same bound controls the difference of the conditional probabilities of $F^a\cap\mathsf{Circ}$ and $W_t\cap\mathsf{Circ}$, since their indicators agree whenever the two partitions agree. In particular $\mathsf{Circ}$ remains in the numerator throughout.

Since \(O_i(t)\) and \(A_i^a\) are increasing, Harris--FKG and the RSW circuit bound on disjoint annuli of fixed radius ratio give
\begin{equation}\label{eq:failure}
 \Prob_a(O_i(t)^c\mid A_i^a)\le\Prob_a(O_i(t)^c),
 \qquad
 \lim_{t\downarrow0}\limsup_{a\downarrow0}\sum_i\Prob_a(O_i(t)^c)=0.
\end{equation}
Indeed, the number of these independent annuli tends to infinity as $t\downarrow0$, and each has a uniform positive probability of an open circuit.

For $0<\eta<t/2$, define
\[
 E_i^a(\eta)=\{\partial B(z_i,\eta)\leftrightarrow\partial B(z_i,d_i)\},
 \qquad E^a(\eta)=\bigcap_i E_i^a(\eta),
\]
with paths confined to the corresponding annuli. The coupling of \cite[Lemma~2.1, (2.7)--(2.11)]{Camia} compares the laws conditioned on $A_i^a$ and on $E_i^a(\eta)$. When the coupling succeeds, the two configurations share an open circuit inside $B(z_i,t/2)$ and have identical colors outside that circuit. Take the product of the local couplings on the disjoint arm cell sets and use identical independent colors on the rest of $D_0$. One may center the comparison circles at $z_i^a$: at fixed positive scales the radius error is at most $|z_i^a-z_i|$, and the annular limits above are insensitive to this displacement. For the point arm at a fixed outer radius the nested round-arm probabilities in \eqref{eq:density-onearm} have ratio tending to one as the bracketing radii coalesce. Let $c(\eta,t)$ be the $\limsup_{a\downarrow0}$ of the probability that any local coupling fails. The cited bound gives $c(\eta,t)\to0$ as $\eta\downarrow0$ for fixed $t$. On success both $W_t$ and $\mathsf{Circ}$ agree in the coupled configurations.

Put $q_a=\Prob_{D_0}^a(F^a\cap\mathsf{Circ}\mid A^a)$ and
\begin{equation}\label{eq:positive}
 q_{a,\eta,t}
 =\Prob_{D_0}^a\bigl(W_t\cap\mathsf{Circ}\mid E^a(\eta)\bigr).
\end{equation}
For fixed $\eta,t$, the latter has a limit by the joint event convergence above. Its denominator has a positive limit by RSW and independence of the disjoint annuli. Define
$b(t)=\limsup_{a\downarrow0}\sum_i\Prob_a(O_i(t)^c)$.
The circuit comparison and the coupling give
\[
 \limsup_{a\downarrow0}|q_a-q_{a,\eta,t}|
 \le b(t)+c(\eta,t),
 \qquad
 \limsup_{a\downarrow0}q_a-\liminf_{a\downarrow0}q_a
 \le2b(t)+2c(\eta,t).
\]
First let $\eta\downarrow0$ at fixed $t$, then take $t\downarrow0$ through the indicated radii. The oscillation vanishes. Since $F^a\subset A^a$,
\[
 \pi_a^{-n}\Prob_{D_0}^a(F^a\cap\mathsf{Circ})
 =q_a\prod_i\frac{\Prob_a(A_i^a)}{\pi_a}.
\]
Equation~\eqref{eq:density-onearm} gives the limit of each factor. Taking $\mathcal P=\{\lambda\}$ proves the exact-partition assertion. Taking $\mathcal P=\mathcal E_n$ proves \eqref{eq:weightedroot}, including the empty sum for odd $n$.
\end{proof}

\begin{remark}\label{rem:nonmono}
The Harris--FKG comparison in \eqref{eq:failure} concerns only an arm and an open circuit. Equality of partitions in \eqref{eq:wireroot} is what preserves a specified separation, such as $12\mid34$, together with the prescribed closed circuits. An additional exterior observation requires joint convergence with the wired graph and the conditioning arms at positive scales.
\end{remark}

The next normalization on a general analytic neighborhood is used in Paper~III. Section~\ref{sec:cov} needs only the round-annulus ratio, which we state separately.

\begin{lemma}[One arm to an analytic Jordan boundary]\label{lem:private-arm}
Let $q$ lie in a bounded analytic Jordan neighborhood $V$ whose closure is contained in the sampled region. Use the ordinary product law there and stop the arm from $q^a$ on first reaching $\partial V$. Then
\begin{equation}\label{eq:private-arm}
 \lim_{a\downarrow0}\pi_a^{-1}\Prob_a(q^a\leftrightarrow\partial V)
     =\crad_V(q)^{-5/48}.
\end{equation}
\end{lemma}

For \(q\in V\), let \(A_V\) denote the point arm from \(q^a\) stopped at \(\partial V\). Write \(\alpha(\eta,V)\) for the continuum probability of an open crossing from \(\partial B(q,\eta)\) to \(\partial V\) in the intervening annulus, and \(\alpha(\eta,d)\) when \(V=B(q,d)\). Set \(x=5/48\) and \(h(u)=\alpha(u,1)\).

\begin{lemma}[One-arm ratios in round annuli]\label{lem:round-arm-ratio}
For each \(\lambda>0\),
\begin{equation}\label{eq:annular-ratio}
 \lim_{u\downarrow0}\frac{h(\lambda u)}{h(u)}=\lambda^x .
\end{equation}
More generally, for \(\overline{B(q,d)}\subset V\) as in Lemma~\ref{lem:private-arm},
\[
 \lim_{a\downarrow0}\Prob_a(A_V\mid A_d)
 =\lim_{\eta\downarrow0}\frac{\alpha(\eta,V)}{\alpha(\eta,d)},
 \qquad A_d=A_{B(q,d)} .
\]
\end{lemma}
\begin{proof}
For \(0<\eta<d\), denote the two annular crossing events at mesh \(a\) by \(E_\eta(V)\) and \(E_\eta(d)\). Their probabilities converge at fixed \(\eta\) by subsection~\ref{subsec:positive-scale-inputs}, and the first event entails the second.

We first compare the conditional extension probabilities. For $\eta<t/2<d/16$, fill $B(q,t)$ and test whether it reaches $\partial V$. This test uses only cells outside the filled disk. Under either conditioning $A_d$ or $E_\eta(d)$, a circuit in $B(q,d/2)\setminus\overline{B(q,2t)}$ joins the incoming arm to any continuation from the disk. On this event the test equals, respectively, $\one_{A_V}$ or $\one_{E_\eta(V)}$. Under either increasing conditioning the failure probability is bounded by the unconditioned probability of the missing circuit. Camia's round local coupling \cite[Lemma~2.1]{Camia} compares the two laws of the exterior test as in Lemma~\ref{lem:weightedroot}. With the errors $b(t)$ and $c(\eta,t)$ used there, this gives
\[
 \limsup_{a\downarrow0}
 \left|\Prob_a(A_V\mid A_d)
   -\frac{\alpha(\eta,V)}{\alpha(\eta,d)}\right|
 \le 2b(t)+c(\eta,t).
\]
Here one first takes the mesh limit of the two fixed annular probabilities. The bound on the oscillation as $a\downarrow0$ tends to zero, first as $\eta\downarrow0$ and then as $t\downarrow0$. The same estimate identifies the resulting limit with $\lim_{\eta\downarrow0}\alpha(\eta,V)/\alpha(\eta,d)$.

For \(V=B(q,R)\) with \(R>d\), the left-hand limit is \((d/R)^x\) by \eqref{eq:density-onearm}. Scale invariance at positive radii gives \(\alpha(\eta,R)=h(\eta/R)\). Taking \(u=\eta/d\) proves \eqref{eq:annular-ratio} for \(\lambda=d/R<1\); replacing \(u\) by \(\lambda u\) and taking reciprocals gives the result for \(\lambda>1\). The case \(\lambda=1\) is immediate.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:private-arm}]
Multiply the conditional extension probability of Lemma~\ref{lem:round-arm-ratio} by \(\Prob_a(A_d)/\pi_a\). Since \(\alpha(\eta,d)/h(\eta)\to d^{-x}\), equations~\eqref{eq:density-onearm} and~\eqref{eq:annular-ratio} give
\[
 \lim_{a\downarrow0}\frac{\Prob_a(A_V)}{\pi_a}
   =\lim_{\eta\downarrow0}\frac{\alpha(\eta,V)}{h(\eta)} .
\]

Let $g:V\to\D$ take $q$ to $0$ and put $s=|g'(q)|$. The analytic boundary allows $g$ to extend conformally to a collar of $\overline V$. The fixed annular event transports to the arm from $g(B(q,\eta))$ to $\partial\D$ by \eqref{eq:restricted-record-covariance} and the annular indicator convergence above. For every $0<\varepsilon<\min(s,1)$, the image disk lies between the concentric disks of radii $(s-\varepsilon)\eta$ and $(s+\varepsilon)\eta$ for small $\eta$. The two round probabilities, divided by $h(\eta)$, converge to $(s-\varepsilon)^x$ and $(s+\varepsilon)^x$. Letting $\varepsilon\downarrow0$ gives $s^x=\crad_V(q)^{-x}$. A first hit of the inner-cell frontier of $V$ has the same limit: bracket that frontier between $g^{-1}(\partial B(0,1-\varepsilon))$ and $g^{-1}(\partial B(0,1+\varepsilon))$ in the analytic collar, then let $\varepsilon\downarrow0$.
\end{proof}

\section{Small boundary changes at fixed hole size}\label{sec:collar}
We estimate how enlarging a fixed hole by a thin strip changes its complete frontier record. The estimate will let us compare the closed circuits used in the next section with deterministic boundaries.

Let $K$ be a compact Jordan body with analytic boundary, as in Section~\ref{sec:density-statement}. Choose a tubular radius $t_*>0$ and boundary charts as in subsection~\ref{subsec:records}. With $n_K$ the outward unit normal, define
\[
 K^{+t}=K\cup\{x+s n_K(x):x\in\partial K,\ 0\le s\le t\},
 \qquad 0\le t<t_*.
\]
The strip $K^{+t}\setminus K$ is its \emph{outer collar}. Fix an analytic Jordan curve $\Gamma$ surrounding $K$, and let $V_\Gamma$ be its bounded interior. Assume $\overline{V_\Gamma}\subset D_0$ and that this closure is disjoint from every root disk and every other hole. Choose $0<\delta_0<t_*$ small enough that $K^{+\delta_0}$ lies strictly inside $\Gamma$ and the boundary charts remain available throughout the collar.

For a closed hole $H\subset V_\Gamma$, let $S_H^{a,\Gamma}$ be the complete frontier record of $V_\Gamma^a$: the colors of its frontier cells and their open connections by paths in $V_\Gamma^a$ after $H^a$ is forced closed. Write $\nu_H^{a,\Gamma}$ for its law. The frontier, variation norm, and common-color coupling are those of subsection~\ref{subsec:records}. All geometric choices are fixed before the mesh limit.

We also specify the record for an outer boundary. For bounded $D_0$ as in Section~\ref{sec:density-statement}, set
\[
 D_0^{-t}=\{z\in D_0:\dist(z,\partial D_0)>t\}
\]
for small $t\ge0$. Choose a fixed analytic Jordan curve $\Gamma_0$ inside $D_0$, enclosing the holes and root disks, and let $V_{\Gamma_0}$ be its interior. The \emph{outer record} gives the colors of cells in $D_0^a\setminus V_{\Gamma_0}^a$ adjacent to $V_{\Gamma_0}^a$, and their open connections through $D_0^a\setminus V_{\Gamma_0}^a$. Replacing $D_0$ by $D_0^{-t}$ closes the additional cells outside $(D_0^{-t})^a$. Take $\delta_0$ small enough that this change stays a positive distance from $\Gamma_0$.

Uniformity below means common upper bounds on the changing boundary lengths, common positive chart and tubular radii, common positive lower and finite upper bounds on the absolute values of chart derivatives, and a common positive distance between each changing boundary and its fixed cut. For simultaneous comparisons, the regions in which the connections are computed have a common positive distance from one another and from the root disks.

\begin{lemma}[Small normal displacements]\label{lem:collar}
For $0<\delta<\delta_0$, sample the colors once and close the selected hole in that sample. There is $C<\infty$, uniform under the stated bounds, such that
\begin{equation}\label{eq:collar}
 \begin{aligned}
 \limsup_{a\downarrow0}\Prob_a
   (S_{K^{+\delta}}^{a,\Gamma}\ne S_K^{a,\Gamma})&\le C\delta,\\
 \limsup_{a\downarrow0}
   \|\nu_{K^{+\delta}}^{a,\Gamma}-\nu_K^{a,\Gamma}\|_{\var}&\le C\delta.
 \end{aligned}
\end{equation}
The same bounds hold for any intermediate forced cell set $J_a$ satisfying
$K^a\subseteq J_a\subseteq(K^{+\delta})^a$. This includes $J_a=J^a$ for any closed set $K\subseteq J\subseteq K^{+\delta}$. The same assertions hold for the outer records when $D_0$ is replaced by $D_0^{-\delta}$, or by any allowed cell set $W_a$ with $(D_0^{-\delta})^a\subseteq W_a\subseteq D_0^a$.
\end{lemma}

\begin{proof}
The coupled frontier colors agree. If their partitions differ, the construction of Lemma~\ref{lem:tails} gives two open frontier ports, a simple open path between them for the smaller hole, and a closed crosscut separating them for the larger hole. This crosscut visits the changed strip. Its portions before the first and after the last visit to $(K^{+\delta})^a$ are disjoint sampled closed paths from that strip to the frontier.

Join their attachment points to forced cells of $K^a$ by inward normal segments with one-cell endpoint adjustments, and join the inner ends within $K^a$. The segments have length $O(\delta+a)=O(\delta)$ for sufficiently small $a/\delta$. Removing redundant pieces gives a simple separating crosscut with the original frontier endpoints, as in Lemma~\ref{lem:stripwitness}. The open path must meet a short segment, since it cannot enter the forced cells or cross a sampled closed path. Attachments within $O(\delta)$ are handled in one enlarged box, as in Figure~\ref{fig:sampled-strip-witness}.

Before sampling, cover $\partial K$ by at most $C\operatorname{length}(\partial K)/\delta$ boxes of diameter $C\delta$, centered at points $x_{\mathsf B}\in\partial K$. Enlarge them by a fixed factor. One box $\mathsf B$ then contains the normal segment met by the open path and the adjacent attachment of the closed path. Follow the open path up to its first visit to $\mathsf B$ and after its last visit, reversing the first portion. Follow the selected closed path from its last visit to $\mathsf B$. These are two open branches and one closed branch from $\mathsf B$ to the frontier, all sampled and pairwise disjoint.

Choose $\rho_{\mathrm{loc}}>0$ smaller than the chart and tubular radii and the distance from $K$ to $\Gamma$. Decrease $\delta_0$ so that every enlarged box satisfies $\mathsf B\subset B(x_{\mathsf B},\rho_{\mathrm{loc}}/2)$. Stop each branch at its first exit from $B(x_{\mathsf B},\rho_{\mathrm{loc}})$. The frontier endpoints lie outside this disk. We obtain three sampled arms on the exterior side of $K^a$, from scale $\delta$ to the fixed outer radius $\rho_{\mathrm{loc}}$. Let $A_{\mathsf B}^a$ denote this arm event. The first and last visits to $\mathsf B$ ensure that later returns through the collar do not remove these arms.

Take $a\downarrow0$ at fixed $\delta,\rho_{\mathrm{loc}}$, then use the boundary chart to send the exterior side to the upper half-plane. This is the comparison of subsection~\ref{subsec:strip-measure}; the relevant arm definitions, convergence, and conformal transport are also given in \cite[Definition~4.5, Lemma~4.18, and Theorem~9.5 with the following discussion]{CCK}. The chart derivative bounds compare the two image scales with $\delta,\rho_{\mathrm{loc}}$. The half-plane three-arm estimate gives
\[
 \limsup_{a\downarrow0}\Prob_a(A_{\mathsf B}^a)\le C(\delta/\rho_{\mathrm{loc}})^2;
\]
see \cite[Propositions~17 and~19, Section~4.6, and Theorem~24(2)]{Nolin}. This bound allows any order of the two open arms and one closed arm. A union bound over the deterministic boxes yields
\begin{equation}
 \limsup_{a\downarrow0}\Prob_a
   (S_{K^{+\delta}}^{a,\Gamma}\ne S_K^{a,\Gamma})
 \le C\frac{\operatorname{length}(\partial K)}\delta
          \left(\frac{\delta}{\rho_{\mathrm{loc}}}\right)^2\le C'\delta.
\end{equation}
The coupling inequality of subsection~\ref{subsec:records} gives the variation bound.

Closing additional cells only splits open connectivity classes. If the two extreme records agree, every intermediate forced cell set therefore has that same record. The bound therefore holds for every intermediate \(J_a\).

For the outer record, the forced side is the closed exterior of $D_0$. The two sampled closed paths run towards the interior cut $\Gamma_0$; join their other ends through the closed exterior. All three sampled arms now lie on the interior side of $\partial D_0$. Boundary charts sending that side to the upper half-plane give the same estimate, with $\operatorname{length}(\partial D_0)$ in place of $\operatorname{length}(\partial K)$. The same nesting argument treats intermediate allowed cell sets.
\end{proof}

\section{Closed circuits and finite-hole correlations}\label{sec:shield}
We transfer the limits of Section~\ref{sec:roots} to $U$ by conditioning full-plane percolation on closed circuits near its boundary components. These circuits prevent open paths between the marks from entering the holes or leaving the outer boundary. Lemma~\ref{lem:weightedroot}, applied in $\C$ with these prescribed circuits, gives the numerator of the conditional probability. The collar estimate compares this law to the forced-hole model.

Fix $D_0,U,K_1,\ldots,K_m$ as in Section~\ref{sec:density-statement}, a configuration $\mathbf z\in\mathcal C_n(U)$, and root disks as in Section~\ref{sec:roots}. Choose fixed cuts $\Gamma_j$ around the inner holes as in Section~\ref{sec:collar}. Their enclosed regions have disjoint closures and avoid all root disks. If $D_0$ is bounded, choose an additional cut $\Gamma_0$ enclosing these regions and all root disks. Its outer record is the one defined in Section~\ref{sec:collar}.

Take $\delta>0$ below all the corresponding values of $\delta_0$ from Section~\ref{sec:collar}. Using the offsets defined there, choose it small enough that the annuli
\[
 \mathcal A_{j,\delta}
 =\operatorname{int}(K_j^{+2\delta/3})\setminus K_j^{+\delta/3},
 \qquad 1\le j\le m,
\]
lie inside their fixed cuts. In the bounded case also set
\[
 \mathcal A_{0,\delta}
 =D_0^{-\delta/3}\setminus\overline{D_0^{-2\delta/3}},
\]
and require it to lie outside $\Gamma_0$. These are the \emph{inner and outer collars} used below. Their closures are pairwise disjoint, lie in $U$, and avoid the root disks.

Under the unmodified full-plane law $\Prob_a$, let $\mathsf{Circ}_{j,\delta}^a$ require a sampled closed circuit in $\mathcal A_{j,\delta}$ surrounding its inner boundary. For $j=0$, this circuit surrounds all holes and root disks. When $D_0=\C$, set $\mathsf{Circ}_{0,\delta}^a$ equal to the certain event. Put
\begin{equation}\label{eq:Cdelta}
 \mathsf{Circ}_\delta^a=\mathsf{Circ}_{0,\delta}^a\cap\bigcap_{j=1}^m\mathsf{Circ}_{j,\delta}^a.
\end{equation}
An empty intersection is the certain event. Let $\mathsf{Circ}_\delta$ be the corresponding event in the limiting full-plane configuration of subsection~\ref{subsec:positive-scale-inputs}, and let $\Prob_\C$ denote that configuration's law. The closed-circuit indicator convergence there gives
\[
 \Prob_\C(\mathsf{Circ}_\delta)=\lim_{a\downarrow0}\Prob_a(\mathsf{Circ}_\delta^a)>0.
\]
Indeed, the RSW circuit construction of subsection~\ref{subsec:interface-count} gives a positive lower bound for each fixed annulus. The disjoint annuli use independent cells for sufficiently small mesh. These lower bounds may depend on $\delta$, which stays fixed during the mesh limit.

\begin{lemma}[Conditional law between closed circuits]\label{lem:mixture}
On $\mathsf{Circ}_\delta^a$, one can select one surrounding closed circuit in each collar so that, conditional on the selected circuits, the remaining cells are independent, each open with probability $1/2$. Here the remaining cells lie strictly outside every inner circuit and strictly inside the outer circuit when present. Let $J_j^a$ consist of the cells on the selected inner circuit and all cells enclosed by it. For all sufficiently small $a$,
\begin{equation}\label{eq:sandwich}
 K_j^a\subseteq J_j^a\subseteq(K_j^{+\delta})^a.
\end{equation}
If an outer circuit is present, let $V_\delta^a$ be the cells strictly inside it. Then
$(D_0^{-\delta})^a\subseteq V_\delta^a\subseteq D_0^a$.
In the plane case $V_\delta^a$ is the full lattice. Filling the $J_j^a$ and the complement of $V_\delta^a$ closed preserves all open connections among the marks. For observations in the remaining region, the conditional law is thus a \emph{mixture}: first sample the circuits, then sample independent colors in that region.

Let $\E_\C^a$ denote expectation over full-plane colors and the independent cluster signs of Section~\ref{sec:density-statement}. Then
\begin{equation}\label{eq:shieldbound}
 \limsup_{a\downarrow0}
 \left|\E_U^a\prod_i\Phi_a(z_i^a)
 -\E_\C^a\left[\prod_i\Phi_a(z_i^a)\mid \mathsf{Circ}_\delta^a\right]\right|
 \le C\delta.
\end{equation}
The constant is uniform for bounded numbers of marks and boundary components, the geometric bounds of Section~\ref{sec:collar}, and root disks with a common positive lower bound on their radii.
\end{lemma}

\begin{proof}
We use the circuit exploration in the proof of \cite[Lemma~2.1]{Camia}, with the colors interchanged. Fix a deterministic order of the cells in each collar. For an inner collar, use the cells on its inner side that share an edge with a collar cell as open starting cells for the search only. They lie outside the random collar; their sampled colors are not changed. Reveal, in the fixed order, the unrevealed collar neighbors of the starting cells and of open cells already reached from them. Add each revealed open cell to this reached set; record a revealed closed cell without crossing it. Stop when all such neighbors have been revealed or the reached set meets the outer boundary of the collar.

On $\mathsf{Circ}_{j,\delta}^a$, a closed circuit blocks the second outcome. The revealed closed boundary contains a surrounding circuit. Select the circuit facing the starting cells, resolving contacts by the fixed cell order. The exploration reveals no cell strictly beyond it. For the outer collar, start instead from its adjacent cells on the outer side and explore inward. This selects a surrounding closed circuit without revealing cells on its inner side.

The \emph{transcript} records the revealed cells, their colors and order, and the selected circuits. Each next revealed cell is determined by earlier revealed colors. The event specifying a transcript therefore constrains only those cells, as in subsection~\ref{subsec:frontier-exploration}. A successful transcript certifies the corresponding closed-circuit event. Conditional on all successful transcripts, the cells between the selected circuits remain independent, each open with probability $1/2$. Each successful transcript already certifies $\mathsf{Circ}_\delta^a$ when all collars have been explored. Averaging over the transcripts compatible with given circuits proves the asserted conditional law.

The inner closed circuits separate the marks from the regions they enclose, and the outer circuit, when present, separates the marks from its exterior. Filling those regions closed therefore preserves the marked partition. The gaps of width $\delta/3$ between the collars and the deterministic extreme boundaries give the exact cell inclusions \eqref{eq:sandwich} and the stated inclusion for $V_\delta^a$, once $a$ is sufficiently small. Assigning independent cluster signs then gives the same sign-averaged marked products as in this filled model.

Fix the selected circuits and generate a fresh, unconditioned product configuration. Close their filled sets in this fresh sample. This realizes the conditional law between the circuits just proved. In the same sample, also form the original model in $U$ and the deterministic models with inner holes $K_j^{+\delta}$ and outer domain $D_0^{-\delta}$. Let $D_j^a$ be the event that the two deterministic extreme records at $\Gamma_j$ differ. The index $j=0$ is included only in the bounded case. By \eqref{eq:sandwich} and Lemma~\ref{lem:collar}, any intermediate record can differ only on $D_j^a$, and
\[
 \limsup_{a\downarrow0}\sum_j\Prob_a(D_j^a)\le C\delta.
\]
If none of these discrepancies occurs, using the same colors in the remaining region gives the same marked partition in the two models.

Write $\E_{\rm circ}^a$ for expectation in the filled model with this fixed circuit collection, including its independent cluster signs. For $n=0$ both products have expectation one, and for odd $n$ both expectations vanish. For even $n\ge2$, the sign average in either model is the parity indicator of \eqref{eq:parity}. It can be nonzero only on the local arm event $A^a$ of \eqref{eq:arms}. Each $D_j^a$ uses cells outside the root disks and is independent of $A^a$. Hence
\begin{equation}\label{eq:rootnorm}
 \left|\E_U^a\prod_i\Phi_a(z_i^a)
       -\E_{\rm circ}^a\prod_i\Phi_a(z_i^a)\right|
 \le
 \left(\pi_a^{-n}\prod_i\Prob_a(A_i^a)\right)
 \sum_j\Prob_a(D_j^a).
\end{equation}
The first factor converges to $\prod_i d_i^{-5/48}$ by \eqref{eq:density-onearm}. For any family $\mathcal P$ without singleton blocks, its indicator in either model likewise implies $A^a$. A difference of the indicators requires one of the same $D_j^a$, since the full partitions coincide otherwise. Thus \eqref{eq:rootnorm} also bounds the difference of the normalized probabilities for $\mathcal P$. The bound is independent of the selected circuits. Averaging over their conditional distribution and taking the upper mesh limit proves \eqref{eq:shieldbound} and its exact-partition version.
\end{proof}

\begin{remark}[Dependence on the circuit probability]
The comparison \eqref{eq:rootnorm} is uniform for every selected circuit collection. Averaging it preserves the same bound, so \eqref{eq:shieldbound} contains no factor $\Prob_a(\mathsf{Circ}_\delta^a)^{-1}$. This probability is used below only at fixed positive $\delta$, when both the conditional numerator and denominator have limits.
\end{remark}

\subsection{Existence of the finite-hole correlations}
At fixed $\delta>0$, Lemma~\ref{lem:weightedroot} applies to the circuit event \eqref{eq:Cdelta}. The sign identity \eqref{eq:parity} and the positive limit of its probability give
\begin{equation}\label{eq:Mdelta}
 M_\delta(\mathbf z):=
 \lim_{a\downarrow0}\E_\C^a\left[\prod_i\Phi_a(z_i^a)\mid \mathsf{Circ}_\delta^a\right]
 =\frac{G_{\C,n}[\mathsf{Circ}_\delta](\mathbf z)}{\Prob_\C(\mathsf{Circ}_\delta)}.
\end{equation}
By \eqref{eq:shieldbound}, the upper and lower mesh limits of the original correlation differ by at most $2C\delta$. Letting $\delta\downarrow0$ proves its convergence and
\begin{equation}\label{eq:approx}
 |G_{U,n}(\mathbf z)-M_\delta(\mathbf z)|\le C\delta.
\end{equation}
In particular, write $H_{\C,\lambda}[\mathsf{Circ}_\delta]$ for the fixed-root limit with $P_\lambda^a\cap \mathsf{Circ}_\delta^a$ in Lemma~\ref{lem:weightedroot}. Applying the preceding comparison to $\{\lambda\}$ gives existence of $H_{U,\lambda}$ by the same oscillation bound and
\begin{equation}\label{eq:exact-collar}
 \left|H_{U,\lambda}(\mathbf z)
 -\frac{H_{\C,\lambda}[\mathsf{Circ}_\delta](\mathbf z)}{\Prob_\C(\mathsf{Circ}_\delta)}\right|
 \le C\delta .
\end{equation}
The mesh limit precedes the limit of vanishing collar width. Summing over the even-block partitions gives \eqref{eq:exact-density-limit}.

On each compact subset of $\mathcal C_n(U)$, choose one common positive radius for the root disks. The bound \eqref{eq:basicbound} is then uniform over that subset and all sufficiently small meshes. It proves local boundedness and local integrability of $G_{U,n}$. It also permits passage of the limit through the integral against any smooth function with compact support in $\mathcal C_n(U)$, as in Section~\ref{sec:density-statement}. The argument applies to every fixed finite number of holes.

\section{Conformal covariance without filling the holes}\label{sec:cov}
We prove the covariance formula \eqref{eq:covariance} using the closed-circuit events of Section~\ref{sec:shield}. Let $f:U\to U'$ satisfy the hypotheses of Theorem~\ref{thm:density-admissibility}: it is a conformal bijection extending holomorphically across each boundary component with nonzero derivative. First take both domains bounded, or both unbounded with $f(\infty)=\infty$ in the charts of Section~\ref{sec:density-statement}. Other changes of chart are treated in Section~\ref{sec:infinity}.

Fix the marks and a sufficiently small collar width $\delta>0$. Use $\mathsf{Circ}_\delta^a$ and $\mathsf{Circ}_\delta$ from \eqref{eq:Cdelta}. Define $f\mathsf{Circ}_\delta$ by requiring a closed circuit separating the two boundaries of each image annulus $f(\mathcal A_{j,\delta})$. Write $(f\mathsf{Circ}_\delta)^a$ for the corresponding event on the target lattice. The boundary extension of $f$ places these annuli in collars of width at most $c_f\delta$, for a constant $c_f$ independent of $\delta$. Boundary components may be permuted.

The following lemma supplies the locality needed to use \eqref{eq:restricted-record-covariance}. All probabilities in its statement are full-plane probabilities.

\begin{lemma}[Transport of the wired partition behind closed circuits]\label{lem:shielded-restriction}
Let \(\boldsymbol W=(W_i)_{i=1}^n\) be disks or conformal images of disks whose closures are pairwise disjoint, compactly contained in \(U\), and disjoint from the collar annuli. They lie on the side of each collar containing the marks. At mesh \(a\), let \(\Pi_{\boldsymbol W}^a\) be the partition obtained by filling these targets open in the plane. For any family \(\mathcal P\) of partitions write \(W(\boldsymbol W)=\{\Pi_{\boldsymbol W}\in\mathcal P\}\) for the limiting wired event. Then the following joint probabilities exist and obey
\begin{equation}\label{eq:shielded-positive-transport}
 \Prob_\C(\mathsf{Circ}_\delta\cap W(\boldsymbol W))
 =\Prob_\C(f\mathsf{Circ}_\delta\cap W(f\boldsymbol W)).
\end{equation}
The probability used to remove the conditioning also satisfies
\begin{equation}\label{eq:shielded-circuit-mass}
 \Prob_\C(\mathsf{Circ}_\delta)=\Prob_\C(f\mathsf{Circ}_\delta)>0 .
\end{equation}
\end{lemma}

\begin{proof}
At positive target radii, subsection~\ref{subsec:positive-scale-inputs} gives joint convergence of the wired graph and the circuit indicators. We show that their intersection can be read from the restricted configuration in \(U\). At mesh \(a\), on \(\mathsf{Circ}_\delta^a\), a closed circuit separates every target from each inner boundary and, when present, from the outer boundary. An open cluster meeting a target cannot cross one of these circuits. Every path in such a cluster stays a positive distance from \(\partial U\), bounded below by the minimum clearance of the annuli and targets, up to a cell diameter. This remains true after wiring the targets. It suffices to recognize the edges of the original-cluster graph of subsection~\ref{subsec:positive-scale-inputs}, then take the connected components of its finite label set.

\emph{Clusters in overlapping windows.}
A window is an open square compactly contained in \(U\); we also allow its image under \(f\). Its clusters are computed from paths within that window. For any positive diameter cutoff chosen at a continuity value, the clusters above the cutoff form a finite list, and their lattice versions can be matched in Hausdorff distance with error tending to zero in probability \cite[Theorem~7.1]{CCK}. One may choose cutoffs decreasing to zero: in each realization there are at most countably many cluster diameters, so almost every cutoff avoids them almost surely. The construction in \cite[proof of Theorem~9.6, following Theorem~9.5]{CCK} reads the window clusters from the loop and quad records in a slightly larger neighborhood and transports that construction under a map conformal across the closed window. Use the same ambient configuration for all windows and their overlaps. For a countable family of windows and cutoffs, successive subsequences and a diagonal choice give almost sure matching in each fixed finite list. All comparisons below can be made on such a subsequence of any initial mesh sequence.

For \(D_*\Subset D\) two windows, a lattice cluster in \(D_*\) lies in one cluster of \(D\). We prove that a limiting cluster of positive diameter in \(D_*\) still determines a unique such parent. Fix a compact set \(J\Subset D\), a lower diameter bound \(l>0\), and \(r<\min(l,\dist(J,\partial D))/10\). If two distinct clusters of diameter at least \(l\) approach the same square of side \(u\ll r\) meeting \(J\), each sends an open path from an enlargement of the square to distance \(r\). In the buffered annulus choose one crossing from each cluster and cut along the two crossings. In each of the two intervening quadrilaterals an open connection between the crossing sides would join the clusters inside \(D\). Planar duality supplies a closed crossing between the inner and outer boundaries in each quadrilateral. Thus four alternating arms cross the annulus. Fixed changes of the inner and outer radii absorb the cell widths. For a common point of two limiting clusters, Hausdorff matching gives the discrete event in the enlarged square for all sufficiently fine meshes. By \eqref{eq:arm4} its probability is at most \(C_r u^p\) for any fixed \(1<p<5/4\). Cover \(J\) by \(O_J(u^{-2})\) squares. The expected sum of their diameter costs of order \(s\), restricted to squares containing such a common point, is \(O_{J,r}(u^{s-2+p})\). Summing over dyadic \(u\) gives almost surely zero \(s\)-dimensional Hausdorff measure for the intersection whenever \(s>2-p\). Exhausting \(J\) and the positive diameter cutoffs bounds every such interior intersection in dimension by \(2-p<1\).

A limiting overlap cluster is compact and connected. Its projection onto the line joining two of its points contains the intervening interval, so positive diameter gives Hausdorff dimension at least one. Its discrete parents have at least its diameter in the limit. After matching the finite lists, any subsequential parent contains the entire overlap cluster. Two different parents would contradict the intersection bound in the interior of \(D\). Existence follows from the finite list, and uniqueness forces the discrete parent to have the same matched index eventually. The parent can therefore be read by containment, a measurable test on compact sets. A conformal map across the windows preserves containment, positive diameter and the parent relation.

\emph{Recovering a connection.}
Use a countable collection of rational grid squares with closure in \(U\). Join a cluster in one window to a cluster in another when a positive-diameter cluster of a smaller window compactly contained in their overlap has these two parents. Accept an edge \(ij\) when a finite chain of these joins begins at a cluster hitting the interior of \(W_i\) and ends at one hitting the interior of \(W_j\). A single window cluster may witness both hits. These are countable unions of finite tests on the restricted configuration. A chain certifies the lattice connection for all sufficiently fine meshes on the matching subsequence: a point in either target interior persists under Hausdorff approximation, and the matching overlap cluster joins the two discrete parents at each link.

Conversely, first erode both targets by a fixed positive amount. Their separation and their clearance inside the original targets are then positive. Consider a lattice path between them on the circuit event within a fixed large box. Choose a rational grid spacing \(l\) less than one hundredth of the separation, the clearance and the boundary buffer. Starting at the first endpoint, cut the path whenever it first reaches maximum-norm displacement \(l\) from the preceding cut. Combine a final shorter segment with its predecessor. For \(a\ll l\), each piece has diameter at least \(l\) and fits inside a grid square of side \(8l\) with a margin of order \(l\). Two consecutive piece squares fit with positive margin in a grid square of side \(32l\). Take these latter squares as the successive windows. Each intervening piece square is compactly contained in both neighboring windows and carries the piece between their parents. The first and last windows contain the eroded endpoints; an individual piece can equally be treated in a single window. All the windows used have closure in \(U\).

There are only finitely many grid windows in this box at spacing \(l\). Choose a common continuity cutoff between \(l/3\) and \(l/2\) in these windows. Although the number of steps of a lattice path may grow with the mesh, the graph of window clusters above the cutoff has eventually bounded size along the matching subsequence. Delete cycles from its witnessing walk. If paths occur along infinitely many meshes, there is a further subsequence with a fixed finite list of window clusters, overlap clusters and parent indices. Each overlap witness has limiting diameter at least \(l\), so uniqueness of parents passes every link to the limit. Compactness puts the limiting endpoints in the closures of the eroded targets, hence in the original interiors. This constructs an accepted chain. By \eqref{eq:smooth-target-continuity} the probability of losing an edge upon erosion tends to zero. A finite union bound covers all pairs of targets.

If \(U\) is unbounded, take the box to contain \(B(0,R_0)\) with all the targets and collars inside that disk. A path needed outside \(B(0,R)\), \(R>2R_0\), requires an arm from \(B(0,R_0)\) to \(\partial B(0,R)\). Disjoint fixed-ratio annuli and RSW bound its probability by a quantity tending to zero with \(R\), uniformly in fine mesh. The same cutoff works in the image by exhaustion, since \(f(\infty)=\infty\) in this chart. This proves the chain criterion for the unrestricted edge on the circuit event.

For transport use the countable square systems in both domains, adjoining the inverse images of the target system to the source system and the images of the source system to the target system. The sufficiency argument applies to every such window and the converse already holds on the original square grids. Hence applying \(f\) gives the same chain criterion in the two domains. The circuit events themselves are read by the absence of an open radial crossing in the respective annuli. Equation~\eqref{eq:restricted-record-covariance} now gives \eqref{eq:shielded-positive-transport} with all labels read jointly. It also gives equality of the two circuit probabilities, which are positive by the fixed-annulus RSW bound and independence in the disjoint collars.
\end{proof}

We now remove the neighborhoods of the roots. Put $x=5/48$ and let $h(u)$ be the round annular probability of Lemma~\ref{lem:round-arm-ratio}. Fix a family $\mathcal P$ of partitions without singleton blocks. For the full-plane root event $F^a=\bigcup_{\lambda\in\mathcal P}P_\lambda^a$, write $H_\mathcal P[\mathsf{Circ}]=\sum_{\lambda\in\mathcal P} H_{\C,\lambda}[\mathsf{Circ}]$, with the root locations understood. Here $\mathsf{Circ}$ is the prescribed collection of collar circuits, kept at fixed positive width. For small $u_i>0$ let $W_{\mathbf u}$ be the event that the partition after wiring $B(z_i,u_i)$ belongs to $\mathcal P$.

Fix disjoint round root disks of radii $d_i$ as in Lemma~\ref{lem:weightedroot}. A wired partition without singletons requires each filled disk to reach outside its own root disk. Up to one-cell contacts this gives the unmodified annular arm from $u_i$ to $d_i$: take the path after its last visit to the filled disk before the first exit. Equivalently one may start this annular arm at an open exterior neighbor of the filled set. Its mesh limit is $\alpha(u_i,d_i)$ by the buffered annular comparison. Denote the intersection of these arms by $E_{\mathbf u}$. Thus at positive scales
\begin{equation}\label{eq:cutidentity}
 \Prob_\C(\mathsf{Circ}\cap W_{\mathbf u})=
 \Prob_\C(\mathsf{Circ}\cap W_{\mathbf u}\mid E_{\mathbf u})\prod_i\alpha(u_i,d_i).
\end{equation}
We claim that the exact normalization is
\begin{equation}\label{eq:root-positive-ratio}
 H_\mathcal P[\mathsf{Circ}](\mathbf z)=
 \lim_{\max_i u_i\downarrow0}
 \frac{\Prob_\C(\mathsf{Circ}\cap W_{\mathbf u})}{\prod_i h(u_i)} .
\end{equation}
For $\max_i u_i<t/2$, under $E_{\mathbf u}$ or $A^a$, the open circuits $O_i(t)$ of Lemma~\ref{lem:weightedroot} attach the incoming arms to every wired continuation. On their intersection $W_{\mathbf u}$ and the wired test at radius $t$ agree under $E_{\mathbf u}$, and the latter test and $F^a$ agree under $A^a$. By Harris--FKG the two circuit failure bounds are each at most $b(t)$ after the mesh limit. At fixed $t$ the product of the local round couplings compares the exterior test at $t$ under the two conditionings, with error tending to zero as $\max_i u_i\downarrow0$. Hence the conditional probability tends to the limit of $\Prob_a(F^a\cap\mathsf{Circ}^a\mid A^a)$, by first removing $\mathbf u$ and then $t$. Finally $\alpha(u_i,d_i)/h(u_i)\to d_i^{-x}$ by \eqref{eq:annular-ratio}. Multiplying gives precisely the fixed-root normalization in Lemma~\ref{lem:weightedroot}. The radii may tend to zero independently in \eqref{eq:root-positive-ratio}.

For the transport, fix a partition $\lambda$ without singletons and take $\mathcal P=\uparrow\!\lambda$, the family of all coarsenings of $\lambda$. Its wired event requires all labels in each specified block to be connected and allows different blocks to merge. Enlarging any of the wired sets preserves this event. For $\mathbf B_u=(B(z_i,u))_i$, write $W(\mathbf B_u)$ for this test. Lemma~\ref{lem:shielded-restriction} gives
\begin{equation}\label{eq:root-conditional-transport}
 \Prob_\C(\mathsf{Circ}_\delta\cap W(\mathbf B_u))
   =\Prob_\C(f\mathsf{Circ}_\delta\cap W(f\mathbf B_u)).
\end{equation}
Put $s_i=|f'(z_i)|$. For every $0<\varepsilon<\min_i s_i$, and all sufficiently small $u$,
\begin{equation}\label{eq:distort}
 B(f(z_i),(s_i-\varepsilon)u)\subset f(B(z_i,u))
                  \subset B(f(z_i),(s_i+\varepsilon)u).
\end{equation}
Use these inclusions in the same target configuration on the right of \eqref{eq:root-conditional-transport}. Divide the resulting inequalities by $h(u)^n$. Equations~\eqref{eq:root-positive-ratio} and \eqref{eq:annular-ratio} give
\[
 H_{\uparrow\!\lambda}[f\mathsf{Circ}_\delta](f\mathbf z)\prod_i(s_i-\varepsilon)^x
 \le H_{\uparrow\!\lambda}[\mathsf{Circ}_\delta](\mathbf z)
 \le H_{\uparrow\!\lambda}[f\mathsf{Circ}_\delta](f\mathbf z)\prod_i(s_i+\varepsilon)^x .
\]
Let $\varepsilon\downarrow0$. Every strictly coarser partition still has no singleton blocks. Starting with the one-block partition and subtracting the masses of strict coarsenings gives, for each exact partition,
\begin{equation}\label{eq:weightedcov}
 H_{\C,\lambda}[f\mathsf{Circ}_\delta](f\mathbf z)
 =\prod_i |f'(z_i)|^{-x} H_{\C,\lambda}[\mathsf{Circ}_\delta](\mathbf z).
\end{equation}
All subtractions are finite. The proof also covers partitions of an odd number of marks, such as a single block of three.

Divide \eqref{eq:weightedcov} by the common positive circuit probability of Lemma~\ref{lem:shielded-restriction}. On the source side apply \eqref{eq:exact-collar}. On the target side the transported circuits lie within $c_f\delta$ of their respective analytic boundaries. Their closed fillings obey the corresponding intermediate-set bounds, so Lemmas~\ref{lem:collar} and~\ref{lem:mixture} give the target error $O_f(\delta)$ for each exact partition. Sending $\delta\downarrow0$ gives the covariance of $H_{U,\lambda}$. Its even-block sum gives \eqref{eq:covariance}. For the empty partition the assertion is the identity $1=1$.

\begin{corollary}[Plane two-point normalization]\label{cor:plane-pair}
For $z\ne w$, $G_{\C,2}(z,w)=C_\Phi|z-w|^{-5/24}$, with
$0<C_\Phi=G_{\C,2}(0,1)<\infty$ in the normalization \eqref{eq:field}.
\end{corollary}
\begin{proof}
Apply covariance to the similarity $v\mapsto z+(w-z)v$. The upper bound is \eqref{eq:basicbound}. For strict positivity choose $0<d<1/8$ and require both roots $0^a,1^a$ to reach radius $d$. Around each root require an open circuit in the annulus of radii $d/2$ and $3d/4$. Require also a horizontal open crossing of the rectangle $[0,1]\times[-d/4,d/4]$. The two short sides lie inside the respective circuits, so the crossing meets both circuits, as do the two root arms. All five events are increasing. RSW bounds the probabilities of the circuits and the rectangle crossing below by positive constants depending only on $d$. Harris--FKG thus bounds the connection probability below by $c(d)$ times the product of the two root-arm probabilities. Divide by $\pi_a^2$ and use \eqref{eq:density-onearm}.
\end{proof}

\section{Exact conditioning and the uniform completion bound}\label{sec:completion}
We now prove the conditioning identity and the exterior bound in Theorem~\ref{thm:density-admissibility}. We use the model and exterior functional defined in Section~\ref{sec:density-statement}.

Let $K^a$ be a finite set of cells sampled in $D_0^a$, and let $N_a=|K^a|$ be their number. Write $\E_{D_0;K^a}^a$ for expectation after forcing these cells closed, leaving the other colors independent and fair, and assigning independent signs to the resulting open clusters. Exact conditioning gives
\begin{equation}\label{eq:density-forcing}
 \E_{D_0}^a\left[2^{N_a}\one_{\{K^a\text{ closed}\}}\prod_i\Phi_a(z_i^a)\right]
 =\E_{D_0;K^a}^a\prod_i\Phi_a(z_i^a).
\end{equation}
Indeed, the closing event has probability $2^{-N_a}$. Conditional on it, all other sampled colors remain independent, and the conditional law of the cluster signs is exactly the law just specified.

For the fixed geometric holes of Section~\ref{sec:density-statement}, take $K^a=\bigcup_{j=1}^mK_j^a$. The right side is then $\E_U^a\prod_i\Phi_a(z_i^a)$, whose mesh limit exists by Section~\ref{sec:shield}. For disjoint cell sets the closing factors multiply exactly. The same identity holds with previously closed holes retained, provided $K^a$ contains only cells that were still sampled. These identities hold before any limit is taken.

For the exterior bound, use the source regions $V_j$, record spaces $S_a(V_j)$, and probabilities $p_{\mathbf z}^a(\mathbf s)$ of Section~\ref{sec:density-statement}. Choose disjoint closed root disks $\overline{B(z_i,d_i)}$ in $U$, outside all source closures. For even $n\ge2$, the event defining $p_{\mathbf z}^a(\mathbf s)$ requires each mark to connect to another mark outside its root disk. It therefore requires all the independent local arms $A_i^a$ from \eqref{eq:arms}, for every record tuple $\mathbf s$. Thus
\begin{equation}\label{eq:normfactor}
 \begin{aligned}
 0\le\pi_a^{-n}p_{\mathbf z}^a(\mathbf s)
 &\le C_a:=\pi_a^{-n}\prod_i\Prob_a(A_i^a),\\
 \limsup_{a\downarrow0}C_a&\le\prod_i d_i^{-5/48}.
 \end{aligned}
\end{equation}
The second line is \eqref{eq:density-onearm}. The bound is independent of the records and of the holes inside the fixed source regions. For a completion testing any family of exact partitions without singletons the same implication gives \eqref{eq:normfactor}, also for odd $n$. For $n=0$, the completion probability is one; for odd $n$, it is zero.

On the compact support of $\psi$, choose a common positive radius for all root disks. The full-plane arm probability for a disk centered at a lattice vertex is independent of that vertex. Together with the circle comparison in Section~\ref{sec:roots}, this bounds $C_a$ uniformly in the marks for all sufficiently small meshes. The finite-sum definition of $\mathcal J_\psi^a$ and the triangle inequality give, for arbitrary complex rows $v_j$,
\begin{equation}\label{eq:multilin}
 \begin{aligned}
 |\mathcal J_\psi^a(v_1,\ldots,v_k)|
 &\le\sum_{\mathbf s}|g_\psi^a(\mathbf s)|\prod_{j=1}^k|v_j(s_j)|\\
 &\le C\|\psi\|_{L^1}\prod_{j=1}^k\|v_j\|_{\var}.
 \end{aligned}
\end{equation}
The last line of \eqref{eq:multilin} gives the completion bound \eqref{eq:density-completion}. On a fixed compact support $K$, one also has $\|\psi\|_{L^1}\le |K|\sup_K|\psi|$, where $|K|$ denotes its product area. The additional-hole laws $\nu_H$ and differences $\nu_H-\nu_\varnothing$ from Section~\ref{sec:density-statement} have variation norms one and at most two, respectively, so the same estimate applies to them.

\section{Infinity and angular averages at fixed radii}\label{sec:infinity}
This section completes the covariance proof for the spherical chart convention of Section~\ref{sec:density-statement}. It also establishes the mesh limits of density observations averaged over ellipse orientations, at fixed positive radii.

\subsection{Truncation and changes of chart}
For a domain $V$ of Section~\ref{sec:density-statement}, write
\[
 G^a_{V,n}(\mathbf z)=\E_V^a\prod_{i=1}^n\Phi_a(z_i^a).
\]
For the truncation estimates, take any $n\ge2$ and any family of partitions without singleton blocks. The formulas below are written for the density sum and apply term by term to the normalized exact-partition probabilities. The empty partition has mass one. For $0<s<t$, let $\alpha_1(s,t)$ be the mesh limit of the full-plane probability of an open path confined to $B(0,t)\setminus\overline{B(0,s)}$ and joining its two boundary circles. This limit exists by \cite[Section~2.4, Lemma~2.9]{GPS}; translation of the annulus does not change it, by subsection~\ref{subsec:positive-scale-inputs}. The RSW bounds of subsection~\ref{subsec:interface-count} give a uniform positive probability of a closed circuit in each of a family of disjoint annuli with fixed radius ratio. An open arm requires all these circuits to be absent. Independence therefore gives constants $C<\infty$ and $\kappa>0$ such that
\[
 \alpha_1(s,t)\le C(s/t)^\kappa.
\]

Take $D_0=\C$, and choose $R$ so that $B(0,R)$ contains all holes and closed root disks. For $L>4R$, put $U_L=B(0,L)\setminus\bigcup_jK_j$. Its lattice model samples $B(0,L)^a$, keeps the forced cells $K_j^a$, and closes all cells outside $B(0,L)^a$, as in Section~\ref{sec:density-statement}. Couple it with the model in $U$ by using the same original colors.

A changed connection between marks requires an open path reaching the newly closed cells near $\partial B(0,L)$. This path contains an open arm from radius $2R$ to radius $L$. A discrepancy of the parity indicators, or of the indicators of any fixed family of partitions without singleton blocks, requires all local root arms as well. The annular event uses cells outside the root disks, so independence and \eqref{eq:density-onearm} give
\begin{equation}\label{eq:infinity}
 \limsup_{a\downarrow0}
 |G^a_{U,n}(\mathbf z)-G^a_{U_L,n}(\mathbf z)|
 \le C\alpha_1(2R,L)\longrightarrow0\quad(L\to\infty).
\end{equation}
Here $C$ depends only on the fixed root disks. The same bound holds for any further closing of cells that leaves every cell of $B(0,L)^a$ unchanged. Compare the large-box argument in \cite[proof of Theorem~7.1, p.~32]{CCK}.

We also need to remove a small neighborhood of a finite point. Fix $p\in U$ distinct from the marks. After shrinking the root disks if necessary, choose $d>0$ so that $\overline{B(p,d)}\subset U$ is disjoint from them. Let $0<r<d/4$, and let $H\subset B(p,r)$ be an additional compact Jordan hole with analytic boundary. A changed marked connection must meet $H^a$ and leave $B(p,d)$. The same independent-arm argument gives
\[
 \limsup_{a\downarrow0}
 |G^a_{U,n}(\mathbf z)-G^a_{U\setminus H,n}(\mathbf z)|
 \le C\alpha_1(2r,d)\longrightarrow0\quad(r\downarrow0),
\]
uniformly over such $H$. This comparison also holds for bounded $D_0$.

Now let $f$ be a spherical conformal map as in Section~\ref{sec:density-statement}, with source and target marks finite in the chosen charts. If a finite point $p$ satisfies $f(p)=\infty$, delete a small closed disk about $p$. If the source contains infinity, also truncate it at a large circle. The remaining source domain and its image are bounded domains with analytic boundaries, so Section~\ref{sec:cov} applies. In the image, the removed regions lie either in disks shrinking to nonmarked finite points or outside disks whose radii tend to infinity. This follows from the chart expressions of $f$. Take the mesh limit first, then remove these auxiliary boundaries using the two estimates above. The derivative factors at the marks are unchanged, giving exact-partition covariance and its even-block sum \eqref{eq:covariance} under the spherical convention. This justifies the finite-path convention at infinity specified in Section~\ref{sec:density-statement}.

\subsection{Density observations averaged over orientations}\label{subsec:fixed-radius-density}
Use $k$ source disks $D_j$ and rows $Q_j^a(r_j,w_j)$ as in subsection~\ref{subsec:jointlimits}, with pairwise disjoint closures contained in $U$. Keep every $r_j>0$ fixed, with each rotated ellipse inside its source disk. For $\boldsymbol\phi=(\phi_1,\ldots,\phi_k)\in[0,2\pi]^k$, set
\[
 U_{\boldsymbol\phi}
 =U\setminus\bigcup_{j=1}^kK_{r_j,e_j,\phi_j}(w_j).
\]
Let $\psi$ be as in Section~\ref{sec:density-statement}, with its marked points outside all source closures. The definition of $Q$ in subsection~\ref{subsec:angular-sources} and finite multilinearity give
\[
 \begin{aligned}
 &\mathcal J_\psi^a
   \bigl(Q_1^a(r_1,w_1),\ldots,Q_k^a(r_k,w_k)\bigr)
 =\left(\prod_{j=1}^k\frac{1}{2\pi e_jr_j^2}\right)\\
 &\quad\times\int_{[0,2\pi]^k}e^{-2i\sum_j\phi_j}
   \left[\int_{\operatorname{supp}\psi}\psi(\mathbf z)
     G^a_{U_{\boldsymbol\phi},n}(\mathbf z)\,d^{2n}\mathbf z\right]
   d\phi_1\cdots d\phi_k.
 \end{aligned}
\]
For $n=0$, omit the inner integration and take $\psi=1$, as before. By \eqref{eq:density-forcing}, $G^a_{U_{\boldsymbol\phi},n}$ is also the expectation in $U$ of $\prod_i\Phi_a(z_i^a)$ multiplied by the closing factors for these ellipses. This identity holds before any limit.

For every fixed $\boldsymbol\phi$, Section~\ref{sec:shield} gives convergence of the density correlation. A common positive radius for the root disks, all outside the source disks, makes \eqref{eq:basicbound} uniform in the angles and in the marks on the support of $\psi$. The prefactors $(2\pi e_jr_j^2)^{-1}$ are fixed and finite. Dominated convergence therefore permits both integrations through the mesh limit and proves \eqref{eq:tested-angular-limit}. Together with the bound from Section~\ref{sec:completion}, this verifies both assumptions of subsection~\ref{subsec:jointlimits} for the density observations and completes Theorem~\ref{thm:density-admissibility}.

\clearpage
\part{The finite stress hierarchy}\label{part:stress}

\section{Arbitrary finite stress insertions with density spectators}\label{sec:ward}
Density factors observed away from the ellipse centers will be called \emph{density spectators}. We construct joint limits of the angular ellipse variables, then identify them by an explicit recursion for their correlations.

\subsection{Ellipse variables and joint limits}\label{subsec:densitycompletion}
Work in the full-plane model of Section~\ref{sec:density-statement}. As in Parts~\ref{part:angular} and~\ref{part:density}, $n$ counts density marks and $m$ counts stress sources, represented at positive radii by $m$ elliptical holes. Fix integers $n,m\ge0$, source centers $\mathbf w=(w_1,\ldots,w_m)$, and density marks $\mathbf z=(z_1,\ldots,z_n)$. Choose source disks $D_j=B(c_j,d_j)$ with pairwise disjoint closures and $w_j\in B(c_j,d_j/8)$. We test the density coordinates against a smooth function $\psi$ with compact support in $\mathcal C_n(\C)$ chosen so that every density coordinate on the support lies outside all source closures. Fix $e_j\in[e_-,e_+]\subset(0,1)$ and radii $0<r_j\le c d_j$, with $c$ small enough for Section~\ref{sec:cauchy}. Write $\boldsymbol r=(r_1,\ldots,r_m)$ and $Y_a=\prod_{i=1}^n\Phi_a(z_i^a)$. We suppress the fixed $n$ and shape parameters in the notation below.

The local ellipse variable \(\tau_{a,r,e}(w)\) defined in \eqref{eq:localtau} is supported in \(B(w,2r)\) and has mean zero by \eqref{eq:forcing}. Independence on disjoint source disks gives the exact lattice identity
\begin{equation}\label{eq:disjoint-ellipse-centering}
 \E_\C^a\bigl[\tau_{a,r_1,e_1}(w_1)\tau_{a,r_2,e_2}(w_2)\bigr]
 =\E_\C^a\tau_{a,r_1,e_1}(w_1)\,
  \E_\C^a\tau_{a,r_2,e_2}(w_2)=0.
\end{equation}
This exact identity gives the vanishing stress two-point function discussed in subsection~\ref{subsec:log-stress}; the nonzero Ward action below identifies the stress normalization.

We pair distributions linearly with \(\psi\), without complex conjugation. Define the fixed-radius correlation by
\[
 \langle F_{m,\boldsymbol r}(\mathbf w),\psi\rangle
 :=\lim_{a\downarrow0}\int\psi(\mathbf z)
 \E_\C^a\left[\prod_{j=1}^m\tau_{a,r_j,e_j}(w_j)Y_a\right]
 \,d^{2n}\mathbf z.
\]
The integral is over the support of $\psi$. Section~\ref{sec:infinity} proves this limit and identifies it with
$\lim_{a\downarrow0}\mathcal J_\psi^a(Q_1^a,\ldots,Q_m^a)$, where
$Q_j^a=Q_{r_j,e_j}^{a,D_j}(w_j)$. For $n=0$, take $\psi=1$ and omit the integration. For $m=0$, the correlation is $G_{\C,n}$ from \eqref{eq:mainlimit}. The finite-mesh integrals are measurable in the centers and radii; their limits have this property.

Choose root disks $B(z_i,\rho_i)$ with pairwise disjoint closures outside the source closures, and let $A_i^a$ be the stopped arms in \eqref{eq:arms}. The normalization used in \eqref{eq:density-completion} is
\begin{equation}\label{eq:densityfactor}
 \pi_a^{-n}\prod_{i=1}^n\Prob_a(A_i^a)
 \longrightarrow\prod_{i=1}^n\rho_i^{-5/48},
\end{equation}
by \eqref{eq:density-onearm}; Section~\ref{sec:completion} supplies the exterior bound. For odd $n$ the correlation is zero, and for $n=0$ we use empty products. On fixed separated compact sets, all bounds below are uniform over $\psi$ through $\|\psi\|_{L^1}$. Constants may depend on $n,m$, the disks, the separation bounds, and $[e_-,e_+]$.

Put $\boldsymbol\epsilon=(\epsilon_1,\ldots,\epsilon_m)$. Apply \eqref{eq:multitelescope}, using \eqref{eq:allradiuscauchy} in the changed slot and \eqref{eq:rowbound} in the other slots. After taking the mesh limits at fixed radii, we obtain
\begin{equation}\label{fin:raw-cauchy}
 \left|\left\langle F_{m,\boldsymbol r}
                    -F_{m,\boldsymbol\epsilon},\psi\right\rangle\right|
 \le C\|\psi\|_{L^1}\sum_{j=1}^m\epsilon_j^{1/4},
 \qquad 0<r_j\le\epsilon_j\le cd_j.
\end{equation}
The fixed disk radii are absorbed into $C$. Comparing two radius tuples through their coordinatewise minimum proves the Cauchy property. Thus a unique joint limit $F_m$ exists, and
\begin{equation}\label{fin:raw-error}
 \left|\left\langle F_{m,\boldsymbol r}-F_m,\psi\right\rangle\right|
 \le C\|\psi\|_{L^1}\sum_{j=1}^m r_j^{1/4}.
\end{equation}
These estimates are uniform as the centers vary within the assigned disks. As in subsection~\ref{subsec:center-dependence}, a finite cover gives uniformity on every compact set of separated centers and density supports.

Use $|\boldsymbol w-\boldsymbol w'|=\max_j|w_j-w_j'|$. The center comparison \eqref{eq:modulus} gives, for sufficiently small $\epsilon>0$, $1<p<5/4$, and $0<\delta_w<c\epsilon$,
\begin{equation}\label{fin:center-modulus}
 \left|\left\langle F_m(\boldsymbol w)-F_m(\boldsymbol w'),\psi
                  \right\rangle\right|
 \le C_p\|\psi\|_{L^1}\bigl(\epsilon^{1/4}+\delta_w\epsilon^{p-3}\bigr),
 \qquad |\boldsymbol w-\boldsymbol w'|\le \delta_w.
\end{equation}
Taking $p=6/5$ and $\epsilon=\delta_w^{20/41}$ makes both terms $\delta_w^{5/41}$. The tested limit is therefore continuous in all separated center configurations, including collinear ones.

\subsection{Ward recursion and transport of tests}
Use $Y=\prod_{i=1}^n\Phi(z_i)$ as notation for the listed continuum density insertions, and write $\langle Y\rangle=G_Y:=G_{\C,n}(\mathbf z)$. Thus the symbols $\Phi(z_i)$ are specified here through their correlations. Empty products give $Y=1$ and $G_Y=1$. Set $h_\Phi=5/96$. Each density factor in \eqref{eq:covariance} is $(f'(z_i)\overline{f'(z_i)})^{-h_\Phi}$. The exponents $h_\Phi$ in the two factors are called its holomorphic and antiholomorphic weights.

For a complex coordinate $\zeta=x+iy$, put
\[
 \partial_\zeta=\tfrac12(\partial_x-i\partial_y),\qquad
 \partial_{\bar\zeta}=\tfrac12(\partial_x+i\partial_y).
\]
Derivatives and multiplication of distributions are defined by
$\langle\partial_\zeta \mathscr F,\psi\rangle=-\langle \mathscr F,\partial_\zeta\psi\rangle$
and $\langle b\mathscr F,\psi\rangle=\langle \mathscr F,b\psi\rangle$ for smooth $b$.
Set $H_0=G_Y$ and define
\begin{equation}\label{eq:WardD}
 \mathcal D_w=\sum_{i=1}^n\left(
 \frac1{w-z_i}\partial_{z_i}+\frac{h_\Phi}{(w-z_i)^2}\right).
\end{equation}
For every integer $m\ge1$, define recursively
\begin{equation}\label{eq:Hrecursion}
 H_m(w_1,\ldots,w_m;Y)=
 \left[\mathcal D_{w_1}+\sum_{j=2}^m\left(
 \frac1{w_1-w_j}\partial_{w_j}+\frac2{(w_1-w_j)^2}\right)\right]
 H_{m-1}(w_2,\ldots,w_m;Y).
\end{equation}
Every derivative acts on the expression to its right. We call this the \emph{Ward recursion}; compare the half-plane identity in \cite{DRC}. After density testing, the rational coefficients in the recursion and the positive separation of the centers from the test support show inductively that $\langle H_m(\mathbf w;Y),\psi\rangle$ is holomorphic in each $w_j$ away from that support and the other centers.

\begin{theorem}[Joint ellipse limits and the Ward identity]\label{thm:finite-stress}
For every fixed pair of integers $n,m\ge0$ and the separated full-plane configurations of subsection~\ref{subsec:densitycompletion}, the joint limit $F_m$, taken in the order specified in subsection~\ref{subsec:limit-order}, exists and satisfies $F_m(\mathbf w)=H_m(\mathbf w;Y)$ as distributions in the density coordinates. After each density test, the limit is holomorphic in the separated stress centers and convergence is locally uniform, with error~\eqref{fin:raw-error} and modulus bounded by $C\|\psi\|_{L^1}\delta_w^{5/41}$. The limit is symmetric under permutations of the source labels and independent of each fixed shape parameter $e_j\in[e_-,e_+]$. No averaging in the radii or centers enters its definition.
\end{theorem}
We denote these limiting correlations by
\[
 \langle T(w_1)\cdots T(w_m)Y\rangle:=F_m(\mathbf w)
 =H_m(\mathbf w;Y),
\]
and call $T(w)$ a \emph{stress insertion} in this class of correlations. Derivatives of an insertion mean derivatives of its correlations. The existence and continuity assertions were proved above; the remaining subsections prove the identification and the independence of the shape parameters.

The case $m=0$ is already known. For $m\ge1$, temporarily replace each remaining radius $r_j$, $2\le j\le m$, by $r_je^{\ell_j}$ and average over the logarithmic variable. Choose nonnegative smooth functions $\chi_j$ on $\R$, of compact support and integral one, and integrate with $\chi_j(\ell_j)d\ell_j$. Also integrate the remaining centers against smooth tests on separated compact sets. On these bounded ranges of $\ell_j$, \eqref{fin:raw-error} shows that the averaged correlations have the same limit $F_m$. These averages are used only in the proof.

\begin{lemma}[Transport of tests and radius averages]\label{lem:weak-transport}
Fix $w_1$. The remaining coordinates are
\[
 x=(z_1,\ldots,z_n,w_2,\ldots,w_m).
\]
Let ${\mathscr C}\subset\operatorname{int}\widetilde {\mathscr C}$ be compact sets of these coordinates, with positive distances between distinct coordinates and from $w_1$. For each $2\le j\le m$, choose bounded open intervals $I_j$ and $\widetilde I_j$ with $\overline I_j\subset\widetilde I_j$. Tests $\Xi(x,\boldsymbol\ell)$ have support in ${\mathscr C}\times\prod_{j=2}^m I_j$. Choose the intervals so that $\operatorname{supp}\chi_j\subset I_j$.

For an integer $k\ge0$, set
\[
 \|\Xi\|_{C^{k}}=\max_{|\alpha|+|\beta|\le k}
 \sup_{x,\boldsymbol\ell}
 |\partial_x^\alpha\partial_{\boldsymbol\ell}^\beta\Xi(x,\boldsymbol\ell)|.
\]
Here $\alpha,\beta$ are tuples of nonnegative integers, and their absolute values are the sums of their entries. The derivatives are taken in the real coordinates, with orders specified by these entries. Let $\mathscr F_{\boldsymbol\rho}$ be distributions in $x$, indexed by positive $(m-1)$-tuples $\boldsymbol\rho$. For fixed $\boldsymbol r=(r_2,\ldots,r_m)$, define
\[
 \langle \mathscr F_{\boldsymbol r},\Theta\rangle_{\rm av}
 :=\int_{\R^{m-1}}
   \big\langle \mathscr F_{\boldsymbol r e^{\boldsymbol\ell}},
               \Theta(\cdot,\boldsymbol\ell)\big\rangle_x
   \,d\boldsymbol\ell,
 \qquad
 \boldsymbol r e^{\boldsymbol\ell}
 =(r_2e^{\ell_2},\ldots,r_{m}e^{\ell_m}).
\]
The subscript $x$ specifies the tested coordinates; $\mathrm{av}$ denotes the integral in which the base radii $\boldsymbol r$ are replaced by $\boldsymbol r e^{\boldsymbol\ell}$. Assume the integrands are measurable, the integrals exist, and, for some $M_{\mathrm{test}}<\infty$,
$|\langle \mathscr F_{\boldsymbol r},\Theta\rangle_{\rm av}|\le M_{\mathrm{test}} \|\Theta\|_{C^{k}}$
for every smooth test supported in $\widetilde {\mathscr C}\times\prod_j\widetilde I_j$. The bound $M_{\mathrm{test}}$ may depend on the base tuple $\boldsymbol r$, but not on the test. For $m=1$, omit all logarithmic variables and their integration. Products $\Xi=\xi(x)\prod_{j=2}^m\chi_j(\ell_j)$, with $\xi$ a smooth test supported in ${\mathscr C}$, give the averages described above.

Let $g_t$, for complex $t$ near zero, be injective holomorphic maps on a fixed neighborhood of all planar points occurring as coordinates of $\widetilde {\mathscr C}$. Require joint smoothness in $\Re t,\Im t,z$, nonzero derivative, and $g_0(z)=z$. Define
\begin{align*}
 X_t(x)&=(g_t(z_1),\ldots,g_t(z_n),g_t(w_2),\ldots,g_t(w_m)),\\
 b_{t,j}(x)&=\log|g_t'(w_j)|,\qquad
 \boldsymbol b_t=(b_{t,2},\ldots,b_{t,m}),\\
 W_t(x)&=\prod_{i=1}^n|g_t'(z_i)|^{5/48}
          \prod_{j=2}^m g_t'(w_j)^2.
\end{align*}
For sufficiently small $|t|$, $X_t({\mathscr C})\subset\widetilde {\mathscr C}$, and the shifted logarithmic supports stay in $\prod_j\widetilde I_j$. With $x=X_t^{-1}(y)$, put
\[
 \Xi_t(y,\boldsymbol\eta)
 =W_t(x)\,|\det D_{\R}X_t^{-1}(y)|\,
   \Xi\bigl(x,\boldsymbol\eta-\boldsymbol b_t(x)\bigr).
\]
The matrix $D_{\R}X_t^{-1}$ is the derivative in real coordinates. Define $\Xi_t$ on the image neighborhood and extend it by zero; its support lies strictly inside that neighborhood. Set
$\Xi_+=\left.\partial_t\Xi_t\right|_{t=0}$ and
$\Xi_-=\left.\partial_{\bar t}\Xi_t\right|_{t=0}$. Then
\begin{align}
 \|\Xi_t-\Xi_0\|_{C^{k}}&\le C|t|\|\Xi\|_{C^{k+1}},\notag\\
 \|\Xi_t-\Xi_0-t\Xi_+-\bar t\Xi_-\|_{C^{k}}
   &\le C|t|^2\|\Xi\|_{C^{k+2}}.\label{eq:testtransport}
\end{align}
Define transport by
$\langle\mathscr P_t\mathscr F_{\boldsymbol r},\Xi\rangle_{\rm av}:=\langle \mathscr F_{\boldsymbol r},\Xi_t\rangle_{\rm av}$.
For smooth families this transports $\mathscr F_{\boldsymbol r e^{\boldsymbol\ell}}(x)$ to
$W_t(x)\mathscr F_{\boldsymbol r e^{\boldsymbol\ell+\boldsymbol b_t(x)}}(X_t(x))$.
It satisfies
\begin{equation}\label{eq:transportsmall}
 |\langle\mathscr P_t\mathscr F_{\boldsymbol r}-\mathscr F_{\boldsymbol r},\Xi\rangle_{\rm av}|
 \le CM_{\mathrm{test}}|t|\|\Xi\|_{C^{k+1}}.
\end{equation}
The constants depend on the fixed enlarged sets and finitely many derivatives of $g_t$, and are independent of the reference radii $\boldsymbol r$.
\end{lemma}

\begin{proof}
For a smooth family, change variables by $y=X_t(x)$ and
$\boldsymbol\eta=\boldsymbol\ell+\boldsymbol b_t(x)$.
The derivative matrix has zero upper-right block and identity lower-right block. Its inverse determinant is therefore $\det D_{\R}X_t^{-1}(y)$. The change-of-variables formula gives $\Xi_t$ and hence the stated transport. Testing by $\Xi_t$ defines the same operation for distributions.

The chain rule and differentiation of the inverse map bound the first two derivatives in $t$ of $\Xi_t$, in the $C^k$ norm, by $C\|\Xi\|_{C^{k+1}}$ and $C\|\Xi\|_{C^{k+2}}$. Taylor's formula in $\Re t,\Im t$ proves \eqref{eq:testtransport}. Apply the assumed distribution bound to $\Xi_t-\Xi_0$ to obtain \eqref{eq:transportsmall}. Derivatives of shifted radius averages act on the smooth test.
\end{proof}

On fixed enlarged supports, \eqref{eq:density-completion}, \eqref{eq:rowbound}, and \eqref{fin:raw-error} give the required bounds with $k=0$. Integration over the bounded sets of centers and logarithmic radii contributes only their fixed volumes. These bounds and measurability make the integrals well defined.

\subsection{Mapping the first ellipse to a disk}
Set $s=r_1$ and $H_s=\overline{B(w_1,s)}$. The Joukowski map used here is
\begin{equation}\label{eq:Joukowski}
 f_t(z)=z+\frac{t}{z-w_1},\qquad
 t=e_1s^2e^{2i\phi_1},\qquad g_t=f_t^{-1}.
\end{equation}
Its inverse $g_t$ maps the exterior of the first ellipse onto $\C\setminus H_s$ and satisfies $g_t(z)-z\to0$ at infinity. For $\theta\in[0,2\pi)$,
\[
 f_t(w_1+se^{i(\phi_1+\theta)})
 =w_1+se^{i\phi_1}\bigl((1+e_1)\cos\theta+i(1-e_1)\sin\theta\bigr),
\]
which is the ellipse boundary of subsection~\ref{subsec:angular-sources}. Injectivity outside $H_s$ follows from
\[
 f_t(z)-f_t(\zeta)=(z-\zeta)
 \left(1-\frac{t}{(z-w_1)(\zeta-w_1)}\right),
 \qquad |t|<s^2.
\]
On compact sets separated from $w_1$, inversion gives
\begin{equation}\label{eq:inverseexp}
 g_t(z)=z+\frac{t}{w_1-z}+O(t^2),\qquad
 g_t'(z)=1+\frac{t}{(w_1-z)^2}+O(t^2),
\end{equation}
uniformly with any fixed number of derivatives. Angular averages of elliptical deformations were used earlier in \cite{DRC}. Here we apply \eqref{eq:covariance} to the density correlations at fixed positive radii and angles, then compare the resulting image holes.

For $j\ge2$, put $K_j(\phi)=K_{r_j,e_j,\phi}(w_j)$ and define the affine map
\[
 \lambda_j=g_t'(w_j),\qquad
 L_{t,j}(\zeta)=g_t(w_j)+\lambda_j(\zeta-w_j).
\]
Take the radii small enough that $g_t(w_j)\in B(c_j,d_j/4)$ and both image holes lie inside the fixed disk $D_j$, for every angle. Taylor's formula bounds $|g_t-L_{t,j}|$ on $K_j(\phi)$ by $C|t|r_j^2$. After rescaling by $r_j$, the boundary parametrizations and their first two derivatives are small perturbations of those of the affine ellipse. Both holes therefore satisfy the shape bounds of subsection~\ref{subsec:records}. Their normal displacement has a common bound $\delta_j$ over all orientations, with
\begin{equation}\label{eq:affineerror}
 \delta_j\le C|t|r_j^2.
\end{equation}

Write $\nu_H^{a,D_j}$ for the complete frontier-record law in $D_j^a$ after closing $H^a$, as in subsection~\ref{subsec:records}. On this common record space, define
\[
 \begin{aligned}
 Q_{j,\mathrm{aff}}^a(t)&=\frac1{2\pi e_jr_j^2}\int_0^{2\pi}e^{-2i\phi}
               \nu_{L_{t,j}K_j(\phi)}^{a,D_j}\,d\phi,\\
 E_j^a(t)&=\frac1{2\pi e_jr_j^2}\int_0^{2\pi}e^{-2i\phi}
       \left(\nu_{g_tK_j(\phi)}^{a,D_j}
             -\nu_{L_{t,j}K_j(\phi)}^{a,D_j}\right)d\phi.
 \end{aligned}
\]
The true image row is $Q_{j,\mathrm{aff}}^a(t)+E_j^a(t)$. Equation~\eqref{eq:stripproved} gives
\begin{equation}\label{eq:rowaffineerror}
 \limsup_{a\downarrow0}\|E_j^a(t)\|_{\var}
 \le C|t|\frac{\alpha_4(Cr_j,d_j)}{r_j}
 \le C_p|t|r_j^{p-1},\qquad 1<p<5/4.
\end{equation}
The last inequality uses the four-arm bound in subsection~\ref{subsec:center-dependence}; the fixed $d_j$ are absorbed into $C_p$. Changing the orientation variable in the affine row gives the exact identity
\[
 Q_{j,\mathrm{aff}}^a(t)=\lambda_j^2
 Q_{|\lambda_j|r_j,e_j}^{a,D_j}\bigl(g_t(w_j)\bigr).
\]
Since $\lambda_j$ stays near one, \eqref{eq:rowbound} supplies a constant $B\ge1$ with $\limsup_{a\downarrow0}\|Q_{j,\mathrm{aff}}^a(t)\|_{\var}\le B$, independent of the small radii and $t$. Each row comparison uses the same mesh and cut for both rows. Their bounds are used with the limit convention of subsection~\ref{subsec:limit-order}.

Expand the multilinear completion over the nonempty subsets $I$ of error slots. By \eqref{eq:density-completion} and \eqref{eq:rowaffineerror}, the image-replacement error, divided by $|t|=e_1s^2$, is bounded by
\begin{equation}\label{eq:totalimageerror}
 \begin{aligned}
 &C\|\psi\|_{L^1}
 \sum_{\varnothing\ne I\subseteq\{2,\ldots,m\}}
 |t|^{|I|-1}B^{m-1-|I|}\prod_{j\in I}C_p r_j^{p-1}\\
 &\hspace{25mm}\le C'_p\|\psi\|_{L^1}\sum_{j=2}^m r_j^{p-1}.
 \end{aligned}
\end{equation}
For the last inequality, take all $C_pr_j^{p-1}$ and $|t|$ at most one and assign each nonempty subset to one of its members. There are finitely many subsets for fixed $m$. The additional disk $H_s$ is represented by a probability row of norm one. After averaging the other centers and logarithmic radii on fixed supports, the same bound holds with $\|\psi\|_{L^1}$ replaced by a constant times $\|\Xi\|_{C^{0}}$.

To see the factor in the affine identity, write $\lambda_j=|\lambda_j|e^{i\theta_j}$ with $\theta_j\in\R$. The radius becomes $|\lambda_j|r_j$ and the orientation becomes $\phi+\theta_j$. The angular change of variable and the radius normalization contribute
\begin{equation}\label{eq:weighttwo}
 |\lambda_j|^2e^{2i\theta_j}=\lambda_j^2.
\end{equation}
The density factors are $|g_t'(z_i)|^{5/48}$ by \eqref{eq:covariance}. These are precisely the factors in $W_t$ of Lemma~\ref{lem:weak-transport}.

\subsection{Removing the additional disk}
Let $F^{(s)}_{m-1,\boldsymbol r}$ be the fixed-radius angular correlation of the remaining $m-1$ sources in $\C\setminus H_s$, defined as in subsection~\ref{subsec:densitycompletion}. Keep $w_1,s$ fixed and write $\boldsymbol r=(r_2,\ldots,r_m)$. Covariance and the image comparison above give
\[
 \begin{aligned}
 \langle F_{m,(s,\boldsymbol r)},\Xi\rangle_{\rm av}
 &=\frac1{2\pi e_1s^2}\int_0^{2\pi}e^{-2i\phi_1}
   \langle\mathscr P_tF^{(s)}_{m-1,\boldsymbol r},\Xi\rangle_{\rm av}
   \,d\phi_1+\mathcal E_{\mathrm{img}},\\
 |\mathcal E_{\mathrm{img}}|&\le C_p \|\Xi\|_{C^{0}}\sum_{j=2}^m r_j^{p-1},\qquad 1<p<5/4.
 \end{aligned}
\]
Here $\mathcal E_{\mathrm{img}}$ is the error in \eqref{eq:totalimageerror}. On the left, $\mathrm{av}$ averages only the remaining radii and tests $x=(z_1,\ldots,z_n,w_2,\ldots,w_m)$, as in Lemma~\ref{lem:weak-transport}. Put
\[
 B_{s;\boldsymbol r}=F^{(s)}_{m-1,\boldsymbol r}-F_{m-1,\boldsymbol r},
\]
so that
\[
 \langle B_{s;\boldsymbol r},\Xi\rangle_{\rm av}
 =\int\big\langle B_{s;\boldsymbol r e^{\boldsymbol\ell}},
                   \Xi(\cdot,\boldsymbol\ell)\big\rangle_x
       \,d\boldsymbol\ell.
\]
Choose $d>0$ so that $\overline{B(w_1,d)}$ avoids the other source disks and the density supports. By \eqref{eq:holeinfluence}, the difference between the record laws with hole $H_s$ and with no hole has variation norm at most $C\alpha_4(Cs,d)$ after taking the mesh limsup. The remaining rows satisfy \eqref{eq:rowbound}. The completion estimate therefore gives, on fixed enlarged supports,
\begin{equation}\label{eq:circleboundnew}
 |\langle B_{s;\boldsymbol r},\Xi\rangle_{\rm av}|
 \le C \|\Xi\|_{C^{0}}\alpha_4(Cs,d)
 \le C_p \|\Xi\|_{C^{0}}s^p,\qquad 1<p<5/4.
\end{equation}
The bound is uniform in the remaining radii. The transport $\mathscr P_t$ changes only $x$ and those radii; the disk $H_s$ stays fixed.

Before transport, $B_{s;\boldsymbol r}$ does not depend on $\phi_1$, so its integral against $e^{-2i\phi_1}$ is zero. Apply \eqref{eq:transportsmall} with $M_{\mathrm{test}}=C_ps^p$ and $k=0$. Since $|t|=e_1s^2$, the normalized angular contribution of the disk difference satisfies
\begin{equation}\label{fin:circle-projection}
 \left|\frac1{2\pi e_1s^2}\int_0^{2\pi}e^{-2i\phi_1}
 \langle\mathscr P_t B_{s;\boldsymbol r},\Xi\rangle_{\rm av}
 \,d\phi_1\right|
 \le C_p \|\Xi\|_{C^{1}}s^p\longrightarrow0.
\end{equation}
Thus the transport difference supplies the factor $|t|$ before division by $e_1s^2$.

For the plane term, put $\mathscr F_{\boldsymbol r}=F_{m-1,\boldsymbol r}-F_{m-1}$. Equation~\eqref{fin:raw-error}, integrated over the fixed center and logarithmic supports, gives
\[
 |\langle \mathscr F_{\boldsymbol r},\Xi\rangle_{\rm av}|
 \le C \|\Xi\|_{C^{0}}\sum_{j=2}^m r_j^{1/4}.
\]
The same cancellation and transport estimate yield
\begin{equation}\label{fin:lower-order-error}
 \left|\frac1{2\pi e_1s^2}\int_0^{2\pi}e^{-2i\phi_1}
 \langle\mathscr P_t \mathscr F_{\boldsymbol r},\Xi\rangle_{\rm av}
 \,d\phi_1\right|
 \le C \|\Xi\|_{C^{1}}\sum_{j=2}^m r_j^{1/4}.
\end{equation}
All transformed tests stay in the fixed enlarged supports. The estimates differentiate these tests, not the finite-radius correlations.

\subsection{Ward identification by induction}\label{subsec:density-identification}
\paragraph{A direct argument for one stress insertion.}
Fix a smooth density test $\psi$ with separated compact support and let $w$ vary in a compact set separated from that support. On fixed enlarged density supports, put
\[
 \|\psi\|_{C^{k}}=\max_{|\alpha|\le k}\sup|\partial^\alpha\psi|,
\]
where derivatives are in the real density coordinates. Write
$G=G_{\C,n}$, $H_s=\overline{B(w,s)}$, and
$G_s=G_{\C\setminus H_s,n}$. The fixed-radius mesh limit defining $F_{1,s}$ is proved for density observations in subsection~\ref{subsec:fixed-radius-density}, which verifies \eqref{eq:tested-angular-limit} in this case. With $t=es^2e^{2i\phi}$ and the maps in \eqref{eq:Joukowski}, covariance gives the exact identity
\[
 \langle F_{1,s}(w),\psi\rangle
 =\frac1{2\pi es^2}\int_0^{2\pi}e^{-2i\phi}
                   \langle G_s,\psi_t\rangle\,d\phi,
\]
where $\psi_t$ is the transported density test of Lemma~\ref{lem:weak-transport} with $m=1$. There are no remaining source coordinates or logarithmic radius variables. The change-of-variables calculation in that lemma gives
\[
 \psi_t=\psi+t\psi_++\bar t\psi_-+\mathcal E_t^\psi,
 \qquad \|\mathcal E_t^\psi\|_{C^{0}}\le C|t|^2\|\psi\|_{C^{2}},
\]
and explicitly
\[
 \psi_+=\sum_{i=1}^n\left[
 -\frac{\partial_{z_i}\psi}{w-z_i}
 +\frac{h_\Phi-1}{(w-z_i)^2}\psi\right].
\]
The uniform local bound \eqref{eq:basicbound} controls $G_s$ on these supports. The normalized angular integral sends $1,t,\bar t$ to $0,1,0$, respectively, and hence
\[
 \langle F_{1,s}(w),\psi\rangle
 =\langle G_s,\psi_+\rangle+O\bigl(s^2\|\psi\|_{C^{2}}\bigr).
\]
Choose a common $d>0$ with $\overline{B(w,d)}$ separated from all density supports. The elementary hole-influence bound \eqref{eq:holeinfluence}, followed by the completion bound \eqref{eq:density-completion} with this single probability-row difference, gives
\[
 |\langle G_s-G,\eta\rangle|
 \le C\|\eta\|_{L^1}\alpha_4(Cs,d)
\]
for tests $\eta$ on the enlarged supports. Integration by parts in the density coordinates gives
$\langle G,\psi_+\rangle=\langle\mathcal D_wG,\psi\rangle$.
Consequently,
\[
 |\langle F_{1,s}(w)-\mathcal D_wG,\psi\rangle|
 \le C\left[\alpha_4(Cs,d)\|\psi\|_{C^{1}}+s^2\|\psi\|_{C^{2}}\right].
\]
The four-arm estimate $\alpha_4(Cs,d)\le C_p(s/d)^p$, for each fixed $0<p<5/4$, from \cite[Theorem~4 and (9)]{SW}, makes this tend to zero, uniformly in the separated center $w$ and in $e\in[e_-,e_+]$. This proves the single-insertion limit and its Ward identity directly. The expression $\mathcal D_wG$ is holomorphic in $w$ after density testing and contains no shape parameter. This argument uses Part~\ref{part:density}, the elementary four-arm hole-influence estimate, and smooth transport of the test; its error involves derivatives of $\psi$. The stronger $L^1$-uniform bounds \eqref{fin:raw-error} and \eqref{fin:center-modulus}, including their case $m=1$, are supplied by Part~\ref{part:angular}.

\paragraph{Induction for several stress insertions.}
For $m\ge2$, suppose $F_{m-1}=H_{m-1}$, with the single-insertion case established above. The limit $H_{m-1}$ is independent of the remaining radii, so the logarithmic radius shifts in $\mathscr P_t$ have no effect on it. Equation~\eqref{eq:inverseexp} gives the coefficient $(w_1-z)^{-1}$ for the change of a coordinate $z$. The multiplier derivatives are
\[
 \left.\partial_t|g_t'(z_i)|^{5/48}\right|_{t=0}
 =\frac{h_\Phi}{(w_1-z_i)^2},\qquad
 \left.\partial_t g_t'(w_j)^2\right|_{t=0}
 =\frac2{(w_1-w_j)^2}.
\]
Hence the coefficient of $t$ in the tested transport of $H_{m-1}$ is
\begin{equation}\label{fin:first-variation}
 \left[\mathcal D_{w_1}+\sum_{j=2}^m\left(
 \frac1{w_1-w_j}\partial_{w_j}+\frac2{(w_1-w_j)^2}\right)\right]
 H_{m-1}(w_2,\ldots,w_m;Y).
\end{equation}
The normalized angular integral sends $1,t,\bar t$ to $0,1,0$, respectively. By \eqref{eq:testtransport}, after division by $e_1s^2$ the tested remainder is bounded by $C \|\Xi\|_{C^{2}}s^2$.

Combining \eqref{eq:totalimageerror}, \eqref{fin:circle-projection}, \eqref{fin:lower-order-error}, and \eqref{fin:first-variation} gives $F_m=H_m$ after the temporary radius and center integrations. Every error vanishes in the joint radius limit. By \eqref{fin:raw-error}, the radius averages have the same limit as the original correlations. Equality against all center tests gives equality at every separated fixed center tuple: the density-tested $F_m$ is continuous by \eqref{fin:center-modulus}, and $H_m$ is holomorphic there. This completes the induction.

The resulting $H_m$ contains no shape parameter $e_j$, so the limit is independent of these parameters. Symmetry follows from the symmetric product of disjoint lattice variables and uniqueness of the joint limit. For $n=0$, $H_0=1$ and the recursion gives $H_m=0$ for $m\ge1$, in agreement with their finite-mesh zero means and independence.

\section{Conclusion and further questions}\label{sec:scope}
In percolation terms, we place small closed ellipses away from two marked sites and ask whether an open path still joins the sites. Rotating an ellipse changes the paths it blocks. Equation~\eqref{eq:ellipse-connection-experiment} takes the cosine and sine components at twice each orientation angle, with the required normalizations. These weighted connection probabilities give a percolation interpretation of repeated stress insertions.

The estimate~\eqref{eq:frontierdefect} applies to the complete frontier record of subsection~\ref{subsec:records}. It records the boundary colors and the connections between open frontier cells. The Cauchy estimate~\eqref{eq:allradiuscauchy} yields the completed local row~\eqref{eq:completed-stress}, for each fixed shape parameter. Lemma~\ref{lem:weightedroot} identifies the fixed-root limit for each marked partition without singletons. Theorem~\ref{thm:density-admissibility} transports these limits to the finite-hole domains. Their even-block sum supplies the density correlations and \eqref{eq:density-completion} bounds their pairing with the local rows.

Theorem~\ref{thm:finite-stress} constructs correlations of every fixed finite collection of stress insertions $T$ and density insertions $\Phi$. These are distributions in the density coordinates. All marked points stay separated on the test supports. After density testing, convergence is locally uniform in the stress centers. The limits are symmetric in the stress insertions, independent of the fixed ellipse shape parameters, and satisfy the Ward recursion~\eqref{eq:Hrecursion}.

Appendix~\ref{sec:ward-consequences} derives the sequential collision identity~\eqref{fin:TT} from the same recursion. Subtracting its poles defines $:TT:$ in Proposition~\ref{fin:normal-square}. The contour modes satisfy~\eqref{fin:witt}, with central charge $c=0$, inside the tested correlations specified in Section~\ref{sec:ward}. The stress response with two densities is nonzero by~\eqref{eq:one-stress-pair}, although correlations containing only separated stress insertions vanish by~\eqref{eq:stress-vacuum-zero}. Complex conjugation gives the corresponding statements with angular weight $e^{2i\phi}$.

The present bounds keep distinct marked points apart; in particular, \eqref{eq:basicbound} is not uniform as density points collide. Further work must control simultaneous collisions and establish compatible subtraction rules when points are grouped in different orders. These statements must remain valid with other insertions present in the same correlations; see \cite[discussion after (2.72)]{Camia}. Mixed Ward identities, involving both angular weights, also remain to be identified. Extending the stress action to other percolation observables requires their joint construction and completion bounds. A further problem is to construct the bulk logarithmic stress partner $t$ jointly with $T$ and recover the coupling $b$ from their mixed correlations, as discussed in subsection~\ref{subsec:log-stress}.

\appendix

\section{Examples and consequences of the Ward identities}\label{sec:ward-consequences}
This appendix records explicit examples and algebraic consequences of the Ward recursion~\eqref{eq:Hrecursion}. Throughout, $n$ denotes the number of density insertions and $m$ the number of stress insertions, as in Section~\ref{sec:ward}. The construction and proof of the joint limit are given in that section.

\subsection{The first three stress responses}\label{sec:stress-examples}
As distributions in the density coordinates, the first two cases of \eqref{eq:Hrecursion} are
\begin{align}
 H_1(w;Y)&=\mathcal D_wG_Y,\label{fin:one-example}\\
 H_2(w_1,w_2;Y)&=
 \left[\mathcal D_{w_1}+\frac1{w_1-w_2}\partial_{w_2}
                    +\frac2{(w_1-w_2)^2}\right]
 \mathcal D_{w_2}G_Y.\label{fin:two-example}
\end{align}
For the third, use the density test $\psi$ and $Y_a$ from subsection~\ref{subsec:densitycompletion}. The identity is
\begin{align}\label{eq:finaltriple}
 &\lim_{r_1,r_2,r_3\downarrow0}\lim_{a\downarrow0}
 \left\langle\E_\C^a\left[\prod_{j=1}^3\tau_{a,r_j,e_j}(w_j)Y_a\right],\psi\right\rangle\notag\\
 &\qquad=
 \left\langle\left[\mathcal D_{w_1}+\sum_{j=2}^3\left(
 \frac1{w_1-w_j}\partial_{w_j}+\frac2{(w_1-w_j)^2}\right)\right]
 H_2(w_2,w_3;Y),\psi\right\rangle.
\end{align}
The recursion determines these correlations once $G_Y$ is given. For four density points, define their complex cross-ratio by
\[
 x=\frac{(z_1-z_2)(z_3-z_4)}{(z_1-z_3)(z_2-z_4)}.
\]
M\"obius covariance leaves the dependence of the four-density correlation on \(x,\bar x\) undetermined. The Ward recursion differentiates that dependence \cite{BLS}.

\subsection{A connection observed through one, two, and three rotating ellipses}
\label{subsec:stress-pair-examples}

For distinct density marks $u,v$, fix $m\ge1$ disjoint holes $\boldsymbol K=(K_1,\ldots,K_m)$ avoiding both marks. Define
\[
 p^a_{\boldsymbol K}(u,v)=\Prob_a\{\text{there is an open path from $u^a$ to $v^a$ avoiding $\bigcup_jK_j^a$}\}.
\]
The event depends only on the colors outside the forced cell sets. For $K_j=K_{r_j,e_j,\phi_j}(w_j)$, exact conditioning and the two-root case of \eqref{eq:parity} give
\begin{align}\label{eq:ellipse-connection-experiment}
 &\E_\C^a\left[\prod_{j=1}^m\tau_{a,r_j,e_j}(w_j)\Phi_a(u^a)\Phi_a(v^a)\right]\notag\\
 &\quad=\pi_a^{-2}\left(\prod_{j=1}^m\frac1{2\pi e_jr_j^2}\right)
 \int_{[0,2\pi]^m}e^{-2i\sum_j\phi_j}
 p^a_{\boldsymbol K}(u,v)\,d\phi_1\cdots d\phi_m.
\end{align}
Here the closing factors are removed by \eqref{eq:density-forcing} before either limit. Theorem~\ref{thm:finite-stress} gives the density-tested limit of this complex angular average of nonnegative probabilities.

For a pair of density insertions put
\[
 G(u,v)=G_{\C,2}(u,v)=C_\Phi|u-v|^{-4h},
 \qquad h=h_\Phi=\frac5{96},\qquad C_\Phi=G_{\C,2}(0,1)>0.
\]
Corollary~\ref{cor:plane-pair} gives this formula and the strict positivity of $C_\Phi$. Its constant cancels from the ratios below. For $1\le i,j\le m$, with $i\ne j$ in $d_{ij}$, define
\begin{equation}\label{eq:stress-pair-notation}
 a_i=\frac{u-v}{(w_i-u)(w_i-v)},\qquad d_{ij}=w_i-w_j,
 \qquad
 \mathcal W_m=\frac{H_m(w_1,\ldots,w_m;\Phi(u)\Phi(v))}{G(u,v)}.
\end{equation}
All points in this subsection are distinct, and the displayed expressions are smooth there. Set $\mathcal W_0=1$. Testing in $u,v$ remains understood for statements about the lattice limits. The formulas below follow from \eqref{eq:Hrecursion}.

One stress insertion gives
\begin{equation}\label{eq:one-stress-pair}
 \mathcal W_1=h a_1^2.
\end{equation}
Indeed, $\partial_u\log G=-2h/(u-v)$ and
$\partial_v\log G=2h/(u-v)$; inserting these derivatives into
\eqref{eq:WardD} and combining fractions gives
\eqref{eq:one-stress-pair}.

Applying \eqref{eq:Hrecursion} once more gives
\begin{equation}\label{eq:two-stress-pair}
 \mathcal W_2=h^2a_1^2a_2^2+
       \frac{2h\,a_1a_2}{d_{12}^2}.
\end{equation}
The first term is the product of the individual normalized responses. The second records how the two local deformations interact and diverges when $w_1$ approaches $w_2$.

A third application of \eqref{eq:Hrecursion} gives the fully symmetric expression
\begin{align}\label{eq:three-stress-pair}
 \mathcal W_3={}&h^3a_1^2a_2^2a_3^2
   +2h^2\sum_{\mathrm{cyc}(i,j,k)}
       \frac{a_i a_j a_k^2}{d_{ij}^2}
   \notag\\
 &+2h\sum_{\mathrm{cyc}(i,j,k)}
       \frac{a_i a_j}{d_{ik}^2d_{jk}^2},
\end{align}
where the cyclic triples are $(1,2,3),(2,3,1),(3,1,2)$. There are three types of terms: a product of individual responses, pair
interactions accompanied by the response at the third center, and terms coupling all three
centers. The formula also shows that the result is independent of the
order in which the Ward recursion is applied. Collinear configurations
are included whenever the marked points remain distinct.

To check the coefficients, for $J\subseteq\{2,\ldots,m\}$ let
\[
 \mathcal A_{1;J}=
 \frac1{w_1-u}\partial_u+\frac1{w_1-v}\partial_v
 +\sum_{j\in J}\left(\frac1{d_{1j}}\partial_{w_j}
                         +\frac2{d_{1j}^2}\right).
\]
Then the normalized Ward recursion reads
$\mathcal W_m=(ha_1^2+\mathcal A_{1;\{2,\ldots,m\}})\mathcal W_{m-1}$, where the response
on the right is evaluated at $w_2,\ldots,w_m$. Direct differentiation and
combination of fractions give
\begin{equation}\label{eq:pair-algebra-check}
 \mathcal A_{1;\{2\}}(a_2^2)
   =\frac{2a_1a_2}{d_{12}^2}.
\end{equation}
Using \eqref{eq:two-stress-pair}, the product rule and the same
partial-fraction calculation give \eqref{eq:three-stress-pair} from the
next recursion step.

Correlations with no density insertions are called \emph{vacuum correlations}. Finite-lattice independence, or \eqref{eq:Hrecursion} with $H_0=1$, gives
\begin{equation}\label{eq:stress-vacuum-zero}
 \langle T(w_1)\cdots T(w_m)\rangle=0,
 \qquad m\ge1,
\end{equation}
for pairwise distinct centers. The lattice variables have zero mean and depend on disjoint cell sets. This agrees with $H_m=0$ for $m\ge1$ when $H_0=1$, while \eqref{eq:one-stress-pair} gives a nonzero correlation with two densities.

\subsection{Sequential stress collisions and local contour operations}\label{subsec:stress-collisions}
Starting with the limiting correlations at distinct centers, we now let two stress centers approach each other. Fix $k\ge0$ and additional centers $\boldsymbol u=(u_1,\ldots,u_k)$. Require $z,v,u_1,\ldots,u_k$ to be pairwise distinct and outside the density supports. The recursion gives
\begin{align}\label{fin:TT}
 H_{k+2}(v,z,\boldsymbol u;Y)
 ={}&\frac{2H_{k+1}(z,\boldsymbol u;Y)}{(v-z)^2}
 +\frac{\partial_zH_{k+1}(z,\boldsymbol u;Y)}{v-z}\notag\\
 &+\left[\mathcal D_v+\sum_{j=1}^k\left(
 \frac1{v-u_j}\partial_{u_j}+\frac2{(v-u_j)^2}\right)\right]
 H_{k+1}(z,\boldsymbol u;Y).
\end{align}
After density testing, the last line is holomorphic in $v$ near $z$. The \emph{central charge} $c$ is the coefficient specified by a term
$\frac{c}{2}(v-z)^{-4}H_k(\boldsymbol u;Y)$ in this expansion. Such a term is absent here, so $c=0$. The two remaining singular coefficients agree with the standard stress coefficients \cite[Section~5.4, (5.121)]{DFMS}.

\begin{proposition}[Sequential normal-ordered square]\label{fin:normal-square}
For these limiting correlations with $v\ne z$, subtract the double and simple poles displayed in \eqref{fin:TT}, then let $v\to z$. This defines an insertion $:TT:(z)$ in correlations with every finite product of additional stress and density insertions at distinct points. Its correlation is the last line of \eqref{fin:TT} evaluated at $v=z$. This subtraction and limit are the \emph{normal ordering} used here.
\end{proposition}
\begin{proof}
The subtracted expression is holomorphic near $z$, so its limit is independent of direction and uniform on every smaller disk avoiding the other insertions.
\end{proof}
With only density spectators, this identity reads
\begin{equation}\label{fin:normal-density}
 \langle:TT:(z)Y\rangle=\mathcal D_z\langle T(z)Y\rangle,
\end{equation}
where $\mathcal D_z$ differentiates only the density coordinates. The limit is sequential, since the constants in the earlier estimates may depend on the distances between distinct stress centers.

Let $\mathcal X$ be a finite product of stress insertions $T$ and density insertions at points distinct from $z$. Let $\mathcal O(z)$ be an insertion whose correlations with such products have been defined above. Choose a counterclockwise circle $\Gamma$ enclosing $z$ and excluding all other insertion points and their density test supports. For $q\in\mathbb Z$, define the \emph{contour mode} $L_q$ by
\begin{equation}\label{fin:modes}
 \langle (L_q\mathcal O)(z)\mathcal X\rangle
 =\frac1{2\pi i}\oint_\Gamma(\zeta-z)^{q+1}
   \langle T(\zeta)\mathcal O(z)\mathcal X\rangle\,d\zeta.
\end{equation}
If the coordinate $z$ itself is density-tested, choose a fixed circle enclosing its whole test support. For repeated operations, use nested circles: $L_pL_q$ places the $p$-circle outside the $q$-circle. All identities involving these modes are understood inside the tested correlations. The mode definition is the convention of \cite[Section~6.2.1, (6.21)]{DFMS}; the nested-contour convention is explained in \cite[Section~6.1.2, (6.15)--(6.18)]{DFMS}. The contours stay fixed and separated in the limiting procedure of subsection~\ref{subsec:limit-order}. Local uniform convergence in Theorem~\ref{thm:finite-stress} permits these integrations.

For integers $p,q$, define $[L_p,L_q]=L_pL_q-L_qL_p$. For
$f(\zeta)=(\zeta-z)^{p+1}$ and $g(\zeta)=(\zeta-z)^{q+1}$,
the difference between the two contour orders is computed from \eqref{fin:TT}. The inner contour gives $2f'g\,T+fg\,\partial T$. Integration by parts on the remaining contour replaces this by $(f'g-fg')T$. Since
$f'g-fg'=(p-q)(\zeta-z)^{p+q+1}$, we obtain
\begin{equation}\label{fin:witt}
 [L_p,L_q]=(p-q)L_{p+q}.
\end{equation}
This is the usual contour calculation \cite[Section~6.2.1, (6.24)--(6.25)]{DFMS}, now valid with every such product $\mathcal X$.

Define the identity insertion $\one$ to leave every correlation unchanged. With no insertion at $z$, the correlation containing $T(\zeta)$ is holomorphic near $z$. Thus $L_q\one=0$ for $q\ge-1$ by Cauchy's theorem. The same contour definition gives
\[
 T=L_{-2}\one,\qquad :TT:=L_{-2}^2\one,\qquad
 \partial_z^2T=2L_{-4}\one.
\]
Now define
\begin{equation}\label{fin:Lambda}
 \Lambda(z)=:TT:(z)-\frac3{10}\partial_z^2T(z).
\end{equation}
From \eqref{fin:witt},
\[
 L_1L_{-2}^2\one=3L_{-3}\one,\qquad
 L_1L_{-4}\one=5L_{-3}\one.
\]
Consequently $L_1\Lambda=0$ and $L_0\Lambda=4\Lambda$. Translation of the contour also gives $L_{-1}\Lambda=\partial_z\Lambda$.

An insertion is called \emph{quasiprimary of holomorphic weight four} if it contributes the factor $M'(z)^{-4}$ under a M\"obius map $M$ of all insertion coordinates. Each additional $T(w)$ contributes $M'(w)^{-2}$, and each density at $q$ contributes $|M'(q)|^{-5/48}$. Changes of density coordinates are interpreted through the test transport of Lemma~\ref{lem:weak-transport}. The three mode relations above give this covariance for $\Lambda$ in the present tested correlations. They correspond to the infinitesimal maps $\zeta\mapsto\zeta+t$, $\zeta\mapsto e^t\zeta$, and $\zeta\mapsto\zeta/(1-t\zeta)$. The identities for the other insertions follow from density covariance and the Ward recursion; integrating these variations gives the stated transformation law.\footnote{For this definition and its relation to the three global generators, see P.~Ginsparg, \emph{Applied Conformal Field Theory}, \href{https://arxiv.org/abs/hep-th/9108028}{arXiv:hep-th/9108028}, Sections~1.3 and~3.5, (1.12)--(1.13) and (3.21)--(3.22).} All coordinates and test supports are taken away from the pole of $M$.

For a normalization check, use $G(u,v)$ and $h=5/96$ from subsection~\ref{subsec:stress-pair-examples}. The preceding formulas give
\begin{align}
 \frac{\langle T(z)\Phi(u)\Phi(v)\rangle}{G(u,v)}
 &=h\frac{(u-v)^2}{(z-u)^2(z-v)^2},\label{fin:pairT}\\
 \frac{\langle\Lambda(z)\Phi(u)\Phi(v)\rangle}{G(u,v)}
 &=h\left(h+\frac15\right)
 \frac{(u-v)^4}{(z-u)^4(z-v)^4}.\label{fin:pairLambda}
\end{align}
For the second identity, call the rational function in \eqref{fin:pairT} $\mathcal W_1(z)$. Using $\partial_u\log G=-2h/(u-v)$ and $\partial_v\log G=2h/(u-v)$, apply \eqref{fin:normal-density} to $\mathcal W_1G$ and subtract $(3/10)G\partial_z^2\mathcal W_1$. Combining the fractions gives \eqref{fin:pairLambda}. At $h=5/96$, its coefficient is $121/9216$. Both coefficients are determined by the density weight and the Ward recursion.

\section{Checks on normalization and on the order of limits}\label{sec:checks}
The following calculations clarify the conditioning, time parameters, and normalization used above.

\subsection{Exact conditioning in an adaptive exploration}
Use the independent cell colors of subsection~\ref{subsec:records} at a fixed mesh. Let $K$ be a finite deterministic set of sampled cells, and let $|K|$ be its number of cells. An adaptive exploration chooses its next unrevealed cell using only earlier choices and revealed colors. Auxiliary random variables independent of all cell colors are also allowed; their values are included in the history. Write $\E$ for expectation over the colors and auxiliary variables.

For $n\ge0$, let $J_n$ be the set queried by step $n$. Let $\mathcal F_n$ be the collection of events determined by the ordered choices, revealed colors, and auxiliary variables. For a random variable $X$ with $\E|X|<\infty$, the conditional expectation $\E[X\mid\mathcal F_n]$ is a function of these data whose integral on every event in $\mathcal F_n$ equals that of $X$. Equalities of conditional expectations hold with probability one. We have
\begin{equation}\label{eq:stoppedlikelihood}
 \E[2^{|K|}\one_{\{K\text{ closed}\}}\mid\mathcal F_n]
 =2^{|K\cap J_n|}
  \one_{\{\text{every queried cell in }K\text{ is closed}\}}.
\end{equation}
At each step the query rule uses no unrevealed color. By induction, all unqueried colors remain independent and fair conditional on the history. If a queried cell in $K$ is open, both sides vanish. Otherwise, the remaining $|K\setminus J_n|$ cells are all closed with conditional probability $2^{-|K\setminus J_n|}$, which proves the identity.

When $J_n\cap K=\varnothing$, the right side is one. Thus an exploration that avoids $K$ has the same history law before and after $K$ is forced closed. This is the property used in Lemma~\ref{lem:completion}.

\subsection{Why a bounded random clock error is not enough}
A bounded change of observation time can destroy an angular cancellation. Let $B_t$ be a standard real Brownian motion started at zero, as in subsection~\ref{subsec:reference-diffusion}, and put $\Theta_t=\sqrt{3/8}\,B_t$. Independently choose a nonnegative random time $\zeta$ with
\[
 \Prob(\zeta>t)=e^{-5t/4},\qquad t\ge0.
\]
This defines the exponential lifetime of rate $5/4$. Here $\Prob$ and $\E$ refer to the joint law of these variables. At deterministic times,
\begin{equation}\label{eq:clockdet}
 \E[\one_{\{t<\zeta\}}e^{2i\Theta_t}]
 =e^{-5t/4}e^{-3t/4}=e^{-2t}.
\end{equation}

Fix $\delta_t>0$. For $L\ge0$, set
\[
 A_L=\{\cos(2\Theta_L)\ge0\},\qquad
 \tau_L=
 \begin{cases}
 L,&\text{on }A_L,\\
 L+\delta_t,&\text{on }A_L^c.
 \end{cases}
\]
Thus $L\le\tau_L\le L+\delta_t$. Conditioning at $L$ and using independent Brownian increments gives
\[
 e^{5L/4}\E[\one_{\{\tau_L<\zeta\}}e^{2i\Theta_{\tau_L}}]
 =\E\!\left[e^{2i\Theta_L}
       \bigl(\one_{A_L}+e^{-2\delta_t}\one_{A_L^c}\bigr)\right].
\]
The extra factor $e^{-2\delta_t}$ includes both survival and angular averaging during the additional wait.

For $L>0$, reducing $2\Theta_L$ to $[0,2\pi)$ gives the probability law $\varrho_L(\theta)d\theta$, where
\[
 \varrho_L(\theta)=\frac1{\sqrt{3\pi L}}
 \sum_{k\in\mathbb Z}
 \exp\!\left[-\frac{(\theta+2\pi k)^2}{3L}\right].
\]
Riemann sums for the Gaussian integral give $\varrho_L(\theta)\to(2\pi)^{-1}$ uniformly in $\theta$ as $L\to\infty$. The integrals of $e^{i\theta}$ under this uniform law over $\cos\theta\ge0$ and $\cos\theta<0$ are $1/\pi$ and $-1/\pi$. Consequently,
\begin{equation}\label{eq:clockstop}
 \lim_{L\to\infty}e^{5L/4}
 \E[\one_{\{\tau_L<\zeta\}}e^{2i\Theta_{\tau_L}}]
 =\frac{1-e^{-2\delta_t}}\pi>0.
\end{equation}
Thus the bounded change of observation time does not preserve the $e^{-2L}$ decay. Equation~\eqref{eq:physical} uses the image of the ellipse under the map $F_t$ of \eqref{eq:Fgerm} at the deterministic time $t=\log(\epsilon/r)$, with $0<r\le\epsilon$ as in subsection~\ref{subsec:two-curve-angular-integral}.

\subsection{A positive normalization test for the one-stress response}\label{subsec:pair-normalization}
Use $C_\Phi$ and $G(u,v)$ from Appendix~\ref{subsec:stress-pair-examples}. For this check, define $\widehat\Phi=C_\Phi^{-1/2}\Phi$: correlations with two hatted factors are $C_\Phi^{-1}$ times the original correlations. Hence
\[
 \widehat G(u,v):=\langle\widehat\Phi(u)\widehat\Phi(v)\rangle
 =|u-v|^{-5/24}.
\]
For pairwise distinct $w,u,v$, \eqref{eq:one-stress-pair} gives
\begin{equation}\label{eq:pairtest}
 \langle T(w)\widehat\Phi(u)\widehat\Phi(v)\rangle
 =\frac5{96}\frac{(u-v)^2}{(w-u)^2(w-v)^2}
       |u-v|^{-5/24}.
\end{equation}
This smooth function represents the density-tested limit of Theorem~\ref{thm:finite-stress}.

At $(w,u,v)=(2,0,1)$, its value is $5/384>0$. With $w=2$ fixed, nonzero nonnegative smooth tests supported sufficiently near $(u,v)=(0,1)$ therefore give a positive real part. The stress insertion has a nonzero correlation with two densities, although its vacuum correlation is zero by \eqref{eq:stress-vacuum-zero}.

\section{Close inner approximations on prescribed lattices}\label{app:close-inner-approximations}
We verify the model-family approximation property in~\ref{hyp:karrila-inner}, which is Karrila's Assumption~5.4. The marked convergence and close-approximation conventions are those of \cite[Sections~3.2.3--3.2.4, pp.~13--14, and Assumption~5.4, p.~26]{Karrila}.

\begin{lemma}[Close inner approximations]\label{lem:close-inner-approximations}
Let $V$ be a bounded simply connected domain, let $u\in V$, and fix $2m$ distinct marked prime ends, $m\ge1$, whose radial limits exist. For every prescribed sequence of translated honeycomb lattices $\Gamma_\nu=b_\nu+a_\nu\mathbb H$, with $a_\nu\to0$, there are admissible marked percolation graphs on these lattices whose domains $\Omega_\nu$ lie in $V$ for all sufficiently large $\nu$. Their boundary marks are distinct and have the prescribed cyclic order. The domains converge to $V$ in the marked Carath\'eodory sense of subsection~\ref{subsec:arc-data}, and the marked endpoints approximate the prescribed prime ends closely in the sense of~\ref{hyp:karrila-inner}. The Euclidean radial limits of distinct prime ends may coincide.
\end{lemma}
\begin{proof}
Let $V$ be any bounded simply connected domain, let $g:\D\to V$ satisfy $g(0)=u$ and $g'(0)>0$, and let $\zeta_1,\ldots,\zeta_{2m}\in\partial\D$ represent the marked prime ends in cyclic order. Assume that their radial limits
\[
 p_j=\lim_{s\uparrow1}g(s\zeta_j)
\]
exist. The prime ends are distinct at this stage; the Euclidean points $p_j$ need not be distinct. Fix any prescribed sequence of translated honeycomb lattices
$\Gamma_\nu=b_\nu+a_\nu\mathbb H$, where $\mathbb H$ is the unit honeycomb lattice and $a_\nu\to0$. We construct admissible marked graphs on every lattice sufficiently far along this sequence.

\emph{(a) Compact cores and lattice domains.}
Choose $R_0<\frac14\min_j|p_j-u|$, put $r_k=2^{-k}R_0$, and choose $s_k\uparrow1$ so that, simultaneously for all marks,
\begin{equation}\label{eq:inner-radial-tails}
 g([s_k,1)\zeta_j)\subset B(p_j,r_k/4).
\end{equation}
Set
\[
 t_k=\frac{1+s_k}{2},\qquad v_k=\frac{1+t_k}{2},\qquad
 K_k=g(\overline{s_k\D}),\quad U_k=g(t_k\D),\quad
 q_{k,j}=g(s_k\zeta_j).
\]
The boundary of $U_k$ is an analytic Jordan curve, $K_k\Subset U_k$, and
$g(v_k\zeta_j)\notin\overline U_k$.

For fixed $k$, we construct the inner approximation as follows. Let $d_a$ be the diameter of a mesh-$a$ hexagon. For $a$ small enough the inner parallel set
\[
 U_k^{-2d_a}=\{z\in U_k:\dist(z,\partial U_k)>2d_a\}
\]
is connected: a compact analytic Jordan curve has a tubular neighborhood with a unique normal coordinate, and its sufficiently small inner parallel curves are again Jordan curves. Take the union of all closed hexagons meeting $U_k^{-2d_a}$, and fill its bounded complementary components. Before filling, every selected hexagon is contained in $U_k$, at distance at least $d_a$ from its boundary. The selected hexagons are connected through shared edges, since they meet the connected open set $U_k^{-2d_a}$ and any two honeycomb faces meeting at a vertex also share an edge. Filling cannot leave $U_k$, because its exterior is connected to infinity and disjoint from the selected hexagons. The resulting finite union has one simple honeycomb boundary cycle: at any vertex of a union of honeycomb faces there are either zero or two boundary edges, and filling removes all inner boundary cycles. Denote its interior by $\Omega_{k,a}$. Thus
\[
 U_k^{-2d_a}\subset\Omega_{k,a},\qquad
 \overline{\Omega}_{k,a}\subset U_k.
\]
For all sufficiently small $a$, this domain contains a neighborhood of $K_k$. These assertions hold uniformly in the translation of the lattice.

\emph{(b) Marked incoming edges and admissible colors.}
Choose a common lattice vertex $u^a$ near $u$. Approximate each radial arc
$g([0,v_k]\zeta_j)$ by a honeycomb edge walk starting at $u^a$ and ending outside $\overline U_k$. Such walks can be chosen within $C_{\mathbb H}a$ of the arcs: follow the finite chain of hexagons crossed by each arc and connect along their edges, doing this separately before and after $q_{k,j}$ with a common intermediate vertex near that point. An arbitrarily small perturbation handles an arc passing through a lattice vertex or along an edge. The initial part lies inside $\Omega_{k,a}$, since the domain contains a fixed neighborhood of $K_k$. Stop at the first boundary vertex $p_j^{k,a}$ of $\Omega_{k,a}$. The final edge $e_j^{k,a}$ joins an interior vertex to a boundary vertex, as required in \cite[Section~3.1.1, p.~11]{Karrila}. Connecting $q_{k,j}$ to the intermediate vertex and following the terminal part of the walk gives a path whose interior lies in
\[
 \Omega_{k,a}\cap B(p_j,r_k/2).
\]
Here and below only the marked endpoint of such an access path lies on the domain boundary.

At fixed $k$, the terminal radial segments are pairwise disjoint compact arcs, even when some $p_j$ coincide. Choose disjoint tracking neighborhoods for these segments. The marks are then distinct and retain their cyclic order. To see the latter directly, erase loops and trim each access path at its last intersection with $\partial K_k$. Its initial point lies on a small arc around $q_{k,j}$, and the resulting disjoint arcs cross the region between $K_k$ and $\partial\Omega_{k,a}$. The Jordan separation theorem forces their terminal points to have the same cyclic order.

We next verify the alternating face prescription. The union of the stopped walks is connected and meets $\partial\Omega_{k,a}$ only at the marked vertices. Take a spanning tree of this union, keeping the terminal edges, and prune its unmarked leaves. The resulting embedded tree has precisely the $2m$ marked boundary vertices as leaves and otherwise lies in $\Omega_{k,a}$. Cutting a Jordan domain along such a tree gives $2m$ components, each incident to one boundary arc between consecutive marks: start with a path between two boundary leaves, then add branches, each of which splits one component in two. Every open hexagonal face of the domain is connected and disjoint from the tree, which uses lattice edges, so it lies in a single component. Assign alternating colors to these components and fix only the boundary faces to their component's color. This is consistent even if a boundary face touches the boundary more than once. Across a marked incoming edge the two incident faces have opposite colors; at any other boundary vertex the interior faces have the same color. All remaining faces are independent fair cells. Hence the measures in \cite[Section~6.1.2, p.~45]{Karrila} are defined on these marked graphs.

\emph{(c) The diagonal on the prescribed lattice sequence.}
The mesh thresholds can be chosen from finitely many positive geometric clearances. At stage $k$ these are the tubular radius of $\partial U_k$, $\dist(K_k,\partial U_k)$, the distances of the finitely many $g(v_k\zeta_j)$ from $\overline U_k$, the widths and separations of the terminal tracking neighborhoods, their clearances from $\partial K_k$ outside the chosen small ordered arcs, and $r_k/8$. Let $c_k>0$ be their minimum. Enlarge the fixed lattice constant $C_{\mathbb H}$ to include the face-diameter bound and, starting with any $\delta_0>0$, take
\[
 \delta_k=\min\{\delta_{k-1}/2,\ c_k/(10C_{\mathbb H})\}.
\]
Every construction above then works for every $a<\delta_k$, independently of the lattice translation. Choose strictly increasing integers $N_k\ge k$ such that $a_\nu<\delta_k$ for every $\nu\ge N_k$, and set
\begin{equation}\label{eq:inner-approximation-diagonal}
 k(\nu)=\max\{k:N_k\le\nu\},\qquad
 \Omega_\nu=\Omega_{k(\nu),a_\nu},\qquad
 e_j^{(\nu)}=e_j^{k(\nu),a_\nu}.
\end{equation}
For the finitely many indices $\nu<N_1$, choose arbitrary admissible marked graphs. This defines an approximation on the entire given sequence, and $k(\nu)\to\infty$.

For all later indices,
$K_{k(\nu)}\subset\Omega_\nu\subset V$; hence every compact subset of $V$ is eventually contained in $\Omega_\nu$, and these domains converge to $V$ in the kernel sense. Write $p_j^{(\nu)}$ for the boundary endpoint of $e_j^{(\nu)}$. The following local access property is stronger than Euclidean endpoint convergence: for every fixed $\ell$ and every $\nu\ge N_\ell$ there is a path
\begin{equation}\label{eq:inner-local-access}
 q_{\ell,j}\longleftrightarrow p_j^{(\nu)}
 \quad\hbox{with interior in }\Omega_\nu\cap B(p_j,r_\ell).
\end{equation}
Indeed, first follow the radial segment from $q_{\ell,j}$ to $q_{k(\nu),j}$, which lies in $K_{k(\nu)}\cap B(p_j,r_\ell/4)$, and then use the terminal access path from (b). In particular $p_j^{(\nu)}\to p_j$. The associated lattice graphs lie inside $V$, and uniform boundedness follows from boundedness of $V$.

\emph{(d) Convergence of the marked conformal coordinates.}
We verify marked convergence by a length--area estimate. Let $f_\nu:\Omega_\nu\to\D$ and $f=g^{-1}:V\to\D$ be normalized at $u$. Kernel convergence gives $f_\nu\to f$ locally uniformly in $V$; see \cite[Section~3.2.3, p.~13]{Karrila}. The maps $f_\nu$ extend continuously to the polygonal boundaries. For a regular radius $r_\ell<t<R_0$, let
\[
 L_{\nu,j}(t)=
 \int_{\Omega_\nu\cap\partial B(p_j,t)}|f_\nu'(z)|\,|dz|,
\]
the total length of the images of all the circle arcs. Cauchy--Schwarz on each circle and the conformal area formula give
\begin{equation}\label{eq:inner-length-area}
 \int_{r_\ell}^{R_0}L_{\nu,j}(t)^2\,\frac{dt}{t}
 \le 2\pi\int_{\Omega_\nu}|f_\nu'(z)|^2\,dA(z)
 =2\pi^2.
\end{equation}
Consequently, we can choose a radius $t=t_{\nu,\ell,j}$, avoiding boundary vertices and tangencies, such that
\[
 L_{\nu,j}(t)\le
 \eta_\ell:=\left(\frac{2\pi^2}{\log(R_0/r_\ell)}\right)^{1/2}.
\]

The intersection of this circle with $\Omega_\nu$ is a finite collection of disjoint crosscuts. There is no whole-circle component: its center $p_j$ is outside $\Omega_\nu$, whereas a simply connected domain containing a circle contains its interior. Cutting a Jordan domain along finitely many disjoint crosscuts gives a tree of complementary components. Since $u$ is outside the circle, and the path in \eqref{eq:inner-local-access} lies inside the smaller ball, one of these crosscuts separates both $q_{\ell,j}$ and $p_j^{(\nu)}$ from $u$. Its image has length at most $\eta_\ell$. A disk crosscut of length $h<1$ cuts off, on the side not containing $0$, a component of diameter at most $2h$: the crosscut and the shorter unit-circle arc joining its endpoints lie in the closed ball of radius $h$ about either endpoint; that convex ball also contains their Jordan interior and excludes $0$. Thus, for $\ell$ large and $\nu\ge N_\ell$,
\[
 |f_\nu(p_j^{(\nu)})-f_\nu(q_{\ell,j})|\le2\eta_\ell.
\]
Taking $\nu\to\infty$ at fixed $\ell$, and then $\ell\to\infty$, yields
\begin{equation}\label{eq:inner-marked-convergence}
 \limsup_{\nu\to\infty}|f_\nu(p_j^{(\nu)})-\zeta_j|
 \le2\eta_\ell+(1-s_\ell)\longrightarrow0.
\end{equation}
Together with convergence of the normalized maps, convergence of the individual prime ends gives marked Carath\'eodory convergence.

\emph{(e) The separating-crosscut condition.}
Fix a mark $j$ and any $0<r<|p_j-u|$. In the notation of \cite[Section~3.2.4, p.~14]{Karrila}, let $S_r$ be the innermost component of $\partial B(p_j,r)\cap V$ separating that prime end from $u$, and fix $w_r\in S_r$. The component of $V\cap B(p_j,r)$ approached by the terminal radial arc is incident to $S_r$; otherwise another circle crosscut would separate $S_r$ from that prime end, contrary to the innermost choice. Choose $\ell$ large enough that $r_\ell<r$ and $q_{\ell,j}$ belongs to this component. There is a fixed path from $q_{\ell,j}$ to $w_r$ lying in $V\cap B(p_j,r)$ except for its endpoint on the circle: use a short segment into the component at $w_r$, then a path inside the component. Its image, including $w_r$, is compact in $V$, so it lies in $\Omega_\nu$ for all sufficiently large $\nu$. Concatenating this path with \eqref{eq:inner-local-access} connects $p_j^{(\nu)}$ to the specified point $w_r$ within $\Omega_\nu\cap B(p_j,r)$, with the two boundary endpoints understood in the usual closure sense. The same construction applies at each fixed radius and permitted reference point.

If repeated prime ends are allowed in the indexing of Karrila's Assumption~5.4, the same construction applies after separating equal disk marks at each stage into distinct, cyclically ordered marks $\zeta_{j,k}\to\zeta_j$, before choosing $\delta_k$. Uniform continuity of $g$ on $\overline{v_k\D}$ allows these perturbations to be chosen so small that the perturbed terminal segments and the short connecting arcs at radius $s_k$ remain within $r_k/8$ of the original segments. The short connecting arcs lie in $K_k$ and join the original $q_{k,j}$ to the perturbed access paths. Thus \eqref{eq:inner-local-access} and the subsequent arguments are unchanged. This also verifies the approximation requirement with repeated limiting marks, completing the verification of the model-family assertion recorded in \cite[proof of Proposition~6.2, p.~46]{Karrila}.
\end{proof}

\section{Geometry of an inner-cell disk}\label{sec:lattice-disk}
This appendix supplies the initial-domain fact used in the exploration invariants of subsection~\ref{subsec:frontier-exploration}.

\begin{lemma}[The lattice disk]\label{lem:lattice-disk}
Let $D=B(z_0,d)$ and use the inner-cell approximation of subsection~\ref{subsec:records} on a triangular lattice of mesh $a$. For sufficiently small $a/d$, the cells contained in $D$ form a nonempty edge-connected set. Their union has no holes and its boundary is one simple cycle of honeycomb edges. The mesh restriction is uniform over translations of the lattice and the center $z_0$.
\end{lemma}
\begin{proof}
Write $x$ for a cell center relative to $z_0$ and $h_1,\ldots,h_6$ for its vertex offsets, and put $M(x)=\max_i|x+h_i|^2$. A decrease of $M$ preserves containment of the cell in $D$. Among the six neighboring-center displacements, choose $v$ making angle at most $\pi/6$ with $-x$. Then
\[
 M(x+v)-M(x)
 \le2x\cdot v+|v|^2+2|v|\max_i|h_i|
 \le-ca|x|+Ca^2,
\]
with constants depending only on the cell geometry. Outside a fixed $O(a)$ neighborhood of $z_0$, both $M(x)$ and $|x|$ decrease under this move. Successive contained cells therefore reach the core of hexagons meeting a fixed $O(a)$-radius disk about $z_0$. For sufficiently small $a/d$, every core cell is contained in $D$. The core is edge-connected: follow a path in this disk through the cells it meets, and use the fact that any two honeycomb faces incident to the same vertex share an edge. This also proves nonemptiness and connects every contained cell to the core.

Every excluded hexagon contains a point outside $D$, and an outward radial ray supplies a chain of excluded hexagons to infinity. The same incidence rule handles passages through vertices. There is consequently no bounded complementary component. At a honeycomb vertex, either zero or two edges separate the contained and excluded cells, so the boundary is a disjoint union of simple cycles. Connectedness and the absence of holes leave exactly one such cycle. All constants are independent of the lattice translation and $z_0$.
\end{proof}

\section{Use of generative AI}
The author conceived the research program before using generative AI. ChatGPT 6 (OpenAI) assisted extensively with proof strategies, mathematical arguments, calculations, and the drafting and revision of the manuscript. The author used Claude Fable 5.2 Max (Anthropic) for partial checks of selected arguments and calculations. The author takes responsibility for the manuscript.

\end{document}